\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm]{geometry}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage{lmodern}
\fi
\usepackage{amsmath,amsthm,amssymb,microtype,xcolor,booktabs}
\ifPDFTeX\microtypesetup{expansion=false}\fi
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,
  urlcolor=blue!50!black,bookmarksdepth=2]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={A derived Kobayashi-Hitchin correspondence and virtual degrees for Haydys-Witten fields on mapping tori},
  pdfauthor={Yexu Xing}}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{mainthm}{Theorem}

\newtheorem{prop}{Proposition}[section]
\newtheorem{cor}[prop]{Corollary}
\newtheorem{lem}[prop]{Lemma}
\theoremstyle{definition}
\newtheorem{example}[prop]{Example}
\newcommand{\End}{\operatorname{End}}
\newcommand{\ad}{\operatorname{ad}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Ext}{\operatorname{Ext}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\HH}{\mathbb H}
\newcommand{\OO}{\mathcal O}
\newcommand{\FF}{\mathcal F}
\newcommand{\GG}{\mathbb G}
\newcommand{\ka}{\mathfrak k}
\newcommand{\uu}{\mathfrak u}
\newcommand{\bp}{\bar\partial}
\newcommand{\vol}{\mathrm{vol}}
\newcommand{\HW}{\mathrm{HW}}
\newcommand{\pair}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\dd}{\mathrm d}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\Alg}{\mathfrak T}
\newcommand{\Mix}{\mathfrak C}
\newcommand{\Real}{\mathfrak H}
\newcommand{\su}{\mathfrak{su}}
\newcommand{\mc}{\operatorname{MC}}
\newcommand{\fix}{\mathfrak l}
\newcommand{\dol}{\mathfrak a}
\newcommand{\mix}{\mathfrak b}
\newcommand{\an}{\mathrm{an}}

\newcommand{\BB}{\mathbf B}
\newcommand{\YY}{\mathbf Y}
\newcommand{\Lie}{\mathfrak g}
\newcommand{\Def}{\operatorname{Def}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\RG}{R\Gamma}
\newcommand{\hlim}{\operatorname*{holim}}
\newcommand{\OOm}{\Omega_{\rm poly}}

\newcommand{\Map}{\operatorname{Map}}
\newcommand{\Fitt}{\operatorname{Fitt}}
\newcommand{\res}{\mathrm{res}}
\newcommand{\Hol}{\mathcal X}
\newcommand{\Sol}{\mathbf{Sol}}
\newcommand{\LA}{\mathbb L}
\newcommand{\dR}{\mathrm d_{\mathrm{dR}}}

\newcommand{\dtest}{\mathrm d_{\mathrm{an}}}
\newcommand{\BBu}{\mathbf B_{\mathrm{pair}}}
\newcommand{\YYu}{\mathbf Y_{\mathrm{pair}}}
\newcommand{\PP}{\mathcal P}
\newcommand{\Str}{\operatorname{Str}}
\newcommand{\Crit}{\operatorname{Crit}}
\newcommand{\cX}{\mathfrak U}
\newcommand{\ct}{\mathrm{cov}}

\title{A derived Kobayashi--Hitchin correspondence and\\
virtual degrees for Haydys--Witten fields on mapping tori}
\author{Yexu Xing}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We study Haydys--Witten fields on the mapping torus of a holomorphic isometry of a polarized projective surface. For irreducible solutions with fixed determinant we identify the real analytic solution stack with a stack of stable triples. Suppose the isometry and its determinant lift come from a generator dense in the maximal compact subgroup of a diagonalizable algebraic group acting with the specified linearizations. We construct a holomorphic enhancement on derived analytic tests, including nonsplit thickenings, and identify its Liouville form with that of an equivariant $(-1)$-shifted cotangent stack on the stable locus. The real equation recovers the real part of this form. In the unrestricted unitary problem, allowing free complex transport gives a $(-2)$-shifted twisted loop stack. We characterize when the tangent comparison for this larger problem extends to marked Artin deformations. For finite-order return we compare localized degrees on projective loci with spectral virtual classes and prove a Lefschetz formula for all lifts of stable pairs.
\end{abstract}

\section{Introduction and main results}\label{ch:1}\label{sec:main}

Let $f$ be a holomorphic isometry of a polarized projective surface $S$. We construct a Kobayashi--Hitchin correspondence for Haydys--Witten fields on its mapping torus. After cutting along a fibre and choosing temporal gauge, we obtain a gradient equation. The gluing preserves the functional, so the energy identity forces every smooth solution to be stationary. The stationary equations define a holomorphic bundle $E$ on $S$ with an endomorphism $\Phi$ valued in the canonical line. The gluing supplies an isomorphism $T:(E,\Phi)\xrightarrow{\sim}f^*(E,\Phi)$.

Only subsheaves preserved by both $\Phi$ and $T$ enter the stability test for $(E,\Phi,T)$. With fixed determinant, Theorem~\ref{thm:main} identifies the real analytic stack of irreducible solutions with the realification of the stack of stable triples. Under the algebraic action hypothesis, $T$ determines a linearization for a finite cover of the acting group (Theorem~\ref{thm:cover}).

The energy identity alone cannot detect nilpotent deformations. At each square-zero step we compute the error in the equations for a graded lift and compare the spaces of corrections. Together with descent, this extends the correspondence to derived analytic families (Theorems~\ref{thm:global}--\ref{thm:form}). The resulting holomorphic stack is equivalent to the stable analytic locus of the $(-1)$-shifted cotangent stack of equivariant bundles. The Liouville form corresponds to the trace pairing on spatial fields and its real part to the one-form on real solutions.

If we let $T$ vary freely as a path from the pair to its pullback, the real dimension of the obstruction space doubles at an irreducible solution with fixed determinant (Proposition~\ref{thm:formal}). For unrestricted unitary gauge, Theorem~\ref{3-thm:test} characterizes when the tangent isomorphism extends to marked deformation classes. Proposition~\ref{2-prop:fat} gives a gauge deformation over a two-parameter Artin ring whose first-order class admits no spectral lift over that ring.

For fixed determinant and $f$ of order $m$, we can impose trivial return after $m$ turns or count all lifts of a stable pair. With the symbol orientation, the weighted count of all lifts over a projective fixed locus is a signed Lefschetz number on vanishing cycles (Theorem~\ref{7-thm:sign}). For the two rotations of $\mathbb P^1\times\mathbb P^1$ in Proposition~\ref{7-thm:example}, this count is $4$ in both cases. With the complex-covector orientation the counts are $-4$ and $0$, respectively.

The \hyperlink{stack-guide}{list of notation} groups the moduli stacks by the data they classify.

\paragraph{Dimensional reduction.}
On a Riemannian product $\R\times W^4$ with metric~$g$, let~$u$ be the positive unit vector along~$\R$ and~$v$ the distinguished unit vector field of the Haydys--Witten equations. Bleher~\cite[Rem.~5.5, Prop.~6.2]{BleRed} uses the angle $\theta=\arccos g(u,v)$. For $v=u$, reduction by translations along~$\R$ gives the Vafa--Witten equations~\cite[\S2.4]{VW} in Witten's conventions~\cite[\S5.3.1, (5.37)]{W}. For comparison, in the flat model $\R^5$ with constant~$v$, reduction along a line at an angle $0<\theta<\pi$ to~$v$ gives the $\theta$-Kapustin--Witten equations. In the same model, reduction along a two-plane gives the extended Bogomolny equations or their twisted variants, and reduction along a four-plane gives the twisted octonionic Nahm equations~\cite[Props.~6.2--6.4]{BleRed}.

Here $\theta=0$ since $u=v=\partial_t$ on the cut cylinder, with~$t$ the interval coordinate. We allow arbitrary time dependence in~\eqref{eq:hw}. Temporal gauge sets the Vafa--Witten scalar to zero on the cylinder, and the energy identity in Lemma~\ref{lem:energy} forces every smooth solution to be stationary. The gluing map~$T$ records the identification of the two ends.

\paragraph{Relation to earlier work.}
The metric problem follows the pattern of the correspondence of Donaldson~\cite{Don} and Uhlenbeck and Yau~\cite{UY}. For real analytic moduli of oriented connections and the issues for pairs see L\"ubke and Teleman~\cite[Thms.~5.5, 5.11, Rem.~5.12]{LT}. Okonek and Teleman~\cite[Thms.~3.3, 3.6, 5.10]{OkTe} prove an orbifold correspondence for toric vortices and compare Fredholm and algebraic virtual classes in that setting. A related use of holonomy occurs for monopoles on a circle times a curve in Charbonneau and Hurtubise~\cite[Def.~2.4, Thm.~4.1]{CH}.

We use the gradient description of Haydys~\cite[\S4.1]{Hay} and a surface functional as in Safronov and Williams~\cite[\S8.2]{SW}. The surface metric input is the twisted quiver theorem of \'Alvarez-C\'onsul and Garc\'ia-Prada~\cite[Thm.~3.1]{AG}. A canonical-bundle-valued pair has a spectral description on the total space of the canonical line~\cite[\S\S1.1--1.4]{TT}. Here the lift enters the stability test and can permute stable factors. See Martinengo~\cite[\S5, Thm.~5.3]{Mar} for infinitesimal deformations of pairs.

The distinction between equivariant objects and fixed isomorphism classes is important in this question. Compare the finite group case for complexes in Beckmann and Oberdieck~\cite[Prop.~3.8]{BO} and the general treatment of homotopy fixed stacks in Aranha et al.~\cite[App.~A]{AK}. For shifted forms on a torus fixed locus see Descombes~\cite[Lem.~6.12]{Des}. Our starting datum is one lift, possibly of infinite order. We construct the group acting on the bundle from this datum and identify the resulting deformation spaces with those of the five-dimensional equation.

For the role of holonomy in product geometries compare Wang~\cite[Thm.~1.17.I]{Wang}. The Higgs field here has degree two as a holomorphic form on the surface. Simpson's correspondence~\cite[Cor.~1.3]{Sim} uses a one-form and additional Chern character conditions. See also Tanaka~\cite[Thm.~1.3]{Tan} for the metric problem on a surface and Bleher~\cite[Def.~2.1, Lem.~2.2]{Ble} for decoupling by an integrated identity.

\paragraph{Two shifts.}
Calaque~\cite[Thm.~2.2]{Cal} proves the shifted symplectic theorem for cotangent stacks. Calaque and Safronov~\cite[Prop.~3.9, Ex.~3.11]{CS} identify the Liouville form under oriented restriction of scalars. We use this for the real part and calculate the primitive directly on invariant spatial fields. For the transport problem, circle integration lowers the degree once more. On a product the categorical comparison and its closed form use Bozec, Calaque and Scherotzke~\cite[Thm.~3.3]{TFT}. We specify the open of spectral objects, the pullback action and the coherent root on a finite cover. Compare the loop and exponential descriptions in Kaubrys~\cite[\S\S6.5--6.7, Prop.~6.13]{Kau} and the surface description of Safronov and Williams~\cite[\S8.2, (27)--(30), Thm.~8.6]{SW}. For the conventions for perturbative twists see Elliott, Safronov and Williams~\cite[Ex.~2.10, Prop.~2.13, Defs.~2.15--2.16, Thms.~10.4--10.6]{ESW}. We make no identification with an off-shell five-dimensional Batalin--Vilkovisky theory.

The projection in the real equation has precedents in Donaldson--Thomas theory on Calabi--Yau fourfolds. See Cao and Leung~\cite[Def.~3.12, Thm.~3.13, Lem.~10.12]{CL}, Borisov and Joyce~\cite[Thm.~3.7(c), Ex.~3.8]{BJ} and Oh and Thomas~\cite[(1)--(4), App.~A]{OTi}. Our projections~\eqref{3-eq:schur} and~\eqref{2-eq:schur} keep the corrections produced by elimination. These matter over nilpotent parameters, where positivity alone cannot separate the equations.

\paragraph{Virtual degrees.}
Joyce, Tanaka and Upmeier~\cite[\S4.2.7, Thms.~4.10--4.11]{JTU} study orientations of this gauge problem. We fix the gauge row and symbol homotopy used below. The spectral comparison uses the obstruction theories of Tanaka and Thomas~\cite[Prop.~5.34]{TT} and Jiang and Kundu~\cite[Prop.~A.6]{JK}. The compactness assumption concerns a selected locus. The group action is induced by the surface automorphism. For the distinction between field-scaling localization and weighted Euler characteristic see Tanaka and Thomas~\cite[\S4]{TTii}.

For proper schemes Behrend~\cite[Thm.~4.18]{Beh} relates a symmetric virtual degree to a weighted Euler characteristic. For analytic comparisons see Kiem and Li~\cite[Def.~1.24, Thm.~1.37]{KL} and Oh and Thomas~\cite[Props.~6.4, 6.13]{OTii}. We construct critical charts in the real section, compare the tangent and cokernel identifications along all nearby zeros, and perturb using a common cotangent test. On the algebraic side the orientation comes from a shifted cotangent stack as in Kinjo~\cite[Thm.~4.9, (4.13)]{Kin}. We need its action on the square root itself. Numbering and page references follow the linked preprint, report or author's version where supplied, and the cited publication otherwise.

\subsection{Stable triples and the algebraic action}\label{scope:stable}

\paragraph{Geometric data.}
Let $S$ be a connected smooth complex projective surface, $\omega$ a K\"ahler form in an ample integral class and $f\in\operatorname{Aut}_{\C}(S)$ an algebraic automorphism with $f^*\omega=\omega$. We impose no order condition on $f$. Use the complex orientation, write $K_S=\bigwedge^2\Omega^1_S$ and identify $f^*K_S$ with $K_S$ by the differential. The metric determines the adjoint $\Lambda_\omega=(\omega\wedge -)^*$ and $\vol_S=\omega^2/2$. For a torsion-free sheaf $A$ of positive rank put
\[
 \deg A=\int_S c_1(A)\wedge\omega,\qquad
 \mu(A)=\deg A/\operatorname{rk}A .
\]
Fix $r\ge2$ and a Hermitian holomorphic line $D$ with Chern curvature $F_D$ satisfying $\Lambda_\omega F_D=0$. Fix a unitary holomorphic lift $\delta:D\xrightarrow{\sim}f^*D$. In particular $\deg D=0$ since $F_D\wedge\omega=(\Lambda_\omega F_D)\vol_S$.

For a bundle $E$ on a space $V$ write $\End E=\mathcal Hom_{\OO_V}(E,E)$ and $\End_0E=\ker(\tr:\End E\to\OO_V)$. In products with a parameter space we suppress pullback from $S$ and write $f$ for $f\times\id$. Juxtaposition of maps denotes composition, with the rightmost map applied first. Over a complex scheme $U$ an object of the groupoid $\Alg(U)$ consists of a rank $r$ vector bundle $E$ on $S\times U$ and algebraic maps
\begin{equation}\label{eq:triple}
 \begin{gathered}
 \Phi:E\longrightarrow E\otimes K_S,\qquad \tr\Phi=0,\qquad
 T:E\xrightarrow{\sim} f^*E,\qquad (T\otimes 1)\Phi=(f^*\Phi)T,\\
 \alpha:\det E\xrightarrow{\sim}D,\qquad (f^*\alpha)\det T=\delta\alpha .
 \end{gathered}
\end{equation}
We call $(E,\Phi,T)$ a triple and include $\alpha$ in the data. An arrow $q:E\xrightarrow{\sim}E'$ satisfies
\[
 (q\otimes1)\Phi=\Phi' q,\qquad T'q=(f^*q)T,\qquad \alpha'\det q=\alpha .
\]
A geometric fibre is \emph{stable} if every coherent subsheaf $A\subset E$ satisfies
\[
 \left.
 \begin{gathered}
 0<\operatorname{rk} A<r,\qquad E/A\ \text{torsion-free},\\
 \Phi(A)\subset A\otimes K_S,\qquad T(A)=f^*A
 \end{gathered}\right\}
 \quad\Longrightarrow\quad \mu(A)<\mu(E)=0.
\]
We call $A$ saturated when $E/A$ is torsion-free. Stability in a family is tested on geometric fibres. Write $(-)^{\an}$ for complex analytification and use a superscript $s$ for stability. Thus $\Alg^{\an,s}$ is the stable open in the analytification of the Deligne--Mumford locus. Section~\ref{sec:atlas} constructs the algebraic stack and its charts and proves analytic openness.

\paragraph{The gauge problem.}
For~$L>0$ put
\[
 M_f=(S\times[0,L])/\big((p,L)\sim(f(p),0)\big)
\]
with its locally product metric and distinguished direction $\partial_t$, where $t\in[0,L]$ is the interval coordinate. Write $\mathcal E_t$ for the restriction of a bundle $\mathcal E$ to the slice at $t$ on the cut cylinder. Glue $D$ by $\delta$ and denote the resulting line with its stationary Chern connection by $(D_f,A_{D_f})$. Let $\mathcal E$ range over rank $r$ Hermitian bundles on $M_f$ equipped with a unitary identification $\det\mathcal E\simeq D_f$. The dagger denotes the Hermitian adjoint, extended to form coefficients by conjugating the form. Use $\uu(\mathcal E)=\{\xi\in\End\mathcal E:\xi^\dagger=-\xi\}$ and $\su(\mathcal E)=\ker(\tr|\uu(\mathcal E))$. Let $\Omega^j(M,V)$ be the smooth $V$-valued $j$-forms on $M$. On $M_f$ a subscript $h$ imposes $\iota_{\partial_t}\eta=0$ on a form $\eta$, and $+$ imposes $*_S\eta=\eta$ for the slice Hodge star. On $S$, $\eta^{p,q}$ denotes the component of type $(p,q)$. For an integer $k\ge4$, write $H^j$ for the $L^2$ Sobolev space of order $j$ on the specified manifold when applied to fields. Our configuration and output spaces are
\[
\begin{aligned}
 \mathcal A_k&=\{A\text{ unitary of order }H^k:\det A=A_{D_f}\},\\
 \mathcal C_k&=\mathcal A_k\times H^k\Omega^{2,+}_h(M_f,\su(\mathcal E)),\\
 \mathcal F_{k-1}&=H^{k-1}(\Omega^1_h\oplus\Omega^{2,+}_h)(M_f,\su(\mathcal E)).
\end{aligned}
\]
For $(A,B)\in\mathcal C_k$ let $\nabla_A$ be its covariant derivative and $F_A=\nabla_A^2$ its curvature. Write $a=A|_{S\times\{t\}}$, $F_a^+=(F_a+*_S F_a)/2$ and $d_a^*$ for the spatial $L^2$ adjoint of the exterior covariant derivative $d_a$. Products of endomorphism-valued forms use wedge product and composition. We use the graded commutator $[u,v]=uv-(-1)^{|u||v|}vu$, with $|u|$ the degree of a homogeneous element in the grading under consideration. In a unitary frame with $\nabla_{A,t}=\partial_t+c$ on sections, the induced derivative of $B$ is $\partial_t B+[c,B]$ in a time-independent coframe. In an oriented orthonormal frame $(e_i)_{i=1}^4$ on a slice set $B_{ij}=B(e_i,e_j)$ and put
\[
 Q(B)_{ij}=\tfrac14\sum_{\ell=1}^4[B_{i\ell},B_{j\ell}],\qquad 1\le i,j\le4.
\]
In Witten's conventions~\cite[(5.28)--(5.29), (5.36)]{W} the Haydys--Witten section $s:\mathcal C_k\to\mathcal F_{k-1}$ is
\begin{equation}\label{eq:hw}
 s(A,B)=\big(\iota_{\partial_t}F_A-d_a^*B,\ 
           \nabla_{A,t}B-2(F_a^+-Q(B))\big).
\end{equation}
Both outputs are trace free since $F_D$ is primitive of type $(1,1)$, hence anti-self-dual. For time-independent fields in temporal gauge $(c=0)$, the equation $s(A,B)=0$ reduces to $d_a^*B=0$ and $F_a^+=Q(B)$. Let $\mathrm{SU}(\mathcal E)$ be the bundle of determinant-one unitary automorphisms. Its group of gauge transformations acts by pullback,
\[
 \mathcal G_{k+1}=H^{k+1}(M_f,\mathrm{SU}(\mathcal E)),\qquad
 (\nabla_A,B)\cdot g=(g^{-1}\nabla_Ag,g^{-1}Bg).
\]
A smooth solution $v$ is \emph{irreducible} if
$\operatorname{Stab}_{\mathcal G_{k+1}}(v)=\mu_r\id_{\mathcal E}$, where $\mu_r=\{\zeta\in\C:\zeta^r=1\}$. We keep these scalar automorphisms. With the coefficient metric $(\xi,\zeta)=-\tr(\xi\zeta)$ on skew endomorphisms, the spatial metric and its time integral are
\[
 \|(\dot a,\dot B)\|_{\rm spatial}^2
  =\int_S\big(|\dot a|^2+\tfrac12|\dot B|^2\big)\vol_S,\qquad
 \int_0^L\|(\dot a,\dot B)\|_{\rm spatial}^2\,\dd t .
\]

\paragraph{Families and the comparison.}
Use open covers of finite-dimensional real analytic spaces. On a ball $U\subset\R^n$ let $\mathcal I=(g_1,\ldots,g_m)$ be an analytic ideal and $i:Z=\{g_1=\cdots=g_m=0\}\hookrightarrow U$. For a real Banach space $V$ write $C^\omega(W,V)$ for real analytic maps $W\to V$, with $W\subset U$ open. Use the sheaves $\OO_U(V)(W)=C^\omega(W,V)$ and $\OO_U=\OO_U(\R)$. Our local model, including maps to $V$, is
\[
 \OO_Z=i^{-1}(\OO_U/\mathcal I),\qquad
 \OO_Z(V)=i^{-1}\!\left(\OO_U(V)/\mathcal I\OO_U(V)\right).
\]
We keep the given ideal, so the quotient may contain nilpotents. Substitution is well defined. For $F\in C^\omega(W,V)$ the difference
$F(u+h)-F(u)=\int_0^1 DF(u+th)h\,\dd t$
belongs to $\mathcal I\OO_U(V)$ whenever the components of $h$ lie in $\mathcal I$, locally where the segment is defined. Lifting the coordinates of a change of presentation in both directions therefore gives inverse maps on the quotients.

For a complex analytic space $Y$ write $Y_\R$ for the real analytic space cut out locally by $\operatorname{Re}g_j=\operatorname{Im}g_j=0$ in the real and imaginary coordinates of a complex chart $Y=\{g_j=0\}_{j=1}^m$. For an \'etale presentation $R\rightrightarrows U$ use the associated stack $[U_\R/R_\R]$. The local equation description preserves fibre products and local isomorphisms, so a common refinement identifies the results from any two presentations.

Locally on $Z$ fix a smooth bundle with the specified determinant. Let $\mathcal C_k(Z)$ and $\mathcal G_{k+1}(Z)$ denote the resulting analytic families, using Banach charts and the preceding quotient. The groupoid defining $\Real$ has objects and arrows
\[
 \begin{gathered}
 v\in\mathcal C_k(Z),\qquad s(v)=0\text{ in }\OO_Z(\mathcal F_{k-1}),\\
 \operatorname{Isom}(v,w)=\{q\in\mathcal G_{k+1}(Z):w\cdot q=v\}.
 \end{gathered}
\]
An arrow is a bundle map in the direction of the isomorphism. Thus $v\cdot g=w$ describes $g:w\to v$. For $q:v\to w$ and $q':w\to u$ the composite is $q'q:v\to u$. In particular the arrow $\zeta\id$ acts on the bundle by $\zeta$. We use this convention for every groupoid of fields below.

Require each ordinary fibre to have a smooth irreducible representative. Allow all choices of local bundle and the corresponding unitary identifications, and stackify for open covers. Time dependence is unrestricted.

\bookmark[level=3,dest=mainthm.1]{Theorem A}
\begin{mainthm}\label{thm:main}
Fix $(S,\omega)$, the isometry $f$, the rank $r$ and the determinant data $(D,\delta)$ as above. Let $\Real$ be the stack of irreducible Haydys--Witten solutions~\eqref{eq:hw} on $M_f$ with fixed determinant and determinant-preserving unitary gauge arrows. Let $\Alg^{\an,s}$ be the complex analytic stack of stable triples $(E,\Phi,T)$ on $S$ with the determinant identification $\alpha$ of~\eqref{eq:triple}. On ordinary real analytic tests, including nonreduced ones, $\Real$ is equivalent to the realification of $\Alg^{\an,s}$
\begin{equation}\label{eq:kh}
 \Real \simeq (\Alg^{\an,s})_\R .
\end{equation}
Every automorphism sheaf is locally constant with scalar group $\mu_r$. The equivalence acts on scalars by the identity of $\mu_r$. At an ordinary solution cut the circle in unitary temporal gauge. Write $\bp_a=\nabla_a^{0,1}$. Take $E=(\mathcal E_0,\bp_{a(0)})$, $\Phi=B(0)^{2,0}/\sqrt2$ and $T:\mathcal E_0\to f^*\mathcal E_0$ the end identification in that gauge, with the given determinant identification. This describes~\eqref{eq:kh} on points. Every family is locally gauge isomorphic to a time-independent one with the gluing of its reference fibre.
\end{mainthm}
Sections~\ref{sec:metric}--\ref{sec:atlas} prove the theorem. Both sides map to a stack of integrable complex fields. Analytic inversion in families preserves the full equation ideal.

\paragraph{The algebraic action.}
For the algebraic enhancement assume in addition that a complex diagonalizable group $G$ of finite type acts on $S$ with a linearized ample line and with a linearization of $D$. For a linearization we write the transport as $T_g:E\to g^*E$ with $T_{g+g'}=g^*T_{g'}\circ T_g$. Write groups additively. In the group formulas $a$ denotes a group element, distinct from the spatial connection. With $G_c$ the maximal compact subgroup, assume
\[
 a\in G_c,\qquad (a|_S,T_a^D)=(f,\delta),\qquad
 \overline{\{na:n\in\Z\}}^{\,\mathrm{top}}=G_c .
\] In particular the powers are Zariski dense. This hypothesis allows a finite cyclic action and torus rotations of infinite order. We do not infer it from invariance of the K\"ahler form.

Let $G^0$ be the identity torus and $d=|\pi_0G|=|G/G^0|$. Choose $w\in G^0$ with $rdw=da$, put $e=a-rw$ and set
\begin{equation}\label{eq:cover}
 H=G^0\times\Z/(rd),\qquad \pi:H\to G,\quad (g,j)\mapsto rg+je,\qquad b=(w,1).
\end{equation}
Since $de=0$, the map $\pi$ is well defined and $\pi(b)=a$. The action of $H$ on $S$ and $D$ is through $\pi$. We fix $w$ once for this action. All derived objects are in characteristic zero. Our grading and tensor signs for complexes $C,C'$ are
\[
 C[i]^j=C^{i+j},\quad d_{C[i]}=(-1)^i d_C,\quad
 d(u\otimes v)=d_Cu\otimes v+(-1)^{|u|}u\otimes d_{C'}v .
\]
For a complex $C$, $H^j(C)=\ker d_C^j/\operatorname{im}d_C^{j-1}$ denotes cohomology. We write $R\Gamma(V,C)$ for derived global sections and $H^j(V,C)=H^j(R\Gamma(V,C))$ for sheaf cohomology. A Sobolev superscript instead precedes a space of fields. Write $\Map$ for a mapping space and use derived tensor products and pullbacks in derived categories. For an object $M$ of the derived category of modules, $M^\vee=R\mathcal Hom(M,\OO)$ denotes its dual over the structure sheaf. A perfect complex is locally represented by a bounded complex of finite rank vector bundles.

For a derived complex scheme $U$ and $j\ge1$ let $\mathrm{Bun}_j^H(S)(U)$ classify $H$-linearized bundles locally isomorphic to $\OO_{S\times U}^{\oplus j}$ on $S\times U$. The action on $U$ is trivial. For $p:X\to Y$ and a point $y:*\to Y$ use the homotopy fibre $\operatorname{hofib}_y(p)=X\times^h_Y\{y\}$, where $\times^h$ is homotopy pullback, so the fixed determinant includes its identification. For a stack $W$ with perfect cotangent complex $\mathbb L_W$ and $n\in\Z$, $T^*[n]W$ denotes the shifted cotangent stack whose fibre at $p:U\to W$ is $\Map_{\OO_U}(\OO_U,p^*\mathbb L_W[n])$. Here $\Map_{\OO_U}$ is the mapping space in the derived $\infty$-category of $\OO_U$-modules. Put
\[
 \BB=\operatorname{hofib}_D\!\left(\det:\mathrm{Bun}_r^H(S)\to\mathrm{Bun}_1^H(S)\right),
 \qquad \YY=T^*[-1]\BB .
\]
We write $t_0$ for classical truncation, restricting the functor of points to ordinary rings. On a stack $W$ with perfect cotangent complex, a closed two-form $\omega_n$ of degree $n$ is shifted symplectic if contraction induces an equivalence $\omega_n^\flat:\mathbb T_W=\mathbb L_W^\vee\xrightarrow{\sim}\mathbb L_W[n]$~\cite[Def.~1.18]{PTVV}.

For a triple on a geometric fibre put
\[
 C_{\Phi,T}=\{u\in H^0(S,\End E):
   (u\otimes1)\Phi=\Phi u,\quad Tu=(f^*u)T\}.
\]
The superscript $\mathrm{simp}$ denotes the locus where $C_{\Phi,T}$ consists of scalars on every geometric fibre. By an $H$-linearized pair here we mean $(E,\Phi)$ with fixed determinant and transports $T_g$ for $g\in H$ satisfying~\eqref{eq:triple} with $(f,\delta,T)$ replaced by $(\pi(g),T^D_{\pi(g)},T_g)$. We take $T=T_b$. Commutation with $T_b$ implies commutation with all transports by the density proved in Lemma~\ref{lem:group}.

\bookmark[level=3,dest=mainthm.2]{Theorem B}
\begin{mainthm}\label{thm:cover}
Assume the algebraic action hypothesis and take $(H,b)$ from~\eqref{eq:cover}. Let $\BB$ be the derived stack of $H$-linearized rank $r$ bundles $E$ on $S$ with an equivariant identification $\det E\simeq D$. Its shifted cotangent stack $\YY=T^*[-1]\BB$ is derived algebraic, with its canonical $(-1)$-shifted symplectic form. It adds an $H$-equivariant derived section $\Phi$ of $\End_0E\otimes K_S$. Let $\Alg$ denote the stack of triples~\eqref{eq:triple}. On the simple loci, where only scalars commute with both $\Phi$ and $T$, evaluation $T=T_b$ induces an equivalence of classical stacks
\begin{equation}\label{eq:classcover}
 (t_0\YY)^{\rm simp}\simeq \Alg^{\rm simp}
\end{equation}
over complex schemes. The equivalence restricts to the stable locus of Theorem~\ref{thm:main} after analytification. In particular it retains the determinant band $\mu_r$ and requires no choice of a root of $T$.
\end{mainthm}
Sections~\ref{sec:cover} and~\ref{sec:cot} prove the theorem. We will use the stack on the analytic open of its truncation specified by stability.

\subsection{Derived real analytic solutions}\label{scope:analytic}

The comparison has to detect a class which lifts as a bundle but fails to lift with its shifted cotangent coordinate. We give such an example in Proposition~\ref{prop:empty}. To distinguish the two lift problems we record the null homotopy of the equation and allow the base itself to have a differential.

\paragraph{Tests.}
We now use $A$ for the coefficient algebra and $A_{\rm conn}$ for a connection. A real analytic test $(Z,A)$ consists of a topological space $Z$ and a sheaf of commutative differential graded (dg) real algebras $A$ with $A^j=0$ for $j>0$. Write $d_A:A^j\to A^{j+1}$ for the differential. A test is bounded if $A^j=0$ for $j<-n$ for some $n\ge0$. Each $z\in Z$ carries a dg residue map $\varepsilon_z:A_z\to\R$ local on $A_z^0$. A section $a\in A^0(V)$ on an open $V$ has continuous value $z\mapsto\varepsilon_z(a_z)$. For a tuple $a=(a_1,\ldots,a_j)$ with values in an open $W\subset\R^j$ require a substitution homomorphism
\[
 C^\omega(W,\R)\longrightarrow A^0(V),\quad F\longmapsto F(a),
 \qquad x_i(a)=a_i,\quad \varepsilon_z(F(a))=F(\varepsilon_z(a)).
\]
It must commute with composition and restriction. A strict map $(Z,A)\to(Z',A')$ consists of a continuous $u:Z\to Z'$ and a local dg map $u^{-1}A'\to A$ respecting this calculus and the residues. Localize this category in the $\infty$-categorical sense at maps for which $u$ is a homeomorphism and $H^j(A'_{u(z)})\to H^j(A_z)$ is an isomorphism for every $z,j$. We use open covers. The input needs no finiteness assumption or splitting.

This ringed-space convention includes dg charts cut out by analytic equations with arbitrary negative generators and differential. It also permits sheaves with no finiteness hypothesis. We use real analytic maps on opens as in~\cite[Def.~4.1.7.1]{Ste} and the dg approach to analytic operations in degree zero as in~\cite[Def.~2.10 and Prop.~2.13]{Pri}. We make no identification of the localization with a different category defined by a geometric envelope. We do not invoke a real analogue of the complex comparison theorem of~\cite{Pri}. See also~\cite[Rems.~4.1.7.4, 4.1.7.7]{Ste}.

For $n\ge0$ write $A_{\langle n\rangle}=\tau_{\ge -n}A$ for the dg quotient
\[
 A_{\langle n\rangle}^j=\begin{cases}A^j& j>-n,\\
 A^{-n}/d_A A^{-n-1}&j=-n,\\0&j<-n.\end{cases}
\]
All limits, colimits and fibres of spaces are homotopical. On the opens of $Z$ write $(-)^\#$ for hypersheafification and $\RG(Z,-)$ for global sections in sheaves of spaces. For a nonpositively graded commutative dg $\C$-algebra $B$ we abbreviate $\YY(\Spec B)$ to $\YY(B)$. For the real analytic realization of the stable locus put
\[
 \begin{aligned}
 \mathcal Y^s_\R(A)&=\hlim_{n\ge0}
    \big[V\longmapsto\YY(A_{\langle n\rangle}(V)\otimes_\R\C)^{s}\big]^\#,\\
 \mathcal Y^s_\R(Z,A)&=\RG(Z,\mathcal Y^s_\R(A)).
 \end{aligned}
\]
Here $A_{\langle n\rangle}(V)$ denotes termwise sections, and the superscript $s$ imposes stability after evaluation at each point of $V$.

\paragraph{The derived equation.}
First work on a \emph{bounded finite chart}. Its degree-zero ring is locally the quotient by finitely many analytic equations on a ball. Each $A^{-i}$ for $i>0$ is finitely presented over $A^0$ and $A^{-i}=0$ for $i\gg0$. Restrict the sheaves to the common zero set of the equations and the degree-zero boundaries. Start with the case
\[
 I=\ker(A\to H^0 A),\qquad I\cap A^0=d_A A^{-1},\qquad
 I\supset A^{<0},\qquad \underbrace{I\cdots I}_{p}=0\ \text{for some power }p\ge1 .
\]
For $j\ge0$ let $\Delta^j$ be the standard simplex with barycentric coordinates $t_0,\ldots,t_j$. Its polynomial differential forms and their extension by $A$ are
\[
 \OOm(\Delta^j)=
 \frac{\R[t_0,\ldots,t_j]\otimes\bigwedge(\dd t_0,\ldots,\dd t_j)}
 {(\sum_{\ell=0}^j t_\ell-1,\ \sum_{\ell=0}^j\dd t_\ell)},\qquad
 R_j=\OOm(\Delta^j)\otimes A .
\]
The variables $t_\ell,\dd t_\ell$ have degrees $0,1$, with $\dd(t_\ell)=\dd t_\ell$ and $\dd(\dd t_\ell)=0$. Over $\C$ we extend the polynomial forms by scalars. Use affine simplex pullbacks. The total differential $\partial$ and product on $R_j$ are
\[
 \begin{aligned}
 \partial(\xi\otimes a)&=\dd\xi\otimes a+(-1)^{|\xi|}\xi\otimes d_Aa,\\
 (\xi\otimes a)(\zeta\otimes b)&=(-1)^{|a||\zeta|}\xi\zeta\otimes ab .
 \end{aligned}
\]
For a Banach space $V$ denote the sheaf of analytic $V$-valued sections over the degree-zero quotient by $\mathcal A_V$, using the ideal quotient of Section~\ref{scope:stable}. For $q\in\Z$ use $R_j^q\langle V\rangle=R_j^q\otimes_{A^0}\mathcal A_V$ for coefficients with values in $V$. In a local affine chart of $\mathcal C_k$ with origin $v_*$ and model space $V_*=T_{v_*}\mathcal C_k$, take $v=(A_{\rm conn},B)$ with $v-v_*\in R_j^0\langle V_*\rangle$ and a witness $\eta\in R_j^{-1}\langle\mathcal F_{k-1}\rangle$. Here $\partial v=\partial(v-v_*)$ for a constant origin. Impose
\begin{equation}\label{eq:zero}
 \partial v=0,\qquad \partial\eta+s(v)=0 .
\end{equation}
Require the reduction over $H^0 A$ to be a classical family with irreducible fibres. In degree $j$ the arrows are determinant-preserving unitary gauges $g$ of total degree zero with $\partial g=0$. Their action is
\[
 (v,\eta)\cdot g=(v\cdot g,g^{-1}\eta g).
\]
Use finite Taylor expansion in $I$ for analytic operations, as in Section~\ref{sec:residual}. The reduction of a closed degree-zero field or gauge is constant on the simplex since its polynomial differential vanishes there. Write $\mathcal Q_j$ for this groupoid. In its nerve $N_i\mathcal Q_j$ consists of strings of $i$ composable arrows, including objects for $i=0$. The local prescription is
\[
 \mathbf{Sol}_{\rm nil}=
 \big[\operatorname{diag} N_\bullet\mathcal Q_\bullet\big]^\#,\qquad
 (\operatorname{diag} N_\bullet\mathcal Q_\bullet)_j=N_j\mathcal Q_j .
\]
The variable $\eta$ records a null homotopy of the equation. The nerve accounts for gauge transformations.

As for $\mathcal Y_\R^s$, write $\Sol(A)$ for the hypersheaf on $Z$ and $\Sol(Z,A)=\RG(Z,\Sol(A))$ for its space of sections. For a bounded finite chart put $\Sol(A)=\hlim_{p\ge1}\Sol_{\rm nil}(A/I^p)$. If $C=(|C|,\OO_C)$ is such a chart, write $\Sol(C)=\Sol(|C|,\OO_C)$ and $\mathcal Y_\R^s(C)=\mathcal Y_\R^s(|C|,\OO_C)$. On a general bounded test $(Z,A)$ define $\Sol(A)$ by hypersheafifying
\begin{equation}\label{eq:extend}
 V\longmapsto \operatorname*{hocolim}_{\,V\to C}\mathbf{Sol}(C)
 \qquad(V\subset Z\text{ open})
\end{equation}
over strict maps $(V,A|_V)\to C$ to bounded finite charts, including open subcharts. A refinement $V\to C'\to C$ acts by pullback from $C$ to $C'$. On an unbounded test use $\Sol(A)=\hlim_{n\ge0}\Sol(A_{\langle n\rangle})$. These prescriptions for $\mathbf{Sol}$ involve only the equation and its gauge action.

\bookmark[level=3,dest=mainthm.3]{Theorem C}
\begin{mainthm}\label{thm:global}
Assume the algebraic action hypothesis of Theorem~\ref{thm:cover}. On the derived real analytic tests of Section~\ref{scope:analytic}, the construction~\eqref{eq:zero}--\eqref{eq:extend} defines a stack $\Sol$ of fixed-determinant fields with a null homotopy of the Haydys--Witten equation, irreducible reduction and unitary gauge arrows. Let $\mathcal Y_\R^s$ be the real analytic realization of the shifted cotangent stack of $H$-linearized bundles with determinant $D$, restricted to stable triples at $b$. There is a natural equivalence
\begin{equation}\label{eq:global}
 \mathbf{Sol}(Z,A)\ \simeq\
 \mathcal Y_{\R}^{s}(Z,A),\qquad \YY=T^*[-1]\BB .
\end{equation}
On ordinary analytic spaces it is the equivalence of Theorems~\ref{thm:main} and~\ref{thm:cover}. It retains the central arrows and compares the entire spaces of lifts along arbitrary morphisms of tests.
\end{mainthm}

Sections~\ref{sec:tests}--\ref{sec:extension} prove the theorem. This includes morphisms mixing the classical parameters with the differential graded directions. Proposition~\ref{prop:local} gives a finite equation for the marked nilpotent fibres. Section~\ref{sec:nonsplit} gives a test whose classical truncation has no retraction even up to homotopy.

\subsection{Holomorphic fields and the Liouville form}\label{scope:hol}

There are two ways to introduce complex coefficients. One comes from the equations for a spatial pair. The other extends all real Taylor coefficients, including those of the moment equation and of unitary gauge. They have different effects even at a smooth point of the classical space.

\paragraph{The spatial equation.}
Use complex tests $(Z,A)$ defined as above with residue $\C$ and holomorphic functional calculus. For a real test let $A_\C=A\otimes_\R\C$. It has this calculus by applying real and imaginary parts of holomorphic functions to the real components of the inputs. Its stalks are local by the squared modulus test. For a complex stack $X$ put $X_{\R}(Z,A)=X(Z,A_\C)$. Write $\mathcal Y^{s}$ for the complex analytic realization of $\YY$ given by the same truncation and descent rule as $\mathcal Y_\R^s$ but evaluating on complex test functions directly.

Define $\Hol$ by the following spatial data, independently of $\BB$. Work with the smooth bundles and fixed unitary end identifications $h$ obtained by cutting smooth irreducible solutions at a reference fibre as in Theorem~\ref{thm:main}. In each such frame let $E$ be the reference bundle at time zero, $\bp_0$ its Dolbeault operator and $h:E\to f^*E$ its gluing. On endomorphism-valued forms use $\sigma_h(u)=h^{-1}(f^*u)h$, with the pullback on form indices. Write $\Omega^{0,i}(V)$ for Dolbeault forms on $S$ valued in $V$ and $H^q\Omega^{0,i}(V)$ for their Sobolev completion of order $q$. On a nilpotent finite chart use $R_j$ over $\C$, with coefficients first. Total degree is the sum of the simplex, dg and Dolbeault degrees. The factor $K_S$ has degree zero. Take $\beta=\sum_{i=0}^2\beta_i$ and $\Psi=\sum_{i=0}^2\Psi_i$ with
\[
 \begin{aligned}
  \beta_i&\in R_j^{1-i}\otimes H^{k+1-i}\Omega^{0,i}(\End_0 E),\\
  \Psi_i&\in R_j^{-i}\otimes H^{k-i}\Omega^{0,i}(\End_0 E\otimes K_S).
 \end{aligned}
\]
The tensors use the Banach-valued convention of Section~\ref{scope:analytic}. Require $\sigma_h(\beta)=\beta$ and $\sigma_h(\Psi)=\Psi$. Use $\bp_0(r\otimes u)=(-1)^{|r|}r\otimes\bp_0 u$ for homogeneous $r\in R_j$, including the holomorphic structure on $K_S$ in the target of $\Psi$. In the total grading impose
\begin{equation}\label{eq:hol}
 D'=\partial+\bp_0+\beta,\qquad (D')^2=0,\qquad [D',\Psi]=0 .
\end{equation}
Here $|D'|_{\rm tot}=1$ and $|\Psi|_{\rm tot}=0$. Modulo $I$ we require a simplex-constant invariant pair with fixed determinant and stable fibres. A complex change of frame $g$ from the frame with gluing $h'$ to that with gluing $h$ has Sobolev order $k+1$, Dolbeault degree and total degree zero, and satisfies $hg=(f^*g)h'$. It preserves the determinant and reduces to an ordinary arrow. Its action is
\[
 (D',\Psi)\cdot g=(g^{-1}D'g,g^{-1}\Psi g).
\]
Conjugation of $D'$ differentiates $g$ in the coefficient directions as well. Apply the nerve, descent and extension of Section~\ref{scope:analytic} over $\C$. The metric serves only to fix the reference frames and norms.

For the comparison with real fields, work in a stationary frame, so all spatial coefficients are independent of $t$ and invariant under $\sigma_h$. Write $\nabla_{A_{\rm conn},t}=\partial_t+c$ and let $a$ be the spatial connection. Put $x_{\rm sc}=\Lambda_\omega B/2$, $y=(\bp_a,\Phi)$ with $\Phi=B^{2,0}/\sqrt2$ and write $\Phi=p\theta$ in a local unit frame $\theta$ of $K_S$. For a trace-free endomorphism $\xi$ use $\bp_a\xi=[\bp_a,\xi]$. The moment map and the infinitesimal complex gauge action are
\[
 M(y)=i\Lambda_\omega F_a+[p,p^\dagger],\qquad R_y\xi=(\bp_a\xi,[\Phi,\xi]).
\]
For the witness $\eta=(\eta_A,\eta_B)$ in~\eqref{eq:zero}, put $\eta_1=(\eta_A^{0,1},\eta_B^{2,0}/\sqrt2)$ and $\eta_2=\Lambda_\omega\eta_B/2$. With $R_y^*$ the Hermitian $L^2$ adjoint for the direct sum metric, the stationary metric constraint is
\[
 c-ix_{\rm sc}=0,\qquad M(y)=0,\qquad \eta_2=0,\qquad R_y^*\eta_1=0 .
\]
We give the comparison on these representatives in Section~\ref{sec:global}.

Fix a real solution $x$ and its stationary pair $y$. For an augmented finite local complex differential graded algebra $B$ with residue $\C$ and nilpotent kernel $\mathfrak m$, define $\widehat{\Sol}^{\,\C}_x(B)$ by taking the complex-linear Taylor extensions of the real equations, witnesses and gauges of~\eqref{eq:zero} at $x$ with increments in $\mathfrak m$. Mark the reduction at $x$, that is, include a chosen identification of the reduction with $x$. Abbreviate evaluation on the one-point test with algebra $B$ by $\Hol(B)$. For a holomorphic point use $\widehat{\Hol}_y(B)=\operatorname{hofib}_y(\Hol(B)\to\Hol(\C))$. Write $\overline B$ for the same real algebra with scalar action $z\cdot b=\bar z b$. For a complex functor $X$ put $\overline X(B)=X(\overline B)$ and denote the corresponding point of $\overline{\Hol}$ by $\bar y$.

\bookmark[level=3,dest=mainthm.4]{Theorem D}
\begin{mainthm}\label{thm:hol}
Assume the algebraic action hypothesis. On derived complex analytic tests let $\Hol$ be the stack of invariant spatial fields $(D',\Psi)$ satisfying~\eqref{eq:hol}, with stable reduction and determinant-preserving complex changes of frame. Let $\mathcal Y^s$ be the complex analytic realization of the stable locus of the equivariant shifted cotangent stack $\YY$ of Theorem~\ref{thm:cover}. For the real solution stack $\Sol$ of Theorem~\ref{thm:global} and the realification $\Hol_\R(Z,A)=\Hol(Z,A_\C)$, there are natural equivalences on real and complex tests, respectively,
\begin{equation}\label{eq:enh}
  \Sol\simeq\Hol_\R,\qquad \Hol\simeq\mathcal Y^s .
\end{equation}
The first is induced by the stationary metric constraint and complex gauges. The construction is independent up to equivalence of the reference frames and the Sobolev order $k\ge4$. The composite on real tests is the comparison of Theorem~\ref{thm:global}. Fix a real solution $x$ with stationary pair $y$. On finite local augmented complex dg algebras $B$ as above, the complex Taylor extension of the marked real equations, witnesses and gauges factors naturally into the marked holomorphic deformation problem at $y$ and its conjugate
\begin{equation}\label{eq:double}
 \widehat{\Sol}^{\,\C}_x(B)\ \simeq\
 \widehat{\Hol}_y(B)\times\widehat{\overline{\Hol}}_{\bar y}(B).
\end{equation}
It intertwines conjugation with exchange of factors and the automorphisms of $x$ with their actions on the two factors.
\end{mainthm}
Section~\ref{sec:hol} proves the theorem. The product describes scalar extension around a real solution. We make no global assertion about complex solutions far from the real locus.

\paragraph{The form to be compared.}
For either ground field $\Bbbk\in\{\R,\C\}$ use the following convention on the given tests. To define forms we use free resolutions over $\Bbbk$. A free analytic germ has a convergent degree-zero coordinate ring, allowing the union over finite coordinate subsets, and freely adjoined graded generators in negative degrees with differential in earlier generators. For a resolution $P\to A$ by such germs let $\Omega^1_P$ represent derivations satisfying the analytic chain rule and put $\LA_A=\Omega^1_P\otimes_P A$. To take exterior derivatives retain the resolution. Write $\Omega^p=\bigwedge_P^p\Omega_P^1$ for $p\ge0$, $\dtest:\Omega^p\to\Omega^{p+1}$ for the analytic exterior derivative and $E(p)=\Omega^p[p]$. Thus $d_E|_{E(p)}=(-1)^p d_{\Omega^p}$ and the usual exterior differential becomes $\dR:E(p)^m\to E(p+1)^{m-1}$. These differentials anticommute because $d_{\Omega}$ commutes with the exterior derivative before shifting. The completed complex of closed forms of weight $p$ is
\[
 C(p)^m=\prod_{i\ge0} E(p+i)^{m-2i},\qquad
 (Dx)_i=d_E x_i+\dR x_{i-1},\quad x_{-1}=0 .
\]
For each finite weight window use derived sheaves with Postnikov completion, that is, take the limit of the good lower truncations, and then take the limit over the windows. The same Postnikov convention applies to a single weight and to module-valued operations. A one-form of degree $-1$ on a stack assigns to its test objects, naturally with all homotopies, sections of the space of $E(1)[-2]$. The space of a complex $M$ over $\Bbbk$ is $\Map_{\Bbbk}(\Bbbk,M)$, taken locally and with descent for sheaves. For an $A$-module this is equivalently $\Map_A(A,M)$ by adjunction. The mixed differential on $C(p)$ is only $\Bbbk$-linear, so we use the first description there. A closed two-form of degree $-1$ uses $C(2)[-3]$. The exterior derivative of a one-form gives the closed lift $(\dR x,0,\ldots)$. Nondegeneracy means the leading form identifies the perfect tangent with its dual shifted by $[-1]$, checked on bounded charts and compatibly on truncations. For a stack $W$, an object $x\in W(A)$ and a connective dg $A$-module $N$ represented in degrees $\le0$, we test the tangent by
\[
 \operatorname{hofib}_x\big(W(A\ltimes N)\to W(A)\big),
 \qquad A\ltimes N=A\oplus N,\quad N^2=0 .
\] Section~\ref{sec:forms} gives the resolution and evaluation details.

Take the trace in Serre duality normalized by Dolbeault integration on $S$. For a variation of~\eqref{eq:hol} over $A\ltimes N$ write $(\dot\beta,\dot\Psi)$ for the $N$-components of $(\beta,\Psi)$ in an extended graded frame. Consider the degree $-1$ functional
\begin{equation}\label{eq:primitive}
 \lambda_{\rm cut}(\dot\beta,\dot\Psi)
       =\int_S\tr(\Psi\,\dot\beta).
\end{equation}
In this formula $\Psi$ is the base field. Multiply with coefficients on the left and take the component of Dolbeault degree two. We will give a simplicial meaning to the formula, in particular when no frame is preferred. On the real equation let $\lambda_{\HW}$ be the descent from the stationary constraint of the real one-form
\[
 \frac1L\operatorname{Re}\int_0^L \lambda_{\rm cut}(\dot\beta(t),\dot\Psi(t))\,\dd t .
\]
Here dots denote the square-zero variation, with $t$ held fixed. Hereafter $\pi$ in a cotangent formula denotes the bundle projection. For $\pi:\YY\to\BB$ write $\lambda_{\YY}$ for the Liouville form, evaluation of the tautological covector on $d\pi$. In other words, $\lambda_{\YY}|_{(E,\xi)}(v)=\xi(d\pi(v))$, with $\xi$ the tautological shifted covector in the normalization of Theorem~\ref{thm:cover}.

\bookmark[level=3,dest=mainthm.5]{Theorem E}
\begin{mainthm}\label{thm:form}
Under the hypotheses of Theorem~\ref{thm:hol}, write
\[
 u:\Sol\xrightarrow{\sim}\Hol_\R,\qquad
 v:\Hol\xrightarrow{\sim}\mathcal Y^s
\]
for the comparisons~\eqref{eq:enh} from real solutions to realified spatial fields and from holomorphic spatial fields to stable equivariant pairs. Formula~\eqref{eq:primitive} defines a degree $-1$ one-form $\lambda_{\rm cut}$ on $\Hol$. For the analytic Liouville form $\lambda_{\YY}^{\an}$ on $\mathcal Y^s$ and the stationary form $\lambda_{\HW}$ on $\Sol$ one has
\[
 \lambda_{\rm cut}\simeq v^*\lambda_{\YY}^{\an},
 \qquad
 \lambda_{\HW}\simeq u^*\operatorname{Re}\lambda_{\rm cut}.
\]
Here $\lambda_{\YY}^{\an}$ is obtained by evaluation followed by the analytic chain rule, and $\operatorname{Re}\lambda_{\rm cut}$ is a form on $\Hol_\R$. In particular the exterior derivatives are identified as closed $(-1)$-shifted symplectic forms on the respective stacks. These comparisons respect determinant-preserving arrows and general test pullbacks.
\end{mainthm}
Sections~\ref{sec:forms}--\ref{sec:trace} prove the theorem. Section~\ref{sec:coords} computes the correction to the primitive on critical coordinates. The real form in the theorem is a form on the derived solution stack. We do not posit a nondegenerate local two-form on the entire space of arbitrary time-dependent inputs.

\subsection{How far does the tangent identification extend?}\label{scope:transport}

Keep $S,\omega,f,M_f,L$ and put $K=K_S$. Here we allow any Hermitian bundle $\mathcal E$ of rank $r\ge1$, all unitary connections and all skew-Hermitian horizontal self-dual fields, including their traces. Ordinary fields and gauges here are smooth. All gauges cover the identity. Write $\mathcal G=\Gamma(M_f,\mathrm U(\mathcal E))$ for the group of smooth sections of the unitary automorphism bundle. Use the section~\eqref{eq:hw} with coefficients in $\uu(\mathcal E)$. The equation and infinitesimal gauges are
\begin{equation}\label{3-eq:hw}
 s(A,B)=0,\qquad \operatorname{Lie}\mathcal G=\Omega^0(M_f,\uu(\mathcal E)).
\end{equation}
With $\Lambda_\omega$ contraction by $\omega$, write $\nabla_{A,t}=\partial_t+c$ in a unitary frame and set
\begin{equation}\label{3-eq:variables}
 x=\tfrac12\Lambda_\omega B,\qquad \Phi=B^{2,0}/\sqrt2,\qquad
 U=(c-ix)/\sqrt2,\qquad D_t=\partial_t+\sqrt2 U .
\end{equation}
At a smooth solution put $E=(\mathcal E_0,\bp_{a(0)})$ and use $\Phi$ on $E$ for the restriction of the field at time zero. In a cut frame with end identification $h:\mathcal E_0\to f^*\mathcal E_0$, positive holonomy means
\[
 \dot U_{\rm par}(t)=-\sqrt2\,U(t)U_{\rm par}(t),\quad U_{\rm par}(0)=\id,\quad T=hU_{\rm par}(L).
\]
The resulting pair $(E,\Phi)$ is algebraic, and $T$ intertwines it with its pullback (Proposition~\ref{3-thm:real}). We use~\eqref{eq:triple} and its arrows with the conditions on determinant, trace and stability omitted.

Let $X=\operatorname{Tot}_S K=\Spec_S\operatorname{Sym}_{\OO_S}K^{-1}$ with projection $\rho:X\to S$. The spectral sheaf $P$ corresponds under the affine projection to the $\operatorname{Sym}K^{-1}$-module
\[
 \rho_*P=E,\qquad \ell\cdot v=(1\otimes\ell)\Phi(v)
 \quad(\ell\in K^{-1},\ v\in E).
\]
The lift of $f$ to $X$ is induced by the inverse of $f^*K\simeq K$ on fibres. Write $T$ also for $P\xrightarrow{\sim} f^*P$. For $j\ge0$ define
\[
 Z^j=\ker\bigl(T^{-1}f^*(-)T-1\colon
 \Ext_X^j(P,P)\longrightarrow\Ext_X^j(P,P)\bigr)
\]
with $\Ext_X^j(P,P)=\operatorname{Hom}_{D(X)}(P,P[j])$ in the derived category of $\OO_X$-modules. For classes $u,v$ of degrees $i,j$ the Yoneda product is $uv=u[j]\circ v$. In particular $Z^0$ is the endomorphism algebra of the triple.

Fix a solution $v_0$ and its triple $\tau_0$. Let $R$ range over ordinary local Artin $\R$-algebras with residue $\R$ and maximal ideal $\mathfrak m$, and put $R_\C=R\otimes_\R\C$. The real variation space and the group of gauges reducing to the identity are
\[
 V=(\Omega^1\oplus\Omega_h^{2,+})(M_f,\uu(\mathcal E)),\qquad
 \mathcal G_1(R)=\exp(\operatorname{Lie}\mathcal G\otimes_\R\mathfrak m).
\]
 With $\pi_0$ denoting isomorphism classes, define
\[
 \begin{aligned}
 \mathcal D_{\HW}(R)&=\{\dot v\in V\otimes_\R\mathfrak m:
 s(v_0+\dot v)=0\}/\mathcal G_1(R),\\
 \mathcal D_f(R)&=\pi_0\{(\tau,\iota):\tau\text{ a triple over }R_\C,\ 
      \iota:\tau|_{\C}\xrightarrow{\sim}\tau_0\}.
 \end{aligned}
\]
The gauge action is on $v_0+\dot v$ and the triple arrows preserve $\iota$. For either functor let $T\mathcal D=\mathcal D(\R[\epsilon]/(\epsilon^2))$. The map $T\mathcal D_{\HW}\to T\mathcal D_f$ records the first variation of $(\bp_a|_0,\Phi|_0,T)$. A tangent vector lifts to order $n\ge2$ if it lies in the image of $\mathcal D(\R[\epsilon]/(\epsilon^{n+1}))\to T\mathcal D$ under reduction modulo $\epsilon^2$.

\bookmark[level=3,dest=mainthm.6]{Theorem F}
\begin{mainthm}\label{3-thm:test}
Fix any smooth solution of~\eqref{3-eq:hw} with unrestricted unitary gauge and its triple $(E,\Phi,T)$. For a local Artin real algebra $R$ with residue $\R$, let $\mathcal D_{\HW}(R)$ and $\mathcal D_f(R)$ be the sets of marked isomorphism classes of deformations of the solution over $R$ and of the triple over $R_\C=R\otimes_\R\C$, respectively. For the spectral sheaf $P$ of $(E,\Phi)$ on $X=\operatorname{Tot}_S K_S$, write $Z^j$ for the invariants of $T^{-1}f^*(-)T$ in $\Ext_X^j(P,P)$. Put $T\mathcal D=\mathcal D(\R[\epsilon]/(\epsilon^2))$. Restriction and holonomy induce a real-linear isomorphism $T\mathcal D_{\HW}\to T\mathcal D_f$. The following conditions are equivalent.
\begin{enumerate}
\item This map extends to a natural isomorphism $\mathcal D_{\HW}\simeq\mathcal D_f$.
\item Every tangent vector lifting to $\R[\epsilon]/(\epsilon^3)$ for $\mathcal D_f$ also lifts for $\mathcal D_{\HW}$.
\item The algebra $Z^0$ is commutative and $au=ua$ for every $(a,u)\in Z^0\times Z^1$.
\end{enumerate}
If these conditions fail, a single tangent vector extends to every order for the triple and fails at second order for the gauge equation.
\end{mainthm}

Propositions~\ref{3-thm:real}, \ref{3-thm:dg} and~\ref{3-thm:finite} justify the construction and the tangent map. Section~\ref{3-sec:test} proves the criterion. The statement concerns marked classes. The infinitesimal automorphisms on the two sides have different real dimensions, as~\eqref{3-eq:hodge} shows.

\subsection{The virtual Lefschetz formula}\label{scope:lifts}

The notation $X$ will now refer to a coarse moduli scheme. Return to the data of Theorem~\ref{thm:main}, with $f$ of order $m\ge1$ and $G=\langle f\rangle$. For a lift $h:V\xrightarrow{\sim} f^*V$ put $h^{(1)}=h$ and $h^{(j+1)}=(f^j)^*h\circ h^{(j)}$ for $j\ge1$. Its return $h^{(m)}$ is an automorphism of $V$. Require $\delta^{(m)}=\id_D$ and fix $c_2(E)$. A \emph{pair} is the datum~\eqref{eq:triple} without $T$, retaining the determinant identification $\alpha$. Require slope stability before lifting, so $\deg A<0$ for every saturated $\Phi$-invariant subsheaf of smaller positive rank.

Choose a $G$-invariant open $\cX$ of this stable pair stack. The generator acts by $(E,\Phi,\alpha)\mapsto(f^*E,f^*\Phi,\delta^{-1}f^*\alpha)$. Assume $\cX$ is a $\mu_r$-gerbe over a quasi-projective coarse scheme $X$ of finite type. Thus on an \'etale cover $\{U_i\to X\}$ there are equivalences
$\cX\times_X U_i\simeq U_i\times B\mu_r$
with the specified scalar action, where $B\mu_r$ classifies $\mu_r$-torsors. This includes nonreduced bases. Assume the scheme equalizer $F=X^f=\operatorname{Eq}(f,\id_X)$ is projective. The space $X$ itself need not be proper.

Over $F$ adjoin all lifts
\begin{equation}\label{7-eq:lift}
 h:E\xrightarrow{\sim}f^*E,\qquad (h\otimes1)\Phi=(f^*\Phi)h,\qquad
 (f^*\alpha)\det h=\delta\alpha .
\end{equation}
Let $Z$ be the \'etale sheaf on $F$ associated to
$U\mapsto\pi_0\{(E,\Phi,\alpha,h)\text{ over }U\text{ as in }\eqref{7-eq:lift}\}$
with underlying pair inducing the given map $U\to F$. There is no condition on $h^{(m)}$. For $x\in F$ represented by $(E,\Phi,\alpha)$, $h^{-1}f^*(-)h$ acts on $A^j=H^j(S,\End_0E)$ independently of the scalar choice of lift. Since $h^{(m)}$ is an automorphism of the pair in $\cX$, it belongs to $\mu_r\id_E$. Its conjugation action is trivial, so the action on $A^j$ factors through $G$. Thus $(A^j)^G=\ker(h^{-1}f^*(-)h-1)$ on $A^j$. Put
\begin{equation}\label{7-eq:parity}
 \chi_f(x)=\sum_{j=0}^2(-1)^j\dim_\C(A^j)^G,\qquad
 \chi_0=\sum_{j=0}^2(-1)^j\dim_\C A^j .
\end{equation}
Writing $\chi(S,V)=\sum_{j=0}^2(-1)^j\dim_\C H^j(S,V)$, we have $\chi_0=\chi(S,\End E)-\chi(S,\OO_S)$. The degree-four term of $\operatorname{ch}(E^\vee)\operatorname{ch}(E)$ is $(r-1)c_1(D)^2-2rc_2(E)$ and its degree-two term vanishes. Riemann--Roch therefore gives
\[
 \chi_0=(r^2-1)\chi(S,\OO_S)+(r-1)c_1(D)^2-2r c_2(E),
\]
where top-degree classes are evaluated on $[S]$.

\paragraph{The two local degrees.}
In the irreducible quotient by the effective group $\mathcal G_{k+1}/\mu_r$, let $Z_{\HW}$ consist of the zeros of~\eqref{eq:hw} admitting a smooth irreducible representative whose pair under Theorem~\ref{thm:main} lies in $\cX$. Near these zeros use the whole section~\eqref{eq:hw} with the fixed determinant and trace-free conditions of Theorem~\ref{thm:main}. At a zero $z$ let $P_z$ denote the derivative of $s$ on the quotient. Orient its real determinant line
\[
 \det P_z=\bigwedge\nolimits^{\rm top}_{\R}\ker P_z
          \otimes\big(\bigwedge\nolimits^{\rm top}_{\R}\operatorname{coker}P_z\big)^\vee .
\]
Write $e,e_I$ for the componentwise local Fredholm degrees with the two orientations below. For either orientation the coefficient at a compact isolated component is the signed sum $\sum_{s'(z)=0}\operatorname{sign}_z(s')$ for a sufficiently small transverse perturbation $s'$ in an isolating neighbourhood. Here the signs compare the induced orientation with the canonical orientation at an invertible derivative, and $\deg$ sums the coefficients.

At $z$ let $x\in F$ be its underlying pair class and $T_xF=\operatorname{Hom}_\C(\mathfrak m_x/\mathfrak m_x^2,\C)$ its Zariski tangent space, with $\mathfrak m_x$ the maximal ideal of $\OO_{F,x}$. For $e$ orient $\ker P_z$ by variation of the pair in $T_xF$ and $\operatorname{coker}P_z$ by the complex dual orientation. Let $Y$ represent a class in $\operatorname{coker}P_z$ and let $v$ be the orthogonal gauge-slice representative of an element of $\ker P_z$, with spatial part $v_{\rm sp}=(\dot a,\dot B)$. Polarize the spatial norm of Section~\ref{scope:stable} to obtain $\langle-,-\rangle_{\rm spatial}$. Identify the underlying real covectors by taking real parts, with pairing
\begin{equation}\label{4-eq:pair}
 ([Y],v)\longmapsto \frac1{2\sqrt2 L}\int_0^L
 \pair{Y(t)}{v_{\rm sp}(t)}_{\rm spatial}\,\dd t .
\end{equation}

For $e_I$ fix a representative $(A,B)$ of $z$ and write $A_t$ for its time coefficient. Now take an arbitrary variation $v\in T_{(A,B)}\mathcal C_k$ before passing to the quotient. Let $(\alpha',\psi,b,c')$ be its components in the coordinates $(\bp_a,\Phi,\Lambda_\omega B/2,A_t)$. Set $u=(c'-ib)/\sqrt2$. For $\xi\in H^{k+1}\Omega^0(M_f,\su(\mathcal E))$ use the infinitesimal action and its weighted $L^2$ adjoint
\[
 \mathcal D\xi=(d_A\xi,[B,\xi]),\qquad
 \pair{\mathcal D^*v}{\xi}_{L^2}=\pair v{\mathcal D\xi}_{L^2},
\]
giving the time component weight one. For the linearized output $(Y_A,Y_B)=ds_{(A,B)}(v)$ in the order of~\eqref{eq:hw}, its pair and scalar components are
\[
 Y_1=(Y_A^{0,1},Y_B^{2,0}/\sqrt2),\qquad Y_2=\tfrac12\Lambda_\omega Y_B .
\]
 With gauge row $\mathcal D^*$, define
\[
 P_{\rm aug}v=\big(Y_1/\sqrt2,-(\mathcal D^*v+iY_2)/2\big),\qquad
 I(\alpha',\psi,u)=(i\alpha',-i\psi,iu).
\]
The same $I$ acts on the source and target of the augmented operator. Transport the complex orientation of $(P_{\rm aug}-I P_{\rm aug} I)/2$ along the segment to $P_{\rm aug}$ and cancel the invertible gauge block. Since each scalar stabilizer has order $r$, set
\[
 N_{\ct}(f;X)=\tfrac1r\deg e(s;Z_{\HW}),\qquad
 N_I(f;X)=\tfrac1r\deg e_I(s;Z_{\HW}).
\]

\paragraph{The trace on the pair space.}
Let $\BBu$ classify derived bundles with the given determinant identification and no lift, and put $\pi:\YYu=T^*[-1]\BBu\to\BBu$. Use the orientation $\mathcal L=\pi^*\det\mathbb L_{\BBu}$ with square identification $\mathcal L^{\otimes2}\simeq\det\mathbb L_{\YYu}$ from the cotangent triangle. Write $\PP$ for the perverse sheaf on $X$ obtained by descent with this orientation. On a smooth complex chart $U$ of dimension $n$ with holomorphic function $W:U\to\C$ let $C=\Crit(W)$ be the zero scheme of $dW$. Subtract the local critical value of $W$. Write $C_{\rm red}$ for the underlying reduced space, $K_U=\bigwedge^n\Omega_U^1$ and $Q$ for the $\mu_2$-torsor on $C_{\rm red}$ of isomorphisms $\mathcal L\simeq K_U$ compatible on squares. Let $i:W^{-1}(0)\hookrightarrow U$ be the inclusion and $\psi_W$ the nearby cycles functor. For a constructible complex $M$ on $U$ use unshifted vanishing cycles $\phi_W$ given by the triangle
\[
 i^*M\longrightarrow\psi_W M\longrightarrow\phi_W M\longrightarrow i^*M[1].
\]
With $\C_U$ the constant sheaf and $\C_{\rm sgn}$ the one-dimensional representation on which $-1\in\mu_2$ acts by $-1$, the chart description is
\[
 \PP|_{C_{\rm red}}\simeq
 \big((\phi_W(\C_U[n]))[-1]\big)|_{C_{\rm red}}
 \otimes (Q\times_{\mu_2}\C_{\rm sgn}).
\]
In particular the zero function with chart orientation gives $\C_U[\dim_\C U]$. Write $\HH_c^j(V,M)=H^j(R\Gamma_c(V,M))$ for compactly supported hypercohomology. Use geometric pullback with the specified orientation and set
\[
 L(f,\PP)=\sum_{j\in\Z}(-1)^j\tr\big(f^*\mid\HH_c^j(X^{\an},\PP)\big).
\]
For a stalk complex $P$ and endomorphism $u$, put $\Str(u\mid P)=\sum_{j\in\Z}(-1)^j\tr(H^j(u))$. We use Behrend's function~\cite[\S\S1.1--1.2, Def.~1.4]{Beh} and Euler integration with compact supports. For a projective scheme $P$ embedded in a smooth variety $M$ with ideal $\mathcal I$, let $D'$ range over components of the normal cone $C_{P/M}=\operatorname{Spec}_P\bigoplus_{j\ge0}\mathcal I^j/\mathcal I^{j+1}$, with generic lengths $m_{D'}$ and reduced images $A_{D'}$. With $\operatorname{Eu}$ the local Euler obstruction extended by zero, put
\[
 \nu_P=\sum_{D'}(-1)^{\dim A_{D'}}m_{D'}\operatorname{Eu}_{A_{D'}},\qquad
 \chi(P,\nu)=\sum_{j\in\Z}j\chi_c(\nu^{-1}(j))
\]
for integer-valued constructible $\nu$, with $\chi_c(W)=\sum_{j\in\Z}(-1)^j\dim_\C H_c^j(W,\C)$.

\bookmark[level=3,dest=mainthm.7]{Theorem G}
\begin{mainthm}\label{7-thm:sign}
Under the hypotheses of Section~\ref{scope:lifts}, let $G=\langle f\rangle$ be the finite group acting on the chosen open stack $\cX$ of pairs stable before lifting. Write $X$ for its coarse scheme, $F=X^f$ for the projective fixed scheme and $\PP$ for the perverse sheaf of vanishing cycles on $X$ with the orientation specified above. Include all determinant-compatible lifts~\eqref{7-eq:lift}, with no prescribed return. The corresponding solution classes $Z_{\HW}$ in the effective gauge quotient form a compact isolated subset of the irreducible zero set. The complex-covector and symbol orientations defining $N_{\ct}$ and $N_I$, respectively, are well defined and $\chi_f$ is locally constant modulo two on $F$. One has
\begin{align}
 N_{\ct}(f;X)&=\chi(F,\nu_F),\label{7-eq:cov}\\
 N_I(f;X)&=\chi\big(F,(-1)^{\chi_f}\nu_F\big)
          =(-1)^{\chi_0}L(f,\PP).\label{7-eq:trace}
\end{align}
More precisely the supertrace on the stalk at $x\in F$ is
\begin{equation}\label{7-eq:stalk}
 \Str(f^*\mid \PP_x)=(-1)^{\chi_0-\chi_f(x)}\nu_F(x).
\end{equation}
\end{mainthm}
Sections~\ref{7-sec:germs} and~\ref{7-sec:sign} give the degree formulas. Section~\ref{7-sec:trace} proves the trace identities. Prescribing the return can change the count, as the rotations in Proposition~\ref{7-thm:example} illustrate.

\section{Stationarity and the classical correspondence}\label{ch:2}

\subsection{Energy and stationarity}\label{sec:metric}

We first separate two issues in the proof of Theorem~\ref{thm:main}. An energy identity forces stationarity on ordinary fibres and leaves the gluing undetermined. For a family over a nonreduced base the same positivity argument would lose the nilpotent directions. We therefore eliminate the time-dependent modes by analytic changes of coordinates in Section~\ref{sec:time}.

\begin{lem}\label{lem:energy}
Let the slice be any closed oriented Riemannian four-manifold and the gluing map an orientation-preserving isometry. Allow all unitary connections and all skew-Hermitian horizontal self-dual fields in~\eqref{eq:hw}. Use the metric of Section~\ref{scope:stable}. For a skew-Hermitian endomorphism field $\xi$ and a slice configuration $z=(a,B)$ put
\[
 d_z\xi=(d_a\xi,[B,\xi]),\quad
 \mathcal H(z)=\pair{F_a^+}{B}-\tfrac13\pair{Q(B)}B .
\]
The pairings in $\mathcal H$ are the ordinary real $L^2$ pairings with coefficient metric $-\tr$. Writing $\nabla_{A,t}=\partial_t+c$, we have
\[
 s=\partial_t z-d_zc-X(z),\qquad
 X=\operatorname{grad}\mathcal H=(d_a^*B,2(F_a^+-Q(B))).
\]
In temporal gauge every smooth solution is constant in time with $X=0$. Conversely any such slice with a unitary identification with its pullback preserving both fields gives a solution. Arrows are precisely the time-independent slice isomorphisms respecting the identification. The statement restricts to trace-free $B$ and fixed determinant when the determinant connection is stationary with anti-self-dual curvature and preserved by the gluing.
\end{lem}
\begin{proof}
Parallel transport identifies the bundle over the cut interval with the initial bundle. In an oriented orthonormal coframe put $e^{ij}=e^i\wedge e^j$ and
\[
 \omega_1=e^{12}+e^{34},\qquad
 \omega_2=e^{13}-e^{24},\qquad
 \omega_3=e^{14}+e^{23}.
\]
For $B=\sum_{j=1}^3 b_j\omega_j$ direct contraction gives
\begin{equation}\label{2-eq:cyclic}
 Q(B)=\tfrac12\big([b_2,b_3]\omega_1+[b_3,b_1]\omega_2+[b_1,b_2]\omega_3\big).
\end{equation}
For instance $4Q(B)_{12}=[b_2,b_3]+[b_3,-b_2]$. The three forms have squared norm two. Cyclicity of trace gives the cubic derivative $3\pair{Q(B)}{\dot B}$. Integration by parts in $\dot F_a=d_a\dot a$ gives the first gradient component. Thus in the gradient description of Haydys~\cite[\S4.1, pp.~189--190]{Hay} our weights give, along solutions in temporal gauge ($c=0$),
\[
 \frac{\dd}{\dd t}\mathcal H=\norm{\dot a}^2+\tfrac12\norm{\dot B}^2 .
\]
The gluing preserves $\mathcal H$ by unitarity and isometry. Integration gives stationarity. Constant data descend with the prescribed identification, and the temporal component of the connection forces each intertwiner to be constant in this frame.
\end{proof}

\paragraph{The surface functional.}
Return to the projective surface and choose an adapted coframe with $\omega_1=\omega$. Write $E$ for the smooth slice bundle. On $E$ and $\End E$ write $d_a=\partial_a+\bp_a$ in types $(1,0),(0,1)$, without assuming $\bp_a^2=0$. The Chern curvature of $D$ is of type $(1,1)$ and primitive, hence anti-self-dual. The prescribed unitary lift preserves this connection. The next identities apply to the full unitary problem. For fixed determinant restrict the variations and gauge parameters to trace zero.
Set~$x=b_1=\Lambda_\omega B/2$, $\Phi=B^{2,0}/\sqrt2$ and~$y=(\bp_a,\Phi)$, using the coordinates $(y,x)$ for $z$. Thus~$B=x\omega+\sqrt2(\Phi-\Phi^\dagger)$. In a local unit frame $\theta$ of $K_S$ write $\Phi=p\theta$ and put
\[
 W_S(y)=\int_S\tr(\Phi\wedge F_a^{0,2}),\quad
 \kappa(y)=(F_a^{0,2},\bp_a\Phi),\qquad
 M(y)=i\Lambda_\omega F_a+[p,p^\dagger]
\]
where the bracket is unchanged by a unitary change of frame of $K_S$. In the fixed determinant problem $\kappa$ and $M$ are trace free by the hypotheses on $D,\Phi$. For variations $w=(\alpha,\psi)=(\dot a^{0,1},\dot\Phi)$ of $y$ use the Hermitian $L^2$ product linear in the first variable. Here $\alpha$ is a form. Use primes for a second variation. Explicitly, write the components of $\alpha$ in an orthonormal $(0,1)$ coframe as $\alpha_1,\alpha_2$ and put $\psi=p_\psi\theta$. Then
\[
 \pair w{w'}=\int_S\tr\left(\sum_{j=1}^2\alpha_j(\alpha'_j)^\dagger+
               p_\psi p_{\psi'}^\dagger\right)\vol_S,\qquad
 \|(\dot a,\dot B)\|_{\rm spatial}^2=2\|w\|^2+\|\dot x\|^2 .
\]
Indeed $\dot a=\alpha-\alpha^\dagger$, the two types of $\psi-\psi^\dagger$ are orthogonal and $|\omega|^2=2$. For a complex endomorphism field $\xi$ use $\|\xi\|^2=\int_S\tr(\xi\xi^\dagger)\vol_S$. Stars on operators denote formal adjoints for the indicated $L^2$ products. Define the pair variation $g_y$ and the complex infinitesimal action $R_y$ by
\[
 \pair w{g_y}=dW_S(w)=\int_S\tr(\psi\wedge F_a^{0,2}-\bp_a\Phi\wedge\alpha),
 \qquad R_y\xi=(\bp_a\xi,[\Phi,\xi]).
\]
The first identity follows by integration by parts and identifies~$g_y$ antilinearly with~$\kappa(y)$. The functional is holomorphic in~$y$ and invariant under complex gauge, so~$R_y^*g_y=0$. In these conventions
\begin{equation}\label{eq:realsplit}
 \begin{gathered}
 \mathcal H=-2\sqrt2\,\operatorname{Re}W_S+i\int_S\tr(M x)\,\omega^2/2,\\
 dM_y(w)=-R_y^*w-(R_y^*w)^\dagger,\qquad
 X=(-\sqrt2\,g_y-iR_y x,-iM).
 \end{gathered}
\end{equation}
For the first formula take~$\theta=(\omega_2+i\omega_3)/2$. Then~$p=(b_2-i b_3)/\sqrt2$, $[b_2,b_3]=i[p,p^\dagger]$ and~$\theta\wedge\bar\theta=\omega^2/2$. Substitution gives the displayed signs. For the second vary~$a$ by~$\alpha-\alpha^\dagger$, use~$i\Lambda_\omega\partial_a\alpha=-\bp_a^*\alpha$ from the K\"ahler identity~\cite[VI, Thm.~6.4]{Dem}, applied in a unitary frame with connection matrix zero at the point, and differentiate the bracket. For the gradient calculation put $q=R_y^*w$. Since $x^\dagger=-x$,
\[
 i\int_S\tr(dM_y(w)x)\vol_S
 =2\operatorname{Im}\int_S\tr(qx)\vol_S
 =2\operatorname{Re}\pair w{-iR_yx}.
\]
Variation in $x$ gives $-iM$ with the skew coefficient metric. These are the two contributions of the moment term to the third identity. Compare the functional decomposition for the trivial bundle in Safronov and Williams~\cite[\S8.2, Thm.~8.6]{SW}.

Since $R_y^*g_y=0$, the squared norm of $X$ in~\eqref{eq:realsplit} is
$4\|g_y\|^2+2\|R_yx\|^2+\|M\|^2$.
At an ordinary stationary solution all three terms vanish, so $\kappa=0$, $R_yx=0$ and $M=0$. The skew section~$x$ is parallel by unitarity, commutes with~$\Phi$ and respects the gluing.

\subsection{The metric of a stable triple}\label{sec:pairmetric}

We now impose the determinant and irreducibility conditions of Theorem~\ref{thm:main}. The trace-free section $x$ vanishes, since it generates a one-parameter subgroup of a finite stabilizer. Thus the isometric gluing $h:E\to f^*E$ supplies $T$ in~\eqref{eq:triple}. The Koszul--Malgrange theorem~\cite[\S6, p.~27]{DP} makes $\bp_a$ a holomorphic structure on $E$. Unitarity identifies $a$ with its Chern connection~\cite[V, Prop.~10.3]{Dem}, and $\bp_a\Phi=0$ makes the field holomorphic. The bundle, field, gluing and determinant identification are algebraic by projectivity~\cite[Props.~10, 18, \S12]{Serre}.

\begin{lem}\label{lem:metric}
Let $\bp_E$ denote the holomorphic structure of a triple and $H_D$ the prescribed metric on $D$. The triple is stable if and only if there is a Hermitian metric $H_E$ on $E$ such that
\[
 T^*f^*H_E=H_E,\qquad \det H_E=\alpha^* H_D,\qquad M(\bp_E,\Phi)=0
\]
and its determinant-one equivariant unitary symmetries are precisely $\mu_r\id_E$. The connection in $M$ is the Chern connection of $(\bp_E,H_E)$. For a fixed equivariant determinant identification such a metric is unique.
\end{lem}
\begin{proof}
Use the twisted quiver metric theorem~\cite[(2.2), Def.~2.5, Thm.~3.1]{AG} with one vertex of weight one, parameter zero and one arrow~$E\otimes K_S^{-1}\to E$. Degree zero supplies the trace constraint. The equation is exactly~$M=0$, and the theorem characterizes ordinary slope-polystability, a sum of slope-stable pairs of degree zero, with metric unique up to pair automorphisms.

We recall why equivariant stability suffices. Call a pair stable (respectively semistable) if every saturated $\Phi$-invariant subsheaf of smaller positive rank has smaller (respectively no larger) slope. Consider
\[
 m=\max\{\mu(A):0\ne A\subseteq E,\ \Phi(A)\subset A\otimes K_S\},
\]
where we include $E$ itself. This maximum exists. Indeed embed~$E$ in a sum of high positive line bundles by generation of a twist of its dual and bound degrees by exterior powers. Slopes have bounded denominators. Saturation preserves $\Phi$-invariance because the induced map to the torsion-free quotient tensored by $K_S$ vanishes at the generic point. If $m>0$, let $A_1,A_2$ be maximizers of largest rank, both saturated. The identity
\[
 \deg(A_1+A_2)+\deg(A_1\cap A_2)=\deg A_1+\deg A_2
\]
and its rank analogue force the sum to have slope $m$ (take $\deg0=0$). It therefore has the same rank as each summand. Saturation gives $A_1=A_2$. Since $f$ preserves degrees, the unique maximizer would satisfy $T(A_1)=f^*A_1$, contradicting stability. Thus the pair is semistable. Stable saturated subsheaves of slope zero exist by taking minimal rank of that slope. They are reflexive by the depth lemma since the quotient is torsion-free, hence bundles on a smooth surface. Their sum is polystable and saturated, as follows. Start with one and add another stable subsheaf. A nonzero intersection of smaller rank in the new one would have negative degree and force positive degree for the sum. A full-rank intersection there forces containment by saturation of the previous sum. For zero intersection the sum is direct and its saturation differs at most at points, since a divisorial gain contradicts semistability. A locally free subsheaf cannot grow inside~$E$ only at points, by reflexivity. Repetition stops by rank. The sum of all such subsheaves is canonical and equivariant, hence is~$E$. The same sum argument with a given polystable decomposition, or induction on rank in a slope-zero subsheaf, shows that any saturated invariant slope-zero subobject of a polystable pair is a direct summand. Indeed a stable subobject maps isomorphically to a stable factor by a nonzero projection, and one splits it off and continues in the complement.

Nonzero maps between slope-zero stable factors are isomorphisms by the slope inequalities for kernel and saturated image and the determinant in equal rank. Their endomorphisms are scalar by subtracting an eigenvalue at a point. For representatives $(P_i)_{1\le i\le N}$ of the distinct stable types write $(E,\Phi)=\bigoplus_{i=1}^N P_i\otimes W_i$ with complex multiplicity spaces $W_i$. After choosing stable solution metrics all solution metrics are their orthogonal sums with arbitrary Hermitian metrics on~$W_i$, by the automorphism assertion of the metric theorem. 
The isomorphism $T$ induces a permutation $\tau$ of these types, carrying $P_i\otimes W_i$ to $f^*P_j\otimes W_j$ for $j=\tau(i)$. Each restriction is a stable isomorphism times a multiplicity isomorphism. There is only one cycle since an orbit sum has degree zero. If a multiplicity exceeds one, take an eigenline of the composite multiplicity map around the cycle and transport it. The resulting proper invariant subbundle also has degree zero. Thus every multiplicity is one and equivariant endomorphisms are scalar.

Choose bases of the multiplicity lines and write $T_i:P_i\to f^*P_j$ for the corresponding components of $T$. For fixed solution metrics $H_i$ on the factors let $a_i>0$ satisfy $T_i^*f^*H_{j}=a_iH_i$ on the arrow $i\to j$. This ratio is constant by uniqueness up to scalars on a stable factor. The determinant of the sum metric differs from the prescribed metric by a constant, since its logarithmic ratio is harmonic by the trace equation. The determinant condition on $T$ gives $\prod_i a_i^{\operatorname{rk}P_i}=1$. The ranks coincide. Hence one can solve $b_i=a_i b_j$ cyclically with $b_i>0$. Rescale by $b_i$ and then by a common positive constant to fix the determinant. This is the unique possible choice. Conversely a proper equivariant saturated subobject of degree zero in a solution is a sum of stable subspaces in the multiplicity description. Its orthogonal complement is preserved by the field and the isometric gluing. For subobject and complement of ranks $a,b>0$, the phases $(e^{ibt},e^{-iat})$ have determinant one and give a noncentral symmetry for $0<t<2\pi/(a+b)$. Positive slope is excluded by polystability.
\end{proof}

An isomorphism of stable triples pulls the unique metric back to the unique metric, so it is unitary. It therefore preserves the Chern connections. Conversely glue the solution of Lemma~\ref{lem:metric} with $x=c=0$ by $T$. Its gauge arrows in temporal frames are time independent by the connection equation. This proves the equivalence on ordinary fibres including all arrows.

\subsection{Gauge transformations and families}\label{sec:time}

We will use the following separation argument for several choices of stabilizer. Write $\|\cdot\|_j$ for the $H^j$ norm relative to a fixed smooth background connection $A_0$.

\begin{lem}\label{lem:compact}
Let $k\ge4$ be integral. Suppose two sequences of configurations converge in $H^k$ on the mapping torus, and unitary gauges $g_j$ of order $k+1$ carry one sequence to the other. A subsequence converges in $H^{k+1}$ to an intertwiner of the limits. If the limits agree this intertwiner belongs to their stabilizer. The conclusion also holds with a prescribed determinant identification.
\end{lem}
\begin{proof}
Writing the two connections as $A_0+a_j,A_0+a'_j$ in pullback order gives $\nabla_{A_0}g_j=g_ja'_j-a_jg_j$. Since $H^k$ is an algebra in dimension five~\cite[Thm.~7.16]{BH},
\begin{equation}\label{eq:gauge-bound}
 \norm{g_j}_{k+1}\le C\bigl(\norm{g_j}_{L^2}
       +(\norm{a_j}_k+\norm{a'_j}_k)\norm{g_j}_k\bigr).
\end{equation}
The first norm on the right is fixed by unitarity. With $K=\sup_j(\|a_j\|_k+\|a'_j\|_k)$ choose $\epsilon>0$ so $CK\epsilon<1/2$. The estimate $\|g\|_k\le\epsilon\|g\|_{k+1}+C_\epsilon\|g\|_{L^2}$ follows by splitting the Sobolev weights at a sufficiently high frequency in local charts. Absorption gives a uniform $H^{k+1}$ bound. Compact inclusion gives a convergent subsequence in $H^k$. The derivative equation then gives convergence in $H^{k+1}$. Unitarity, any determinant condition and the intertwining equations pass to the limit.
\end{proof}

We use an intermediate stack $\Mix$ on the ordinary analytic tests of Theorem~\ref{thm:main}. Its variables are the spatial pair $y=(\bp_a,\Phi)$ and the time connection $\partial_t+u$ in determinant-adapted complex frames, with the same determinant data. They are of order $k$ and satisfy
\begin{equation}\label{eq:mixed}
 \kappa(y)=0,\qquad \partial_t y-R_yu=0 .
\end{equation}
In these frames $u$ is trace free. The derivative of a family of Dolbeault operators here means the derivative of its coefficients in a fixed product frame. The second equation says time transport preserves the pair. A determinant-preserving complex gauge $g$ of order $k+1$ acts by
\[
 (y,u)\cdot g=
 \big((g^{-1}\bp_ag,g^{-1}\Phi g),\ g^{-1}ug+g^{-1}\partial_tg\big).
\] On ordinary fibres we require a smooth representative whose triple, obtained by complex time transport, is stable. A smooth solution in its parallel frame is a constant pair glued by an isomorphism. Arrows between two such presentations are constant in time and are precisely the triple isomorphisms. Sobolev arrows between smooth representatives are smooth by the time and Dolbeault equations for the arrow, whose joint symbol is injective. Thus the ordinary fibres can equally be represented by the metric solutions of Section~\ref{sec:pairmetric}. We first prove an equivalence
\[
 \Real\longrightarrow\Mix,\qquad
 (A,B)\longmapsto(\bp_a,\Phi,\partial_t+c-ix).
\]
In unitary frames this formula is gauge covariant. Its validity on nonreduced families will follow from the next two lemmas.

\paragraph{Time translations.}
Fix a smooth irreducible metric solution in its temporal frame, with spatial configuration $z_0=(a_0,B_0)$, pair $y_0=(\bp_{a_0},B_0^{2,0}/\sqrt2)$ and gluing $h$. Use this \emph{fixed} presentation on the whole mapping torus. The boundary condition is $v(L)=\sigma v(0)$ with
\[
 \sigma v=h^{-1}f^*v\,h
\]
on endomorphism-valued tensors, using the differential for form indices. Matching of derivatives is understood in the sense of Sobolev sections on the quotient. Write $V^\sigma=\ker(\sigma-\id_V)$ on any such space $V$. The operator $\sigma$ is unitary and preserves the spatial connection. Translations on the infinite cylinder act isometrically on each Sobolev space on the torus using the stationary connection and product metric. Denote the projection onto their fixed subspace by $\Pi$. This consists of time-independent $\sigma$-fixed tensors. In particular
\[
 \Pi v=\lim_{b\to\infty}\frac1b\int_0^b v(\,\cdot+s)\,\dd s .
\]
Indeed the averages converge to zero on differences of a translate and the original vector. Their span is dense in the orthogonal complement by unitarity, and the averages are contractions. Thus the projections agree across orders, commute with all equivariant bounded operators between orders and apply also to the gauge spaces. No bound on inverse frequencies for time differentiation is required.

\begin{lem}\label{lem:time}
Each real family through the reference solution is locally unitarily gauge equivalent to a stationary family in a fixed gauge slice with $x=c=0$ and $\kappa=M=0$. Each complex family solving~\eqref{eq:mixed} through it is locally complex gauge equivalent to a stationary family in a complex slice with $u=0$. These assertions also hold for the respective field equations without a stability restriction near the reference solution.
\end{lem}
\begin{proof}
All local inverses below act on the ambient spaces of fields, hence on analytic tests. We use Sobolev multiplication~\cite[Thm.~7.16]{BH}, analytic inversion~\cite[p.~1081]{Whit} and elliptic estimates on closed manifolds~\cite[VI, (2.3)--(2.4)]{Dem}. Orders at least $k-1>5/2$ are algebras. The gauge action in exponential coordinates is analytic from orders $k+1,k$ to order $k$. We write $H^j$ for Sobolev order in this subsection.

For the real equation set $d=d_{z_0}$ for the spatial gauge derivative, $J=dX_{z_0}$ for the spatial Hessian at the reference field, and use $\mathcal D$ for the full gauge derivative. The adjoint uses the weights of Section~\ref{sec:main} and weight one on $c$. As a Hessian, $J$ satisfies $J^*=J$. Differentiating $X(z_0\cdot g)=g^{-1}X(z_0)g$ at $g=1$ gives $Jd=0$ since $X(z_0)=0$. For a spatial variation $v$ and time component $c$ the full operators are
\begin{equation}\label{eq:lin}
 \mathcal D\xi=(d\xi,\partial_t\xi),\qquad
 \mathcal D^*(v,c)=d^*v-\partial_t c,\qquad
 P(v,c)=\partial_t v-Jv-dc
\end{equation}
with $P$ the section derivative. The operator $\mathcal D^*\mathcal D:H^{k+1}\to H^{k-1}$ on trace-free skew parameters is invertible by ellipticity and irreducibility. The gauge action times the affine slice $\ker\mathcal D^*$ therefore gives local analytic coordinates, with the gauge near the identity.

The operator~$(P,\mathcal D^*)$ is elliptic. Omitting the Fourier factor~$i$, at a nonzero spatial covector~$\eta$ the symbol of~$J$ sends a one-form and self-dual form~$(a',b')$ to
\[
 (-\iota_{\eta^\sharp}b',\,2(\eta\wedge a')^+).
\]
It squares to~$-|\eta|^2$ on the sum of the transverse one-forms and the self-dual forms, as seen by taking~$\eta$ along the first coordinate. Thus the time symbol minus this symbol is invertible there. On the longitudinal coefficient~$a_\parallel$ and time coefficient~$c$, with time covector~$\rho$, the two rows are~$\rho a_\parallel-|\eta|c$ and~$-|\eta|a_\parallel-\rho c$. Pure time covectors give invertibility directly.

Let $Y$ vary in the spatial output space over the circle. Integration on the closed mapping torus gives
\begin{align*}
 \norm{P(v,c)}^2+\norm{\mathcal D^*(v,c)}^2
 &=\norm{\partial_t v}^2+\norm{Jv}^2+\norm{dc}^2
   +\norm{d^*v}^2+\norm{\partial_t c}^2,\\
 \norm{P^*Y}^2&=\norm{\partial_tY}^2+\norm{JY}^2+\norm{d^*Y}^2 .
\end{align*}
The gradient cross terms vanish by self-adjointness and matching, the two mixed gauge terms cancel by time integration by parts, and~$Jd=0$. Since~$P\mathcal D=0$, restriction to the slice preserves the image of~$P$. It is closed by ellipticity of the square operator and invertibility of the gauge block. Distributional cokernel elements are smooth by the adjoint elliptic equation with zero gauge component. 
Thus on the slice $P$ is Fredholm, with kernel $(v,0)$ and cokernel representatives $v$ given by the same space $(\ker J\cap\ker d^*)^\sigma$. Here $(\ker d)^\sigma=0$. In particular, with $H^j_{\rm in}$ and $H^j_{\rm out}$ denoting the variation and output spaces of Sobolev order $j$,
\[
 P:(1-\Pi)(\ker\mathcal D^*\cap H^k_{\rm in})
 \xrightarrow{\ \sim\ } (1-\Pi)H^{k-1}_{\rm out}.
\]
Indeed every complementary output pairs trivially with the cokernel representatives. Project any preimage in the slice by $1-\Pi$, which commutes with $P$ and preserves the slice. Injectivity follows from the kernel description, and the bounded inverse theorem applies. Write $a'$ for displacement from the reference solution in the full slice and $s(a')$ for the section evaluated at this displaced field. The map
\begin{equation}\label{eq:analytic}
 a'\longmapsto\big(\Pi a',(1-\Pi)s(a')\big)
\end{equation}
is analytically invertible near zero. On arguments $(p,0)$ the inverse is exactly $p$ because $s$ commutes with time translation. The equality is an identity of analytic maps and survives passage to a quotient by any test ideal. Thus every zero in the slice is stationary, including over nilpotents.

On stationary variations the rows of the equation, expressed as pair and scalar outputs, become by~\eqref{eq:realsplit}
\begin{equation}\label{eq:two}
 s_1=\sqrt2\,g_y-R_y(c-ix),\qquad s_2=iM(y)+[c,x].
\end{equation}
On $\sigma$-fixed trace-free complex parameters, $\Delta_0=R_0^*R_0$ for $R_0=R_{y_0}$ is invertible from $H^{j+1}$ to $H^{j-1}$ for $j=k-1,k$. Indeed the kernel there is zero by equivariant simplicity, and the Green operator of the spatial elliptic operator commutes with $\sigma$. The assertion persists for $\Delta_y=R_y^*R_y$ by bounded perturbation. Apply $\Delta_y^{-1}R_y^*$ to the first row and use $R_y^*g_y=0$. This gives $c-ix=0$, hence $c=x=0$ by skew-Hermitian splitting. The remaining equations are $\kappa=M=0$.

For~\eqref{eq:mixed} write $\Phi_0$ for the reference field and $D_1=d\kappa_{y_0}$, so that
$D_1(\alpha,\psi)=(\bp_0\alpha,\bp_0\psi+[\alpha,\Phi_0])$ with $\bp_0$ the reference Dolbeault operator. On the pair and time variables $(w,u)$ use the unweighted complex metric. The complex gauge derivative and the equation derivative are
\[
 D_0\xi=(R_0\xi,\partial_t\xi),\qquad
 P_c(w,u)=(D_1 w,\partial_t w-R_0u).
\]
Again $D_0^*D_0$ is invertible by simplicity, and the affine slice $\ker D_0^*$ gives holomorphic coordinates together with complex gauge. The augmented linearization satisfies
\[
 \norm{P_c(w,u)}^2+\norm{D_0^*(w,u)}^2
 =\norm{D_1 w}^2+\norm{R_0^* w}^2+\norm{\partial_t w}^2+
   \norm{R_0 u}^2+\norm{\partial_t u}^2 .
\]
The cross terms cancel by time integration. Its symbol is injective by this identity at principal order, since the Dolbeault exterior and contraction symbols together are injective at real nonzero spatial covectors. Its kernel lies in the fixed subspace. On the complementary slice $P_c$ therefore has a bounded left inverse $Q_c$ from order $k-1$ to $k$, by the elliptic estimate and closed image, using orthogonal projection onto that image. Surjectivity of $P_c$ is unnecessary. Replace the second entry in~\eqref{eq:analytic} by $Q_c(1-\Pi)$ applied to the complex equation. The same inverse argument proves stationarity. Then $R_yu=0$ implies $u=0$. All stationary equations have the spatial Sobolev orders stated above since constant extension on the fixed subspace gives equivalent norms.
\end{proof}

\subsection{One critical space for two slices}\label{sec:local}

All spatial spaces in this subsection are~$\sigma$-invariant. Denote the complex pair variations of order~$j$ by~$V_j$. Thus
\[
 V_j=\left[H^j\Omega^{0,1}(\End_0E)\oplus H^j\Omega^{2,0}(\End_0E)\right]^\sigma .
\] Write~$y_0$ for the base pair and~$R_0=R_{y_0}$. The real stationary slice condition at the reference, by~\eqref{eq:lin}, is~$\operatorname{skew}R_0^*(y-y_0)=0$, with~$\operatorname{skew}b=(b-b^\dagger)/2$. The complex slice is $R_0^*(y-y_0)=0$ on constant variations. Set~$C_j=\ker R_0^*\subset V_j$. On a complex space of order~$k$ in this decomposition use \emph{represented covectors}, the functionals~$u\mapsto\pair u{a'}$ with representing element of order~$k-1$ in the same summand, given its conjugate Sobolev space topology. This convention makes~$dW_S$ holomorphic with values in represented covectors.

\begin{lem}\label{lem:constant}
On the constant slice the section is equivalent, by real analytic source coordinates and invertible real analytic fibre maps, to
\begin{equation}\label{eq:restricted}
 (w,\lambda,q')\longmapsto (p(w),\lambda,q'),\qquad
 p(w)=d_w W_S(y_0+w),\quad w\in C_k .
\end{equation}
Here $p(w)$ acts on $C_k$ by $u\mapsto dW_S|_{y_0+w}(u)$. The endomorphism fields $\lambda,q'$ are trace free, the former Hermitian of order $k-1$ and the latter complex of order $k$. 
\end{lem}
\begin{proof}
Define~$L_y=\Delta_y^{-1}R_y^*$ and the orthogonal projection~$H_y=1-R_y L_y$. At a moment zero~$\Delta_y$ preserves skew sections by~\eqref{eq:realsplit} applied to a unitary gauge variation and hence commutes with the adjoint involution.

Write~$y=(y_0+w)\cdot g$ with~$g=\exp\xi$ a small determinant-one complex gauge of order~$k+1$. The dot denotes pullback. These are holomorphic coordinates since the derivative~$(w,\xi)\mapsto w+R_0\xi$ is an isomorphism. Write $\xi=\xi_s+\xi_h$ with $\xi_s=\operatorname{skew}\xi$ and $\xi_h=(\xi+\xi^\dagger)/2$. The two real functions
\[
 \big(\operatorname{skew}R_0^*(y-y_0),\,M(y)\big)
\]
have derivative in the skew and Hermitian parts of~$\xi$ equal to~$(\Delta_{y_0}\xi_s,-2\Delta_{y_0}\xi_h)$. Set the first function to zero and use the second as~$\lambda$. Together with~$q'=c-ix$ these give the claimed coordinates.

For an arbitrary output~$(Y_1,Y_2)$ of~\eqref{eq:two} put~$q_Y=-L_yY_1$, $x_Y=i(q_Y+q_Y^\dagger)/2$. Define its new components to be
\begin{equation}\label{eq:target}
 \left(u\longmapsto\tfrac1{\sqrt2}\pair{g^{-1}ug}{H_yY_1},
       \ -i(Y_2-[c,x_Y]),\ q_Y\right),\qquad u\in C_k .
\end{equation}
The first component is a represented covector by orthogonal projection to~$C_{k-1}$ after applying the adjoint of conjugation. At the centre this is an isomorphism by the splitting into the image of~$R_0$ and~$C_{k-1}$, and it stays invertible nearby. On the actual section,~$R_y^*g_y=0$ gives~$q_Y=q'$, $x_Y=x$. Gauge invariance of~$W_S$ gives precisely~\eqref{eq:restricted}. This calculation works with arbitrary inputs in the chart.

\end{proof}

\begin{lem}\label{lem:charts}
In the stationary complex slice, the equation $p(w)=0$ is equivalent to $\kappa(y_0+w)=0$ on analytic tests. There is a finite-dimensional holomorphic function $W$ with vanishing first and second derivatives at zero whose critical space, with its derivative ideal, represents this slice germ. The full real section in a gauge slice reduces by real analytic coordinate and invertible target changes to $(dW,\id)$, where the identity acts on an auxiliary real Banach space.
\end{lem}
\begin{proof}
For $v=(\alpha',\psi)\in V_k$ and an invariant pair $(k_0,k_1)$ of trace-free endomorphism forms of types $(0,2),(2,1)$ and order $k-1$, use the bilinear pairing
\[
 \ell_{(k_0,k_1)}(v)=\int_S\tr(\psi\wedge k_0-k_1\wedge\alpha').
\]
This identifies the two curvature outputs with represented covectors on $V_k$ by pointwise exterior duality and the Hermitian metric. The identification respects fixed spaces since $h$ is isometric. In particular it is a bounded isomorphism with bounded inverse, with both representing tensors of order $k-1$. For $z=y_0+w$ define
\[
 B_z:C_k\oplus H^{k+1}(\End_0 E)^\sigma\longrightarrow V_k,\qquad
 (v,\xi)\longmapsto v+R_z\xi .
\]
This is invertible near the centre. By gauge invariance $\ell_{\kappa(z)}B_z=(p(w),0)$. Recovering the full covector by $B_z^{-1}$ is bounded also in the represented topology. Indeed, writing $L_0=\Delta_0^{-1}R_0^*$, the first component of $B_z^{-1}$ is
\[
 I_z=1-R_z(L_0 R_z)^{-1}L_0.
\]
It is the projection onto $C_k$ along the current gauge image. Its $L^2$ adjoint preserves order $k-1$ since
\[
 I_z^*=1-R_0(R_z^*R_0)^{-1}R_z^* .
\]
The inverse in this formula acts from order $k-2$ to $k$ by the same perturbation argument as in Lemma~\ref{lem:time}. Hence $\ell_{\kappa(z)}=p(w)I_z$ as represented covectors, giving equality of equations on all tests. The extension of a covector by this formula depends holomorphically on $w$ in the conjugate representing spaces.

By Lemmas~\ref{lem:time} and~\ref{lem:constant}, $p'(0)$ is Fredholm of index zero. Indeed the time reduction~\eqref{eq:analytic} splits off an identity also as a section. Write $(p_0,r')=(\Pi a',(1-\Pi)s(a'))$ and denote the remaining row $\Pi s(a')$ in these coordinates by $A(p_0,r')$. From it subtract
\[
 \left(\int_0^1 \partial_{r'}A(p_0,t r')\,\dd t\right) r'
\]
using the complementary output $r'$. This invertible triangular change leaves $A(p_0,0)$. The real index is twice the complex index of $p'(0)$.

Set $V=\ker p'(0)$ and $N_j=C_j\cap V^{\perp_{L^2}}$ for $j=k,k-1$. The kernel is smooth by the injective joint spatial symbol in Lemma~\ref{lem:time} and the just-proved equivalence at the linear level. Symmetry of the Hessian and index zero give the entire annihilator of $V$ as image. Let $p_V,p_N$ be the restrictions of $p$ to test vectors in $V,N_k$ respectively, with the represented topology. For $w=a+b\in V\oplus N_k=C_k$ the map $(a,b)\mapsto(a,p_N(a+b))$ is biholomorphic near zero. Writing $r'=p_N(a+b)$ for this new complementary variable, denote the inverse second coordinate by $b(a,r')$ and set
\[
 W(a)=W_S\big(y_0+a+b(a,0)\big).
\]
Write $\partial_1 b$ for the derivative in the $V$-variable. Differentiating $p_N(a+b(a,0))=0$ at $0$ gives $\partial_1 b(0,0)=0$ because $V=\ker p'(0)$ and the complementary derivative is invertible. For $u\in V$, the chain rule and the same equation give
\[
 dW(a)u=p(a+b(a,0))\big(u+\partial_1 b(a,0)u\big)=p_V(a+b(a,0))u .
\]
Hence $d^2W(0)=0$. In linear coordinates $a_1,\ldots,a_n$ on $V$ the critical germ has local ring given by the convergent power series quotient $\C\{a_1,\ldots,a_n\}/(\partial_{a_i}W)_{1\le i\le n}$. The same triangular subtraction eliminates $r'$ from this first row. This proves the assertion with no passage to reduced spaces.
\end{proof}

\begin{prop}\label{prop:functor}
On ordinary real analytic tests, the assignment $u=c-ix$ of Section~\ref{sec:time} gives an equivalence $\Real\to\Mix$ from the irreducible unitary solution stack to the stack of integrable spatial pairs with compatible complex time connection~\eqref{eq:mixed}. In $\Mix$ the transported triple is stable on ordinary fibres and arrows are determinant-preserving complex gauges. Each automorphism sheaf is the constant group sheaf $\mu_r$.
\end{prop}
\begin{proof}
Lemma~\ref{lem:time} proves that the assignment respects the equations in families, by gauge covariance. Locally at a chosen test point identify the ordinary fibre with a reference solution. A fixed gauge at this point may be used on the entire local presentation. A complex solution then has stationary slice coordinate $w$ satisfying $p(w)=0$. Use Lemma~\ref{lem:constant} with $\lambda=q'=0$. This gives a real solution whose complex image is identified with the given family by the time-independent complex gauge $g$ of that lemma. The nearby ordinary zeros in this construction are smooth in the real slice by elliptic regularity applied to~\eqref{eq:lin}, since the nonlinear remainders have order zero. They have only scalar symmetries. In fact invertibility of $\Delta_y$ excludes equivariant trace-free endomorphisms and any symmetry is stationary. This proves local essential surjectivity.

To check an arrow, take two real objects and a complex arrow between their images. At the chosen ordinary fibre it comes from a unitary arrow by Section~\ref{sec:pairmetric}. Use this arrow to take a common reference. Put both families in the real slice by gauges reducing to the identity. They are stationary and each has coordinates $(w,0,0)$ as above. Conjugating the given arrow by the two corrections $g$ now gives a complex arrow reducing to the identity between full complex slice points. By uniqueness in the complex action-times-slice coordinates it is the identity and the two $w$ agree. The real slice points and their correcting gauges coincide, so the original arrow is unitary. Faithfulness follows from inclusion of gauges. The same argument for an automorphism, after removing its scalar at the reference point, leaves the identity. This proves the sheaf assertion over nonreduced tests as well.

Finally local lifts of an object glue by lifting its transition arrows using full faithfulness. The lifted cocycle holds by faithfulness. This gives an equivalence on stacks without making any global choice of slice.
\end{proof}

\subsection{Analytification and descent of the comparison}\label{sec:atlas}

We construct the other arrow $(\Alg^{\an,s})_\R\to\Mix$. The family on an algebraic chart gives an analytic map into the complex slice. To invert this map we compare completions of \emph{finite-dimensional} spaces and then check the arrow spaces. In particular the argument does not require a universal bundle on a space of isomorphism classes.

\paragraph{Algebraic charts.}
The stack of coherent sheaves flat over the base with proper support is algebraic and locally of finite presentation~\cite[Tags 09DS, 0DLZ]{Stacks}. These results apply to the projective surface over $\C$. The rank $r$ bundle locus is open. At a point of a free fibre lift a basis, giving a surjection locally by Nakayama's lemma. Its finitely generated kernel vanishes by flatness over the base and another application of Nakayama's lemma. Project the closed bad locus using properness. Adjoin $\Phi,T,\alpha$ by relative Hom and Isom, affine of finite presentation~\cite[Tags 08K6, 08K9]{Stacks}. The bundles are flat over the base with proper support. All remaining equations in~\eqref{eq:triple} are closed equalities of morphisms. The same description of isomorphisms gives an affine diagonal of finite presentation.

At a stable triple the scheme of automorphisms is $\mu_r$ by Lemma~\ref{lem:metric} and its simplicity argument. The linear equations defining endomorphisms commute with extension from $\C$ to any $\C$-algebra by flatness, using a finite affine cover. The determinant then imposes the $r$th power equation. Thus all our points lie in the open Deligne--Mumford locus, which admits a surjective \'etale scheme atlas $U$~\cite[Tags 0DSM, 0DSN, 06N3]{Stacks}. Its arrow space $U\times_{\Alg} U$ is a scheme by the diagonal calculation. Analytify this groupoid, working locally in finite type charts. The source and target become local analytic isomorphisms, including at nonreduced points, by standard \'etale coordinates~\cite[Tag 00UE]{Stacks} and the implicit function theorem. Surjectivity on complex points gives local sections, also for common refinements.

\begin{lem}\label{lem:families}
Near a point of $U$ over a stable triple the tautological family gives a holomorphic family of solutions of~\eqref{eq:mixed} in a fixed smooth bundle. The construction respects the atlas arrows up to change of frame. The locus over stable triples in $U^\an$ is open.
\end{lem}
\begin{proof}
Glue the bundle over the cut by its varying $T$. Use the given holomorphic pair with the product time connection, which matches across the seam because $T$ intertwines the pair. The determinant is identified with the fixed line via $\alpha$. On a neighborhood of a chosen parameter identify this family smoothly in the spatial and time variables with the bundle of the central fibre, holomorphically in the parameter. Here and in this proof holomorphic Banach-valued maps on a complex chart mean local holomorphic lifts modulo the chart ideal.

For details, take smooth bundle charts with parameter-holomorphic transition functions on a finite cover of the compact mapping torus. They come from bundle frames on the surface times the parameter chart, with transitions also using $T$ at the seam. On smaller patches choose local identifications reducing to the given one at the reference point. Take their sum with a smooth partition of unity on the mapping torus. It is invertible after shrinking and its determinant is corrected by the scalar root near one. This gives the required global identification on the family. These operations give actual Banach-valued maps. Embed the parameter chart in a polydisc. Locally in the surface coordinates the holomorphic entries lift to ambient holomorphic functions, and differences of lifts are sums of generators of the parameter ideal times holomorphic coefficients by the product presentation. On smaller relatively compact patches these lifts are holomorphic into any fixed spatial Sobolev order by Cauchy estimates. The same holds in the cut charts that cross the seam, using the fixed diffeomorphism $f$. Passing to smooth cutoffs, spatial and time derivatives, inverses and roots preserves the ideal with such coefficients, lowering the order for derivatives. One can assemble the resulting variations in the reference bundle using a fixed partition of unity. The equations thus hold modulo the whole ideal. The identical construction for bundle maps gives holomorphic gauge arrows. Their composition is preserved, and two choices of identifications give the transition gauge. Realification gives families on the tests of Section~\ref{sec:main}.

To see openness, choose the metric representative at the central fibre. In a sufficiently small neighborhood the complex slice proof of Lemma~\ref{lem:time} applies to every ordinary member. It makes the field stationary, and Lemmas~\ref{lem:constant} and~\ref{lem:charts} supply the moment correction with no prior stability assumption on the nearby member. This is a smooth solution with scalar stabilizer as in Proposition~\ref{prop:functor}. It represents the original triple since the gauge isomorphism between smooth data is smooth. Lemma~\ref{lem:metric} proves stability. The atlas construction therefore gives the promised map of stacks.
\end{proof}

\begin{lem}\label{lem:completion}
At a point $o$ of this atlas over a stable triple, fix a marking, that is, an identification of its fibre with the reference triple. The holomorphic map from the atlas germ to the slice germ $\operatorname{Crit}(W)$ of Lemma~\ref{lem:charts} is an analytic isomorphism.
\end{lem}
\begin{proof}
Apply the holomorphic gauge coordinates and the complex part of Lemma~\ref{lem:time} to Lemma~\ref{lem:families}, then the holomorphic reduction of Lemma~\ref{lem:charts}. This constructs a convergent map of germs. We check its effect on local Artin $\C$-algebras $A'$ with maximal ideal $\mathfrak n$ and residue field $\C$. Arrows preserve the chosen identification on the closed fibre.

A marked algebraic triple has a unique lift to the chosen atlas point together with the isomorphism extending the marking. Indeed the pullback of the atlas to $\operatorname{Spec}A'$ is an \'etale scheme by the affine diagonal and the chosen closed point lifts uniquely through successive powers of the maximal ideal~\cite[Tags 02HM, 04FD]{Stacks}. This describes the marked groupoid up to equivalence by the set of based atlas maps.

On the complex field side every marked gauge is near the identity, by nilpotence. The complex gauge coordinates apply by Taylor expansion and give a unique marked slice solution. Such solutions are smooth coefficientwise. In the stationary slice the joint linearization $(D_1,R_0^*)$ has injective symbol and the nonlinear terms have order zero. Induction on powers of $\mathfrak n$ therefore gives smooth coefficients by elliptic regularity. We may consequently use smooth data and smooth arrows, since a Sobolev arrow between smooth fields is smooth by the same joint time and Dolbeault argument as before.

Smooth integrable data over $A'$ give a holomorphic triple over the thickened surface. In the time direction solve for a parallel frame on the cut, successively modulo $\mathfrak n^j$, so the second equation in~\eqref{eq:mixed} gives a constant pair with an intertwining end map. For the spatial Dolbeault operator solve for local holomorphic frames successively on $\mathfrak n^j/\mathfrak n^{j+1}$. More precisely, in a lifted local frame holomorphic to order $j-1$, write the operator modulo $\mathfrak n^{j+1}$ as $\bp+\gamma$, with $\gamma$ valued in $\mathfrak n^j/\mathfrak n^{j+1}$, $j\ge1$. Then $\bp\gamma=0$ since $\gamma\wedge\gamma=0$ in this layer. The change of frame $1+u$ removes $\gamma$ if $\bp u=-\gamma$, so the local Dolbeault lemma~\cite[I, (3.29)(b)]{Dem} applies. The field equation makes the arrow holomorphic. Conversely glue such a triple, identifying smooth bundles by local lifts and a partition of unity as in Lemma~\ref{lem:families}, correcting the determinant. In the parallel frames, arrows are exactly holomorphic intertwiners of the triples. All steps preserve the determinant identification.

Finally coherent comparison on $S$~\cite[Props.~10, 18, \S12]{Serre} applies by viewing a bundle on this thickening as an ordinary holomorphic bundle with $A'$-action. Algebraize its endomorphisms and all arrows. To check local freeness over the thickening, reduce modulo $\mathfrak n$, lift a local basis and use Nakayama's lemma. The resulting surjection is between ordinary bundles of the same rank, so is an isomorphism. This gives the comparison also for determinant and pullback by $f$. The resulting equivalence is inverse to the atlas construction on marked tests, naturally in $A'$. Thus the finite germ map induces an isomorphism on completions, since maps into Artin rings agree for algebraic and analytic local rings by finite Taylor expansion.

Embed both germs minimally in balls by eliminating equations with independent linear terms. The balls have the same dimension by the tangent isomorphism. Lift the germ map to an ambient map. Its derivative is invertible, so it has a holomorphic inverse locally. After this identification the two ideals agree on completion, hence agree by Krull intersection for the Noetherian analytic local rings~\cite[II, (2.7), IX, (1.3)(b)]{Dem}. This proves the lemma.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:main}]
The atlas map is locally essentially surjective on real analytic tests by Lemma~\ref{lem:completion}. Indeed the complex slice of a test family yields coordinates in the realification of $\operatorname{Crit}(W)$ by the inverse equations of Lemma~\ref{lem:charts}. These coordinates lift to the realified atlas with the corresponding gauge isomorphism. This uses realification of a holomorphic inverse, with no extension of a real family to a family of Hermitian metrics over a complex base.

To check full faithfulness, work locally with two atlas maps and a complex gauge arrow between their images. At the chosen ordinary point the arrow is a triple isomorphism and hence a point of the atlas arrow scheme. Near this point the source is a local analytic isomorphism. Lift the first atlas map along this branch and replace it by the target of the lift. The remaining gauge arrow is now the identity on the reference fibre, and both maps take that fibre to the same atlas point. Use a common bundle identification and the same slice coordinates. Uniqueness of the complex gauge coordinates forces the two slice points to agree. By Lemma~\ref{lem:completion} the two test maps are equal locally, and by the same uniqueness the remaining arrow is the identity. The original lift is unique since the branch was fixed by its fibre arrow. This argument proves full faithfulness on arrow sheaves. Descent gives the equivalence, and Proposition~\ref{prop:functor} completes~\eqref{eq:kh}. Both functors preserve scalar multiplication.
\end{proof}

\section{Equivariant bundles and the shifted cotangent stack}\label{ch:3}

\subsection{Extending the lift in families}\label{sec:cover}

Even for $G=\{0\}$ the covering group in~\eqref{eq:cover} matters. The triple may then have a nonidentity scalar $T$ with $T^r=1$. Its action must still be recorded. More generally the linearizations over a group element form a torsor, and extending the lift simultaneously over a family requires control of this torsor over nonreduced schemes.

\begin{lem}\label{lem:group}
The map $\pi$ in~\eqref{eq:cover} is a finite surjection and $b$ generates a dense subgroup of the maximal compact of $H$. For any family of simple triples over a complex scheme $B$, $T$ extends uniquely to an $H$-linearization over $\pi$ preserving $\Phi$ and the determinant identification, with value $T$ at $b$.
\end{lem}
\begin{proof}
The element $e$ has order $d$ since $de=0$ and its component generates $\pi_0G$. The assertion about $\pi$ follows from the power map of a torus. The element $da$ generates densely in the connected compact torus, by taking the powers in the identity component. Since $rdw=da$, $w$ lies in the compact torus and the powers of $b$ with second coordinate zero are dense there. This proves density in every component, also Zariski density by Laurent expansion.

Write $G_B=G\times B$ and $H_B=H\times B$. Over $G_B$ consider, for a variable group element $g$, all linear maps $v:E\to g^*E$ respecting $\Phi$ and satisfying
\[
 (f^*v)T=(g^*T)v .
\]
They form a linear scheme $V$. Indeed relative Hom is affine of finite presentation, as in Section~\ref{sec:atlas}, and the constraints are linear equalities. Write $P=G_B$ and $0:P\to V$ for the zero section. For $u:U\to P$ one has
\[
 M=0^*\Omega^1_{V/P},\qquad
 \operatorname{Hom}_P(U,V)=\operatorname{Hom}_{\OO_U}(u^*M,\OO_U).
\]
Here $M$ is finitely presented. To see this on test algebras multiply $v$ by the dual number variable. The result identifies linear solutions with tangent vectors at zero since the coefficient extension is split free and all the equations are linear.

With $\delta_g:D\to g^*D$ the given linearization of $D$, the invertible maps in $V$ satisfying $(g^*\alpha)\det v=\delta_g\alpha$ form a group $C$ over $B$ with law
\[
 (g,v)+(g',v')=(g+g',(g^*v')\circ v).
\]
We verify commutativity below. Each geometric fibre over $B$ maps onto $G$ over the same field. Indeed its image is constructible~\cite[Tag 054K]{Stacks} and contains all powers of $a$ by using $T$. These powers stay dense after field extension by expanding a function in a linearly independent set of coefficients. A dense constructible subgroup contains a dense open and meets every translate of that open, hence is the whole group. The kernel at each geometric point is $\mu_r$. Composition with any such invertible lift shows that the linear solution space at every geometric point of $G\times B$ has dimension one.

To exclude relations supported on nilpotents consider $\Fitt_0(M)$, the ideal of maximal presentation minors with size the number of generators. On each section $na$ the lift given by the $n$th iterate of $T$ gives a surjection from the restricted module to the structure sheaf since its value is nowhere zero. Thus this ideal vanishes along every section by base change~\cite[Tag 07Z6]{Stacks}. On an affine rectangle write a function in the ideal as $\sum p_i\otimes q_i$ with the $q_i$ linearly independent over $\C$ on the base. Each $p_i$ vanishes at all powers in its open set, hence is zero. Thus the ideal vanishes. Locally $M$ is cyclic by its fibre dimensions, and the ideal just computed is then the relation ideal. Consequently $M$ is invertible.

Each local generator of the linear solution line is an isomorphism by the fibre test. Its determinant differs from the prescribed one by a unit from the parameter scheme, since global functions on $S$ are constant and this computation commutes with scalar extension over $\C$. The determinant constraint is now an $r$th root equation for a unit. Thus the projection $C\to G_B$, $(g,v)\mapsto g$, is a finite \'etale $\mu_r$-torsor with central kernel. Its commutator descends to $G_B\times_B G_B\to\mu_r$ and is trivial on pairs of powers, hence everywhere by the same density argument.

In additive notation on $C$, multiplication by $r$ descends to a homomorphism $s:G_B\to C$ over multiplication by $r$ on $G_B$. Regard $T$ as a section over $a$. The required homomorphism is
\[
 H_B\longrightarrow C,\qquad (g,j)\longmapsto s(g)+j(T-s(w)).
\]
It is well defined since $d(T-s(w))$ belongs to the kernel and is killed by $r$. It covers $\pi$ and sends $b$ to $T$. Two such maps agree on powers and hence agree by separatedness and schematic density. The construction is compatible with arbitrary base change. Transporting it by an isomorphism of triples proves that every arrow respects the whole linearization.
\end{proof}

\subsection{Forgetting the field}\label{sec:cot}

We will also need the moduli problem before choosing a lift. For this calculation we may take any diagonalizable group $H$ of finite type acting algebraically on $S,D$, including the one-element group. Write $\BB$ for its derived stack of equivariant bundles with fixed determinant identification.

\begin{prop}\label{prop:cot}
The derived stack of $H$-linearized rank $r$ bundles $E$ on $S$ with an equivariant identification $\det E\simeq D$ and an equivariant derived section of $\End_0 E\otimes K_S$ is $\YY=T^*[-1]\BB$, with its canonical shifted symplectic form. Its base $\BB$ has perfect cotangent complex of amplitude contained in $[-1,1]$.
\end{prop}
\begin{proof}
For a group $J$ acting on $V$ write $[V/J]$ for the quotient stack. Put $BJ=[\Spec\C/J]$ and $\mathcal S=[S/H]$. The multiplicative group is $\GG_m=\mathrm{GL}_1$ and $\Map$ between stacks denotes the derived mapping stack. Equivariant descent gives
\[
 \BB\simeq\operatorname{hofib}_D\!\left(
 \Map(\mathcal S,B\mathrm{GL}_r)\xrightarrow{\det}
 \Map(\mathcal S,B\GG_m)\right).
\] First apply the mapping stack theorem of Halpern-Leistner and Preygel~\cite[Thm.~5.1.1]{HLP} to $S$ and the two classifying stacks. The surface is proper and flat over the field and the targets have affine diagonal. This gives locally almost finitely presented derived bundle stacks with affine diagonal, also after the derived determinant fibre. The linearization on $D$ gives an action on this fibre. Writing $\mathcal U$ for this determinant fibre before taking linearizations, we have
\[
 \BB\simeq\mathcal U^{hH}:=
 \operatorname{hofib}_{\id_{BH}}\!\left(
 \Map(BH,[\mathcal U/H])\longrightarrow\Map(BH,BH)\right).
\]
Indeed a section is an object of $\mathcal U$ together with coherent descent data for the $H$-action. The classifying stack $BH$ is flat and formally proper since $H$ is linearly reductive~\cite[Rems.~A.16, A.19, Thm.~A.20]{AK}. For the local finiteness assertion apply~\cite[Thm.~5.1.1]{HLP} to maps out of $BH$ to the quotient and to $BH$, taking the fibre over the identity. The quotient has affine diagonal, as is seen after pullback by parametrizing a group element and an isomorphism. This gives the required derived Artin stacks with affine diagonal.

For a test base $B$ let $p:S\times B\to B$ be the projection, $Rp_*$ its derived pushforward and $(-)^H$ the weight-zero summand for $H$. The tangent and shifted cotangent of $\BB$ at $E$ are respectively
\begin{equation}\label{eq:dual}
 \big(Rp_*\End_0 E\big)^H[1],\qquad
 \big(Rp_*(\End_0 E\otimes K_S)\big)^H .
\end{equation}
Indeed the tangent of the ordinary bundle mapping stack is derived sections of the adjoint bundle shifted by one~\cite[proof of Thm.~2.5]{PTVV}. The trace differential of determinant is split by division by $r$. Passing to coherent linearizations takes the invariant summand~\cite[Cors.~A.30--A.31]{AK}, since the character-zero projection is exact. For the dual formula use the trace and integration in degree two. Explicitly, put $C_E=Rp_*\End_0 E$ and $D_E=Rp_*(\End_0 E\otimes K_S)$. The pairing is
\[
 C_E\otimes D_E\xrightarrow{\ \cup\ }Rp_*(\End_0 E\otimes\End_0 E\otimes K_S)
 \xrightarrow{\tr}Rp_*K_S\xrightarrow{\int_S}\OO[-2],
\]
where $\tr(u\otimes v)=\tr(uv)$ and $\OO$ is the structure sheaf of the test. Both complexes commute with base change and are perfect. One way to see this is to use the finite affine cover and its intersections for base change. For perfectness, on a discrete base use proper perfect pushforward~\cite[Tag 0B91]{Stacks}. On a connective derived affine the finite cover gives a bounded-above module whose reduction to the discrete base is this perfect pushforward. Locally such a module is perfect. Present the reduction by a bounded finite free complex locally. The top free term maps to the reduction, and one lifts this map since cohomology in the top possible degree is unchanged under reduction. Its cone reduces to the complex with the top term removed. Repeat. A bounded-above module with zero reduction vanishes, since the top nonzero cohomology would survive. These top-degree assertions follow by tensoring with the fibre of the map to the discrete ring, concentrated in strictly negative degrees. Thus the pairing is perfect by testing its cone on field fibres and using Serre duality~\cite[VI, (7.3)]{Dem}. Formation of the trace and the integration map commutes with the action, using the canonical lift on $K_S$. As $D_E\simeq C_E^\vee[-2]$ and duality exchanges opposite characters, we get
$\mathbb L_{\BB,E}[-1]\simeq(C_E^H)^\vee[-2]\simeq D_E^H$. This proves~\eqref{eq:dual}.

The second complex in~\eqref{eq:dual} gives exactly the space of equivariant derived fields. Formula~\eqref{eq:dual} bounds the cotangent amplitude since the fibre cohomology of a bundle on $S$ lies in degrees zero through two. Local finite presentation of $\BB$ follows on smooth affine charts by~\cite[Thm.~7.4.3.18(1), p.~1369]{HA}. Indeed the cotangent complex there is perfect by transitivity and the discrete algebra is finitely presented. The shifted cotangent construction for an Artin stack with perfect cotangent gives a derived algebraic stack with its canonical shifted symplectic form~\cite[Thm.~2.2]{Cal}. \end{proof}

\begin{proof}[Conclusion of Theorem~\ref{thm:cover}]
Take the particular $H$ of~\eqref{eq:cover}. On discrete bases the section space is the set of ordinary equivariant fields. Consequently Lemma~\ref{lem:group} proves~\eqref{eq:classcover}. Simplicity is open by the same relative endomorphism presentation and the fibre dimension condition. The open of stable triples in the analytification was established in Lemma~\ref{lem:families}. This finishes Theorem~\ref{thm:cover}.
\end{proof}

\subsection{A family of extensions on a quadric}\label{sec:ex}

The same family exhibits a gerbe without a global object and supplies the compact spaces used for the trace calculation. First construct it independently of any choice of return map. On $S=\mathbb P^1\times\mathbb P^1$ write $\OO(b,c)=\OO_{\mathbb P^1}(b)\boxtimes\OO_{\mathbb P^1}(c)$. Use coordinates $([X:Y],[Z:W])$, unit-area Fubini--Study forms $\omega_i$ and
\[
 \omega=5\omega_1+3\omega_2,\qquad
 A=\OO(1,-1),\qquad C=\OO(4,-2),\qquad D=A\otimes C.
\]
Take $r=2$. Here $A$ denotes a line bundle. Put $u=X/Y$. We allow either the trivial group or a diagonalizable group acting on the two factors with chosen linearizations of $A,C$ inducing that of $D$. Write $H$ for this group and $\Ext^j$ for ordinary Ext on $S$. The chosen transports act on a class $v\in\Ext^1(C,A)$ by $v\mapsto (T_g^A)^{-1}[1]\circ g^*v\circ T_g^C$, where $g\in H$ and we view $v$ as a map $C\to A[1]$.

\begin{prop}\label{prop:pencilcalc}
Every nonsplit extension of $C$ by $A$ is slope stable. Put
\[
 V=\Ext^1(C,A)=(\C u^{-1}\oplus\C u^{-2})Y^{-3}
                 \otimes\operatorname{span}(Z,W),\qquad U=V^H .
\]
With the convention that projective space parametrizes lines, the family obtained by allowing the subline $A$ to be tensored by a line from the base, keeping the determinant identification, gives the following open substack of the equivariant bundle stack $\BB$
\[
 \mathcal R_U=[(U\setminus0)/\GG_m]
       =\sqrt[2]{\OO_{\mathbb P(U)}(-1)/\mathbb P(U)} .
\]
The action is $t\cdot v=t^2v$. Over a map $u_0:B\to\mathbb P(U)$ the square root stack parametrizes lines $N$ on $B$ equipped with $N^{\otimes2}\simeq u_0^*\OO(-1)$. In particular the open without equivariance has coarse space $\mathbb P(V)$.
\end{prop}
\begin{proof}
Degree on $\OO(b,c)$ is $3b+5c$, so the end terms have degrees $-2,2$. A saturated destabilizing line is locally free by reflexivity. It maps nontrivially to $C$ by degree. Its zero divisor would have degree at most two, whereas every nonzero effective divisor has degree at least three. The map would therefore split the extension.

In the Laurent quotient on the first factor the two charts remove powers at least zero and at most $-3$. Line bundle cohomology and the product formula~\cite[Tags 01XT, 0BEC]{Stacks} give the asserted $V$. The groups $\Ext^j(C,A)$ vanish for $j\ne1$, and $A^\vee\otimes C=\OO(3,-1)$ is acyclic. Writing $R\operatorname{Hom}_H$ for the invariant part of derived global Hom, we get
\[
 R\operatorname{Hom}_H(A,A)=\C,\quad
 R\operatorname{Hom}_H(A,C)=0,\quad
 R\operatorname{Hom}_H(C,A)=U[-1].
\]
These formulas commute with base extension by the calculation in Proposition~\ref{prop:cot}.

For a test bundle $E$ on $S\times B$ let $M=(Rp_*(A^\vee\otimes E))^H$. We suppress $p^*$ on factors from $B$ when clear. Require that $M$ be a line in degree zero locally over the derived base and that evaluation $A\otimes M\to E$ be a subbundle with nonsplit extension on geometric fibres. These conditions are open. For the first use perfectness and base change as in~\eqref{eq:dual}, splitting invertible matrix blocks on the discrete base and lifting a generator. For the second project the rank drop locus by properness. The determinant identification makes the quotient $C\otimes M^{-1}$ canonically. Nonsplitting is then nonvanishing of the extension class.

The space of these extensions with fixed end identifications is the mapping space from the quotient to the subbundle shifted by one. Indeed an extension triangle determines that map and conversely is recovered by taking its fibre. The middle term is a vector bundle since the sequence splits locally on the underlying derived affines by projectivity of the quotient. Its determinant is the product of the ends by these local splittings, which differ by unipotent triangular matrices. Applying derived equivariant Hom from $A$ recovers exactly $M$ and evaluation by the first two formulas above. Thus allowing $M$ to vary introduces precisely the line isomorphisms, retaining all higher homotopies. For fixed $M$ and end identifications the extension space is
\[
 \begin{aligned}
 &\Map_{H,S\times B}(C\otimes p^*M^{-1},A\otimes p^*M[1])\\
 &\hspace{1cm}\simeq\Map_B\big(\OO_B,(Rp_*(C^\vee\otimes A))^H[1]\otimes M^{\otimes2}\big)\\
 &\hspace{1cm}\simeq\Map_B(\OO_B,U\otimes M^{\otimes2}),
 \end{aligned}
\]
where the first mapping space is in equivariant complexes and the others in complexes on $B$.

Consequently the open is the smooth classical quotient stack $[(U\setminus0)/\GG_m]$ of weight two, interpreted on derived bases. Indeed a fibrewise nonzero section gives a line $M^{-2}\subset U$, and $M^{-1}$ is a square root of the tautological line on $\mathbb P(U)$.
\end{proof}

We now impose an infinite-order symmetry. Its fixed extension classes cut out a projective line on which the gerbe remains nonneutral.

\begin{prop}\label{thm:pencil}
For an infinite rotation of $\mathbb P^1\times\mathbb P^1$ there are rank two data satisfying~\eqref{eq:cover} for which the shifted cotangent stack $\YY$ of equivariant pairs contains the derived open
\[
 T^*[-1]\mathcal R,\qquad
 \mathcal R=\sqrt[2]{\OO_{\mathbb P^1}(-1)/\mathbb P^1}.
\]
The truncation lies in the stable locus and the associated $\mu_2$-gerbe has no global object even in the real analytic category. The tangent and obstruction spaces at every geometric point have complex dimension one each.
\end{prop}
\begin{proof}
Use multiplicative notation and let $t\in G=\GG_m$ act by $([X:Y],[Z:W])\mapsto([tX:Y],[Z:W])$. Fix $q$ of modulus one and infinite order, and let $a=q$ give $f$. Let $h_A^0,h_C^0$ be the tensor lifts fixing the frames $YW^{-1},Y^4W^{-2}$ over $YW\ne0$. Take
\[
 h_A=h_A^0,\qquad h_C=t^2h_C^0,\qquad \delta=(h_A\otimes h_C)|_{t=q}.
\]
The polarization is linearized. The lifts at $q$ are unitary for the product metrics and $iF_D/(2\pi)=5\omega_1-3\omega_2$ is primitive. In~\eqref{eq:cover} take $H=\GG_m\times\mu_2$, $\pi(z,\epsilon)=z^2$ and $b=(\sqrt q,-1)$ for a chosen square root of $q$. Pull both linearizations back to $H$. On $u^{-j}$ the transport $h_A^{-1}f^*(-)h_C$ has weight $q^{2-j}$. Thus $U$ is the two-dimensional $u^{-2}$ summand. The displayed Laurent representatives are fixed already on the overlap and give the required lifts by gluing.

Proposition~\ref{prop:pencilcalc} gives $\mathcal R=\mathcal R_U$ in $\BB$. The tautological line has clutching map of odd winding number, so even a continuous square root is impossible. Restricting $\YY$ to this open of $\BB$ gives $T^*[-1]\mathcal R$ since cotangent complexes restrict under open immersions. The gerbe is locally the product of a smooth curve and $B\mu_2$ in the \'etale topology, so the truncation is the zero section. Along it the tangent complex of the derived open is the sum of the tangent line and the cotangent line shifted by $[-1]$. The centre acts trivially on both. Theorem~\ref{thm:main} transports the same nonneutral gerbe to the classical gauge stack.
\end{proof}

\section{Derived solutions and nilpotent lifts}\label{ch:4}

The comparison on nilpotent extensions starts with a graded lift, which need not satisfy the equations. Its residual is a cocycle in the kernel of the extension. The space of corrections is the space of paths from that cocycle to zero. We compare these spaces for the five-dimensional section and for the invariant pair, including the case in which they are empty. We first prove the convergence statement needed to pass from nilpotent extensions to analytic charts.

\subsection{Recovering a test from nilpotent quotients}\label{sec:tests}

For the algebraic target assume the action of Theorem~\ref{thm:cover}. On a bounded test $(Z,A)$ the hypersheaf $\mathcal Y_{\R}^{s}(A)$ on $Z$ is obtained from the presheaf
\begin{equation}\label{eq:algtest}
 V\longmapsto \YY\big(A(V)\otimes_{\R}\C\big)
\end{equation}
by keeping the objects stable at every real point of the open $V\subset Z$ and then hypersheafifying. Sections in this formula are taken term by term before sheafification. We use the underlying topological space of the classical test, including for restrictions of the ambient sheaves. For an affine derived target $\Spec B$ the value before imposing stability is $\Map_{\mathrm{CAlg}_{\C}}(B,A(V)\otimes_\R\C)$, the derived space of maps of commutative differential graded algebras. For an ordinary affine target and ordinary test this is the local equation prescription of Section~\ref{sec:main}. We use this functor of points to specify the real analytic realization throughout. Compare the sheafification formula in complex analytic geometry~\cite[Lem.~3.7, Thm.~3.13]{HP}. We do not assume that a real analytic test has a global Stein complexification.

At $o\in Z$ with residue map $\varepsilon_o:A_o\to\R$ we have
\[
 \big(\mathcal Y_{\R}^{s}(A)\big)_o
 \simeq
 \{\,u\in\YY(A_o\otimes_\R\C)\mid
       (\varepsilon_o\otimes 1)^*u\text{ is stable}\,\}.
\]
Here $A_o$ is the stalk and the braces select whole components. Indeed the stack is locally almost of finite presentation by the construction in Proposition~\ref{prop:cot} and the perfect linear stack construction. In detail one can check the latter on an affine chart of the base, where a section is a map out of the dual perfect module, a compact object. Thus evaluation commutes with filtered colimits in a fixed truncation range~\cite[Def.~17.4.1.1, Rem.~17.4.1.6(b)]{SAG}. Stability can be checked at the centre of a germ. The complexified stalk is local with residue $\C$, since an element with nonzero residue has invertible squared modulus. On the discrete reduction the object factors locally through the simple locus and can be read in an \'etale atlas. For the \'etale lift choose local equations $F(u,v)=0$ whose Jacobian in $v$ is invertible at the chosen complex point. The holomorphic implicit function $v=v(u)$ evaluates in $A_o^0\otimes_\R\C$ on any lifts of the parameters, by the real analytic calculus for its real and imaginary parts. Reduction modulo degree-zero boundaries gives the required solution in $H^0(A_o)\otimes_\R\C$ by the divided difference formula. The resulting map into the chart is analytic, hence is stable after shrinking by Lemma~\ref{lem:families}. The same argument applies on intersections. In particular $\mathcal Y_{\R}^{s}$ sends quasi-isomorphisms to equivalences and on ordinary tests gives precisely the right side of~\eqref{eq:kh}, by Theorem~\ref{thm:cover}. Realification in~\eqref{eq:algtest} uses complexification of the \emph{test} algebra, with no doubling of the field equations on the complex side.

\paragraph{Finite presentations.}
A bounded finite chart is locally a sheaf $A$ in degrees $[-n,0]$, $n\ge0$, with $A^0$ a quotient of the real analytic functions on a ball by finitely many analytic equations and with each $A^{-i}$ a finitely presented module over $A^0$. Use the restriction of these sheaves to the zero set of the equations and the boundaries in degree zero. The multiplication and differential are given by maps of the presented modules. All these finite data can be used on a neighborhood of any given point in the ambient ball. Namely, write the relations and maps in finite presentations, lift the entries to convergent power series and express each of the finitely many identities on generators by relations. The complexified presentations then give coherent modules on a complex neighborhood, with these same identities. Shrinking is allowed. On the real locus their stalks are complexifications of the corresponding real stalks. This argument always uses the specified ideals. It never replaces them by the full vanishing ideals of real sets.

Set $R=H^0 A$, $I=\ker(A\to R)$, $J=d A^{-1}\subset A^0$ and $A_p=A/I^p$ for $p\ge1$. Thus $I=J\oplus\bigoplus_{i=1}^n A^{-i}$ as graded modules. Here $d=d_A$. Superscripts on $I$ and $J$ denote ideal powers, while $A^{-i}$ denotes a graded piece. The ideal of degree-zero boundaries of each $A_p$ is nilpotent and $H^0 A_p=R$.

\begin{prop}\label{prop:recover}
Let $\mathcal Y_{\R}^{s}$ be the real analytic realization of the stable locus of $\YY$. On every bounded finite chart the natural map of hypersheaves
\[
 \mathcal Y_{\R}^{s}(A)\longrightarrow \hlim_{p\ge1}\mathcal Y_{\R}^{s}(A_p)
\]
is an equivalence. The same assertion holds for any contravariant functor of such spaces with values in hypersheaves on their classical spaces, compatible with open restrictions and sending quasi-isomorphisms to equivalences.
\end{prop}
\begin{proof}
We prove a local statement uniform in $p$. Write $Z_i=\ker(d:A^{-i}\to A^{-i+1})$, with $Z_0=A^0$. Shrink once so that for some $c\ge1$ and all $i=0,\ldots,n$,
\begin{equation}\label{eq:AR}
 Z_i\cap J^s A^{-i}\ \subset\ J^{s-c} Z_i
 \qquad(s\ge c).
\end{equation}
This is the local analytic Artin--Rees lemma~\cite[Thm.~3.5.10, p.~79]{Sch}. Apply it to the finite complexifications on a complex ball, lifting $J$ to the ambient ideal. In the tensor formulation of that theorem use the quotient $A^{-i}/Z_i$. A tensor giving an element of the intersection maps to zero in the product with this quotient, so its image in the tensor product with the quotient vanishes after lowering the exponent by $c$. Right exactness gives~\eqref{eq:AR}. Restriction and faithful scalar extension at the real stalks justify the real assertion.

Here is a choice of acyclic differential ideals between the powers. For $m\ge c+1$ let $s_i=m+(n-i)(c+1)$. Define
\[
 K_m^0=J^{s_0},\qquad
 K_m^{-i}=\{u\in J^{s_i}A^{-i}:du\in K_m^{-i+1}\}\quad(1\le i\le n).
\]
They form decreasing ideals. Indeed for $u\in K_m^{-i}$ and $v\in A^{-j}$, with $i+j\le n$, we have $uv\in J^{s_{i+j}}A^{-i-j}$ since $s_i\ge s_{i+j}$. For $i+j>0$, both $(du)v$ and $u\,dv$ belong to $K_m^{1-i-j}$ by induction on $i+j$. Every cycle in $K_m^{-i}$ belongs to $J^{s_i-c} Z_i$ by~\eqref{eq:AR}. Since $J=dA^{-1}$, a product of one factor from $J$ with a cycle is a boundary, by multiplication of a primitive by that cycle. Hence such a cycle lifts under $d$ from $J^{s_i-c-1}A^{-i-1}$, and for $i<n$ this lift belongs to $K_m^{-i-1}$ by definition. At $i=n$ the cycle vanishes. This proves acyclicity, including the case $n=0$.

In every degree we have
\[
 I^{s_0+n}\subset J^{s_0}A\subset K_m\subset J^m A\subset I^m .
\]
Indeed at most $n$ negative factors can occur in a nonzero product, and $J^{s_0}A$ satisfies the recursive conditions. For example, if $m_1=c+1$ and $m_{j+1}=m_j+n(c+2)$ for $n>0$, then $I^{m_{j+1}}\subset K_{m_j}\subset I^{m_j}$. Thus both towers are cofinal in their interleaving. For $n=0$ both ideals vanish. The quotient sheaves are again finite charts by the coherent presentations. Each map $A\to A/K_m$ is a quasi-isomorphism. Passing to limits proves the assertion on this neighborhood and thus globally. The map in the statement uses only $I$ and is natural for all test maps. Neither an inverse limit of stalks nor a choice of $K_m$ enters its definition.
\end{proof}

For example, take $A=\R\{x\}\otimes\bigwedge(u)$ with $|u|=-1$ and $du=x$, where $\R\{x\}$ is the ring of convergent real power series at zero. Then $H^0A=\R$. Killing $x^p$ alone introduces a spurious cycle $x^{p-1}u$. The corresponding acyclic ideal uses $x^p$ in degree zero and $x^{p-1}u$ in degree $-1$. This illustrates the need to keep the differential in the construction.

\subsection{Lifts and their residual equations}\label{sec:residual}

We work locally on bounded finite charts. During a nilpotent calculation allow an augmentation $A\to R$ onto an ordinary analytic base, surjective in degree zero, with nilpotent kernel $I$. In the tower of Section~\ref{sec:tests} this is the map to $H^0$. All statements about sections in the calculation can be checked at a parameter germ. At a germ write $A^0=\R\{z_1,\ldots,z_l\}/\mathfrak a$. For a real Banach space $B$ with continuous dual $B^*$ let $B\{z\}$ denote germs of convergent $B$-valued power series at the origin. Given a finite $A^0$-module $N$, set
\[
 N(B)=N\otimes_{A^0}\big(B\{z\}/\mathfrak a B\{z\}\big),\qquad
 \lambda_*:N(B)\to N,\quad n\otimes b\mapsto \lambda(b)n
 \quad(\lambda\in B^*).
\]

\begin{lem}\label{lem:flat}
The functor $N\mapsto N(B)$ is exact. For every finite module $N$, $\bigcap_{\lambda\in B^*}\ker\lambda_*=0$.
\end{lem}
\begin{proof}
First work over a smooth germ with coordinates $z$. For a submodule $L$ of a free module of rank $m$ with basis $(e_i)_{i=1}^m$, order monomials $z^\alpha e_i$ by the weights $\nu\cdot\alpha+\mu_i$. Choose the $l+m$ entries of $\nu\in\R^l$ and $\mu\in\R^m$ positive and rationally independent. Bounded intervals contain only finitely many terms. Take the least weight as initial. For each basis vector the set of initial exponents in $L$ is upward closed and has finitely many minimal elements. Indeed, from any infinite sequence of distinct minimal exponents one could successively extract subsequences nondecreasing in each of the finitely many coordinates, contradicting minimality. Choose elements $g_j$ of $L$ with these leading terms, normalized to coefficient one. Assign each divisible monomial to its first divisor on the list, leaving a complementary support.

Use the norm
\[
 \Big\|\sum_{\alpha,i} b_{\alpha i} z^\alpha e_i\Big\|_t
       =\sum_{\alpha,i}\|b_{\alpha i}\|_B\,t^{\nu\cdot\alpha+\mu_i}
 \qquad(\alpha\in\mathbb N^l,\ 1\le i\le m).
\] For small $t>0$ the given analytic series have finite norm. With the assigned supports, division by the leading monomials is an isometric decomposition, weighting each quotient by the weight factor of its divisor. Replacing the leading terms by $g_j$ changes the reconstruction operator by norm at most the maximum of the ratios of the weighted tail norms to the leading weights. This tends to zero by convergence. The Neumann series gives division with convergent Banach-valued quotients and remainder. If every scalar evaluation of the input belongs to $L$, each evaluated remainder belongs to $L$ and must vanish by its support. Separation by linear functionals proves vanishing. The zero submodule uses only separation.

For any matrix $D$ between finite free modules over $P=\R\{z\}$, apply the division to $L=\ker D$. Every vector in $\ker D_B$, where $D_B=D\otimes_P B\{z\}$, has all scalar evaluations in $L$. The vanishing remainder writes it as $\sum_j g_j b_j$ with $b_j\in B\{z\}$. Thus $\ker D_B$ is the image of $L\otimes_P B\{z\}$, giving exactness by the finite relation criterion for flatness. Taking $L$ the relation module of a finite presentation proves separation for the quotient. Base change to the specified equation ring gives both assertions.
\end{proof}

Thus all layers of $I$ have their expected coefficients. A simplicial field lifting an ordinary one is a lift in $A^0$ plus an element with coefficients in $\OOm(\Delta^j)\otimes I$. Existence of an ambient field lift follows by the quotient convention in Section~\ref{sec:main}. A lift is not required to solve the equation. Apply every analytic operation by its Taylor expansion in the correction. Changing the lift translates the Taylor polynomial by a nilpotent amount and gives exactly the same value. This also follows by applying Taylor's formula to ambient representatives with remainder in a vanishing ideal power. It proves the chain rule and functoriality even for substitutions that change the lift of an ordinary coordinate. Use local exponential coordinates for gauges. In particular an ordinary gauge arrow admits a closed lift as an ambient gauge, by taking coefficients in $A^0$ constant on simplices.

\paragraph{Simplicial linear equations.}
For a bounded complex $N$ of real vector spaces put $P^a_j(N)=(\OOm(\Delta^j)\otimes N)^a$ and $Z^a_j(N)=\ker(\partial:P^a_j\to P^{a+1}_j)$, using the total differential. For $a\in\Z$ this means $\partial(\omega\otimes v)=\dd\omega\otimes v+(-1)^{|\omega|}\omega\otimes d_N v$. The simplicial vector space $P^a_\bullet$ is contractible by multiplication by $\sum_{\lambda(i)=1}t_i$ for a simplex $\lambda:[j]\to[1]$, an order-preserving map of the ordinals $[j]=\{0,\ldots,j\}$ and $[1]=\{0,1\}$. Moreover
\[
 \partial:P^{a-1}_\bullet(N)\longrightarrow Z^a_\bullet(N)
\]
is a Kan fibration. Given a horn opposite vertex $i$, treat its faces $t_b=0$, $b\ne i$, successively. Extend the discrepancy on each new face by pullback under $(t_i,t_b)\mapsto(t_i+t_b,0)$, leaving all other coordinates fixed. This preserves earlier faces. Subtract the derivative of this lift from the required value. The difference is closed and zero on the horn. Polynomial integration along the linear contraction to $i$ gives a primitive zero on the horn, also with the tensor differential. This proves the claim. In particular~\eqref{eq:zero} computes the homotopy zero of the section over its closed fields in a marked fibre. The construction is equivariant, so taking the homotopy quotient gives the same calculation over the gauge classifying space.

In the derived category of real complexes, with its mapping spaces, we have
\[
 Z^a_\bullet(N)\simeq\Map(\R,N[a]),\qquad
 \pi_i Z^a_\bullet(N)\simeq H^{a-i}(N)\quad(i\ge0).
\]
To pass from degree-$a$ cycles to degree-zero cycles for the shifted complex, multiply each term of simplex form degree $q$ by $(-1)^{aq}$. Indeed polynomial forms tensored with $N[a]$ give a simplicial resolution. Each level is equivalent to the constant complex by contraction. The matching maps are surjective degreewise since each $P^b_\bullet$ is a contractible simplicial vector space and therefore fills boundaries. Mapping from the free rank-one complex computes the asserted space~\cite[Prop.~4.4]{DK}. For the natural integration comparison to simplicial cochains see also~\cite[proof of Prop.~2.4, (2.38)--(2.40)]{DR}, applied to $N[a]$. Consequently on finite diagrams the homotopy limit of these spaces is the space of the derived limit complex shifted by $a$, since mapping from the unit preserves limits.

\paragraph{Working with all gauge variables.}
Write $z=(z_i)$ for graded coordinates and $Q$ for a degree-one derivation on coordinate functions with $Q^2=0$. Here $Q$ is a vector field, distinct from the quadratic term $Q(B)$ in~\eqref{eq:hw}. With $Q(z)$ denoting its coordinate components, impose on each simplex
\[
 \partial z+Q(z)=0 .
\]
Take simplex forms and test coefficients on the left. For a variable in row $i$ of the unshifted deformation complex, $z_i$ has coefficient degree $1-i$ and its residual $\partial z_i+Q(z_i)$ has coefficient degree $2-i$. Ordinary reduction fixes the classical fields and sets the remaining variables to zero. We use the standard action on the gauge coordinate $\gamma$ of coefficient degree one,
\[
 \gamma\longmapsto g^{-1}\gamma g+g^{-1}\partial g ,
\]
with all total degree-zero gauges $g$ reducing to ordinary arrows, without imposing closedness. The other variables transform by the usual pullbacks. For bundles with varying frames the formula is read in frames extended from $A^0$.

For the systems below the gauge equation is $\partial\gamma+[\gamma,\gamma]/2=0$. At a fixed ordinary object every such $\gamma$ can be killed in each simplex by a gauge reducing to the identity. Its first surviving layer is closed and has a primitive since the coefficient layer is nonpositive and the polynomial simplex contracts to a vertex. Lift the negative primitive and exponentiate, then continue through the finite filtration. The stabilizer of zero is exactly the closed gauges. Thus the zero-gauge-coordinate subgroupoid, with closed gauges, is equivalent in each simplex degree to the full groupoid. We take the diagonal of the nerves. A degreewise equivalence gives a weak equivalence there by realization in the two directions. In a fixed frame the group of all gauges reducing to the identity is simplicially contractible by logarithm, the contraction of $P^0_\bullet$ and exponentiation. Its homotopy quotient therefore leaves the marked solution space unchanged. This explains the relation with the marked Chevalley--Eilenberg model on split coefficients.

\begin{lem}\label{lem:resid}
Consider one step $A'\to A''$ of a nilpotent filtration over $R$ with kernel $K$ annihilated by the augmentation ideal of $A'$. Thus $K$ is a complex of $R$-modules with $K\cdot K=0$. Fix a classical object with a marking, meaning an identification of the reduction with that object. Suppose the graded coordinates lift freely before imposing their equations, with differences on this step given by the coefficients of $K$. Write $(C^\bullet,d_C)$ for the unshifted linear complex at that object and let $N$ be its total complex with coefficients in $K$. Thus with $b\in K$ homogeneous and $w\in C^i$,
\[
 N^a=\bigoplus_{p+i=a} K^p\otimes_R C^i,\qquad
 d_N(b\otimes w)=d_K b\otimes w+(-1)^{|b|}b\otimes d_Cw.
\]
For analytic rows use the coefficient construction of Lemma~\ref{lem:flat}. Then the lift space over $A'$ is naturally the homotopy fibre over zero of a map
\begin{equation}\label{eq:resid}
 \{\text{solutions over }A''\}\ \longrightarrow\ Z^2_\bullet(N)
\end{equation}
in the models just described. The map can be represented by adjoining unrestricted graded lifts to its source. The assertion holds for diagrams, provided frames lift locally and all changes of lifted frame over a fixed marking are allowed. A morphism intertwining the vector fields acts on the target by its linear map at the reduction.
\end{lem}
\begin{proof}
First use one graded frame. Keep the full gauge coordinate. Take graded lifts $z$ with the equation imposed only downstairs. Projection to the lower solutions is a weak equivalence. In local coordinates a graded linear splitting of the coefficient surjections gives a simplicial section of this projection using an arbitrary lift of the constant ordinary origin. Its fibres are the simplicial vector space $P^1_\bullet(N)$, ignoring the differential. This splitting only concerns vector spaces over the ground field.

The residual $\partial z+Q(z)$ is in $Z^2_\bullet(N)$. Indeed applying the coefficient differential and the linearization gives zero by the graded chain rule and $Q^2=0$. In this identity the linearization on the residual can be evaluated on the reduction, since the ideal kills $K$. Writing $r(z)=\partial z+Q(z)$ and $D$ for the total differential on simplex forms with coefficients in $N$, we obtain
\[
 D r(z)=0,\qquad r(z+u)=r(z)+D u,\qquad u\in P^1_\bullet(N).
\]
The second identity uses the vanishing of products in $K$ to discard the nonlinear Taylor terms. The homotopy fibre can therefore be computed by adjoining $u$ with derivative equal to the negative residual, by the Kan fibration above. Translation $(z,u)\mapsto (z+u,u)$ identifies the result with genuine solutions times a contractible space. The same chain rule gives the last assertion, including nonlinear coordinate maps.

For clarity on frames, use all graded frames with the marking, and arrows given by all the degree-zero changes above. A marked change acts trivially on the identified residual complex because it reduces to the identity. If different graded bundles lifting the reduction are used, assume they are isomorphic respecting the marking and that their changes lift through the filtration. These facts are checked in each use below. Choosing one frame for the proof gives a full subgroupoid meeting every isomorphism class in each simplex degree, also for partial solutions. Its marked gauge group is contractible as above. Hence the projection from partial solutions and the homotopy fibre calculation are equivalences also for the nerves. The residual itself and the inclusion of genuine solutions with zero primitive are defined without the frame choices. This gives a natural diagram of equivalences, to which homotopy limits may be applied.
\end{proof}

In particular a map between such diagrams is an equivalence on marked spaces if it is one on the ordinary reduction and induces a quasi-isomorphism on the derived limit of the linear complexes at each layer. This follows by induction using~\eqref{eq:resid}, including components with no lift. In particular, for a diagram on a finite poset with linear complexes $N_J$, a chosen lower solution lifts exactly when its residual class vanishes in $H^2(\hlim_J N_J)$. After choosing a lift, the fibre is equivalent to $\Map(\R,(\hlim_J N_J)[1])$, by translation in the loop space of the residual target.

\begin{prop}\label{prop:local}
At a fixed classical family in the real slice of Lemma~\ref{lem:charts}, the marked nilpotent lift space of~\eqref{eq:zero} has a finite model. With $V=\ker p'(0)$ and $W$ the critical function of that lemma, the simplices in the germ at the reference fibre are
\[
 \partial a=0,\qquad \partial e+dW(a)=0 ,
\]
where $a$ is a $V$-valued lift of coefficient degree zero and $e$ is $V^\vee$-valued of coefficient degree $-1$, reducing to zero. Here $dW$ is the holomorphic differential and we regard both complex spaces as real. This calculation does not require an algebraic group action.
\end{prop}
\begin{proof}
Use the full real action-times-slice coordinates of Lemma~\ref{lem:time}. They and their inverses act on lifts by the analytic calculus above. For a closed field both resulting coordinates are closed, by the chain rule. Acting by the inverse gauge puts the field in the slice and transports its witness. Uniqueness in these coordinates removes all gauges reducing to the identity between two such representatives. Apply the analytic section changes of Lemma~\ref{lem:charts}. An invertible output change $L(v)$ transports the witness by $L(v)$ since $\partial L(v)=0$ for closed $v$. Thus the remaining auxiliary row has the form $\partial e'+b=0$, $\partial b=0$, where $b$ reduces to zero. The choice of $e'$ is unrestricted and determines $b$. This simplicial factor is contractible by the contraction of $P^{-1}_\bullet$. The remaining row is the displayed equation.
\end{proof}

\subsection{A comparison that commutes with gauge arrows}\label{sec:global}

A choice of complement in Lemma~\ref{lem:charts} depends on the reference solution. Its variation need not give any preferred maps of derived charts. We instead compare equations before taking slices, retaining the infinitesimal gauge variables. We use slices only to prove that the resulting maps are equivalences.

\begin{lem}\label{lem:stationstack}
The classical real analytic solution stack $\Real$ of Theorem~\ref{thm:main} has a presentation by stationary metric families $\kappa=M=0$ with fixed isometric gluing $h$ in each local chart, $x=c=0$, and stationary determinant-preserving unitary isomorphisms intertwining the gluings. Here $x=\Lambda_\omega B/2$ and $\nabla_{A,t}=\partial_t+c$ in the fixed cut frame.
\end{lem}
\begin{proof}
Local existence is Lemma~\ref{lem:time}. Use presentations about smooth stationary solutions. A gauge arrow between two such families is stationary on the chosen ordinary fibre by the time equation. Use this fixed arrow to identify the two presentations at the fibre. Put both families in the full real slice by small stationary gauges. This is possible because the inverse action coordinates commute with time translations in the fixed reference frame. Equivalently restrict the inverse to the fixed subspaces, where its derivative stays invertible by equivariance of the inverse linear map. The remaining gauge arrow reduces to the identity and maps one slice point to another. It is the identity by uniqueness of the full action coordinates, as an equality over the test ideal. Thus the arrow itself was stationary. Taking descent proves the assertion.
\end{proof}

\paragraph{Infinitesimal gauges.}
For a gauge-equivariant section $s_0$ and a gauge parameter $\xi$ put
\[
 U_\xi(v)=\left.\frac{\dd}{\dd t}\right|_{0}v\cdot\exp(t\xi),
 \qquad
 \rho_\xi\eta=\left.\frac{\dd}{\dd t}\right|_{0}\eta\cdot\exp(t\xi).
\]
Thus on spatial pairs $U_\xi(y)=R_y\xi$. In shifted notation take a gauge variable $\gamma$, the field $v$ and a variable $\eta$ in the output space, with respective coefficient degrees $1,0,-1$. The notation $\gamma^a U_a$ means contraction of the gauge argument with $\gamma$, and similarly for $\rho$ and repeated contractions. These are continuous multilinear operations and require no basis. Set
\begin{equation}\label{eq:Q}
 Q\gamma=\tfrac12[\gamma,\gamma],\qquad Qv=-\gamma^a U_a(v),\qquad
 Q\eta=s_0(v)-\gamma^a\rho_a\eta .
\end{equation}
The formula uses the right gauge action on fields. The vector fields obey $[U_a,U_b]=U_{[a,b]}$ and the linear output operators satisfy $[\rho_a,\rho_b]=-\rho_{[a,b]}$. Together with $ds_0\,U_a=\rho_as_0$ they imply $Q^2=0$. Indeed $Q^2\gamma=0$ by Jacobi, while
\[
 \begin{aligned}
 Q^2v&=\tfrac12\gamma^a\gamma^b([U_a,U_b]-U_{[a,b]})(v),\\
 Q^2\eta&=\gamma^a(\rho_as_0-ds_0\,U_a)
          -\tfrac12\gamma^a\gamma^b([\rho_a,\rho_b]+\rho_{[a,b]})\eta .
 \end{aligned}
\]
The minus sign in $Qv$ comes from passing the differential across a coefficient of degree one in Lemma~\ref{lem:resid}. Thus the unshifted linear complex at $s_0(v)=0$ is
\[
 C^0\xrightarrow{\ \xi\mapsto U_\xi(v)\ } C^1
 \xrightarrow{\ ds_0(v)\ }C^2 ,
\]
where $C^0,C^1,C^2$ are the gauge algebra, field variations and output space, respectively. Expand at the family, with gauge and output variables zero there. Use this expansion for displacements from a solution, and the full formula at a lift. The full model uses~\eqref{eq:hw} on $M_f$ and the gauge orders of that section. On a single fibre putting $\gamma=0$ and restricting to a Coulomb slice gives a quasi-isomorphism into this model. Indeed the quotient of linear terms is the gauge derivative onto its image, invertible there by~\eqref{eq:lin}. Thus the extra variables implement the gauge quotient only once.

\paragraph{The invariant pair.}
Write $\sigma=h^{-1} f^*(-)h$ for transport in a stationary presentation, including the differential of $f$ on form indices. At a stationary solution with pair $y=(\bp_a,\Phi)$ the invariant differential graded Lie algebra is
\begin{equation}\label{eq:inv}
 \fix^n=\left(\bigoplus_{i+j=n}
 \Omega^{0,i}(S,\End_0E\otimes\wedge^j K_S)\right)^\sigma ,
 \qquad d_y=\bp_a+[\Phi,-].
\end{equation}
Write $(i,j)$ for the Dolbeault and internal degrees, with $0\le i\le2$ and $0\le j\le1$. For sections $a,b$ of bidegrees $(i,j),(i',j')$, let $a\wedge b$ denote separate exterior products in both indices and composition on endomorphisms. The conventions are
\[
 a\cdot b=(-1)^{ji'}a\wedge b,\qquad
 [a,b]=a\cdot b-(-1)^{(i+j)(i'+j')}b\cdot a .
\] Use Sobolev order $k+1-n$ in degree $n$. This is the Dolbeault complex of $\End_0E\xrightarrow{[\Phi,-]}\End_0E\otimes K_S$ with invariance imposed on cochains. Write $\fix_\R$ for restriction of scalars.

On this side use the Maurer--Cartan equation of the full graded algebra, with the Dolbeault operator allowed to vary. In local holomorphic frames of the prescribed determinant line, and compatible spatial frames, the equation reads
\[
       (\partial+\bp+y_{\rm loc}+\gamma+\theta+\xi)^2=0 .
\] Here $\bp$ is the ordinary Dolbeault operator in the chosen frame, $y_{\rm loc}=(\bp_a-\bp)+\Phi$ is in row one, $\gamma$ is the trace-free gauge coordinate in row zero, $\theta$ and $\xi$ lie in rows two and three with coefficient degrees $-1,-2$ respectively, and we multiply with the exterior signs above. The trace part of the connection is prescribed. This formula makes sense for any lift of a classical pair, integrable or otherwise. Its curvature satisfies the graded Bianchi identity by associativity. Use changes of frame in spatial row zero of total coefficient degree zero with the prescribed ordinary reduction. We write $\Lie_{\HW}$ and $\Lie_{\rm stat}$ for the graded systems of~\eqref{eq:Q} on the mapping torus and on its stationary fields respectively.

\paragraph{The intermediate equation.}
On the presentation of Lemma~\ref{lem:stationstack} use first the stationary part of~\eqref{eq:Q}. Write the stationary field as $v=(y,q)$ with $q=c-ix$. In the two output rows of~\eqref{eq:two} write $s=(s_1,s_2)$ and $\eta=(\eta_1,\eta_2)$. Then
\[
 s_1=\sqrt2\,g_y-R_yq,\qquad s_2=iM(y)+[c,x].
\]
Both $R_y$ and $g_y$ are the spatial operators of Section~\ref{sec:metric}. Use invariant unitary gauges. Inside this graded space take the constraints
\begin{equation}\label{eq:cut}
 q=0,\quad M(y)=0,\quad \eta_2=0,\quad R_y^*\eta_1=0 .
\end{equation}
They define an analytic submanifold in the ordinary field coordinates and a vector subbundle in the output coordinates near every base solution. Indeed $dM_y R_y$ is $-2\Delta_y$ on Hermitian parameters at a moment zero, by~\eqref{eq:realsplit} and Lemma~\ref{lem:constant}. This is invertible on the invariant trace-free parameters of order $k+1$ with target order $k-1$. In order $k-1$ on outputs use the projection $1-R_y\Delta_y^{-1}R_y^*$. The inverses exist as analytic germs on the ambient spaces by bounded perturbation, hence over every base ideal. The constraints are preserved by $Q$. The gauge terms preserve them by unitary equivariance. The section term lies in the indicated subbundle by $R_y^*g_y=0$ and $s_2=0$ there. Denote the resulting model by $\mathfrak c$.

Using the spaces $V_j$ and the pairing $\ell$ of Section~\ref{sec:local}, define the real-linear map
\[
 J_{\rm tr}:V_{k-1}\longrightarrow\fix^2_\R,
 \qquad \ell_{J_{\rm tr}u}(w)=\pair wu\quad(w\in V_k).
\] It is a bounded isomorphism and $J_{\rm tr}g_y=\kappa(y)$. Use the diagram
\begin{equation}\label{eq:zig}
 \Lie_{\HW}\ \longleftarrow\ \Lie_{\rm stat}\
 \longleftarrow\ \mathfrak c\ \longrightarrow\ \fix_\R .
\end{equation}
The left arrows include stationary fields and the constraints, respectively. The last map includes the unitary gauge in the complex gauge, keeps the pair $y$, sends $\eta_1$ to $\theta=J_{\rm tr}\eta_1/\sqrt2$ and sets the Lie degree-three coordinate to zero. It is defined over real coefficients, extending real-linear maps to graded tests.

\begin{prop}\label{prop:zig}
All maps in~\eqref{eq:zig} are morphisms of formal graded spaces with vector field and induce quasi-isomorphisms on linear terms over analytic germs of families.
\end{prop}
\begin{proof}
For the last map, the vector field in the pair algebra has curvature $\kappa(y)$ in its degree-two row, the infinitesimal gauge terms of~\eqref{eq:Q}, and, when the degree-three variable is zero, the remaining row is $-d_y\theta$ after the coefficients of $\theta$ of degree $-1$ are moved to the left. These follow by expanding the graded commutator with coefficients on the left. There is no bracket of two degree-two entries on the surface. Indeed for $\theta=(\theta_0,\theta_1)$ of spatial bidegrees $(2,0),(1,1)$ and a degree-zero parameter $\zeta$, integration by parts gives
\[
 \begin{aligned}
 \ell_\theta(R_y\zeta)
   &=\int_S\tr\big([\Phi,\zeta]\wedge\theta_0-\theta_1\wedge\bp_a\zeta\big)\\
   &=-\int_S\tr\big(\zeta(\bp_a\theta_1+[\Phi,\theta_0])\big).
 \end{aligned}
\]
The last parenthesis is $d_y\theta$ in spatial degree three. The trace pairing is nondegenerate on invariant sections since the metric identification with dual tensors commutes with the isometry and invariant smooth tensors are dense by elliptic smoothing. Hence $d_y\theta=0$ is equivalent to $\ell_\theta R_y=0$, or $R_y^*\eta_1=0$. This calculation works without integrability. In fact the degree-three trace pairing with gauge parameters identifies the map $d_y$ on this row with $R_y^*$ up to sign under the real metric identifications. This is an operator identity of orders $k-1$ to $k-2$, so it holds over the base ideal. The section row maps to $\kappa(y)$ with exactly the stated factor. Equivariance gives the gauge terms. The left arrows intertwine the vector fields by construction.

Here are the normal complexes of the three arrows, in unshifted Lie degrees. All splittings can be taken over the local ring of analytic functions at a test point. The differentials below are unshifted, with the coefficient signs specified in Lemma~\ref{lem:resid}.
\begin{enumerate}
\item For stationary inclusion take complementary time modes. At the reference solution the augmented derivative $(P,\mathcal D^*)$ is an isomorphism on these modes by Lemma~\ref{lem:time} and the gauge splitting. With the adjoint row fixed at the reference, both this augmented map and the composition of the adjoint row with the current gauge derivative remain invertible for a nearby stationary family. Inverses commute with projection. The section derivative annihilates the gauge image along the family. Hence the complementary complex splits into the gauge directions and the isomorphism on the slice.
\item For $\mathfrak c\to\Lie_{\rm stat}$ use quotient coordinates $(dM_y\dot y,\dot q)$ in degree one and
\[
 (-iY_2,-\Delta_y^{-1}R_y^*Y_1)
\]
in degree two. These are split surjections by the two inverses above. The differential is the identity by~\eqref{eq:two}, since $R_y^*\,dg_y=0$ at $g_y=0$ by differentiating $R_y^*g_y=0$.
\item For $\mathfrak c\to\fix_\R$ the degree-zero quotient consists of Hermitian gauge parameters and the degree-one quotient is given by $dM_y$. The differential between them is $-2\Delta_y$. In degree two the image is exactly $\ker d_y$ by the trace identity. The quotient maps isomorphically to degree three because $R_y^*$ has the bounded right inverse $R_y\Delta_y^{-1}$ at the indicated orders. Thus both blocks are contractible.
\end{enumerate}
This proves the assertion. In particular no assumption on ranks of harmonic spaces along the test is needed.
\end{proof}

\begin{prop}\label{prop:gaugeall}
On nilpotent charts over the stationary classical presentation,~\eqref{eq:zig} gives equivalences of the full spaces of lifts. These maps descend, with ordinary reduction Theorem~\ref{thm:main} on the complex pair.
\end{prop}
\begin{proof}
Use the groupoids of Section~\ref{sec:residual}. For the first three systems the changes of frame are unitary, stationary in the middle two. For the last use complex stationary changes. In every case they reduce to the given classical arrows on the presentation, with complex image on the last system. Concretely keep a stationary classical object together with an identification of the reduction of the lifted object with its indicated image. An arrow is a classical arrow and a lifted change of frame commuting with these identifications on reduction. For the full system, forgetting this classical presentation gives an equivalence after descent by Lemma~\ref{lem:stationstack}. A stationary isomorphism on the reduction lifts as an ambient change of frame by exponential coordinates, applied after the fixed central-fibre isomorphism. In the invariant spaces one uses the exponential on the invariant Lie algebra. Such lifts exist locally through every stage, without imposing any equation on the transported field other than those already satisfied. Thus the projection to the ordinary groupoid lifts isomorphisms, by transport of the object. We may compute the homotopy fibres by taking strict markings. Indeed for each simplex degree this is the usual isofibration of groupoids, and realization over a constant groupoid preserves this fibre description by transport along its arrows.

The field and output coordinates of the cut lift by their analytic submanifold and bundle charts. The others lift in affine coordinates. All transformations intertwine the full differential, including the inhomogeneous term on $\gamma$, by the chain rule. In particular the real-linear trace map is extended over the real test ring, before regarding the target as complex. Restricting~\eqref{eq:Q} to $\gamma=0$ recovers~\eqref{eq:zero} on the full side. The zero-gauge-coordinate argument therefore identifies it with $\mathbf{Sol}_{\rm nil}$.

The contractions in Proposition~\ref{prop:zig} are by analytic bounded operators and are linear over the classical ring. Tensor them with the complex $K$ of a filtration step. Lemma~\ref{lem:flat} gives exactly the modules of differences in Lemma~\ref{lem:resid}. Thus all three normal complexes stay contractible, without assuming flatness of $K$. Apply that lemma inductively. All maps on the groupoids use the intrinsic equations, pullbacks, metric adjoint and trace pairing. In particular they commute with composition and pullback also when one changes the stationary frame. The inverses used to verify the linear condition do not enter the maps. This proves the descent assertion.
\end{proof}

\section{Descent and the derived correspondence}\label{ch:5}

\subsection{Affine lifts without a distinguished bundle}\label{sec:aff}

We now impose the algebraic action hypothesis. Choose a very ample power of the linearized line and an eigenbasis $(s_i)_{i=1}^m$ of its sections. The opens $U_i=\{s_i\ne0\}$ give an ordered invariant affine cover of $S$. Intersections $U_J=\bigcap_{i\in J}U_i$ are affine by separatedness. Use the poset $\mathcal I=\{\varnothing\ne J\subseteq\{1,\ldots,m\}\}$ with arrows $J\to J'$ for $J\subseteq J'$. In this subsection write $A\to R$ for the complexification of the nilpotent test, $I$ for its kernel and $\OOm(\Delta^j)$ for the polynomial forms with complex coefficients. For a complex scheme $X$ and an ordinary complex algebra $B$ put $X_B=X\times_\C\Spec B$. We work at a germ, or over the corresponding section rings when the maps are surjections. All diagrams use restrictions to the smaller opens.

Here equivariance refers to $H$ in~\eqref{eq:cover}, acting trivially on test coefficients. Fix an ordinary equivariant pair $P=(E,\Phi)$ with determinant identification over $S_R$. On $U_J$ consider the following model $\mathcal L_J$. Use \emph{all} equivariant vector bundles $M$ on $(U_J)_{A^0}$ with prescribed determinant and an identification of their reduction with $E$. Extend the coefficients to $A$. In simplex dimension $j$, put $R_j=\OOm(\Delta^j)\otimes_\C A$ with total differential $\partial$ as in Section~\ref{scope:analytic}. Use the invariant coordinates
\[
 \begin{aligned}
 \gamma&\in (R_j^1\otimes_{A^0}\Gamma((U_J)_{A^0},\End_0 M))^H,\\
 \Psi&\in (R_j^0\otimes_{A^0}\Gamma((U_J)_{A^0},\End_0 M\otimes K_S))^H .
 \end{aligned}
\]
Require
\[
 \partial\gamma+\tfrac12[\gamma,\gamma]=0,\qquad
 \partial\Psi+[\gamma,\Psi]=0,\qquad
 (\gamma,\Psi)\bmod I=(0,\Phi).
\]
For $D_J=\Gamma(U_J,\OO_S)$ we also write $M$ for the projective module of sections over $D_J\otimes_\C A^0$. Its grading by $H$-characters is independent of cohomological degree. Use all equivariant determinant-preserving changes of total degree zero respecting the marking, acting on the connection $\partial+\gamma$ and the field by conjugation. The use of projective summands makes these formulas independent of a free presentation. Write $\mathcal L_J$ also for the diagonal nerve. Its linear complex on a step with kernel $K$ is the total tensor complex of $K$ with
\begin{equation}\label{eq:LJ}
 L_J=\Gamma\big((U_J)_R,\End_0 E\otimes\wedge^\bullet K_S\big)^H ,
 \qquad d=[\Phi,-],
\end{equation}
in rows zero and one.

\begin{prop}\label{prop:aff}
For the ordinary $H$-linearized pair $P$ over $R$, the space of marked lifts in the algebraic shifted cotangent stack $\YY$ is computed by the affine lift spaces $\mathcal L_J$ via a natural equivalence
\[
 \operatorname{hofib}_P\big(\YY(A)\longrightarrow\YY(R)\big)
 \simeq \hlim_{J\in\mathcal I}\mathcal L_J .
\]
The formula is compatible with simultaneous changes of the reduction and marking and with pullback of the extension.
\end{prop}
\begin{proof}
Vector bundles and the spaces of derived sections on $[S/H]$ have open descent. The diagram with one term per nonempty subset computes the limit by iterating binary unions along intersections. Fibres commute with this limit. We prove the assertion on each invariant affine.

An equivariant bundle on the ordinary affine is a finite projective module with a character grading. It is a summand of a finite sum of character shifts of the ring. Indeed take homogeneous generators and the degree-preserving part of a splitting. Its idempotent lifts through the nilpotent ideal in degree zero, successively across square-zero steps. For a lift $p$ of an idempotent the correction $-(2p-1)(p^2-p)$ suffices on such a step. A determinant identification lifts by projectivity in the graded category and invertibility on reduction. The same argument lifts all frame identifications. For an error in the determinant of a frame map multiply by the inverse scalar $r$th root of the error, defined by the finite binomial series at one. These arguments also give the graded lifts and changes of frame required in Lemma~\ref{lem:resid}. In particular there is no choice of a global lift on $S$ in this construction.

For any bundle $F$ on the discrete quotient affine, derived sections with an additional complex of coefficients $N$ over $R$ are
\[
 \Gamma((U_J)_R,F)^H\otimes_R N .
\]
The module of sections before invariants is projective over the affine ring and flat over $R$, and invariants are a direct summand. For the derived assertion use the quotient nerve with terms $(U_J)_R\times H^p$~\cite[\S3.1, before Def.~3.1]{BFN}. Write $H_c$ for the maximal compact subgroup of $H$ and $\dd g$ for its Haar probability measure. For a regular inhomogeneous group $p$-cochain $c$ with $p>0$ put
\[
 (h_p c)(g_1,\ldots,g_{p-1})
       =(-1)^p\int_{H_c} c(g_1,\ldots,g_{p-1},g)\,\dd g .
\]
This integral extracts the constant character in $g$. In additive group notation the inhomogeneous coboundary is
\[
\begin{aligned}
 (\delta c)(g_1,\ldots,g_{p+1})
 &=g_1\cdot c(g_2,\ldots,g_{p+1})+(-1)^{p+1}c(g_1,\ldots,g_p)\\
 &\quad+\sum_{i=1}^p(-1)^i c(g_1,\ldots,g_i+g_{i+1},\ldots,g_{p+1}).
\end{aligned}
\]
For $p>0$ all terms in $\delta h_p+h_{p+1}\delta$ cancel in pairs except the last face of $h_{p+1}\delta$, which gives $c$. The terms combining the final two arguments cancel by translation invariance of constant-character extraction, first on $H_c$ and then on $H$ by density. In degree zero $h_1\delta$ is the identity minus invariant projection. This contraction works with the total differential and product totalization. Use the multiplicative inclusion of invariant sections to compare operations. The same calculation works for a graded projective summand extended from $A^0$ to $A$.

Every derived bundle lift is equivalent compatibly with the marking to such an extension of $M$. Indeed take the internal Hom from this model to the given lift. Write $U$ for this internal Hom and $I^l=0$. The fibre of $U\to U\otimes_A^{\mathbf L}R$ is $U\otimes_A^{\mathbf L}I$. Its filtration has successive factors
\[
 U\otimes_A^{\mathbf L}(I^p/I^{p+1})
 \simeq \End E\otimes_R^{\mathbf L}(I^p/I^{p+1}),\qquad 1\le p<l,
\]
by dualizability and associativity of the derived tensor product. The calculation just made shows that derived sections of this fibre have vanishing $H^1$. The marked identity lifts in degree zero, and its cone vanishes by the same filtration. The determinant correction applies also to derived identifications, as follows.

Polynomial simplex forms give simplicial resolutions for the coefficient algebra by connective truncation. Each level is equivalent by contraction and matching maps are surjective in negative degrees, as in Section~\ref{sec:residual}. Evaluation on a free degree-zero generator thus uses closed total degree-zero elements, with the polynomial operations~\cite[Prop.~4.4]{DK}, \cite[\S\S4.8.1--4.8.4]{Hin}. For an extended projective module the formulas restrict by its idempotent. This models the spaces of maps of the bundles and their composition, since the resolutions on Hom are obtained by tensoring the matrix operations with simplex forms. Between extended models the subspace of equivalences lifting a given isomorphism consists of closed matrices with that reduction. Inversion works strictly by nilpotence. Reduction to a discrete space computes the strict fibre here. The determinant is computed in local frames by the polynomial determinant, and the relative units admit logarithm. The relative determinant map on automorphisms has a simplicial splitting by exponentiation of the scalar logarithm divided by $r$. Its strict kernel therefore computes the homotopy kernel, and the determinant discrepancy of a lifted marking can indeed be corrected.

For each such bundle model the space of fields is the space of sections of its invariant trace-free canonical endomorphism module, given by the same cycles with field reduction $\Phi$. This description is natural under the closed isomorphisms. Hence taking all the models with closed changes and their fields computes the marked pair space. Explicitly, on choosing one model the marked bundle space is connected by the preceding argument and has the computed automorphism space. The total field space over it is the homotopy quotient by that group, precisely the nerve in this frame. The comparison functor includes all models, so needs no choices under restriction. Finally introducing $\gamma$ and all degree-zero changes gives an equivalent nerve by Section~\ref{sec:residual}. This proves the proposition.
\end{proof}

\subsection{Gluing the comparison over the surface}\label{sec:total}

We construct the maps on lifts before testing their linear terms. In particular the comparison will make sense when local lifts exist but a global lift is obstructed.

\paragraph{A common presentation.}
We return to a real nilpotent test $A\to R$ with kernel $I$. In $\mathcal L_J$ we use $A_\C\to R_\C$. Work over a small open of the test with a map into the realification of an affine \'etale chart as in Section~\ref{sec:atlas}, restricted analytically to the stable locus. Keep the resulting algebraic equivariant pair $P$ over the complexified ordinary ring, using Theorem~\ref{thm:cover}. Also take a stationary metric presentation and a specified isomorphism in $\Mix$ between its complex image and the glued chart object. Arrows between such data commute with this isomorphism. Locally these choices exist, and forgetting the extra choices gives an equivalence after descent by Theorem~\ref{thm:main} and Lemma~\ref{lem:stationstack}. In particular, given the metric arrow, the chart arrow is uniquely determined as a section of the arrow sheaf. Evaluation on regular functions of affine arrow charts gives the corresponding algebraic arrows over the complexified parameter rings. Composition and pullback are preserved, locally on those charts.

We may take the stationary presentation and identifying gauge at order $k+3$ for fields and $k+4$ for gauges. Indeed the classical proof works at these orders and passage to order $k$ commutes with gluing into $\Mix$. Both orders give the same atlas equivalence, also on arrows. About the chosen point take a smooth reference. On the cut both time operators in the original temporal frames are product operators. Hence the identifying gauge is constant in time there and restricts to a spatial bundle identification intertwining $T$ and $h$, the Dolbeault operators and the fields. This assertion includes the test ideal. In cut frames the difference from the initial value is integration of the time derivative, which is zero modulo the ideal. Evaluation and this integration into functions continuous in time with one lower spatial Sobolev order are bounded by the one-dimensional Sobolev estimate and Cauchy--Schwarz. The frames of Lemma~\ref{lem:families} allow this calculation on the closed cut. We thus have more than the required spatial regularity. At the centre the identification is smooth by the spatial Dolbeault equation.

\paragraph{Local analytic frames.}
The fixed reference gluing $h$ extends to a smooth $H_c$-action on the fixed bundle. Indeed use the central-fibre identification just obtained and the algebraic linearization of Theorem~\ref{thm:cover}. It preserves the metric by density of the powers of $b$, since $h$ is unitary. The same density, with the isometry assumption, applies to the geometry on $S$. The identification of the reduced family intertwines the entire compact action. It intertwines $b$ and its powers, so one can pass to their limits on every parameter jet. The action on the algebraic family is smooth on the compact group in spatial frames, including on the finite jets. Equality on jets suffices by Lemma~\ref{lem:flat} and Krull intersection after scalar evaluation.

Choose compact $H_c$-invariant sets $F_i\subset U_i$ whose interiors cover $S$. For example take closed positive superlevel sets of an averaged subordinate partition of unity at a sufficiently small common level. Write $F_J=\bigcap_{i\in J}F_i$. In the analytic diagram use spatial germs along $F_J$, keeping the parameter open variable. These are sections on neighborhoods of $F_J$ times the parameter open, up to shrinking and sheafification in the parameter, with Sobolev norms on smaller patches and analytic dependence on parameters as in Lemma~\ref{lem:families}. Empty intersections give a point for moduli and zero for complexes. This use of compact sets permits simultaneous shrinking of parameter neighborhoods after finitely many local lifts.

Let $\mathcal Q_J$ be the diagonal nerve of the groupoid of lifts on these germs for the full invariant pair equation of Section~\ref{sec:global}, marked by the stationary reduction. Allow determinant-identified $H_c$-equivariant spatial bundle frames over $A_\C^0$ identified on reduction with the fixed frame. Use frames locally isomorphic in this category, along $F_J$ after shrinking the parameter open, to the constant reference bundle with its action. Allow all equivariant changes of total degree zero as before. Equivalently the equation in one such frame is the square-zero equation of Section~\ref{sec:global}, and its objects in other frames are transported by the connection change formula. Keep the orders $k+1-i$ in row $i$, including order $k+1$ on frame changes. The ordered intersections carry restriction functors.

There is a diagram of spaces over the ordinary presentation
\begin{equation}\label{eq:spacecompare}
 \mathcal L_J\longrightarrow\mathcal Q_J
 \longleftarrow \mathcal P_{\rm inv},
\end{equation}
where $\mathcal P_{\rm inv}$ is the space of marked lifts on all of $S$ for the invariant system on the right of~\eqref{eq:zig}, constant in $J$. The right map is restriction. For the left map take the spatial bundle of $M$ in Proposition~\ref{prop:aff}, with its holomorphic Dolbeault operator and the given $\gamma,\Psi$. In algebraic frames the latter have holomorphic spatial coefficients. Thus adjoining the Dolbeault operator gives a square-zero total operator. Changes of algebraic frame respect it. This procedure uses only evaluation on functions, restriction and the reduction identification.

Here are details ensuring that the left map lands in the specified category and that Lemma~\ref{lem:resid} applies. An algebraic lifted projective module is locally given by holomorphic spatial frames with the degree-zero parameter coefficients, for instance by taking invertible minors of its idempotent. Over the reduction the marking and the common presentation give the required spatial isomorphism. Lift this isomorphism as a bundle map, first on smaller patches by the coefficient surjections and then by a smooth partition of unity, which only acts in space. Take invariant neighborhoods of the compact sets by shrinking. Average the lifted map over $H_c$. In local frames this integral is valid on analytic Sobolev families. Indeed compactness in the group and space gives finitely many patches and a common parameter radius for analytic representatives. On these patches group pullback is uniformly bounded on the indicated Sobolev spaces and strongly continuous on sections. One can integrate the series coefficientwise on a smaller radius, using smooth partitions in the group and space. The resulting class is independent of representatives by the same argument for multiples of generators of the parameter ideal. The average retains its prescribed reduction and is invertible by nilpotence. Correct the determinant by the scalar root at one. The same procedure lifts changes of spatial frame over a lower quotient, also with the simplex coefficients, respecting their total degree. In fixed frames the invariant graded coordinates therefore lift freely. One may equally lift in the fixed linear subspaces by averaging. The kernel coefficients are those of Lemma~\ref{lem:flat}. No averaged identification is used as a choice in~\eqref{eq:spacecompare}.

All these constructions are defined locally on parameter opens, using algebraic objects over their rings of functions, then passing to sheaves. In making the stalk calculations one may use germ coefficients directly. The finite projective matrices, changes of frame, relations, sections of the two affine modules and each polynomial simplex descend to neighborhoods of the parameter point by finite presentation. For the analytic terms this is built into the germ construction on compact sets. The homotopy limits below commute with passage to germs since the indexing poset has only finitely many nondegenerate chains.

\paragraph{Linear calculation with arbitrary layers.}
At the chosen parameter point $z$ put $\Lambda=(R_\C)_z$. Write $Q_J$ for the complex of invariant cochains of~\eqref{eq:inv} on the spatial germs along $F_J$ with coefficients over $\Lambda$, and $\fix$ for the corresponding global complex. Linearizing~\eqref{eq:spacecompare} gives
\begin{equation}\label{eq:compare}
 L_J\longrightarrow Q_J\longleftarrow\fix .
\end{equation}
The left map evaluates regular cochains under the specified identification and the right map restricts. We restrict scalars to $\R$ at the end. For a bounded complex $K$ of finite $\Lambda$-modules the analogous arrow diagram uses coefficients in $K$. For a diagram of complexes $C_J$ with restriction maps $\res$, put
\[
 \begin{aligned}
 \check C^{p,q}&=\bigoplus_{|J|=p+1} C_J^q,\qquad
 \operatorname{Tot}^n=\bigoplus_{p+q=n}\check C^{p,q},\\
 (\delta c)_{i_0\ldots i_{p+1}}
   &=\sum_{a=0}^{p+1}(-1)^a
       \res(c_{i_0\ldots\widehat{i_a}\ldots i_{p+1}}),
       \qquad i_0<\cdots<i_{p+1},\\
 d_{\operatorname{Tot}}|_{\check C^{p,q}}&=\delta+(-1)^p d_C .
 \end{aligned}
\]
These are the ordered \v Cech cochains and their total complex. The hat omits an index and the restriction is to the full intersection.

\begin{lem}\label{lem:orders}
This ordered total computes the derived limit on the subset poset. The augmentation from a single complex is the map from the limit of its constant diagram.
\end{lem}
\begin{proof}
Use the resolution of the constant diagram of scalars whose term in degree $-p$ is the sum, over $|J|=p+1$, of the free covariant diagrams on $J$, with the simplex boundary. Each summand represents evaluation at $J$. On a subset $J'$ the augmentation is the augmented simplex complex on the vertices of $J'$, hence is exact. Denote this bounded projective resolution by $P^\bullet$. For $h:P^{-p}\to C^q$ the internal Hom differential has terms $d_Ch$ and $(-1)^{p+q+1}h\partial_P$, where $\partial_P$ is the simplex boundary. The map to the ordered total multiplies the component $(p,q)$ by
\[
 \epsilon(p,q)=(-1)^{pq+p(p+1)/2}.
\]
Indeed $\epsilon(p,q+1)/\epsilon(p,q)=(-1)^p$ and $\epsilon(p+1,q)/\epsilon(p,q)=(-1)^{p+q+1}$. Thus the two terms become $(-1)^p d_C$ and $\delta$, respectively. This computes the derived Hom from the constant diagram, hence the derived limit. The nerve of the poset is contractible by its terminal object, and $\epsilon(0,q)=1$ preserves the augmentation.
\end{proof}

\begin{prop}\label{prop:compare}
At every parameter germ both maps in~\eqref{eq:compare} induce quasi-isomorphisms on derived limits, also with coefficients in $K$.
\end{prop}
\begin{proof}
Choose an invariant smooth partition of unity with supports in the interiors of $F_i$. Denote the functions by $\chi_i$ and extend cochains by antisymmetry with repeated indices giving zero. On the augmented \v Cech rows put
\[
 (h_{\check C}c)_{i_0\ldots i_{p-1}}=\sum_{i=1}^m\chi_i c_{i\,i_0\ldots i_{p-1}}
 \quad (p\ge0).
\]
For $p=0$ this is a global section. Since $\sum_i\chi_i=1$, the augmented rows satisfy $\delta h_{\check C}+h_{\check C}\delta=1$. A germ along $F_i\cap F_J$ times this cutoff extends by zero near the rest of $F_J$. Exactness of the augmented rows gives the right assertion by the finite filtration by internal degree, also with coefficients. The contraction need not commute with the spatial differential. Global invariant sections are precisely families with values in the fixed subspace. One can average globally, using local lifts and cutoffs on the compact surface. For coefficients in any finite module the same argument works on a finite presentation, since projection to invariants commutes with the scalar relations.

The left total over $\Lambda$ before adding coefficients is a bounded flat complex, perfect and compatible with scalar extension. Indeed the affine modules before projection are projective over the affine spatial rings, and projection to weight zero is a direct summand commuting with scalar extension. The full affine \v Cech complex computes proper perfect pushforward~\cite[Tags 01XD, 0B91]{Stacks}. The invariant summand is again perfect. Its ordinary total with coefficients in $K$ computes its derived tensor with $K$.

The global $\fix$ is homotopy equivalent over $\Lambda$ to a bounded finite free complex, compatibly with evaluation at the centre. Use the Hodge splitting there of the elliptic pair complex, whose symbol is the sum of Dolbeault symbols. The Green operators commute with the compact action. The differential on coexact summands maps boundedly and invertibly to the next exact summands in the specified Sobolev orders, including after projection. These blocks remain invertible on the analytic germ by bounded perturbation. For such an invertible block $D$, use the factorization
\[
 \begin{pmatrix}1&0\\-CD^{-1}&1\end{pmatrix}
 \begin{pmatrix}D&B\\ C&E\end{pmatrix}
 \begin{pmatrix}1&-D^{-1}B\\0&1\end{pmatrix}
 =
 \begin{pmatrix}D&0\\0&E-CD^{-1}B\end{pmatrix}.
\]
Apply these changes of basis to the complex, including the adjacent arrows. The adjacent differentials have zero entries into and out of the block since $d_y^2=0$ over the test. At the centre later blocks are unchanged. This leaves the finite harmonic spaces with a matrix differential. These operations work on any $K$ by tensoring.

Thus the analytic total is perfect and its derived residue fibre agrees with the total on the central surface. More generally its derived tensor with $K$ maps by a quasi-isomorphism to the total with coefficients in $K$. Indeed the comparison square with the global augmentation has horizontal quasi-isomorphisms by the row argument, and the global vertical arrow is an equivalence by cancellation and the description of invariant coefficients. This argument needs no assertion of flatness for a space of noncompact local sections.

On the central fibre first forget invariance. The left map is coherent comparison on the projective surface~\cite[Props.~10, 18, \S12]{Serre} followed by Dolbeault resolution~\cite[I, (3.29)(b)]{Dem}. More explicitly the regular cochain gives the corresponding holomorphic cochain in the smooth resolution on $U_J$, then restricts to the germ along $F_J$. Both smooth resolutions, on the opens and on the compact sets, are augmented quasi-isomorphically by global smooth sections by the partition argument. Global smooth and Sobolev cohomology agree by elliptic splitting. The central identification is smooth. Restoring invariance takes weight zero on algebraic cohomology by exactness, and compact invariants on analytic cohomology by the global equivariant splitting. The comparison intertwines these actions. The cone of the left map is therefore perfect with vanishing residue fibre. Splitting unit entries off a finite free representative and reducing modulo the maximal ideal proves that it vanishes. Tensoring as above proves the result for $K$.
\end{proof}

\begin{proof}[Nilpotent comparison]
Work first with a fixed reduction and marking. At each step of the filtration take $K$ to be the complexified kernel. The residual maps of Lemma~\ref{lem:resid} are compatible with~\eqref{eq:spacecompare}, including the map adjoining the Dolbeault operator. Indeed the latter preserves curvature on every graded lift by holomorphicity of the algebraic coefficients, even before imposing flatness. The two comparisons on residual spaces after taking the diagram limits are equivalences by Lemma~\ref{lem:orders} and Proposition~\ref{prop:compare}. Indeed for each system write $X_p$ for its marked space after taking the diagram limit at $A/I^p$, and $N_{J,p}$ for its linear complex with coefficients in $(I^p/I^{p+1})\otimes_\R\C$, restricted to real scalars. Lemma~\ref{lem:resid} gives
\[
 X_{p+1}\simeq
 X_p\times^{h}_{\Map(\R,(\hlim_J N_{J,p})[2])}\{0\}.
\]
Both maps between the three systems are equivalences at $p=1$, where the marked spaces are contractible. The residual comparison and this pullback formula give the induction step. Proposition~\ref{prop:aff} identifies the left limit with the actual marked algebraic space, and Proposition~\ref{prop:gaugeall} identifies the right limit with the marked equation.

To remove the markings keep the common classical presentation and let the identifications of all reductions vary. The groupoids used above have arrows over every classical arrow by transport of markings. Equivalently take their total spaces over the classical groupoid, with fibres the marked spaces. The comparison maps are defined on these total spaces. For an ordinary arrow one composes the marking with that arrow, using its spatial identification on the analytic side and its algebraic map on the other side. This commutes with restriction, changing the chart, and every pullback of coefficient algebras. Isomorphisms of the lifted bundles are retained throughout. Consequently equivalence on the marked fibres gives equivalence of the total spaces. Forgetting the common presentation is an equivalence after descent, since over a given reduction it just adds a presentation with an isomorphism to it. We obtain the natural nilpotent comparison
\[
                 \mathbf{Sol}_{\rm nil}(A)\simeq\mathcal Y_{\R}^{s}(A).
\]
On the ordinary base all identifications use the classical cut and its determinant, including its action on scalars.
\end{proof}

\subsection{All tests and descent}\label{sec:extension}

First let $A$ be a bounded finite chart. Apply the nilpotent comparison to every $A_p$. The equivalences are natural in $p$ and in all maps of such charts. Proposition~\ref{prop:recover} gives
\[
 \mathbf{Sol}(A)\simeq\hlim_p\mathcal Y_{\R}^{s}(A_p)\simeq\mathcal Y_{\R}^{s}(A).
\]
This proves invariance under quasi-isomorphisms on these charts, including changes of presentation for which the maps on the powers separately need not be quasi-isomorphisms. If $I$ is already nilpotent the tower is eventually constant.

To pass to a test $(Z,A)$ without a finite presentation we must compare~\eqref{eq:extend} with the algebraic functor. Work first on strict tests in degrees $[-n,0]$. One may allow all finite bounds on the charts. In fact each map $V\to C$ in~\eqref{eq:extend} factors uniquely through the chart with algebra $\tau_{\ge -n}\OO_C$ by the degree constraint, so these refinements suffice. Indeed all lower degrees and $d\OO_C^{-n-1}$ must map to zero. In the refinement category this truncation is the initial refinement among those of bound $n$, since every arrow from a chart of that bound factors uniquely through the truncation. We always include open subcharts. On a finite chart this prescription recovers the original sheaf locally, by the identity refinement. Composition of test maps and restriction give the pullbacks in this construction.

Replace $\mathbf{Sol}(C)$ by $\mathcal Y_{\R}^{s}(C)$ using the natural comparison. There is now a map to $\mathcal Y_{\R}^{s}(A)$ by pullback. We check it on stalks. At $z\in Z$ first use the category $D_z$ of maps from the test germ to actual charts $C$, with refinement arrows given by actual chart maps commuting as germs on the test. Thus a morphism $u\to u'$ is a strict chart map $q:C'\to C$ with $q u'=u$ as test germs. The stalk of~\eqref{eq:extend} is the homotopy colimit over $D_z$ with values $\mathcal Y_{\R}^{s}(C)$. Indeed in each degree of the simplicial replacement a string of actual chart maps needs only the initial map from an open around $z$ and finitely many equalities there. Taking the neighborhood colimit gives exactly these strings with test germ maps, and commutes with realization.

Both $D_z$ and its version $G_z$ using pointed chart germs and germ arrows are filtered. Two maps admit their product chart by adjoining both lists of generators and equations, with the graded tensor signs, and imposing the degree bound. Work in small presentation neighborhoods of the image points before forming this refinement. Parallel refinements with equal composites from the test are equalized by restricting about the image point, then imposing equality on the finitely many coordinate and module generators, and on their differentials. This gives actual equality on the new chart in the case of $D_z$. These operations use convergent power series in the combined degree-zero coordinates. In negative degrees there are just finitely many monomials at the given bound. After quotient the modules are still finitely presented. A point chart gives nonemptiness.

Passing from the space of sections $\mathcal Y_{\R}^{s}(C)$ to the stalk $\mathcal Y_{\R}^{s}(\OO_C)_c$ at the image point $c$ does not change the filtered colimit over $D_z$. In fact adjoining one more target neighborhood of $c$ to the index computes the latter colimit of stalks. Shrinking the target to that neighborhood is itself an available refinement in $D_z$. More explicitly, each simplex at a stalk comes from such a refinement and every equality of simplices there holds on a further one, using simplicial set models and ordinary filtered colimits to compute filtered homotopy colimits. Now the diagram of stalks factors through $G_z$. The functor $D_z\to G_z$ is final. For a given germ object, the category of arrows from it to images of objects of $D_z$ is nonempty by taking a representative. It is filtered by the same product and equalizer arguments, imposing also equality of the two composites from the given germ when forming a common refinement. For those extra equations one uses representatives on sufficiently small target neighborhoods. Thus its nerve is contractible. This proves the desired germ description without requiring a neighborhood invariant under a self-map.

Moreover
\[
 \operatorname*{colim}_{(C,c)\in G_z}\OO_{C,c}\ \xrightarrow{\ \sim\ }\ A_z .
\]
A degree-zero element is represented by its map to the line. For an element of negative degree adjoin a generator and its differential with the second differential zero, truncating at the chosen bound. If the differential has degree zero its real value is zero. These maps exist on neighborhoods by the functional calculus and the sheaf operations. Equality of two elements is imposed on the product by the same finite quotient as above. This proves the formula degree by degree. The stalk observation following~\eqref{eq:algtest}, at the fixed bound $n$, now proves that the map to $\mathcal Y_{\R}^{s}(A)$ is an equivalence. In particular the larger test requires no choice of a topology on an infinite tensor product of Banach spaces.

Apply the bounded construction to all $\tau_{\ge -n}A$ and take the limit in hypersheaves. All transitions are the actual pullbacks. The quotients in degree zero inherit the analytic operations by the local divided difference formula. The map $A\to\lim_n\tau_{\ge -n}A$ is an isomorphism degree by degree. For the functors we use the indicated homotopy limits, without commuting a stalk through such a limit. This proves~\eqref{eq:global}. Both sides satisfy open hyperdescent and invert the specified weak equivalences, the latter by the bounded stalk calculation and passage to the limit. The universal property of localization gives the equivalence on the localized category. Descent then gives it on gluings, and homotopy pullback gives the assertion on spaces of lifts. This finishes Theorem~\ref{thm:global}.

\subsection{A nonsplit base and a lifting obstruction}\label{sec:nonsplit}

Consider the open of Proposition~\ref{thm:pencil}. Its coarse base is smooth and the ordinary field is zero. The two extensions below distinguish a nonzero shifted field from a deformation of the ordinary base point.

\paragraph{A nonsplit square-zero extension.}
On the test germs below, $\mathcal Y^s_\R(A)$ means the stalk of the hypersheaf at the origin. Use $x,y$ for real analytic coordinates. Let $P=\R\{x,y\}$, $J=(x^2,xy)$ and $B_0=P/J$. On the graded commutative algebra $P[u,v]$ put $|u|=|v|=-1$, $du=x^2$, $dv=xy$. Consider the analytic germ with algebra
\[
 A_*=P[u,v]/(J,u,v)^2,\qquad z=xv-yu .
\]
Thus $A_*^0=P/J^2$, $A_*^{-1}=B_0u\oplus B_0v$ and all lower terms vanish. The augmentation to $B_0$ has square-zero kernel. This statement concerns the differential ideal, which contains degree-zero boundaries.

\begin{prop}\label{prop:sample}
The augmentation $A_*\to B_0$ has no section even after inverting quasi-isomorphisms. Fix a constant classical object $P_0$ of the open of Proposition~\ref{thm:pencil} over $B_0$. Write $\mathcal F$ for its marked lift space over $A_*$ in the derived solution stack $\Sol$ or, equivalently by~\eqref{eq:global}, in the real analytic stack $\mathcal Y^s_\R$ of stable equivariant pairs, based at the constant lift. In a local coordinate, with $\C\{y\}=\R\{y\}\otimes_\R\C$, we have
\[
 \pi_0\mathcal F=\C\{y\}z,\qquad \pi_1\mathcal F=\C\{y\}z,\qquad \pi_j\mathcal F=0\quad(j>1).
\]
Forgetting the marking but retaining the given classical isomorphism class adds a factor $B\mu_2$. For each $a\in\R$ the substitution $u\mapsto u+az$ fixing $x,y,v$ acts on both displayed groups by multiplication by $1-ay$.
\end{prop}
\begin{proof}
The differential onto $J/J^2$ has kernel $\R\{y\}z$. Indeed a linear combination of $u,v$ over $P$ with derivative in $J^2$ can be adjusted by coefficients in $J$ to have zero derivative. The resulting relation on $x^2,xy$ is a multiple of $(-y,x)$ by cancellation in $P$. A multiple of this vector belongs to $J\oplus J$ exactly when its multiplier lies in $(x)$. This proves the kernel assertion, with $H^0 A_*=B_0$.

Recall the elementary triple product for closed elements $a_1,a_2,a_3$ of degree zero whose adjacent products have primitives $b_{12},b_{23}$. The class of $a_1 b_{23}-b_{12}a_3$ is defined modulo $[a_1]H^{-1}+H^{-1}[a_3]$. Changing the primitives gives exactly this ambiguity. Changing the first representative by $dt$ and $b_{12}$ by $ta_2$ changes the expression by $d(t b_{23})$. The last case is the reversed calculation, and in the middle case the two changes cancel by taking corrections $a_1t,ta_3$. This defines a natural class on cohomology, preserved under quasi-isomorphisms, hence natural also after localization. For $x,x,y$ on $A_*$ it is $z$ modulo $y\R\{y\}z$, which is nonzero. On $B_0$ it is zero. A section would preserve this class and induce the identity on $H^0$, which is impossible. Indeed the space of points together with the system of cohomology rings at all stalks and these triple classes is functorial and sends the inverted maps to isomorphisms. A retraction on tests would give the forbidden section at the origin.

Trivialize the tautological line locally and use a coordinate $w$ on the curve vanishing at the chosen point. The stack in that chart is a product with $B\mu_2$, and the function algebra in the two other coordinates is free on $w$ in degree zero and $\theta$ in degree $-1$, with differential zero. The discrete finite \'etale band lifts uniquely with its marking. This follows also by lifting the two idempotents of a trivialized torsor, since the derivative of the idempotent equation is a unit there. Put $K=\ker(A_*\to B_0)\otimes_\R\C$. Thus
\[
 \mathcal F\simeq\operatorname{hofib}_{P_0}\big(\mathcal Y^s_{\R}(A_*)\to\mathcal Y^s_{\R}(B_0)\big)
 \simeq Z^0_\bullet(K)\times Z^{-1}_\bullet(K).
\] The only cohomology of $K$ is $\C\{y\}z$ in degree $-1$. The calculation of Section~\ref{sec:residual} gives the stated groups, the components coming from $\theta$ and the loops from $w$. The stabilizer acts trivially in the product chart. Finally the substitution sends $z$ to $(1-ay)z$ and is invertible since $1-ay$ is a unit. Naturality of Theorem~\ref{thm:global} transports this action to the five-dimensional equation.
\end{proof}

The computation uses the full classical germ in the marking. Fixing only the value at its closed point would also allow the classical coordinate to vary. The example tests a nonsplit source and a smooth gerbe with a shifted cotangent direction.

\paragraph{An obstructed derived field.}
On the same chart we can determine exactly which components lift across a further square-zero extension. Use the ordinary ring
\[
 A_+^0=(P/J^2)\ltimes B_0\varepsilon ,
 \qquad
 (p,b)(q,c)=(pq,\bar p c+\bar q b),
\]
where the bars denote reduction to $B_0$ and the second coordinate is the coefficient of $\varepsilon$. Put $A_+^{-1}=B_0u\oplus B_0v$, with action through $B_0$, zero products in negative degrees, and
\[
 du=x^2,\qquad dv=xy+\varepsilon .
\]
All other terms vanish. This is a differential algebra since both right sides are annihilated by $J$ and $\varepsilon$, and act by zero on the negative part. It gives a finite analytic germ by adjoining the coordinate $\varepsilon$ and the relations $\varepsilon^2=J\varepsilon=0$ to $P/J^2$. Killing $\varepsilon$ gives a surjection $A_+\to A_*$ with square-zero kernel $B_0\varepsilon$ in degree zero.

\begin{prop}\label{prop:empty}
Keep the same constant object over $B_0$. A marked component $g(y)z$ of Proposition~\ref{prop:sample} extends to $A_+$ exactly when $g(0)=0$. Its obstruction in the shifted coordinate is
\begin{equation}\label{eq:error}
 g(0)x\varepsilon\ \in\ (B_0\otimes_\R\C)\varepsilon .
\end{equation}
In particular the constant classical object extends. The component $z$ has empty lift space even after forgetting the marking.
\end{prop}
\begin{proof}
After scalar extension the relevant part of the cohomology sequence is
\[
 H^{-1}(A_+\otimes_\R\C)\longrightarrow
 H^{-1}(A_*\otimes_\R\C)\xrightarrow{\ \delta\ }(B_0\otimes_\R\C)\varepsilon .
\]
For a closed representative $a$ and any graded lift $\tilde a$, $\delta[a]=[d\tilde a]$. The graded lift $\tilde z=xv-yu\in A_+^{-1}$ satisfies $d\tilde z=x\varepsilon$, so $d(g(y)\tilde z)=g(0)x\varepsilon$ since $xy=0$ on $B_0$. The element $x$ is nonzero in $B_0$ and the kernel has no primitives. Equivalently the degree $-1$ lift is unique as a graded element, and the lower algebra has no boundaries in this degree. Thus a closed lift of the shifted coordinate exists exactly as stated. The coordinate $w$ can stay zero throughout. The constant object lifts by the ground field map, so the change of degree-zero cohomology of the test presents no impediment to its lift. Every possible lift of our derived object lies in the open chart since the underlying point is unchanged. The band acts trivially on the obstruction. These statements therefore hold without a marking, and Theorem~\ref{thm:global} identifies the same empty and nonempty fibres on the gauge side.
\end{proof}

\section{Holomorphic fields and exact shifted symplectic forms}\label{ch:6}

We identify the differential of the projection that forgets the field. On spatial representatives, pairing this differential with the tautological covector gives the trace integral~\eqref{eq:primitive}. We must also compute it for changes of frame in families. We begin by constructing the holomorphic comparison on which the calculation takes place.

\subsection{A holomorphic stack from the temporal cut}\label{sec:hol}

A complex chart for the real zero set does not prescribe the transitions of its derived thickening. We use the whole groupoid of~\eqref{eq:hol} to obtain these transitions. The fixed metric is only used to specify a reference, to take Sobolev norms and to prove comparison with the real equation.

\paragraph{Ordinary families.}
Use holomorphic parameter families in the complex stack $\Mix$ of Section~\ref{sec:time}. A reference in temporal gauge can be chosen at a single fibre by Lemma~\ref{lem:metric}. In a neighborhood of this fibre the complex part of Lemma~\ref{lem:time} applies holomorphically. Indeed its action coordinates use the affine slice given by the adjoint of a \emph{fixed} complex-linear gauge derivative. The projection $\Pi$, the left inverse on the complementary modes and that adjoint are complex linear. The remaining nonlinear maps are complex gauge action and the equations~\eqref{eq:mixed}, which are holomorphic. Inversion therefore gives a holomorphic stationary representative with zero temporal component in the reference frame, over the whole parameter ideal. Any arrow between such representatives has zero time derivative in the cut frames. It is stationary, also for coefficient germs, by applying time projection to all finite jets and using Lemma~\ref{lem:flat} over $\C$. This proof applies to Hom between different references, with the two end identifications on the two sides of the Hom bundle. One can equally identify the references using the central-fibre arrow.

Conversely constant extension in time defines a map from the ordinary spatial groupoid to the complex mixed one. The allowed fibres agree by the holomorphic bundle and temporal transport description in Section~\ref{sec:time}. In particular one can require that each ordinary fibre be isomorphic to a smooth stable one. Near a smooth reference this also follows by the complex slice and Lemmas~\ref{lem:constant}--\ref{lem:charts} on points. The preceding argument proves full faithfulness and local essential surjectivity. Finally the map from the algebraic atlas in Section~\ref{sec:atlas} to the complex slice is holomorphic and is an isomorphism on analytic germs by Lemma~\ref{lem:completion}. The arrow proof there uses holomorphic gauges and local biholomorphisms of the arrow charts. Using these maps directly, before taking real and imaginary coordinates, gives the ordinary holomorphic equivalence with $\mathcal Y^s$. No choice of a holomorphically varying unitary representative was made.

\paragraph{Derived comparison.}
In a local holomorphic frame $e$ for $K_S$ write $\Psi=\Psi_e\otimes e$ in~\eqref{eq:hol}. In the algebra of~\eqref{eq:inv} put $e$ last and give it internal degree one. Thus $e^2=0$ and $e\,u=(-1)^{|u|}u\,e$ for a homogeneous cochain $u$ of internal degree zero, with $|u|$ its combined coefficient and Dolbeault degree. The invariant total connection then satisfies
\[
 (D'+\Psi_e e)^2=(D')^2+[D',\Psi_e]e .
\] In the row notation of Section~\ref{sec:global}, $\gamma=\beta_0$, $\theta=(\beta_2,\Psi_1)$ and $\xi=\Psi_2$, restoring the canonical factor. Thus~\eqref{eq:hol} includes the equation in row three and all its gauge transformations. Its ordinary reduction uses exactly the objects just treated.

We explain how to adapt the proof of Theorem~\ref{thm:global}. In Lemma~\ref{lem:flat} use complex vector monomials and complex linear functionals. The norm estimate is unchanged. In Section~\ref{sec:total} take the ordinary holomorphic stationary presentation just constructed and an identification with the ordinary chart. The spatial identification now comes from a holomorphic arrow in $\Mix$. Orders can be raised by using this ordinary atlas at the two orders. The extension of $h$ to the compact group is made at the central fibre as before. Invariant cutoffs and compact averaging act by bounded linear operators on the parameter series. The determinant root is holomorphic near one. No adjoint of a varying field occurs in the arrows~\eqref{eq:spacecompare}. In the linear proof the Hodge splittings are taken at the centre and inversion of the complementary blocks is holomorphic in the parameter. Thus Proposition~\ref{prop:compare} holds over the complex germ with all its coefficient layers. 

Proposition~\ref{prop:aff} and Lemma~\ref{lem:resid} apply directly over $\C$. They identify~\eqref{eq:hol} with the holomorphic realization of $\YY$ on nilpotent charts, including ordinary arrows, by the last argument of Section~\ref{sec:total}. Proposition~\ref{prop:recover} now uses the given complex charts themselves. The proof of Section~\ref{sec:extension} uses holomorphic substitution, adjoining a complex coordinate in degree zero. This proves the second equivalence in~\eqref{eq:enh}.

The construction uses all reference changes. Restriction to any collection meeting every reference class gives the same stack by constant transport. Increasing $k$ induces the same comparison. More explicitly, on a higher-order family the cone of the inclusion of the higher-order linear complex into the lower-order one is contractible at the central smooth representative. The harmonic spaces agree by elliptic regularity and the exact summands contract by Hodge theory. Let $d_0$ be the central cone differential, $h_0$ a bounded map of degree $-1$ with $d_0h_0+h_0d_0=1$, and $d$ the family differential. Put
\[
 U=dh_0+h_0d=1+(d-d_0)h_0+h_0(d-d_0).
\]
After shrinking, $\|U-1\|<1$ on ambient representatives, so $U^{-1}$ is holomorphic. Modulo the parameter ideal we have $d^2=0$, hence $dU=Ud$ and $d(h_0U^{-1})+(h_0U^{-1})d=1$. Lemma~\ref{lem:resid} and the extension argument give the same assertion on lifts. Thus the inclusions give equivalences, compatibly with each other.

\paragraph{Going back to the real equation.}
On a real finite chart with nilpotent $I$, the realification of~\eqref{eq:hol} is the invariant system of~\eqref{eq:zig}, with reductions allowed to vary. There are two details here. First, on the reduction we can replace the stationary holomorphic pair groupoid on complexified coefficients by the common presentation with metrics. This is only a change of the \emph{ordinary} base groupoid by Theorem~\ref{thm:main} and Lemma~\ref{lem:stationstack}. Its arrows have the complex images used in Proposition~\ref{prop:gaugeall}. Second, a complexified real chart has its original real topological space. Locally its functions and all finite presentations are the restrictions of the complexified analytic equations to germs along that space. A parameter series with values in a complex Banach space extends by the same convergent series. Equalities, including the nilpotence and differential relations on the finite presentations, extend after shrinking by writing the required ideal memberships. For the nilpotence of the ideal of $H^0$ it suffices to check products of the finitely many generators of the boundaries and negative modules. These extensions agree as germs by equality of the power series modulo the given ideals. In particular the natural restriction from complex neighborhoods gives the stated identification on stalks and after descent. This argument can also be read in~\eqref{eq:extend} using the complexified chart germs.

Consequently~\eqref{eq:zig} gives the first equivalence of~\eqref{eq:enh} on these tests. Both routes to the algebraic diagram use the same evaluation of functions and spatial identifications. For general tests complexification of coefficients commutes with good truncation, takes stalkwise quasi-isomorphisms to quasi-isomorphisms and respects descent on the same underlying space. In particular $(\mathcal Y^s)_{\R}$ is precisely $\mathcal Y_\R^s$. Hence the just-proved complex comparison gives the recovery property of Proposition~\ref{prop:recover} for $\Hol_\R$, and its bounded stalks commute with the filtered colimits in Section~\ref{sec:extension}. Extending the constraint maps by limits and local colimits gives the first equivalence on all tests and identifies the composite. These uses of the algebraic comparison verify equivalences of the extensions. The maps on the initial nilpotent charts are given by fields.

\paragraph{Doubling.}
For the test $B$ of Theorem~\ref{thm:hol} take the real algebra $A=\R\times_\C B=\R\oplus\mathfrak m$ with multiplication induced from $B$. The marked real calculation at $x$ over $A$ is precisely the complex Taylor calculation in the theorem. Indeed the increments are real field spaces tensored over $\R$ with the underlying real space of $\mathfrak m$, or equivalently their complexifications tensored over $\C$ with $\mathfrak m$. The same identity holds for real gauge parameters, brackets, outputs and Taylor coefficients. Now
\[
 A_\C\ \xrightarrow{\sim}\ B\times_\C\overline B,\qquad
 a\otimes z\longmapsto(za,z\bar a).
\]
The bar on $a$ here denotes its image in the conjugate algebra. To check the isomorphism, the scalar part is diagonal and the two projections on the ideal are the two eigenspace projections for its original multiplication by $i$. In fact, writing $J$ for multiplication by $i$ on the underlying real ideal, the two projections on $\mathfrak m\otimes_\R\C$ are $(1-iJ)/2$ and $(1+iJ)/2$. For elements $u,v$ of opposite eigenvalues, $(Ju)v=u(Jv)$ gives $uv=0$. In the marked holomorphic calculation the origin is fixed and the increments, equations and marked gauge group thus split as a product in every simplex degree. Reading the second system on $B$ conjugates its data. This proves~\eqref{eq:double} with all pullbacks and scalar actions. Unmarked scalar extension is not inferred by taking two unrelated copies of the ordinary stabilizer in this argument.

\subsection{Analytic differentials and test variations}\label{sec:forms}

We use the graded mixed convention of~\cite[pp.~13--14, Rems.~1.6, 1.17]{PTVV}. For an analytic function $F$ of $l$ variables and degree-zero sections $a_1,\ldots,a_l$ with values in its domain, the unshifted analytic exterior derivative $\dtest$ satisfies
\[
 \dtest F(a_1,\ldots,a_l)=\sum_{j=1}^l (\partial_j F)(a_1,\ldots,a_l)\,\dtest a_j .
\]
Compare the treatment of derivations for functional calculus in~\cite[Defs.~3.15--3.16, 3.19]{Pri}. We give the resolution argument on our site. It avoids an identification of the absolute algebraic cotangent complex of a convergent power series ring with the analytic one.

\begin{lem}\label{lem:free}
Both on real and on complex tests the prescription of Section~\ref{sec:main} gives functorial graded mixed complexes up to equivalence. A free analytic germ can itself be used to compute its forms. There is a natural map from algebraic derived forms of the coefficient algebras to these analytic forms, respecting the exterior derivative and closed lifts.
\end{lem}
\begin{proof}
Over a test $(Z,A)$ take the free analytic sheaf on the underlying degree-zero sections with their assigned values. Explicitly use formal coordinates $X_a$ for local sections $a$ and functions of finite tuples defined near their values, identifying functions by equality of germs in the independent variables. Restrict the symbols with their labels, merging equal labels, and sheafify. At a point this gives the union of the free convergent germ algebras on finite subsets of the labels in the stalk, centred at their residues. Indeed a finite tuple and any finitely many equalities of labels are represented on a common neighborhood. Composition of germs gives the calculus. Evaluation $X_a\mapsto a$ is a surjection at stalks. One may first form these symbols before taking relations among the sections, so that the label for a sum imposes no additive relation between variables.

Adjoin generators in degree $-1$ for all pairs $(b,u)$ with $b$ a degree-zero element already constructed, $u\in A^{-1}$ and $b$ mapping to $d u$. The generator maps to $u$ and has differential $b$. In degree $-j$ do the same for closed $b$ of degree $1-j$ mapping to $du$, $u\in A^{-j}$. Take the free graded commutative extensions and sheafify at each step. This is functorial in local test maps. Writing $\varepsilon:P(A)\to A$ for the augmentation, the extension rule for each $j\ge1$ is
\[
 |x_{b,u}|=-j,\qquad d x_{b,u}=b,\qquad
 \varepsilon(x_{b,u})=u,\qquad db=0,\quad\varepsilon(b)=d_Au.
\]
This gives a surjective quasi-isomorphism on stalks. Indeed cycles lift using $b=0$, boundaries of lifted cycles are dealt with at the next step, and for any $u$ the cycle $du$ has a closed lift. All equations involved are finite. 

Put $P=P(A)$. The module $\Omega^1_P$ is generated by $\dtest a$ for $a\in P$ subject to linearity over $\Bbbk$, the Leibniz rule and the analytic relation above. Set $\Omega^p_P=\bigwedge^p_P\Omega^1_P$. For homogeneous $a,b\in P$, the internal differential $d_\Omega$ and the wedge product satisfy
\[
 d_{\Omega}(\dtest a)=\dtest(d_Pa),\qquad
 \dtest a\wedge\dtest b=-(-1)^{|a||b|}\dtest b\wedge\dtest a .
\]
In each weight the forms are graded free on exterior monomials in the differentials of the generators. Their module differentials are triangular in the generators, hence these modules compute their derived base changes by ordinary tensor. More explicitly, filter the basis monomials of a fixed weight by the sum of the absolute degrees of the variables differentiated. On each quotient only the coefficient differential remains.

Here are details of homotopy invariance at a point. A free algebra as above lifts along any surjective quasi-isomorphism of local dg algebras with the given calculus. Lift the degree-zero variables with prescribed residue. For each negative generator correct the differential error of any lift by a primitive in the acyclic kernel. A disk extension adds two generators $t,s$ with $dt=s$, $ds=0$, $|t|<0$. Use convergent functions in $s$ if it has degree zero. Adjoining disks is a quasi-isomorphism on functions and on forms of each weight. The graded derivation sending $s$ to $t$ and $t$ to zero, extended on their differentials by commuting with the exterior derivative, anticommutes with the internal differential to give the Euler operator counting new variables and their differentials. Explicitly, if $\iota$ is this derivation and $m>0$ is the count of a monomial $u$, then
$(d\iota+\iota d)u=m u$. Thus $\iota/m$ contracts this summand. This preserves convergence and works for any number of disks by passage to finite subsets.

Factor a quasi-isomorphism of free germs $P_1\to P_2$ by adjoining disks mapping $t$ onto all negative elements of $P_2$ and $s$ onto their differentials. The resulting map $q:R'\to P_2$ is also onto degree zero by surjectivity on $H^0$. It is a surjective quasi-isomorphism and has a section $j$. We show that $jq$ and the identity induce the same map on the cohomology of forms. Construct a cylinder for $R'$ with first copy $i_0$ and a disk $(t_a,s_a)$ of degrees $|a|-1,|a|$ for each generator $a$ of $R'$. Write $p$ for projection killing the disks. Make a second copy by
\[
 i_1(a)=i_0(a)+s_a+b_a,\qquad db_a=i_1(da)-i_0(da).
\]
Use $b_a=0$ in degree zero. Inductively the right side is a cycle in the kernel of projection for the earlier disks, so choose $b_a$ there using the disk contraction. A map of this cylinder to $R'$ with restrictions $\id,jq$ is constructed by sending every disk to $\ker q$. The prescribed image of $s_a$ is $jq(a)-a$ minus the image of $b_a$, a cycle in that kernel. Send $t_a$ to a primitive. On forms the two inclusions induce the same cohomology map since both are sections of $p$, already an equivalence on forms. This proves the assertion about $jq$ and hence the invariance under $q$. The argument works equally with polynomial degree-zero variables for ordinary algebraic forms.

Thus a weak equivalence induces a quasi-isomorphism in each weight after free resolution. For comparison use the algebraic free resolution of the underlying algebra of $P$ and send its differentials to the analytic ones by evaluation. Its augmentation to $A$ is an algebraic resolution up to quasi-isomorphism. Equivalently compare functorial algebraic resolutions of $P$ and $A$ by the augmentation. This constructs the map before taking products, with the two differentials. Sheafify in each weight, take the Postnikov completion of each finite window as in Section~\ref{sec:main}, and then take the limit over the windows of $C(p)$. In the notation of Section~\ref{scope:hol}, let $C_{\le l}(p)$ be the quotient that keeps $0\le i\le l$ in $C(p)$. The order of the limits is
\[
 \hlim_{l\ge0}\ \hlim_{n\ge0}
     \tau_{\ge -n}\big(C_{\le l}(p)\big)
\]
in derived sheaves. Invariance of each finite window follows from its weight filtration. This proves the lemma without interchanging a product with passage to a stalk.
\end{proof}

\paragraph{Evaluation of a linear functional.}
For a test $(Z,A)$, a connective dg $A$-module $N$ and $a\in\Z$, denote by $\mathcal Z^a(N)$ the sheaf of spaces associated to $N[a]$. For bounded $N$ it is the hypersheafification of $V\mapsto Z^a_\bullet(N(V))$ on opens $V\subset Z$, as in Section~\ref{sec:residual}. For unbounded $N$ take the limit on good truncations. For a stack $X$ put $X(A)(V)=X(V,A|_V)$ on opens $V\subset Z$. Consider a natural linear operation on square-zero variations, written as a map of sheaves on $Z$,
\begin{equation}\label{eq:operation}
    X(A\ltimes N)\longrightarrow \mathcal Z^{-1}(N)
\end{equation}
over $X(A)$, where $\mathcal Z^{-1}(N)$ is understood as a constant family over that base. Here $A\ltimes N$ has the same underlying space, the square-zero multiplication and the following analytic operations in degree zero,
\[
 (a,u)(b,v)=(ab,av+bu),\qquad
 F(a+u)=F(a)+\sum_{i=1}^l (\partial_i F)(a)u_i,
\]
where in the second formula $a,u$ are $l$-tuples. Naturality includes a test map $u:(Z',A')\to(Z,A)$ together with a $u^{-1}A$-linear map $u^{-1}N\to N'$ to the module on the source. For $P=P(A)$ as in Lemma~\ref{lem:free}, the universal substitution
\begin{equation}\label{eq:universal}
 P\longrightarrow P\ltimes\Omega^1_P,\qquad a\longmapsto(a,\dtest a)
\end{equation}
is then available on the actual test category. Given a point of $X(A)$, use $X(P)\simeq X(A)$ and apply~\eqref{eq:operation} to its image by~\eqref{eq:universal}. This yields a one-form since $\Omega^1_P[-1]=E(1)[-2]$. The inverse of the equivalence here is taken in the functor category. Applying the mixed differential gives the closed lift of Section~\ref{sec:main}. In fact $d_E\dR+\dR d_E=0$ by the shifts and $\dR^2=0$. These are natural maps on spaces, so they preserve homotopies of operations.

For clarity, this recipe applied to the evaluation functional of an algebraic one-form on $\YY$ gives its analytic pullback. On a bounded coefficient algebra take a free polynomial resolution. The differential of a family into the algebraic stack is tested by the map from this resolution to its split extension by differentials, given by the same universal substitution. This is the definition of the cotangent map by derivations. Composing with the functional therefore pulls back the one-form. Mapping the polynomial resolution to $P$ as in Lemma~\ref{lem:free} commutes with substitution by the chain rule, including the induced map on the modules in the split extensions. This proves the comparison with analytic differentials. When the resolution or module is unbounded one may test against every bounded truncation of the split extension. More explicitly, for a given bound $n$ the composite from $P$ to
\[
  (\tau_{\ge -n}P)\ltimes \tau_{\ge -n}\Omega^1_P
\]
factors through $\tau_{\ge -n}P$, since the exterior derivative commutes with the internal differential. The module structure descends to this quotient by the same truncation rule. Hence the construction only uses the bounded evaluation of the family at that stage. These comparisons commute with restriction, descent and the limit on truncations.

\paragraph{Tangent and nondegeneracy.}
On a bounded test and a bounded module the tangent calculation for $\mathcal Y^s$ is the sheafified algebraic calculation. Indeed the split extensions are bounded, their reduction on ordinary points is unchanged and the fibre commutes with hypersheafification. For a local section $u$ of $\mathcal Y^s(A)$ write $u^*$ for pullback defined by descent from local algebraic representatives. With mapping spaces in modules the formula is
\[
 \begin{aligned}
 \operatorname{hofib}_u\big(\mathcal Y^s(A\ltimes N)\to\mathcal Y^s(A)\big)
 &\simeq\Map_A(u^*\LA_\YY,N)\\
 &\simeq\Map_A(A,u^*\mathbb T_\YY\otimes_A^{\mathbb L}N),
 \end{aligned}
\]
where $\mathbb T_\YY=\LA_\YY^\vee$ is the algebraic tangent. This is the defining property of the perfect cotangent complex. On a test represented by local objects use descent for these perfect complexes. Variations with arbitrary connective $N$ are recovered by truncations. On unbounded bases the pullback complexes at all bounded stages are compatible by derived scalar extension. This is the perfect tangent system used here.

The leading pairing of a pulled-back form on this system is the original pairing with coefficients extended. To see this by the test definition, probe with two square-zero summands, taking the component linear in each differential at the zero section. The module of differentials relative to the base, restricted to that section, has its linear projection to the summands, given by the two projection derivations. These derivations satisfy the analytic chain rule by the first Taylor formula. On a resolution they are obtained by composing with its augmentation. Thus the chain-rule map in Lemma~\ref{lem:free} preserves both evaluations, including over shifted summands. Such probes detect the pairing since finite free shifts test module maps with their homotopies, and perfect modules are retracts of finite cell modules. This verifies that the closed lift obtained from the algebraic symplectic form is nondegenerate on the indicated tangent system. It does not require the absolute analytic and algebraic cotangents of the parameter ring to agree.

\subsection{The Liouville functional before taking slices}\label{sec:trace}

To prove Theorem~\ref{thm:form} we first evaluate~\eqref{eq:operation} on spatial fields and then compare the result with the differential of the bundle projection. Applying~\eqref{eq:universal} last ensures that the calculation includes parameter-dependent changes of gauge.

\paragraph{Normalization.}
In~\eqref{eq:dual} fix the scalar of the trace map $\RG(S,K_S)\to\C[-2]$ by identifying it on $H^2$ with integration of Dolbeault representatives. This is possible by coherent comparison and Serre duality since $S$ is connected~\cite[Thm.~1, \S12]{Serre}, \cite[VI, (7.3)]{Dem}, \cite[Tags 0FW0, 0FW4]{Stacks}. Two trace maps so normalized agree up to a contractible space of identifications. Indeed their mapping space has no higher homotopy since $H^{2+i}(S,K_S)=0$ for $i>0$. The same statement holds on the invariant summand. We use this normalized duality to identify a canonical field with the tautological shifted covector. A different scalar in that identification rescales the field coordinate.

\begin{prop}\label{prop:eval}
For the holomorphic system~\eqref{eq:hol} formula~\eqref{eq:primitive} gives a natural linear operation~\eqref{eq:operation} on bounded finite charts with nilpotent $I$ and bounded connective $N$ with finite presentations in every degree. Under the comparison $\Hol\simeq\mathcal Y^s$ of~\eqref{eq:enh} it evaluates the Liouville form of $\YY=T^*[-1]\BB$.
\end{prop}
\begin{proof}
Use $R=H^0 A$ and work first over the reduction to $R$. In $A\ltimes N$ take the whole nilpotent ideal $I\oplus N$. This is necessary even when $H^0 N\ne0$. In the groupoids of Sections~\ref{sec:global}--\ref{sec:total}, allow all gauge coordinates and changes of frame with the specified reductions over $R$. This computes the same spaces as first reducing to $R'=H^0(A\ltimes N)$. Indeed the gauge coordinate over $R'$ is a closed simplex one-form in the square-zero summand $H^0N$. Kill it by integration and lift the required degree-zero change through the coefficient surjections. Equivalently use the elimination of the whole gauge coordinate in Section~\ref{sec:residual}. When this coordinate vanishes over $R'$, the remaining fields and arrows there are simplex constant by their equations. Thus the subgroupoid with the required ordinary reduction over $R'$ allowed to vary is full and meets every isomorphism class in each degree. The ordinary common presentation at $R'$ restricts to one at $R$, and the evaluation maps of~\eqref{eq:spacecompare} are the same on the lifted frames. Forgetting the extra presentation is an equivalence by the argument at the end of Section~\ref{sec:total}.

For the graded bundles take all extensions from $A^0$ by the given split coefficient map. They suffice by graded projectivity in Section~\ref{sec:aff} and by the frame lifting in Section~\ref{sec:total}. In these frames keep all objects over $A\ltimes N$ but take only changes pulled back from $A$. This inclusion is an equivalence on diagonal nerves. In fact an arbitrary change factors uniquely as a base change of frame and a relative factor $1+h$, with $h$ in $P^0_\bullet$ of the invariant trace-free endomorphisms with $N$ coefficients. Indeed, if $g$ reduces to $g_0$ over $A$, use its split extension $\widetilde g_0$ to write
\[
 g=\widetilde g_0(1+h),\qquad
 h=\widetilde g_0^{-1}g-1,\qquad \det(1+h)=1+\tr h .
\]
The last equality uses $N^2=0$. In particular $P^0_\bullet$ here has the meaning of Section~\ref{sec:residual}, with no closedness condition. For a fixed list of frames a string of arrows is determined by the first object and the successive changes. Thus in each nerve degree the extra factors are contractible simplicial vector spaces, by the contraction used there. This proves the assertion by realization. The construction respects restriction, including all the intersections in the cover. Merely omitting the \emph{closed} relative gauges would give an incorrect argument.

In the resulting presentation a variation has equations
\[
 [D',\dot\beta]=0,\qquad [D',\dot\Psi]+[\dot\beta,\Psi]=0.
\]
With coefficients on the left, write $\chi=\tr(\Psi\,\dot\beta)$ and let $\chi_i$ be its component of Dolbeault degree $i$ for $0\le i\le2$. Graded cyclicity kills the connection commutator, so
\[
 (\partial+\bp)\chi
 =\tr\big([D',\Psi]\dot\beta+\Psi[D',\dot\beta]\big)=0 .
\]
Here the total degree of $\chi$ is one. Thus $\chi_1$ has coefficient degree zero and
$\partial\int_S\chi_2=-\int_S\bp\chi_1=0$
by Stokes' theorem. This integral is strictly invariant on the chosen presentation because the variation of the bundle coordinate transforms by conjugation. It gives a cycle of degree $-1$ with coefficients in $N$. Integration is continuous at the stated Sobolev orders. This gives an operation on the entire nerve, commuting with the simplex maps. The use of the equivalent presentation has retained the homotopies of changes with nonzero relative part. Linearity follows by simultaneous use of two modules and their addition map. The same argument with a map of modules gives naturality.

\paragraph{The differential of the bundle projection.}
We identify the operation on the algebraic diagram. At a point $(E,\Phi)$ of the shifted cotangent, evaluation of the Liouville one-form is the composite
\begin{equation}\label{eq:taut}
 \mathbb T_\YY\ \xrightarrow{d\pi}\
    \big(Rp_*\End_0 E\big)^H[1]
 \xrightarrow{\tr(\Phi\, -)}
    \big(Rp_*K_S\big)^H[1]
 \xrightarrow{\int_S} \OO[-1].
\end{equation}
Here $p$ is the surface projection over the point, and the modules in the display are pulled back to it. This is the tautological section followed by the cotangent map, by~\eqref{eq:dual} and~\cite[Def.~1.20]{PTVV}, \cite[\S2.1]{Cal}. For the nonequivariant section stack the identification with transgression, including primitives, is given in~\cite[Prop.~3.9, Rem.~3.10, Ex.~3.11]{CS}. We take the invariant summand of the duality on $S$. This uses exact weight projection and avoids a properness requirement on the quotient by a torus.

We verify the first arrow on simplices. On an invariant affine in~\eqref{eq:spacecompare} take the gauge coordinate of the base over $A$ to be zero, leaving its variation $u=\dot\gamma$ unrestricted. This is a full subgroupoid meeting every isomorphism class in each simplex degree by using $A$-changes alone. Its remaining base arrows are closed. On $U_J$ let $M$ be the equivariant bundle over $A^0$ of Section~\ref{sec:aff} and set
\[
 C_N=\Gamma((U_J)_{A^0},\End_0 M)^H\otimes_{A^0}N,\qquad
 d_{C_N}=1\otimes d_N .
\]
Write $B$ for the classifying space of a simplicial group and brackets for the homotopy quotient. The additive group $P^0_\bullet(C_N)$ acts by $h:u\mapsto u-\partial h$ in the geometric arrow convention. After forgetting the field the tangent of the bundle stack with coefficients in $N$ is represented by
\[
 B Z^0_\bullet(C_N)\ \longrightarrow\
 [Z^1_\bullet(C_N)/P^0_\bullet(C_N)]\
 \longleftarrow\ Z^1_\bullet(C_N).
\]
The left map is the stabilizer at zero, the right one uses identity arrows. The first is an equivalence by exactness in degree one on each simplex and the second by contractibility of the acting group. The left space computes the actual marked bundle variation, since the canonical split lift exists and its automorphism kernel is given by closed cycles, by the projective Hom calculation of Proposition~\ref{prop:aff}. This also explains why passing from a pair to $u$ computes the differential of forgetting the field. These maps are natural for closed changes over $A$.

To specify the sign use the extension boundary convention of~\cite[Tag 0FNG, items 5, 7, 9]{Stacks}. In the extended graded frame the differential has upper right entry $u$ in the order (kernel, quotient). More precisely, the extension over $A\ltimes N$, viewed over $A$, has kernel $K=N\otimes_{A^0}M$ and quotient $Q=A\otimes_{A^0}M$. Tensor both with simplex forms on the left, use total differentials, and let $s_0$ be the graded splitting. Then
\[
 d_{\rm ext}=\begin{pmatrix}d_K&u\\0&d_Q\end{pmatrix},\qquad
 d_{\rm ext}s_0-s_0d_Q=\binom{u}{0}.
\]
A geometric intertwiner $1+h$, with $h:Q\to K$ in the upper right block, from the extension with entry $u$ to that with entry $u'$ obeys $d'_{\rm ext}(1+h)=(1+h)d_{\rm ext}$. Its upper right block gives
$u'=u-d_K h+h d_Q=u-dh$.
This arrow convention is inverse to the right pullback of an operator by a frame change. For a string of such intertwiners with successive increments $h_i$, the corresponding simplex of cocycles is given by
\[
 u-d\left(\sum_{j=0}^{l} t_j\sum_{i=1}^j h_i\right),
\]
where the $t_j$ are barycentric coordinates on $\Delta^l$, $d$ includes the simplex differential and the empty sum at $j=0$ is zero. The increments add, giving the faces and degeneracies of the nerve. The formula also works with pre-existing simplex coefficients by taking the diagonal. For a loop the term $-dt\,h$ gives $+dt\,h$ after the identification with cycles in the shifted complex, whose sign is $(-1)^{\deg_{\rm simplex}}$. This fixes the tangent convention on infinitesimal automorphisms. In~\eqref{eq:taut} shift the whole product map with the closed total degree-zero $\Psi$. The source and target tensor-shift signs then agree. In the cycle notation the answer is $\tr(\Psi u)$.

\paragraph{Trace on the cover.}
The last cochain is the affine version of the spatial construction. Multiplication and trace here are the actual operations on Hom and sections by the polynomial resolutions of Proposition~\ref{prop:aff}. In particular equivariant sections include multiplicatively into the group cochains. The two operations agree under evaluation in~\eqref{eq:spacecompare}. For the first arrow the Dolbeault operator of the lifted graded frame has zero $N$-variation since the frame extends from $A^0$. In such frames $\dot\beta$ is precisely the image of $u$. All operations are applied \emph{before} passing to limits of diagrams. Thus descent gives the cup product on derived sections with its homotopies, without requiring a strictly multiplicative ordered \v Cech comparison.

For the scalar target of the trace, the two diagram maps in~\eqref{eq:compare} with the single bundle $K_S$ give the same resolution comparison as in Proposition~\ref{prop:compare}. In this case the global contraction is just the fixed Dolbeault splitting on the line and there is no varying endomorphism differential. The affine cochains are the scalar cochains tensored with coefficients. The global analytic complex with coefficients in $N$ receives the ordinary tensor of the constant complex with $N$ by multiplication of sections. This arrow is a quasi-isomorphism by the fixed harmonic splitting, which leaves precisely the finite harmonic space tensored with $N$. It commutes with integration. The corresponding map on the middle total is a quasi-isomorphism by the partition argument with and without parameters. Hence the comparison on the trace target is the constant comparison tensored with $N$. The normalization at the beginning of this subsection identifies its two trace maps naturally in $N$. On taking the limit of~\eqref{eq:spacecompare} we have therefore obtained~\eqref{eq:taut} on the whole space of variations. All constructions respect the common ordinary arrows, so removing the markings gives the assertion.
\end{proof}

\begin{lem}\label{lem:varext}
The operation of Proposition~\ref{prop:eval} extends naturally to all test and module pairs and still computes~\eqref{eq:taut}.
\end{lem}
\begin{proof}
Let $A,N$ first be bounded finite, meaning a bounded finite chart and a bounded connective module with finitely presented terms. Put $I=\ker(A\to H^0 A)$ and $J'=\ker(A\ltimes N\to H^0(A\ltimes N))$. For $p\ge2$ we have
\[
 (I\oplus N)^2\subset J'\subset I\oplus N,\qquad
 (A\ltimes N)/(I\oplus N)^p=(A/I^p)\ltimes(N/I^{p-1}N).
\]
Indeed $H^0(A\ltimes N)=H^0 A\ltimes H^0 N$ and
$(I\oplus N)^p=I^p\oplus I^{p-1}N$ for $p\ge2$, since $N^2=0$. In particular
$(I\oplus N)^{2p}\subset (J')^p\subset(I\oplus N)^p$.
The displayed quotients therefore form a cofinal tower for the variation test. It computes the value of $\Hol$ by construction. The analogous assertion for $\mathcal Z^{-1}(N)$ follows from the proof of Proposition~\ref{prop:recover} on the split algebra. The acyclic subideals there split into algebra and module parts since their defining powers of the degree-zero boundaries split, the differential preserves the two summands and the recursive preimage condition preserves this splitting. Each module part is therefore acyclic and the two module filtrations are cofinal. This proves recovery in hypersheaves. Taking the limit gives the desired operation. Its agreement with the algebraic operation is preserved since the latter is natural under the same coefficient quotients.

At any fixed degree bound use~\eqref{eq:extend} for diagrams of a test and a module, with arrows consisting of a test refinement and a compatible module map in the direction of the coefficient homomorphism. The filtered germ proof of Section~\ref{sec:extension} applies. For the common refinement take the sum of the extended graded modules over the product chart with their induced differentials, truncated to the bound. Equalize arrows by quotienting by the differences on generators and their differentials, after equalizing the base. To realize an element use a free module generator and its differential, or a closed generator in degree zero. This proves filteredness and recovers $N$ as well as $A$ on stalks. The split algebras commute with these filtered colimits. By the bounded stalk property already proved, the source and target of~\eqref{eq:operation} are recovered in this way. Finally the truncation of the split algebra is the split algebra of the truncations. Take the indicated limits in sheaves. This gives natural operations on general tests and proves the comparison there.
\end{proof}

\begin{proof}[Conclusion of Theorem~\ref{thm:form}]
Apply the universal substitution~\eqref{eq:universal} and Lemma~\ref{lem:free}. Proposition~\ref{prop:eval} and Lemma~\ref{lem:varext} identify the one-forms before passing to closed forms. The nondegeneracy of $\dR\lambda_\YY$ is~\cite[Thm.~2.2]{Cal}, so the tangent calculation of Section~\ref{sec:forms} applies.

For the real formula pull back a variation to the common constraint of~\eqref{eq:zig}. Apply the map to~\eqref{eq:hol} and take the real part of the trace, or equivalently use
\begin{equation}\label{eq:timeform}
 \frac{1}{L}\operatorname{Re}
 \int_0^L\int_S\tr(\Psi\,\dot\beta)\,dt .
\end{equation}
The integrand on this presentation is stationary, and changing temporal origin preserves it by pullback and change of frame. A field and its variation are taken together on the constraint, so the equivalences on tests and their split extensions justify descent through both left arrows. On complexified real test functions the analytic derivative agrees with the complexified real derivative on holomorphic substitutions by the chain rule. In more detail, on a freely resolved real test one can apply the complex variation operation to $P_\C\to P_\C\ltimes(\Omega^1_P)_\C$ induced by the real universal substitution. This is a holomorphic derivation by the Cauchy--Riemann equations. Evaluation of the complex one-form on it agrees with the real universal evaluation before taking real part, by naturality of the module operation. Passing through a free complex resolution gives the same statement by composing its differential with this derivation. Thus the real form, including the closed lift, is the stated real part.

Equivalently the algebraic calculation on the real base is restriction of scalars along $\Spec\C\to\Spec\R$ with orientation $\operatorname{Re}=\tfrac12\operatorname{Tr}_{\C/\R}$. Pushforward is restriction along a finite free algebra and $\operatorname{Re}(zw)$ has matrix $\operatorname{diag}(1,-1)$ in the basis $1,i$, also after base change. Thus the hypotheses of~\cite[Defs.~2.17--2.19, Prop.~3.9]{CS} hold for this orientation and the perfect base cotangent. They identify the restricted primitive with that of the shifted cotangent of the restricted base. One can see nondegeneracy directly. For any perfect complex over complexified coefficients, composition with real part identifies its complex dual restricted to the real base with the real dual, by the same two-by-two matrix and passage to perfect summands. The leading pairing is therefore perfect over the real coefficients too. The open condition is imposed on the reduction, which is unchanged for test variations. This proves the assertion.
\end{proof}

\subsection{The primitive on a critical chart}\label{sec:coords}

We compute the pullback of the form, including a term which disappears from the two-form. The coordinates in this subsection are holomorphic. Here $a$ parametrizes the critical chart. We denote the corresponding Dolbeault operator by $\bp(a)$ and its curvature of type $(0,2)$ by $\bp(a)^2$. Let $V\oplus N_k=C_k$, $a\in V$, $b(a,0)$, $I_y$ and $W$ be as in Lemma~\ref{lem:charts}. Choose linear coordinates $(a_i)_{1\le i\le n}$ on $V$, where $n=\dim_\C V$, use this range for each sum indexed by $i$, write $\partial_i=\partial/\partial a_i$ and put
\[
 y(a)=(\bp(a),\Phi)=y_0+a+b(a,0),\qquad
 P=\C\{a_i\}[p_i],\qquad |p_i|=-1,\quad
 d_Pp_i=\partial_i W,\quad d_Pa_i=0 .
\]
Here $\bp(0)=\bp_0$, $\Phi$ depends on $a$ and the $p_i$ are free graded generators. They are distinct from the components of the section $p(w)$ in~\eqref{eq:restricted}. With $\dd a_i\in V^\vee$ the coordinate covectors, write $\rho$ for the represented covector on $C_k$ equal to $\sum_i p_i\,\dd a_i$ on $V$ and zero on the fixed $N_k$. Define $\theta=(\theta_0,\theta_1)$ in spatial degree two of~\eqref{eq:inv}, with coefficients in $P^{-1}$, by
\begin{equation}\label{eq:witness}
       \ell_\theta=-\rho I_{y(a)} .
\end{equation}

\begin{prop}\label{prop:primitive}
There is a family of~\eqref{eq:hol} over the germ $P$ given by
\[
 \beta=\bp(a)-\bp_0+\theta_0,\qquad \Psi=\Phi+\theta_1 .
\]
It induces equivalences of marked nilpotent lift spaces over the ordinary critical germ. In this family, with $F=\int_S\tr(\Phi\,\theta_0)$ of degree $-1$, one has
\begin{equation}\label{eq:corrected}
 \begin{aligned}
 d_P F&=-W,&
 \lambda_{\rm cut}&=\sum_i p_i\,\dtest a_i+\dtest F,\\
 d_P\lambda_{\rm cut}&=0,&
 \dR\lambda_{\rm cut}&=\sum_i \dtest p_i\wedge\dtest a_i .
 \end{aligned}
\end{equation}
On unshifted forms $d_P$ denotes the induced internal differential $d_\Omega$ and $\dR$ is written using the exterior derivative $\dtest$.
\end{prop}
\begin{proof}
The lifting in~\eqref{eq:witness} is holomorphic by Lemma~\ref{lem:charts}. Put $w=a+b(a,0)$ and $y=y(a)$. Since $p(w)|_{N_k}=0$ and the derivative of $b$ takes values in $N_k$, the chain rule gives
\[
 d_P\rho=\sum_i\partial_i W\,\dd a_i=p(w)
 \quad\text{on }C_k .
\]
Now $d_PI_y=0$ since $I_y$ depends only on $a$. The identities $\ell_{\kappa(y)}=p(w)I_y$ and $I_y R_y=0$ of Lemma~\ref{lem:charts} yield
\[
 \ell_{d_P\theta}=-(d_P\rho)I_y=-\ell_{\kappa(y)},
 \qquad \ell_\theta R_y=0 .
\]
The trace identification therefore gives $d_P\theta=-\kappa(y)$. The identity $\ell_\theta R_y=0$ is precisely the remaining row $\bp(a)\theta_1+[\Phi,\theta_0]=0$, with the coefficient of degree $-1$ taken out on the left. These are all rows of~\eqref{eq:hol} when the gauge and top coordinates are zero. This defines the family on every quotient by a power of the augmentation ideal to $H^0P$, hence on the germ by recovery.

More explicitly, fix an ordinary map to the critical germ and mark the spatial object by the resulting pair. Consider lifts of the map by the Koszul equations in total simplex coefficients and lifts of this marked object in~\eqref{eq:hol}. Substitution of the displayed fields intertwines the equations even on unrestricted graded inputs. Indeed the defect in the pair row comes from the differential of $y(a)$ applied to the defect in $a$, and the witness row uses the differential of~\eqref{eq:witness} and the identity $d_P\theta=-\kappa$. The last row vanishes identically. At the centre the resulting map of linear complexes includes $V$ in pair degree one and its dual by~\eqref{eq:witness} in degree two. The complementary blocks contract. In degrees zero to one the map onto the gauge image is $R_0$. In degrees two to three the last row on the metric dual of that image is invertible since it is, up to the trace identification and sign, $R_0^*$ on the gauge image. The requisite inverses use $\Delta_0^{-1}$ at the two orders of Lemma~\ref{lem:charts}. The remaining block from $N_k$ to its represented covectors is the invertible complementary Hessian. Thus the cone contracts. Inverting $d h_0+h_0 d$ for a central contraction $h_0$ as in Section~\ref{sec:hol} gives a contraction over the ordinary germ. Lemmas~\ref{lem:flat} and~\ref{lem:resid} now give the assertion on lifts by induction, with the ordinary marking fixed. No choice of a global critical chart is involved.

For the universal derivative one can use the free model $P$ itself by Lemma~\ref{lem:free}. With $I=\ker(P\to H^0P)$, $M=\Omega^1_P$, substitution into $(P/I^l)\ltimes(M/I^{l-1}M)$ factors through $P/I^l$ by the Leibniz rule. Thus the formula on variations applies term by term and recovers the answer in $M$ by Lemma~\ref{lem:varext}. Taking Dolbeault degree two gives
\[
 \begin{aligned}
 \lambda_{\rm cut}
 &=\int_S\tr\big(\Phi\,\dtest\theta_0+
                \theta_1\wedge\dtest(\bp(a)-\bp_0)\big)\\
 &=-\ell_\theta(\dtest y)+\dtest F
   =\sum_i p_i\,\dtest a_i+\dtest F .
 \end{aligned}
\]
The last equality uses the fact that the graph derivative differs from the inclusion by a map to $N_k$. Now $d_P F=-\int_S\tr(\Phi\,\bp(a)^2)=-W(a)$, with the normalization in Lemma~\ref{lem:charts}. The internal differential on unshifted forms satisfies
\[
 d_{\Omega}\!\left(\sum_i p_i\,\dtest a_i+\dtest F\right)
 =\sum_i(\partial_i W)\,\dtest a_i+\dtest(d_P F)=0 .
\] Exterior differentiation proves the remaining identity.
\end{proof}

The need to account for $W$ when using the coordinate expression $\sum_i p_i\,\dtest a_i$ also occurs in the description of critical models in~\cite[\S4.2.2, Def.~4.29]{PriQ}. Here the surface field gives an actual primitive for $-W$ in $P$. This is a restriction on the critical model. For example it implies $W\in(\partial_i W)_i$ in the convergent local ring, by writing $F$ in the odd generators.

\paragraph{Reading the pairing on the equation.}
Fix an ordinary stationary solution with pair $y=(\bp_a,\Phi)$, returning to the connection notation of Section~\ref{sec:metric}. In~\eqref{eq:inv} take cocycles $v=(\alpha',\psi)\in\fix^1$ and $\nu=(\nu_0,\nu_1)\in\fix^2$ representing a tangent and an obstruction class, respectively. With a left square-zero parameter $\epsilon$ of degree $-1$ both variations $v,\epsilon\nu$ have total tangent degree zero. Antisymmetrizing the derivative in that order gives
\[
 (\dR\lambda_{\rm cut})(v,\epsilon\nu)
  =\epsilon\int_S\tr(\psi\wedge\nu_0-\nu_1\wedge\alpha')
  =\epsilon\,\ell_\nu(v).
\]
For $\zeta\in\fix^0$, integration by parts gives $\ell_\nu(R_y\zeta)=-\int_S\tr\big(\zeta(\bp_a\nu_1+[\Phi,\nu_0])\big)=0$. Adding $d\kappa_y(v')$ with $v'\in\fix^1$ to $\nu$ has zero effect by symmetry of $d^2W_S$ and $d\kappa_y(v)=0$. On stationary horizontal representatives of~\eqref{eq:zig} take $\nu=J_{\rm tr}\eta_1/\sqrt2$ with $\eta_1$ the first output in~\eqref{eq:cut}. The real coefficient with $v$ first is
\[
 \frac{1}{\sqrt2}\operatorname{Re}\pair v{\eta_1}
 =\frac{1}{2\sqrt2\,L}\int_0^L
     (v(t),\eta_1(t))_{\rm spatial}\,\dd t ,
\]
where the real spatial metric is that of Section~\ref{sec:metric}. Thus the order and the normalization can be read on the original solution representatives.

On the pencil $T^*[-1]\mathcal R$ of Proposition~\ref{thm:pencil} take a local base coordinate $w$ and its dual fibre coordinate $p$ of degree $-1$. By Theorem~\ref{thm:form} the primitive is $p\,\dtest w$ and the form is $\dtest p\wedge\dtest w$. The change $p'=p/(\dd w'/\dd w)$ preserves the primitive and the central sign acts trivially. The marked scalar extension has two ordinary tangent lines and two obstruction lines over $\C$ by~\eqref{eq:double}. The single holomorphic problem has one of each.

\section{Free transport and twisted loops}\label{ch:7}

\subsection{One generator and the invariant pair}\label{scope:formal}\label{sec:formal}

The pointed comparison below requires only the hypotheses of Theorem~\ref{thm:main}. It distinguishes the deformations of an invariant pair from those obtained by allowing the return map to vary freely. Fix a solution and use the unitary temporal frame. Denote the stationary pair by $y_0=(\bp_0,\Phi_0)$, its unitary lift by $h=T$, and the induced action by $\sigma u=h^{-1}(f^*u)h$, including pullback of form factors. The smooth Dolbeault differential graded Lie algebra of the pair and its fixed subalgebra are
\begin{equation}\label{eq:pair}
 \dol^n=\bigoplus_{i+j=n}\Omega^{0,i}(S,\End_0E\otimes\wedge^j K_S),
 \qquad d=\bp_0+[\Phi_0,-],\qquad \fix=\dol^\sigma .
\end{equation}
Here $0\le i\le2$, $0\le j\le1$. As in~\eqref{eq:inv}, the product of bidegrees $(i,j),(i',j')$ uses the sign $(-1)^{ji'}$ before exterior multiplication in each factor and composition in $\End E$. The bracket is the graded commutator in this ambient algebra. Thus $\fix^n=\ker(\sigma-1\mid\dol^n)$ before Sobolev completion. In this subsection $t$ is elapsed time divided by $L$, so $0\le t\le1$ and a dot differentiates in this parameter. The twisted path algebra is
\[
 \mix=\{a(t)+\dd t\,b(t)\in\C[t,\dd t]\otimes\dol:
                   a(1)=\sigma a(0)\},
\]
where $\deg t=0$, $\deg\dd t=1$, $(\dd t)^2=0$. In degree $n$, $a\in\dol^n[t]$ and $b\in\dol^{n-1}[t]$. With time forms on the left the differential and bracket are
\[
 \begin{aligned}
 d_{\mix}(a+\dd t\,b)&=da+\dd t\,(\dot a-db),\\
 {[\alpha\otimes u,\beta\otimes v]}
 &=(-1)^{|u||\beta|}\alpha\beta\otimes[u,v]
 \end{aligned}
\]
for homogeneous time forms $\alpha,\beta$ and homogeneous elements $u,v$ of $\dol$. We write $(-)_\R$ for restriction of scalars.

\paragraph{Conventions.}
On a graded vector space $L_*$ an $L_\infty$ structure is a formal vector field $Q$ of degree one on $L_*[1]$ with $Q(0)=0$ and $Q^2=0$ as a derivation. Denote its graded symmetric Taylor coefficients by $Q_j$ for $j\ge1$. For a differential graded coefficient ideal $(\mathfrak m,\partial)$ with $\mathfrak m^N=0$, the Maurer--Cartan condition on $a\in(\mathfrak m\otimes L_*)^1$ reads
\[
 (\partial\otimes1)a+\sum_{j=1}^{N-1}\frac{1}{j!}Q_j(a,\ldots,a)=0.
\]
We extend the Taylor coefficients on the left by the graded tensor rule. For a differential graded Lie algebra the sum is $(1\otimes d)a+[a,a]/2$, with $(1\otimes d)(c\otimes u)=(-1)^{|c|}c\otimes du$. A morphism is a degree-zero formal map $F:L_*[1]\to L'_*[1]$ with $F(0)=0$ satisfying $dF\,Q=Q'\circ F$.

For an analytic map $s_0\colon U_0\to F_0$ between Banach spaces with $s_0(0)=0$, the two-term $L_\infty$ model of the derived zero has underlying spaces $L_*^1=U_0$, $L_*^2=F_0$ and Taylor brackets
\[
 Q_j(u_1,\ldots,u_j)=d^j s_0(0)(u_1,\ldots,u_j)
 \quad (j\ge 1,\ u_i\in U_0).
\]
All brackets with an input in $F_0$ vanish, so $Q(u,\eta)=(0,s_0(u))$. At the chosen solution $(A,B)$ take $\mathcal D\xi=(d_A\xi,[B,\xi])$ for $\xi\in H^{k+1}\Omega^0(M_f,\su(\mathcal E))$. We take $\mathfrak g_{\rm sl}$ to be this model for~\eqref{eq:hw} on the affine slice with tangent $\ker \mathcal D^*$, translated to the origin. The adjoint uses the spatial weights of Section~\ref{scope:stable} and weight one on the time coefficient. We use marked deformations, so gauges reduce to the identity. A quasi-isomorphism induces a cohomology isomorphism by its linear term, and $\simeq$ allows zigzags. Our tangent complex is $L_*[1]$.

For an augmented finite-dimensional local commutative dg Artin algebra $A'$ in nonpositive degrees with residue $\Bbbk=\R$ or $\C$ and nilpotent augmentation ideal $\mathfrak m$, let $\mc$ denote the set of solutions of the Maurer--Cartan condition above. The simplicial functor has
\[
 \mc_j(L_*;A')=
 \mc\bigl(\Omega^\bullet_{\rm poly}(\Delta^j)\otimes\mathfrak m\otimes L_*\bigr)
 \qquad(j\ge0)
\]
with the total differential and the simplex pullbacks of Section~\ref{scope:analytic} over $\Bbbk$.

\begin{prop}\label{thm:formal}
At a fixed-determinant irreducible solution of Theorem~\ref{thm:main}, let $\mathfrak g_{\rm sl}$ be the real slice model, $\fix$ the invariant subalgebra of the trace-free pair algebra $\dol$ and $\mix$ the twisted path algebra of $\dol$. There are quasi-isomorphisms
\begin{equation}\label{eq:split}
 \mathfrak g_{\rm sl}\simeq\fix_\R,\qquad
 \fix\otimes\Lambda(\tau)\xrightarrow{\ \sim\ }\mix,\qquad
 \deg\tau=1,\quad d\tau=0 .
\end{equation}
Here $\Lambda(\tau)=\C\oplus\C\tau$ with $\tau^2=0$. The second map sends $u\otimes1$ to $u$ and $u\otimes\tau$ to $(-1)^{|u|}\dd t\,u$ for homogeneous $u\in\fix$. Both comparisons induce weak equivalences of simplicial Maurer--Cartan functors on finite-dimensional augmented local commutative differential graded Artin algebras in nonpositive degrees, with residue the respective ground field and nilpotent augmentation ideal. The constant inclusion $\fix\to\mix$ admits a retraction after inverting quasi-isomorphisms. On ordinary marked Artin classes the comparison through this inclusion is the correspondence~\eqref{eq:kh}. If $n=\dim_\C H^1(\fix)$, then
\[
 \dim_\R H^2(\mathfrak g_{\rm sl})=2n,\qquad
 \dim_\R H^2(\mix_\R)=4n .
\]
The full models are inequivalent if $n>0$. Proposition~\ref{thm:pencil} gives $n=1$.
\end{prop}

In~\eqref{eq:double} a change of scalars gives a conjugate factor. Here the second summand comes from the time one-form and has a different degree.

We retain the brackets in both steps of the proof. They control the comparison on differential graded bases.

An invertible source change $\phi$ and invertible target change $A(u)$ with $s'_0(\phi(u))=A(u)s_0(u)$ give an isomorphism of the two-term models by $(u,\eta)\mapsto(\phi(u),A(u)\eta)$ in shifted variables. The vector field has no component along $u$. An identity equation is an acyclic direct summand. This also explains independence of the affine gauge slice for the marked equation near our point. Two local slices through the point transverse and complementary to the gauge orbit are related by a unique near-identity gauge from the inverse action coordinates. The resulting map between slices is invertible by the same uniqueness, and the gauge acts linearly on the equation bundle.

\begin{lem}\label{lem:formal}
The complex two-term model of $p$ in~\eqref{eq:restricted} is $L_\infty$ quasi-isomorphic to $\fix$. The real model $\mathfrak g_{\rm sl}$ is quasi-isomorphic to the restriction of scalars of this two-term model.
\end{lem}
\begin{proof}
For the real claim, use~\eqref{eq:analytic}, the triangular subtraction in Lemma~\ref{lem:charts} and Lemma~\ref{lem:constant}. These split off only identity equations. We now compare $p$ with the whole invariant complex, including degrees zero and three.

Use the Sobolev completion of~\eqref{eq:pair} in order $k+1-j$ in total degree $j$. These orders admit the graded bracket by Sobolev multiplication. The pair complex is elliptic by the Dolbeault symbol and the zeroth-order field term. Hodge projection and the Green homotopy commute with $\sigma$ since the gluing preserves the pair and the metric. They show that smooth inclusion on the invariant complex is a quasi-isomorphism and
\begin{equation}\label{eq:fixedcoh}
 H^j(\fix)=H^j(\dol)^\sigma .
\end{equation}
The cohomology action is unitary. The trace pairing of complementary degrees, given by integration of the $(0,2)$ component with one canonical factor, is perfect on cohomology. Indeed the trace identifies the dual of the two-term bundle complex tensored by $K_S$ with the original complex up to shift by one, with opposite transpose for the commutator. Equivalently the integral pairs the two Dolbeault columns by Serre duality~\cite[VI, (7.3)]{Dem}. Integration by parts and cyclicity make the induced differentials adjoint up to sign, so the pairing remains perfect after taking their cohomology and hence on the total groups by the two-column filtration. Transport preserves it by change of variables. The invariant parts still pair perfectly by the unitary eigenspace decomposition. Thus $H^0(\fix)=H^3(\fix)=0$ by simplicity, and the remaining groups in degrees one and two are dual.

For $z=y_0+w$ with $w\in C_k$ write $C_k^{\rm rep}$ for the represented covectors of Lemma~\ref{lem:charts}. Define $J_w$ by
\begin{equation}\label{eq:J}
 J_w\colon C_k^{\rm rep}\to\fix^2_{k-1},\qquad
 \ell_{J_w\eta}=\eta\circ I_z ,
\end{equation}
where the subscript $k-1$ denotes Sobolev order and $I_z$ projects onto $C_k$ along $\operatorname{im} R_z$. Lemma~\ref{lem:charts} gives boundedness and holomorphic dependence. With $d_z=d+[w,-]$ we obtain
\[
 dw+\tfrac12[w,w]=\kappa(z)=J_w p(w),\qquad d_z J_w\eta=0 .
\]
For the second identity pair with an arbitrary invariant degree-zero input $\xi$. By integration by parts and the trace identity the result up to sign is $\ell_{J_w\eta}(R_z\xi)=0$, since $I_zR_z=0$. This detects the whole output by pointwise duality and invariance, using smooth invariant test sections, dense by invariant heat regularization. No integrability of $z$ is needed.

The map of shifted variables
\[
 (w,\eta)\longmapsto w+J_w\eta
\]
is now an $L_\infty$ morphism. Indeed the target vector field has constant term in $\eta$ equal to $J_w p(w)$ and linear term zero by the second identity, with the tensor product sign for the odd coefficient. The quadratic term in $\eta$ has Lie degree four, which is absent. The source vector field differentiates only in the $\eta$ direction and gives $J_w p(w)$. This verifies the morphism identity on graded coefficients to all orders.

At the origin the linear term includes the slice in degree one and extends covectors by $J_0$ in degree two. The former represents every class of closed one-cochains uniquely by the splitting along $R_0$. The latter identifies the output with all closed two-cochains, since closedness is precisely annihilation of $R_0$ by the same integration argument. The image of $d$ in degree two comes entirely from the slice since $dR_0=0$. Hence the induced maps in degrees one and two are isomorphisms. The other cohomology groups vanish, proving the lemma.
\end{proof}

\begin{lem}\label{lem:path}
The constant forms map of~\eqref{eq:split} is a quasi-isomorphism of differential graded Lie algebras.
\end{lem}
\begin{proof}
Evaluation at zero maps $\mix$ onto $\dol$, since $a\mapsto(1-t)a+t\sigma a$ gives a graded section. Its kernel consists of relative forms with values in $\dol$. Integration $a+\dd t\,b\mapsto\int_0^1 b(t)\,\dd t$ identifies the kernel up to homotopy with $\dol[-1]$. Indeed, for the section $u\mapsto\dd t\,u$, a homotopy from the identity to the composite of integration with this section is
\[
 a+\dd t\,b\longmapsto \int_0^t b(s)\,\dd s-t\int_0^1 b(s)\,\dd s .
\]
Differentiating the interpolation of a closed $a$ gives $\dd t\,(\sigma-1)a$, so the connecting map is $\sigma-1$. The exact sequence gives
\[
 0\to\operatorname{coker}(\sigma-1\mid H^{j-1}(\dol))
 \to H^j(\mix)\to\ker(\sigma-1\mid H^j(\dol))\to0 .
\]
By~\eqref{eq:fixedcoh} and unitarity, invariants map isomorphically to coinvariants. Constant zero-forms and constant one-forms on the invariant algebra realize the two terms. Their inclusion respects the differential and bracket, giving the assertion. The augmentation $\tau\mapsto0$ on this model retracts the constant zero-forms.
\end{proof}

\begin{proof}[Completion of the proof of Proposition~\ref{thm:formal}]
Take $A'$ with augmentation ideal $\mathfrak m$ as in the definition of $\mc_\bullet$. Use the finite complete filtration by powers $\mathfrak m^a$, $a\ge1$. All Taylor operations respect it. Each quasi-isomorphism above induces a quasi-isomorphism on every filtration term by tensoring over a field. Dolgushev and Rogers~\cite[Thm.~2.2, Rem.~2.3]{DR} therefore give weak equivalences on these simplicial sets. Restriction of scalars on a real test amounts to using $A'\otimes_\R\C$ on the complex side.

The polynomial path construction with coefficients in $\mathfrak m$ computes the homotopy equalizer of identity and transport on the pair functor. Indeed constants give a filtered quasi-isomorphism to free paths by integration, and endpoint evaluation is surjective at each filtration by interpolation. Pull back this path fibration along $(1,\sigma)$ and use the path and pullback results of Rogers~\cite[Props.~6.5, 6.7, Thm.~7.4, Cor.~7.5]{Rog}. The equalizer describes one generator, with no finite-order relation on its lift.

On ordinary Artin tests the slice construction gives the pair $y_0+w$ with fixed $h$. The morphism defined using~\eqref{eq:J} sends an ordinary solution to $w$, and the constant inclusion uses precisely this pair and gluing. In the real comparison the complex gauge $g$ removes the metric correction. Thus these maps realize the marked comparison of Lemma~\ref{lem:completion}. More explicitly, on the Lie side an ordinary one-simplex gives gauge transport by solving its time equation over the nilpotent ideal. Successive integration is polynomial and any marked gauge is joined to the identity by exponentiating a linear path in its logarithm. For the twisted path algebra a solution itself gives a pair with end map by this same transport. Its gauge arrows respect the two endpoints. Conversely any marked end map differs from the reference by a near-identity gauge after smooth identification of the bundle. A logarithm path realizes that gauge as transport, and an intertwiner at zero extends uniquely by parallel transport. Hence passage to components is exactly passage to marked classes.

By duality and Lemma~\ref{lem:path},
\[
 H^2(\mathfrak g_{\rm sl})\simeq H^2(\fix)_\R,\qquad
 H^2(\mix)\simeq H^2(\fix)\oplus\dd t\,H^1(\fix),
\]
which gives the asserted real dimensions. They measure cohomology in tangent degree one. Indeed let $A'=\Bbbk\oplus\Bbbk\epsilon$ with $|\epsilon|=-1$, $\epsilon^2=\partial\epsilon=0$. Then $\pi_0\mc_\bullet(L_*;A')=H^2(L_*)\,\epsilon$, since all nonlinear terms vanish and one-simplices identify cocycles differing by a coboundary. Addition and scalar multiplication are induced by maps of square-zero tests. Proposition~\ref{thm:pencil} gives $n=1$, so the discrepancy occurs even at stable points with only a finite centre.
\end{proof}
\paragraph{What persists in families.}
Here is the corresponding statement for split coefficients over an ordinary real analytic family $x$ of Theorem~\ref{thm:main} on a space $Z$ with structure sheaf $\OO=\OO_Z$. Let $A'$ be a real test algebra as in the last proof. On this family use $\OO\otimes_\R A'$ with augmentation ideal $\OO\otimes_\R\mathfrak m$. Write $\Def(L_*;A')$ for the space $\RG(Z,[V\mapsto\mc_\bullet(L_*(V);A')]^\#)$, where $L_*(V)$ denotes analytic sections of the family of algebras over $V\subset Z$ open. In a stationary presentation take the invariant pair algebra of~\eqref{eq:inv} with differential at the varying pair and the Sobolev orders specified there. For $\Def_{\HW}(x;A')$ take the full equations with gauges as in~\eqref{eq:Q}, expanded along $x$. Then
\[
 \Def_{\HW}(x;A')\simeq\Def(\fix_\R;A').
\]
Indeed the augmentation supplies the origin for the graded lifts in each model. Subtraction of that origin gives precisely the Taylor equations with coefficients in the ideal. For the marked groupoids the unrestricted changes of frame in Section~\ref{sec:residual} are contractible, giving the stated simplicial models. Proposition~\ref{prop:gaugeall} gives the equivalence with ordinary arrows, hence also its descent and base change. In particular no condition on constancy of tangent rank enters this assertion. Under the algebraic action assumption, Theorem~\ref{thm:global} further identifies these spaces with the corresponding marked fibres of the analytic realization of $\YY$, by taking the fibre of the augmentation map.

\subsection{The projected equation and its ordinary solutions}\label{3-sec:projection}\label{3-sec:metric}

We now work on $0\le t\le L$ in the full unitary problem of Section~\ref{scope:transport}. We allow traces and impose no determinant condition. We separate the real equation into a moment component and a projection of complex curvature. Positivity recovers the whole complex equation at ordinary zeros. On nilpotent bases we must keep the projection.

Use~\eqref{3-eq:variables} with $\Lambda=\Lambda_\omega$. Recall $B=x\omega+\sqrt2(\Phi-\Phi^\dagger)$, where dagger takes the coefficient adjoint and conjugates forms without reversing exterior factors. The complex fields $(\bp_a,\Phi,D_t)$ are otherwise arbitrary, subject to gluing. Indeed $\bp_a$ determines the unitary $a$, and
\[
 c=(U-U^\dagger)/\sqrt2,\qquad x=i(U+U^\dagger)/\sqrt2.
\]

Put $K=K_S$. For a local unit frame~$\theta$ of~$K$ write~$\Phi=p\theta$ and set~$[\Phi,\Phi^\dagger]_K=[p,p^\dagger]$. On endomorphism-valued spatial forms write $D_t q=\partial_t q+\sqrt2[U,q]$ in a time-independent form frame. Define the curvature components by
\begin{equation}\label{3-eq:k}
 \begin{gathered}
 \kappa=(F_a^{0,2},\bp_a\Phi),\qquad
 b=\tfrac1{\sqrt2}\bigl([D_t,\bp_a],D_t\Phi\bigr),\\[2pt]
 \mathcal M=i\Lambda F_a+[\Phi,\Phi^\dagger]_K+[U,U^\dagger]
       +\tfrac1{\sqrt2}\partial_t(U+U^\dagger).
 \end{gathered}
\end{equation}
Use the same unitary frame for the last term as for~$U$. The complex equation is $\kappa=b=0$. At fixed time write $A^{q,j}=\Omega^{0,q}(S,\End E\otimes\Lambda^j K)$ for $0\le q\le2$, $j=0,1$ on the slice bundle $E$. We use
\[
 \mathcal W=A^{1,0}\oplus A^{0,1},\qquad
 \mathcal K=A^{2,0}\oplus A^{1,1}.
\]
Then $b\in\mathcal W$ and $\kappa\in\mathcal K$. For $w=(\alpha,\psi)\in\mathcal W$ varying $(\bp_a,\Phi)$ and $\kappa=(k_0,k_1)\in\mathcal K$ put
\[
 \ell_\kappa(w)=\int_S\tr(\psi\wedge k_0-k_1\wedge\alpha),\qquad
 \pair{w}{g_\kappa}=\ell_\kappa(w).
\]
The Hermitian products are the direct sum~$L^2$ products, linear in the first variable, using~$\omega^2/2$ on~$S$. Integrate in~$\dd t$ for products on~$M_f$. The map~$g:\mathcal K\to\mathcal W$, $\kappa\mapsto g_\kappa$ is a pointwise antilinear isometry by exterior duality. Denote its inverse by~$g^{-1}$. For time-dependent curvature data in $\mathcal K\oplus\mathcal W$ with the given gluing, define a real involution, its positive projection and a symmetric complex bilinear pairing by
\begin{equation}\label{3-eq:star}
 *_{Q}(\kappa,b)=(g^{-1}b,g_\kappa),\quad
 \pi_+=\tfrac12(1+*_{Q}),\quad
 \mathsf Q((\kappa,b),(\kappa',b'))=
 \int_0^L\bigl(\ell_\kappa(b')+\ell_{\kappa'}(b)\bigr)\,\dd t.
\end{equation}
In particular $*_{Q}^2=1$, and $\mathsf Q(v,v)=\pm\norm v_{L^2}^2$ on the two real eigenspaces $*_{Q}v=\pm v$. For variations of $(\bp_a,\Phi,U)$ the infinitesimal complex gauge action on an endomorphism $\xi$ is
\[
 R\xi=(R_s\xi,\partial_t\xi/\sqrt2+[U,\xi]),\qquad
 R_s\xi=(\bp_a\xi,[\Phi,\xi]).
\]
Take the constant two-form $\Omega(v,w)=2\operatorname{Im}\pair{v}{w}$ on the space of variations. For the skew-Hermitian moment map $\mu$ and a skew-Hermitian gauge parameter $\xi$, use the $L^2$ identification with the dual and the convention
\[
 d\pair{\mu}{\xi}(v)=\Omega(R\xi,v),\qquad
 \pair{\mu}{\xi}=-\int_{M_f}\tr(\mu\,\xi)\,\dd\vol_{M_f}.
\]
Here $\xi\in\Omega^0(M_f,\uu(\mathcal E))$ and $\dd\vol_{M_f}=\vol_S\,\dd t$. The notation $\mu(E)$ for slope is reserved for bundles and sheaves.

\paragraph{The metric condition.}
For the unrestricted triples of Section~\ref{scope:transport}, test polystability on the pair $(E,\Phi)$ alone. Thus a stable pair has strictly larger slope than any saturated $\Phi$-invariant subsheaf of smaller positive rank, and a polystable pair is a sum of stable pairs of one slope.
For a polystable degree-zero pair write
\[
 (E,\Phi)=\bigoplus_{i\in I} P_i\otimes W_i
\]
Here $I$ is a finite index set, $P_i$ are mutually nonisomorphic stable factors and $W_i$ are complex multiplicity spaces. The lift $T$ determines a permutation $\sigma$ of $I$ by $P_i\simeq f^*P_{\sigma i}$. For $i\in I$ put $d=\min\{j\ge1:\sigma^ji=i\}$. Using isomorphisms $t_i\colon P_i\to f^*P_{\sigma i}$, write
\[
 T|_{P_i\otimes W_i}=t_i\otimes A_i,\qquad
 A_i\colon W_i\xrightarrow{\sim} W_{\sigma i},\qquad
 C_i=A_{\sigma^{d-1}i}\cdots A_i ,
\]
where $C_i:W_i\to W_i$ is the return around this orbit, with $C_i=A_i$ if $d=1$. Rescaling $t_i$ only rescales the return on its orbit, and changing the starting index conjugates it.

\begin{prop}\label{3-thm:real}
On the full space of fields on~$M_f$, equation~\eqref{3-eq:hw} is equivalent by invertible real changes of target to
\begin{equation}\label{3-eq:projected}
 \pi_+(\kappa,b)=0,\qquad \mu=-i\mathcal M=0.
\end{equation}
Here~$\mu$ is a moment map for unitary gauge and~$\mathsf Q((\kappa,b),(\kappa,b))=0$ identically after integration. Hence on ordinary fields~\eqref{3-eq:projected} is equivalent to~$\kappa=b=\mu=0$.

Restriction at zero and holonomy of~$D_t$ in positive time give a bijection of unitary solution classes, allowing all bundles, with algebraic isomorphism classes of triples for which the pair is polystable of degree zero and every return matrix is diagonalizable. There is no finite-order hypothesis on~$f$.
\end{prop}

\begin{proof}[Proof of the equation assertion]
In~\eqref{eq:realsplit} write $m$ for $M$ and $W$ for $W_S$. Thus $dW(w)=\ell_\kappa(w)$,
$\delta m=-R_s^*w-(R_s^*w)^\dagger$ and the spatial gradient is
$(-\sqrt2\,g_\kappa-iR_sx,-im)$.
The velocities in~\eqref{eq:hw} have components
$(\partial_t(\bp_a,\Phi)-R_sc,\dot x+[c,x])$. Subtracting the gradient gives
\begin{equation}\label{3-eq:defect}
 \bigl(\sqrt2(b+g_\kappa),\ i\mathcal M\bigr)
\end{equation}
because~$[U,U^\dagger]=i[x,c]$ and~$(U+U^\dagger)/\sqrt2=-ix$. This proves the target change in~\eqref{3-eq:projected}, since the second component of~$\pi_+(\kappa,b)$ is~$(b+g_\kappa)/2$ and determines the first.

For a variation~$v=(w,\delta U)$ the final contribution to~$R^*v$ is~$-\partial_t\delta U/\sqrt2+[U^\dagger,\delta U]$. The endpoint terms cancel by the unitary gluing over the isometry. Thus~$\delta\mathcal M=-(R^*v+(R^*v)^\dagger)$ by~\eqref{eq:realsplit}. Pairing~$-i\delta\mathcal M$ with skew-Hermitian~$\xi$ gives~$2\operatorname{Im}\pair{R\xi}{v}$. Equivariance follows from~$\mathcal M=m-i(\dot x+[c,x])$.

Conjugation invariance of~$W$ gives~$\ell_\kappa(R_s\xi)=0$ for every complex~$\xi$. Hence
\[
 \mathsf Q((\kappa,b),(\kappa,b))
 =\sqrt2\int_0^L\frac{\dd}{\dd t}W(a(t),\Phi(t))\,\dd t=0.
\]
The endpoint values agree because pullback by~$f$ preserves the integral. This identity holds for every field without an equation of motion. The kernel of~$\pi_+$ is negative definite for the real part of~$\mathsf Q$, proving the assertion on ordinary zeros.
\end{proof}

\paragraph{From transport to triples.}
The complex equation on ordinary fields modulo complex gauge gives all triples. By integrability, $\kappa=0$ defines a holomorphic pair~\cite[\S6, p.~27]{DP}. Let $h$ identify the end of the cut bundle with its pullback at time zero. In this calculation abbreviate $U_{\rm par}(t)$ of Section~\ref{scope:transport} to $P(t)$, so $\dot P=-\sqrt2 U P$, $P(0)=1$. For $y=(\bp_a,\Phi)$ the equation $b=0$ gives
\[
 \partial_t(P^{-1}yP)=\sqrt2\,P^{-1}bP=0,\qquad T=hP(L).
\]
Here conjugation of $\bp_a$ includes its action on $P$. Conversely a constant pair with zero temporal coefficient in a complex frame glues by~$T$, and a smooth Hermitian metric expresses these data in~\eqref{3-eq:variables}. Intertwiners in temporal frames are constant in time and satisfy the triple relation. The comparison of analytic and algebraic bundles, arrows and coherent subsheaves on the projective surface uses Serre~\cite[Prop.~10, \S12, Prop.~18]{Serre}.

\begin{proof}[Proof of the classification in Proposition~\ref{3-thm:real}]
In unitary temporal gauge, Lemma~\ref{lem:energy} gives constant spatial fields and a unitary end identification $h\colon E\to f^*E$. By~\eqref{3-eq:projected} we have $\kappa=0$, $R_s x=0$ and $m=0$. The skew-Hermitian $x$ is parallel by $\bp_a x=0$ and unitarity. Thus
\begin{equation}\label{3-eq:polar}
 T=h\exp(iLx),\qquad hx=(f^*x)h .
\end{equation}
Here~$h$ intertwines the pair with its pullback and~$\exp(iLx)$ is positive Hermitian.

Tracing $m=0$ and integrating gives degree zero~\cite[\S2.3]{AG}. The ordinary pair argument in Lemma~\ref{lem:metric} applies here. With weight one, parameter zero and twist $K^{-1}$ the one-loop correspondence~\cite[(2.2), Def.~2.5, Rem.~2.6(iii), Thm.~3.1]{AG} identifies existence of a metric solving $m=0$ with polystability in degree zero. Compare~\cite[Defs.~1.1--1.2]{Tan}. Stable factors of distinct types have no nonzero intertwiners, and each factor has only scalar endomorphisms. This gives the permutation and multiplicity matrices above. Fix solution metrics on the stable factors. Since $f^*$ preserves the equation, metric uniqueness up to scalars allows each chosen $P_i\to f^*P_{\sigma i}$ to be rescaled to an isometry. All remaining metric choices are Hermitian metrics on the $W_i$.

Write~$h$ on multiplicities as unitary maps~$h_i$ and~$\exp(iLx)$ as positive maps~$D_i$. Then~$A_i=h_i D_i$ and~$D_{\sigma i}h_i=h_iD_i$. The return around an orbit of length~$d$ is the product of the returning unitary and~$D_i^d$, which commute. It is normal and therefore diagonalizable.

Conversely choose one starting multiplicity space on each orbit. For its diagonalizable return matrix~$C$, choose a metric making a chosen eigenbasis orthonormal. Put~$D_i=(C^\dagger C)^{1/(2d)}$. Transport the metric successively so that~$h_j=A_jD_j^{-1}$ is unitary, and transport~$D_{\sigma j}=h_jD_jh_j^{-1}$. After~$d$ steps the composite of the~$h_j$ is~$CD_i^{-d}$, unitary for the initial metric and commuting with~$D_i$. Thus both prescriptions close. Put $D=\bigoplus_{i\in I}\id_{P_i}\otimes D_i$ and $h=\bigoplus_{i\in I}t_i\otimes h_i$ in the isometric choices of $t_i$. Take $x=(iL)^{-1}\log D$. The endomorphism~$x$ is parallel and commutes with~$\Phi$. Gluing the constant solution by~$h$ gives~\eqref{3-eq:projected} and recovers the original~$T$.

Finally any two such metrics at the starting space are related by an isometry commuting with~$C$, since distinct eigenspaces of a normal matrix are orthogonal. It intertwines the positive roots. Extend it along the orbit by~$q_{\sigma j}=A_j q_j A_j^{-1}$. This is consistent at return and intertwines the propagated polar data isometrically. Every solution has this form since its positive part satisfies~$D_i^{2d}=C^\dagger C$. The resulting isometry intertwines the Chern connections and unitary gluings. This proves injectivity as well as surjectivity.
\end{proof}

\subsection{Twisted loops, transgression and the finite cover}\label{3-sec:loops}\label{3-sec:cover}

Allowing the transport to vary gives a twisted family over a circle. Integration on this circle lowers the symplectic degree by one.

Use the shift convention of Section~\ref{scope:stable}. In this section $\mathcal P_{\rm c}(Z)$ denotes the moduli stack of perfect complexes with proper support on a smooth variety $Z$. On a derived affine test $D$ its value is the space of perfect $\FF$ on $Z\times D$ with $\operatorname{supp}(\FF)\to D$ proper, retaining equivalences and their higher homotopies. For a stack $B$ with perfect cotangent complex use $T^*[n]B$ as in Section~\ref{scope:stable}, with mapping spaces over $D$ taken in the derived category of quasi-coherent modules. As in Section~\ref{scope:hol}, take the exterior derivative of the Liouville form. Its leading pairing identifies the tangent with the $n$-shifted cotangent~\cite[Def.~1.18]{PTVV}~\cite[Thm.~2.2]{Cal}.

Let $\mathcal B\subset\mathcal P_{\rm c}(S)$ be the derived open of rank $r$ vector bundles, here with no determinant condition. For a stack $B$ with pullback action $f^*$ define its twisted loop stack by
\[
 \mathcal L_fB
 =\operatorname{Eq}^{h}(\id,f^*\colon B\rightrightarrows B)
 = B\times^h_{B\times B} B ,
\]
using the diagonal and the graph $(\id,f^*)$. The superscript denotes a homotopy limit. A point is an object $P$ with a path $P\xrightarrow{\sim} f^*P$, including higher coherences in families. For $f=\id$ this is the mapping stack from the Betti circle $S^1_{\rm B}=B\Z$. Orient the circle in the direction of transport. Return to $X=\operatorname{Tot}_S K$ with projection $\rho:X\to S$ as in Section~\ref{scope:transport}. With $\GG_m=\Spec\C[z,z^{-1}]$ define
\[
 Y=X\times\GG_m,\qquad
 \mathfrak P=\mathcal P_{\rm c}(X)\times_{\mathcal P_{\rm c}(S)}\mathcal B,\qquad
 \mathfrak H_f=\mathcal L_f\mathfrak P .
\]
The maps to $\mathcal P_{\rm c}(S)$ are $R\rho_*$ and the open inclusion. The lift of $f$ to $X$ sends $(p,\vartheta)$ to $(f(p),((d f_p)^*)^{-1}\vartheta)$ using the induced map on canonical lines. For $\pi=\rho\circ\operatorname{pr}_X\colon Y\to S$ set
\[
 \mathfrak S=\{\FF\in\mathcal P_{\rm c}(Y)\mid R\pi_*\FF\in\mathcal B\}.
\]
Let $\theta_X$ be the tautological two-form, locally $w\,dz_1\wedge dz_2$ for fibre coordinate $w$ in this frame of $K$. Orient $X,Y$ by
\[
 \Omega_X=\dd\theta_X,\qquad \Omega_Y=\Omega_X\wedge dz/z.
\]

The subscript in $\mathfrak H_f$ distinguishes this complex transport stack from the real solution stack $\Real$ of Theorem~\ref{thm:main}.

\begin{prop}\label{3-thm:stack}
Let $\mathcal B$ be the derived stack of rank $r$ bundles on $S$ with unrestricted determinant. Let $\mathfrak P$ and $\mathfrak S$ classify perfect complexes of relatively proper support on $X=\operatorname{Tot}_S K_S$ and $Y=X\times\GG_m$, respectively, whose derived pushforward to $S$ lies in $\mathcal B$. The complex transport stack $\mathfrak H_f=\mathcal L_f\mathfrak P$ records an object of $\mathfrak P$ and a path to its pullback by $f$. Its classical complex points and arrows are the triples and isomorphisms of Proposition~\ref{3-thm:real} before imposing the metric condition. There are equivalences with the indicated closed~$(-2)$-shifted symplectic forms
\begin{equation}\label{3-eq:loop}
 \mathfrak H_f\simeq\mathcal L_f(T^*[-1]\mathcal B)
 \simeq T^*[-2]\mathcal L_f\mathcal B,\qquad
 \mathfrak H_{\id}\simeq\mathfrak S .
\end{equation}
Use circle integration on the twisted loops, the cotangent form on the right of the first chain, and the form induced by~$\Omega_Y$ on~$\mathfrak S$.

If~$f^m=\id$ for an integer~$m\ge1$, restriction to the degree~$m$ cover gives~$p_m\colon\mathfrak H_f\to\mathfrak S$. Its pullback of the spectral form equals~$m$ times the form on~$\mathfrak H_f$. The domain is the homotopy fixed stack for the residual cyclic action on the cover data. With the positive generator acting on a pair by pullback as in the path convention, the descent datum downstairs is a twisted root of the Laurent action. On ordinary points it satisfies
\begin{equation}\label{3-eq:root}
 (f^{m-1})^*T\circ\cdots\circ f^*T\circ T=z|_{\pi_*\FF},
\end{equation}
where~$\pi\colon Y\to S$, $\FF$ is the cover sheaf, and the right side denotes multiplication by~$z$ on the pushforward. For~$m=1$ the left side is~$T$.
\end{prop}

\begin{proof}[Proof of~\eqref{3-eq:loop}]
We track the monodromy and the order of the volume forms.

\emph{The surface.}
Kinjo~\cite[Thm.~5.1]{Kin} proves the $(-1)$-shifted symplectic identification for properly supported coherent sheaves on $X$ over the surface moduli by pushforward. We give the categorical construction on the bundle open to track pullback by $f$. For $Z=S,X,Y$ the differential graded category $\operatorname{Perf}(Z)$ of perfect complexes is of finite type in the Morita sense~\cite[Def.~1.3, Thm.~1.4]{Ef}. Indeed $Z$ is separated of finite type in characteristic zero, and smoothness makes bounded coherent complexes perfect.

For a derived affine test $D$ and projections $p_Z,q_D$ of $Z\times D$, use the covariant convention sending a family $\FF$ to
\begin{equation}\label{3-eq:fm}
 P\longmapsto Rq_{D*}(\FF\otimes^{\mathbb L}p_Z^*P)
 \quad\text{from }\operatorname{Perf}(Z)\text{ to }\operatorname{Perf}(D).
\end{equation}
These pseudo-perfect objects form $\mathcal P_{\rm c}(Z)$~\cite[Ex.~5.4]{KM}. For derived families see~\cite[Thm.~2.3.1, Constr.~A.3.1, Thm.~A.3.5]{LM}, whose kernel hypotheses apply by the preceding finiteness and smoothness. Restriction along pullback from $S$ implements pushforward by the projection formula. The bundle condition pulls back from $\mathcal P_{\rm c}(S)$~\cite[p.~8]{TV}. Indeed, on $S\times D$, local cancellation in a finite free model gives openness of Tor amplitude zero and rank $r$. Properness of $S$ makes the image of the complement closed in $D$.

The Calabi--Yau completion of $\operatorname{Perf}(S)$ in dimension three is Morita equivalent to $\operatorname{Perf}(X)$ with the class of $\Omega_X$~\cite[Ex.~2.7, Prop.~4.1, Cor.~4.2]{KM}. To pass from the presentable version, take compact objects. The shifted inverse dualizing generator tensors by $K^{-1}$, a line in degree zero, so its tensor and symmetric algebras agree. Free modules on compact generators are compact generators by adjunction to the forgetful functor, here pushforward. Bozec, Calaque and Scherotzke~\cite[Prop.~6.11, Cor.~6.12, Thm.~6.17]{BCS} identify the moduli of objects in the completion, with the form induced by the smooth Calabi--Yau category~\cite[Thm.~5.5]{BDii}, with $T^*[-1]\mathcal P_{\rm c}(S)$ and its canonical form.

The inverse dualizing generator in~\eqref{3-eq:fm} extends the object by the action $K^{-1}\otimes E\to E$ of the tautological coordinate. The resulting universal covector is the Liouville section by the proof of~\cite[Thm.~6.17]{BCS}. Pullback of the canonical line, evaluation, composition and duality commute naturally with automorphisms of $S$, and the lift of $f$ preserves $\theta_X$. Hence $\mathfrak P\simeq T^*[-1]\mathcal B$ equivariantly over the bundle open. Classical points are the pairs $(E,\Phi)$ by the affine module description, their support finite over $S$ since the image algebra is a coherent submodule of $\End E$. Taking the homotopy equalizer gives the triples with their isomorphisms.

\emph{Twisted transgression.}
The locally constant family over the Betti circle with fibre $\mathcal B$ and identification $(P,1)\sim((f^*)^{-1}P,0)$ has section stack $\mathcal L_f\mathcal B$. Its relative cotangent is perfect, since the fibre tangent at $E$ is the shifted relative derived endomorphism complex, perfect by properness and smoothness of $S$. Taking the cotangent lift at the seam gives the relative shifted cotangent family with section stack $\mathcal L_f(T^*[-1]\mathcal B)$.

Apply Calaque and Safronov~\cite[Prop.~2.23, Ex.~2.24, Prop.~3.9]{CS} with base a point, the oriented Betti circle with orientation line $\OO[1]$, and twist $\C[-2]$ on the point. Their relative construction applies to this locally constant family. It identifies the integral of the relative Liouville one-form with the Liouville one-form on $T^*[-2]\mathcal L_f\mathcal B$. Indeed, for a section with vertical tangent local system $N$ and monodromy $M$ on the fibre $N_0$, the section tangent is
\[
 R\Gamma(S^1,N)\simeq\operatorname{fib}(M-1\colon N_0\to N_0).
\]
Here $\operatorname{fib}$ denotes the homotopy fibre at zero. The two terms arise from one vertex and one oriented edge, so the tangent is again perfect. Poincar\'e duality gives
\[
 R\Gamma(S^1,N^\vee[-1])\simeq
 R\Gamma(S^1,N)^\vee[-2].
\]
The displayed correspondence evaluates covectors by cup product and integration. It is the identification of universal sections in the proof of their Proposition~3.9. Integration commutes with the de Rham differential, giving the assertion on closed forms. This is the relative version of the shift by one in~\cite[Thm.~2.5]{PTVV}.

\emph{The Laurent factor.}
For~$f=\id$ use the comparison of commutative and categorical transgression of Bozec, Calaque and Scherotzke~\cite[Thm.~3.3, Lems.~3.4, 3.7, (3.8)]{TFT}. The space is the oriented circle, a finite Poincar\'e space of dimension one. The input category is~$\operatorname{Perf}(X)$ of Calabi--Yau dimension three. The linearization of the circle is Morita equivalent to the group algebra~$\C[\Z]=\C[z,z^{-1}]$. The tensor category in their formula identifies with~$\operatorname{Perf}(Y)$ by external product, taking the idempotent-complete tensor product~\cite[Props.~3.21, 4.6]{BFN}. On families, extending the covariant functor along the Laurent algebra is giving an automorphism. In~\eqref{3-eq:fm} the positive generator acts by multiplication by~$z$. Restriction to the chosen point of the circle forgets that action. Thus evaluation followed by pushforward to~$S$ is precisely pushforward from~$Y$, and the open on the loop side corresponds to~$\mathfrak S$.

For the class comparison take the tensor order of~\cite[(3.8)]{TFT}, with the threefold first. The positive circle class maps to~$dz/z$ by~\cite[\S3.1, Prop.~3.5]{MP}. In normalized Hochschild chains it is represented by~$z^{-1}\otimes z$. Under the Hochschild--Kostant--Rosenberg map with factor~$1/j!$ in degree~$j$, the shuffle of a degree-three volume with this one-form gives their ordered wedge, since~$4\cdot3!/4!=1$. Top negative cyclic classes are determined by these top forms~\cite[Lem.~5.11, Prop.~5.12]{BDi}. Thus the product class gives~$\Omega_Y$. The comparison of closed forms now follows from the cited transgression theorem, with shift~$2-3-1=-2$. This last equivalence in~\eqref{3-eq:loop} is a specialization of that theorem.
\end{proof}

\begin{proof}[Proof of the cover assertion in Proposition~\ref{3-thm:stack}]
View~$\mathfrak H_f$ as the section stack of the same locally constant family with fibre~$\mathfrak P$. Pull it back to the oriented circle of length~$mL$. The pulled back family trivializes by successively applying~$(f^j)^*$ on the~$j$th interval for~$0\le j<m$, since~$(f^m)^*=\id$. Restriction of sections is the map~$p_m$ after the Laurent identification. The corresponding concatenated path has successive segments~$T,f^*T,\ldots,(f^{m-1})^*T$. This proves~\eqref{3-eq:root} on points and specifies the map on paths in families.

The generator acts on covering sections by $s(t)\mapsto f^*s(t-L)$. The cover nerve in degree $j$ is the covering circle times $(\Z/m)^j$. On every test this gives the cosimplicial diagram for homotopy fixed points, whose totalization computes sections downstairs since the Betti circle is the homotopy quotient of the free cover. After choosing an initial point, transport identifies each rotation with the identity. The composite over $m$ rotations traverses the full loop, giving precisely the ordered product above.

Write $\omega_f$ for the transgressed form and $\omega_{\rm sp}$ for the spectral form. Transgression pulls back by evaluation and pairs with the fundamental chain~\cite[\S2.1, Thm.~2.5]{PTVV}. After restricting sections, evaluation upstairs pulls back evaluation downstairs. Since the cover pushes its fundamental class to $m$ times that of the base, these operations give a homotopy of closed forms $p_m^*\omega_{\rm sp}\simeq m\omega_f$.
\end{proof}

\begin{example}\label{3-ex:root}
Let~$S=\mathbb P^1\times\mathbb P^1$ with equally normalized product metric, and let~$f$ exchange the factors. This mapping torus is not diffeomorphic to~$S\times S^1$. Indeed the degree-two cohomology with rational coefficients is the invariant part of~$H^2(S,\mathbb Q)$, since~$H^1(S,\mathbb Q)=0$. This follows by covering the circle by two arcs with two overlap components, where the difference map in Mayer--Vietoris has kernel given by agreement on one overlap and agreement up to~$f^*$ on the other. The two generators are exchanged, giving dimension one, while the product has dimension two.

On the double cover take the family over~$\operatorname{Spec}\C[q,q^{-1}]$ with~$E=\OO_S$, $\Phi=0$ and Laurent action~$q$. Its sheaf is on the zero section at~$z=q$. Mark the identification with this family upstairs. On any classical affine test over the parameter, endomorphisms of the trivial line are functions on the test because~$H^0(S,\OO_S)=\C$. The space of lifts with this identification is represented by
\[
 \operatorname{Spec}\C[q,q^{-1},s]/(s^2-q).
\]
Indeed~$T$ must be multiplication by a unit~$s$, and~\eqref{3-eq:root} is exactly its square equation. The marking leaves no automorphisms of the lift. Every complex fibre lifts and satisfies the metric condition. There is no algebraic section, since a Laurent unit has integral exponent. Omitting rotation and imposing the ordinary order-two relation would give~$s^2=1$ and two sections. Thus even the classical families over the cover moduli distinguish the two descent problems.
\end{example}

\section{The obstruction map and its real projection}\label{ch:8}

\subsection{The mixed complex and the surface trace}\label{3-sec:trace}

We compute the pairing on the tangent complex before imposing the real projection. Its normalization uses both the trace on a surface spectral sheaf and the length convention for time. The assertion on closed forms in Proposition~\ref{3-thm:stack} uses transgression separately.

Fix a solution of $\kappa=b=0$ in~\eqref{3-eq:k}. On the cut use $E$ for the smooth slice bundle, equipped at time zero with the holomorphic structure $\bp_{a(0)}$. Denote by $\Omega_S^{0,q}$ the spatial Dolbeault forms. For the induced endomorphism bundles form the graded algebra~$\mathcal A$ on~$M_f$ with local terms
\[
 \mathcal A^n=
 \bigoplus_{e+q+j=n}
 (\dd t)^e\wedge\Omega^{0,q}_S(\End E\otimes\Lambda^j K),
 \qquad e,j\in\{0,1\},\quad 0\le q\le2 .
\]
Use smooth slice forms depending on $t$ and matching to all orders under gluing. Write $u=(\dd t)^e\otimes a$ and $v=(\dd t)^{e'}\otimes b$ for bidegrees $(q,j)$ and $(q',j')$ of $a,b$, with $(\dd t)^0=1$, $(\dd t)^1=\dd t$. Multiply in the order time, Dolbeault, exterior powers of $K$, composing endomorphisms in the indicated order. Thus
\[
 uv=(-1)^{(q+j)e'+jq'}(\dd t)^e\wedge(\dd t)^{e'}\otimes(a\wedge b),
 \qquad [u,v]=uv-(-1)^{|u||v|}vu ,
\]
where $a\wedge b$ takes the exterior products in the two spatial factors separately. In this section $D$ denotes the total differential. Define
\[
 D=\bp_a+[\Phi,-]+\dd t\wedge D_t,\qquad
 \operatorname{Tr}_4(\dd t\,\gamma)=
 \frac1{\sqrt2}\int_0^L\int_S\tr(\gamma)\,\dd t
 \quad(\gamma\text{ of bidegree }(q,j)=(2,1)).
\]
The integral places the holomorphic two-form from $K$ first. Extend the trace by zero outside degree four. The complex equation gives $D^2=0$. For the remainder of this section set $\tau=\sqrt2\,\dd t$ on $[0,L]$ and give it unit norm in the graded tensor product metrics. For a displacement $v=w+\tau\delta U$ with $w=(\delta\bp_a,\delta\Phi)$ the curvature increment is $Dv+v^2=\kappa+\tau b$, with $\kappa,b$ in~\eqref{3-eq:k} evaluated at the displaced fields. We carry the pairing $\mathsf Q$ and involution $*_{Q}$ of~\eqref{3-eq:star} to $\mathcal A^2$ by $\kappa+\tau b\leftrightarrow(\kappa,b)$. In particular, for $u=\kappa+\tau b$, $v'=\kappa'+\tau b'$ in degree two,
\[
 \operatorname{Tr}_4(uv')=
 \int_0^L\bigl(\ell_\kappa(b')+\ell_{\kappa'}(b)\bigr)\,\dd t
 =\mathsf Q(u,v').
\]
We write $D_j=D|_{\mathcal A^j}:\mathcal A^j\to\mathcal A^{j+1}$ for the graded components of $D$.

\begin{prop}\label{3-thm:dg}
At a solution of $\kappa=b=0$, the mixed algebra $\mathcal A$ of time and Dolbeault forms gives the tangent complex $\mathcal A[1]$ of the complex transport stack $\mathfrak H_f=\mathcal L_f\mathfrak P$ at the triple obtained by holonomy. Before shifting,~$\mathcal A$ is a differential graded algebra model of the homotopy equalizer of the identity and the transported pullback on derived endomorphisms of the surface spectral object on~$X$. The cyclic trace~$\operatorname{Tr}_4$ pairs complementary cohomology groups perfectly. On~$H^2(\mathcal A)$ its form agrees up to a single nonzero complex scalar, fixed for~$S$ and the trace conventions, with the middle pairing of Proposition~\ref{3-thm:stack}. The real projection in~\eqref{3-eq:star} uses the displayed normalization.

For an ordinary local Artin $\C$-algebra with residue $\C$ and maximal ideal $\mathfrak n$, holonomy identifies the groupoid of solutions $v\in\mathcal A^1\otimes_\C\mathfrak n$ of $Dv+v^2=0$ modulo marked complex changes of frame $g\in1+\mathcal A^0\otimes_\C\mathfrak n$, acting by $v\cdot g=g^{-1}vg+g^{-1}D_0g$, with the groupoid of marked deformations of the triple. Here marked means equipped with an identification on the residue field, and maps respect that identification.
\end{prop}

We first compute the surface trace, then compare the path algebra with the homotopy equalizer in Section~\ref{3-sec:paths}. We will also use the following composition rule in the product calculation.

\begin{lem}\label{lem:cech-algebra}
Let $P^\bullet$ be a bounded complex of finite locally free sheaves on a separated Noetherian scheme. On a finite ordered affine open cover $(U_i)_{1\le i\le N}$, the total \v Cech algebra of its internal endomorphisms represents $R\operatorname{Hom}(P^\bullet,P^\bullet)$ with composition. Use $\delta_{\mathrm C}$ for the alternating sum of restrictions, with sign $(-1)^a$ for deleting the entry $i_a$ from $(i_0,\ldots,i_{p+1})$ in the differential from degree $p$ to $p+1$. Write $d_P$ for the differential of $P^\bullet$ and $d_{\rm int}c=d_P c-(-1)^q c d_P$ for a cochain $c$ of internal degree $q$. For $c,c'$ of \v Cech degrees $p,p'$ and internal degrees $q,q'$, respectively, the conventions are
\[
 \begin{aligned}
 d_{\rm tot}c&=\delta_{\mathrm C}c+(-1)^p d_{\rm int}c,\\
 (cc')_{i_0\ldots i_{p+p'}}&=
 (-1)^{q p'}c_{i_0\ldots i_p}\circ c'_{i_p\ldots i_{p+p'}} .
 \end{aligned}
\]
Here $i_0<\cdots<i_{p+p'}$ and both maps are restricted to the common intersection.
\end{lem}
\begin{proof}
Choose a quasi-isomorphism $q_0\colon P^\bullet\to I^\bullet$ to a bounded below complex of injectives. Let $D'$ be the indicated \v Cech algebra, $D''$ the global endomorphism algebra of $I^\bullet$, and $J$ the total \v Cech Hom complex from $P^\bullet$ to $I^\bullet$. Composition makes $J$ a $(D'',D')$-bimodule. Both $q_0\cdot\colon D'\to J$ and $\cdot q_0\colon D''\to J$ are quasi-isomorphisms. Indeed all finite intersections are affine, and Hom from a finite locally free sheaf preserves injectives by exactness of its left adjoint. Thus the two \v Cech complexes compute derived sections by affine acyclicity and injectivity respectively, and global Hom into $I^\bullet$ preserves quasi-isomorphisms in the first argument~\cite[Tags 01XB, 0FLH, 070J]{Stacks}.

In degree $n$ take triples $(a,b,h)\in D'^n\oplus D''^n\oplus J^{n-1}$. The first two components use the given differentials and products. The third components are
\[
 d(a,b,h)_3=q_0a-bq_0-dh,\qquad
 ((a,b,h)(a',b',h'))_3=ha'+(-1)^nbh'.
\]
The bimodule laws give associativity and the Leibniz rule, with the two middle terms from $bq_0a'$ cancelling. Each algebra projection has acyclic kernel, the shifted cone of one of the two comparisons.
\end{proof}

\paragraph{The spectral resolution.}

At time zero write $\mathcal F_X$ for the spectral sheaf $P$ of $(E,\Phi)$ from Section~\ref{scope:transport}, reserving $P^\bullet$ for a resolution. With $0\le q\le2$, $0\le j\le1$, set
\[
 A_S^n=\bigoplus_{q+j=n}\Omega^{0,q}(S,\End E\otimes\Lambda^j K),
 \quad d=\bp_a+[\Phi,-],\quad
 \operatorname{Tr}_3(\gamma)=\int_S\tr(\gamma)\quad(n=3).
\]
For $\gamma\in A_S^3$ the integral again places the $K$ factor first. Extend the trace by zero in other degrees. Products have sign~$(-1)^{jq'}$ for bidegrees~$(q,j),(q',j')$. This accounts for the minus sign in~$\operatorname{Tr}_3(\kappa w)=\ell_\kappa(w)$. The trace kills boundaries and is graded cyclic by Stokes' theorem and the matrix trace.

\begin{prop}\label{3-prop:trace}
The algebra~$A_S$ represents the derived endomorphism algebra of~$\mathcal F_X$. For~$\Omega_X=\dd\theta_X$, its geometric Serre functional in the unscaled Dolbeault integration convention is~$2\pi i\operatorname{Tr}_3$. The construction respects pullback by~$f$ and transport by isomorphisms of pairs.
\end{prop}

\begin{proof}
Use the projective completion~$\bar X=\mathbb P_S(\OO\oplus K)$ of lines, with projection~$p_X$ and infinity divisor~$H$. Let~$s$ be the section cutting out~$H$ and~$z_1'$ the other homogeneous coordinate valued in~$\OO(H)\otimes p_X^*K$. Suppressing pullbacks, the spectral resolution, in degrees~$-1,0$, is
\begin{equation}\label{3-eq:resolution}
 P^{-1}=(E\otimes K^{-1})(-H)
 \xrightarrow{\ z_1'-s\Phi\ } P^0=E.
\end{equation}
It is invertible at infinity. In the affine chart the linear monic matrix gives an injection by highest powers and has cokernel~$E$ with coordinate acting by~$\Phi$ by polynomial division. Compare~\cite[Props.~2.2, 2.11]{TT} for the surface resolution.

The holomorphic algebra $\End E\otimes\Lambda^\bullet K$ with differential $[\Phi,-]$ maps after pullback to the internal endomorphisms of $P^\bullet$. Degree zero acts diagonally. A section $e$ of $K$ acts by $-s\iota_e$ from degree $-1$ to zero, where $\iota_e$ evaluates $K^{-1}$ on $e$. Indeed, for a degree-zero endomorphism $u$,
\[
 (z_1'-s\Phi)u-u(z_1'-s\Phi)=-s[\Phi,u],
\]
and the product of two degree-one maps vanishes. This proves compatibility with differentials and products. Postcomposition with the augmentation $P^\bullet\to\mathcal F_X$ (extension by zero understood) is a quasi-isomorphism of Hom complexes since $P^\bullet$ is bounded locally free. The resulting Hom terms have finite support over $S$, hence have no higher direct images. Pushing the composite forward gives the termwise isomorphisms $u\mapsto u$ in degree zero and $v\mapsto-v$ in degree one on the chart $s=1$. Thus the algebra map induces a quasi-isomorphism after derived pushforward.

For the algebra assertion take the Dolbeault resolution of the endomorphisms on~$\bar X$. Pullback of forms followed by this algebra map preserves products and induces the preceding quasi-isomorphism on global complexes by the Dolbeault theorem~\cite[V, (11.7)]{Dem}. To compare with algebraic derived composition, one may use ordered \v Cech totalizations on a finite affine cover of~$\bar X$. The algebraic \v Cech algebra maps multiplicatively into the analytic \v Cech--Dolbeault totalization by analytification, and global Dolbeault forms map into the latter by restriction. The latter map is a quasi-isomorphism by partitions of unity. The former is one by coherent comparison~\cite[\S12, Thm.~1]{Serre} on each term and the bounded internal filtration. Lemma~\ref{lem:cech-algebra} identifies the product with derived composition since $\bar X$ is projective and $P^\bullet$ is bounded locally free. Restriction to~$X$ preserves derived endomorphisms because the resolution is contractible outside the support. The direct Dolbeault construction is natural in the pair and surface. The auxiliary covers used to verify it can be compared by common refinement.

For the trace, multiply by~$\Omega_X$ near the support and apply the supertrace of the resolution followed by the trace on~$H^3(\bar X,K_{\bar X})$~\cite[Tags 0FVY, 0FY8]{Stacks}. Supertrace is evaluation after interchanging a vector and its dual, giving the sign~$(-1)^j$ on degree~$j$. Use a holomorphic frame~$e$ of~$K$ and write~$\theta_X=w e$, $\Phi=p e$, $\gamma=a e$ with~$a$ of Dolbeault degree two. In this frame the image of $\gamma$ is the $(0,2)$-form $C=-a$ with values in $\mathcal Hom(P^{-1},P^0)$ on the affine chart. Off the support let~$\beta$ be zero on~$P^0$ and equal to~$(w-p)^{-1}C$ on~$P^{-1}$. Then~$\bp\beta=0$ and~$[d_P,\beta]=C$ with~$d_P$ the differential in~\eqref{3-eq:resolution}. This prescription uses only inversion of~$d_P$.

Take a smooth cutoff~$\chi$ equal to one on a large closed disk bundle containing the spectrum in its interior and zero outside a larger disk bundle. In Dolbeault degree $q$ use total differential $\bp+(-1)^q[d_P,-]$. The representative
\[
 \Omega_X\otimes(\chi C+\bp\chi\wedge\beta)
\]
is closed since the two terms involving~$\bp\chi\wedge C$ cancel. It extends by zero and represents the desired class since it agrees near the support and the internal Hom is acyclic on the complement. Its supertrace is~$\Omega_X\otimes\bp\chi\wedge\tr((w-p)^{-1}a)$. Integrate with holomorphic factors first. Only the vertical part of~$\bp\chi$ contributes. On each fibre, using an inner circle of radius~$R$ beyond the operator norm of~$p$ where~$\chi=1$, we get
\[
 \int_{\C}dw\wedge\bp\chi\,(w-p)^{-1}
 =\oint_{|w|=R}(w-p)^{-1}\,dw=2\pi i\,\id .
\]
The first sign comes from integrating~$-\dd(\chi(w-p)^{-1}dw)$ on the annulus. The second equality uses the Laurent coefficient at infinity. It applies also to nonsemisimple fields. This proves the formula. Passing to algebraic Serre duality multiplies the integration functional by one nonzero scalar on the one-dimensional space~$H^3(\bar X,K_{\bar X})$ by duality and comparison~\cite[VI, (7.3)]{Dem}. It is therefore independent of the point and of the pair. Naturality of the resulting functional follows also directly by change of variables on~$S$ and trace invariance.
\end{proof}

\subsection{Holonomy and the homotopy equalizer}\label{3-sec:paths}

Parallelize $D_t$ on the cut interval. The spatial differential becomes constant and $\sigma a=T^{-1}(f^*a)T$ now denotes a trace-preserving algebra automorphism of $A_S$ commuting with $d$. The pullback includes form factors. The smooth path model for $\mathcal A^n$ consists of $a(t)+\dd t\,b(t)$, where $a(t)\in A_S^n$, $b(t)\in A_S^{n-1}$. Denoting time derivatives of order $j$ by $a^{(j)},b^{(j)}$, we require
\[
 a^{(j)}(L)=\sigma a^{(j)}(0),\qquad
 b^{(j)}(L)=\sigma b^{(j)}(0)\qquad(j\ge0).
\]
Unlike the polynomial Lie model of Section~\ref{sec:formal}, this algebra uses all endomorphisms. Its differential is
\[
 D(a+\dd t\,b)=d a+\dd t\,(\dot a-d b).
\]
Here $b$ denotes a general time coefficient without a rescaling. The metric need not be constant in this frame. Only transport and the complex trace are used in this path calculation.

\begin{lem}\label{3-lem:cone}
The path algebra computes the homotopy equalizer of~$\id,\sigma$ in associative differential graded algebras. Its cohomology algebra is computed by the following complex with multiplication, where~$|(a,b)|=n$.
\begin{align*}
 C^n&=A_S^n\oplus A_S^{n-1},\qquad
 d_C(a,b)=(d a,(\sigma-1)a-d b),\\
 (a,b)(a',b')&=(aa',\,b\sigma a'+(-1)^n a b').
\end{align*}
The comparison on cohomology is induced by $I:\mathcal A^n\to C^n$ given by $I(a+\dd t\,b)=(a(0),\int_0^L b\,\dd t)$.
\end{lem}
\begin{proof}
Choose a smooth function $\chi\colon[0,L]\to\R$ equal to zero near $0$ and one near $L$. Define $J\colon C\to\mathcal A$ and $H\colon\mathcal A^\bullet\to\mathcal A^{\bullet-1}$ by
\[
 \begin{aligned}
 J(a,b)&=a+\chi(\sigma-1)a+\dd t\,\chi' b,\\
 H(a+\dd t\,b)&=\int_0^t b(s)\,\dd s-\chi(t)\int_0^L b(s)\,\dd s .
 \end{aligned}
\]
The primitive vanishes at the endpoints and its positive derivatives satisfy the twisted matching conditions. Integration gives $ID=d_C I$, since $\int_0^L\dot a\,\dd t=(\sigma-1)a(0)$. Differentiating the displayed formulas gives $DJ=Jd_C$, $IJ=1$ and $DH+HD=1-JI$. This contraction also works when the only condition is $a(L)=\sigma a(0)$. Thus inclusion in the latter path algebra is a quasi-isomorphism. Unrestricted interval forms with values in~$A_S$ give a path object since constants are a quasi-isomorphism by integration and the pair of endpoint maps is surjective. Pullback against~$(1,\sigma)$ computes the homotopy equalizer~\cite[Thm.~4.1.1, \S4.2]{Hin}. One may also replace the other leg by a fibration as in~\cite[Props.~10.11--10.12]{DS}. Comparing the short exact sequences with quotient the two endpoint values shows that the resulting pullback is quasi-isomorphic to the first.

To verify the product, take the free associative interval algebra on~$t_0$ and~$e_0=dt_0$ in degrees zero and one with endpoints~$0,1$ for~$t_0$. Here~$d$ denotes the interval differential. Its positive word lengths are contractible, being tensor powers of a contractible pair. It maps both to smooth forms by~$t_0\mapsto\chi$ and to the quotient with
\[
 t_0^2=t_0,\quad t_0e_0=0,\quad e_0t_0=e_0,\quad e_0^2=0 .
\]
Both are quasi-isomorphisms after tensoring on the right by~$A_S$, using smooth paths in the first case. This follows by contraction to constants in all three unrestricted models. The maps remain quasi-isomorphisms after imposing the value condition by the exact sequence with quotient~$A_S$ given by endpoint difference~$\mathrm{ev}_L-\sigma\mathrm{ev}_0$. In the quotient algebra a constrained element is~$a+t_0(\sigma-1)a+e_0b$, giving the displayed product. The same linear formula in the free algebra is a chain section and maps to~$J$ on smooth paths. Thus~$I$ induces the algebra comparison, although integration alone need not preserve multiplication on cochains.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{3-thm:dg}]
By Proposition~\ref{3-prop:trace} and Lemma~\ref{3-lem:cone} we have the asserted algebra model. At a perfect object with proper support the tangent is its shifted derived endomorphisms~\cite[Prop.~3.3, Lem.~3.4]{BDii}. Taking the tangent of the diagonal and graph pullback for~$\mathfrak H_f$ gives the homotopy fibre of~$\sigma-1$ on~$A_S[1]$, hence~$C[1]$~\cite[proof of Thm.~2.9]{PTVV}. In fact, at the seam the variation of the target is pulled back by~$f$ and then identified with the source by~$T^{-1}$. For a perturbation~$\partial_t+\beta$ in a parallel frame, differentiation of transport gives~$-T^{-1}\delta T=\int_0^L\beta\,\dd t$. This checks the sign of the cone coordinate in degree one.

The trace $\operatorname{Tr}_4$ kills boundaries by Stokes' theorem and $\operatorname{Tr}_3\circ\sigma=\operatorname{Tr}_3$. It is graded cyclic by the tensor signs. For a space $W$ with an automorphism $\sigma$ put $W^\sigma=\ker(\sigma-1)$ and $W_\sigma=W/(\sigma-1)W$. The short exact sequence of complexes $A_S[-1]\to C\to A_S$ has maps $b\mapsto(0,b)$ and $(a,b)\mapsto a$. Its connecting map is $\sigma-1$, so
\[
 0\longrightarrow H^{n-1}(A_S)_\sigma\longrightarrow H^n(C)
 \longrightarrow H^n(A_S)^\sigma\longrightarrow0 .
\]
Two left-hand classes multiply to zero. For $[b]\in H^{n-1}(A_S)_\sigma$ and a complementary class represented by $(a',b')\in C^{4-n}$, Lemma~\ref{3-lem:cone} gives
\[
 \operatorname{Tr}_4\!\left(J(0,b)J(a',b')\right)
 =\tfrac1{\sqrt2}\operatorname{Tr}_3(b\,\sigma a')
 =\tfrac1{\sqrt2}\operatorname{Tr}_3(b a').
\]
The last equality uses $d b=0$ and $(\sigma-1)a'=d b'$. This pairs the left term perfectly with the complementary right term, since the annihilator of $(\sigma-1)H^{n-1}(A_S)$ is $H^{4-n}(A_S)^\sigma$ by equivariant Serre duality. Consequently a class annihilating the complementary group must first have zero image on the right, and then vanish on the left. No semisimplicity assumption on transport enters this argument.

The underlying two-form from the Calabi--Yau structure is the shifted Serre pairing~\cite[Cor.~2.5, proof of Thm.~5.5]{BDii}. Transgression pairs tangent cochains by cup product followed by evaluation on the oriented circle~\cite[proof of Thm.~2.5]{PTVV}. In the interval cochain algebra just used, a vertex cochain times the edge evaluates at the initial vertex, and the edge times a vertex cochain evaluates at the final one. This is the ordered simplicial cup product with the endpoint identification~$\sigma$. Integration on the single edge takes the second component of~$I$. Consequently on middle classes the pairing is the one from Proposition~\ref{3-prop:trace} integrated along the circle, up to the fixed suspension sign. This proves the scalar assertion including the time scale. In particular using the average in the definition of~$I$ would change this comparison by~$1/L$.

Finally let~$R$ be a local Artin complex algebra with nilpotent maximal ideal~$\mathfrak n$. Vary the fields over~$\mathfrak n$. For~$(w,u)\in C^1\otimes\mathfrak n$ the Maurer--Cartan equation~$d_C(w,u)+(w,u)^2=0$ is
\[
 d w+w^2=0,\qquad d(1+u)=(1+u)\sigma w-w(1+u).
\]
Equivalently $(d+w)(1+u)=(1+u)(d+\sigma w)$ as operators on the pair, so the new gluing is $T(1+u)^{-1}$. A marked frame $g\in 1+A_S^0\otimes\mathfrak n$ acts by
\[
 w\longmapsto g^{-1}w g+g^{-1}d g,\qquad
 1+u\longmapsto g^{-1}(1+u)\sigma g .
\]
In the path model the equations for $w(t)+\dd t\,\beta(t)$ are
\[
 dw+w^2=0,\qquad \dot w=d\beta+[w,\beta].
\]
Solve $\dot P=-\beta P$, $P(0)=1$. Differentiation gives $P^{-1}(d+w(t))P=d+w(0)$, where $d$ acts on the endomorphism coefficients. At the endpoint $w(L)=\sigma w(0)$, giving $1+u=P(L)^{-1}$. Conversely take $P(t)=\exp(-\chi(t)\log(1+u))$ and transport the initial pair. The finite series and the constant ends ensure smooth matching. For paths $v_1,v_2$ with transports $P_1,P_2$, fix an initial intertwiner from the second to the first. The unique arrow $g:v_2\to v_1$ extending it satisfies
\[
 v_1\cdot g=v_2,\qquad g(t)=P_1(t)g(0)P_2(t)^{-1},
\]
since the time equation gives $\frac{\dd}{\dd t}(P_1^{-1}gP_2)=0$. The rule for $1+u$ above is precisely $g(L)=\sigma g(0)$. Higher derivatives match by the equation for $g$ and the matching of the time coefficients.

To pass from the initial pair and gluing to algebraic triples, use the local frame and algebraization argument in the proof of Lemma~\ref{lem:completion}. Those steps use only integrability, the filtration by powers of $\mathfrak n$ and projectivity of $S$. Here one omits the determinant correction and allows all endomorphisms. The marked smooth trivializations still exist by a partition of unity. This proves the assertion for the full marked groupoid, naturally in $R$.
\end{proof}

\subsection{The real derivative and the two slices}\label{3-sec:hodge}

Return to a unitary solution. The projection cuts out a real half of middle cohomology. The moment equation leaves one more summand, the Lie algebra of the stabilizer.

In the reduction below $s\ge4$ is an integer Sobolev order. Use order $s$ for fields, $s+1$ for gauges and $s-1$ for equation values. Write $\norm{-}_q$ for the Sobolev norm of order $q$ and $D_j^*$ for the $L^2$ adjoint with the unit generator $\tau$. For nilpotent coefficients evaluate real analytic germs by finite Taylor expansion. Use zero maps at the ends of $\mathcal A$ and put
\[
 H^j=\ker D_j\cap\ker D_{j-1}^*,\qquad V=H^1,\qquad
 H^2_+=\{v\in H^2\mid *_{Q}v=v\}
\]
for the harmonic spaces and the positive part in degree two. Here $H^j$ without an argument denotes harmonic representatives and $V$ now denotes the harmonic subspace of the complex displacement space. For a $*_{Q}$-invariant subspace $W$ the notation $W_+$ means $\ker(*_{Q}-1\mid W)$.
At the base solution $v_0$ let $K_0=\operatorname{Stab}_{\mathcal G}(v_0)$ and $\ka=\operatorname{Lie}K_0$. We identify $\ka$ with its dual by the real $L^2$ product. Here $\rho$ denotes the infinitesimal pullback action on $V$, given by $\rho(\xi)y=\left.\frac{\dd}{\dd t}\right|_{t=0}e^{-t\xi}ye^{t\xi}=[y,\xi]$ for $\xi\in\ka$. For the real derivative $L_{\HW}$ of~\eqref{3-eq:projected} on displacements $v\in(\mathcal A^1)_\R$ and its cohomology set
\[
 \begin{aligned}
 L_{\HW}v&=(\pi_+D_1v,-i\,d\mathcal M(v)),\\
 H^1_{\HW}&=\ker L_{\HW}/D_0\Omega^0(M_f,\uu(\mathcal E)),\qquad
 H^2_{\HW}=\operatorname{coker} L_{\HW}.
 \end{aligned}
\]
These are real spaces. The target of $L_{\HW}$ is $(\mathcal A^2)_+\oplus\Omega^0(M_f,\uu(\mathcal E))$ at the indicated orders.

\begin{prop}\label{3-thm:finite}
At every unitary solution on~$M_f$ the involution preserves~$H^2$, and there are~$K_0$-equivariant identifications
\begin{equation}\label{3-eq:hodge}
 H^0=\ka\otimes_\R\C,\qquad H^1_{\HW}\simeq V_{\R},\qquad
 H^2_{\HW}\simeq H^2_+\oplus\ka ,
\end{equation}
where subscript~$\R$ forgets the complex structure. In this reduction $k$ denotes the holomorphic obstruction map. There exist germs at zero of
\begin{itemize}
\item a holomorphic map~$k\colon V\to H^2$ with~$k(0)=dk_0=0$ and~$\mathsf Q(k,k)=0$,
\item a real analytic family of surjections~$P_y\colon H^2_{\R}\to H^2_+$ with~$P_0=\pi_+|_{H^2}$ and maximal negative kernels for~$\operatorname{Re}\mathsf Q$,
\item a real analytic symplectic form~$\Omega_V$ on~$V_{\R}$ with~$(\Omega_V)_0=\Omega|_V$ and a moment map~$\nu\colon V_\R\to\ka$ with~$\nu(0)=0$.
\end{itemize}
All data are equivariant or invariant under~$K_0$. The two reduced equations in these coordinates are
\begin{equation}\label{3-eq:charts}
 \begin{array}{rl}
 \text{complex transport and integrability}\quad& k(y)=0,\\[2pt]
 \text{Haydys--Witten}\quad&P_y k(y)=0,\quad \nu(y)=0 .
 \end{array}
\end{equation}
For a local Artin $\C$-algebra with residue $\C$ and maximal ideal $\mathfrak n$, the first equation presents the marked triple groupoid. For a local Artin $\R$-algebra with residue $\R$ and maximal ideal $\mathfrak m$, the second presents the marked gauge groupoid. Explicitly the two action groupoids are
\[
 \begin{aligned}
 &[\{y\in V\otimes_\C\mathfrak n\mid k(y)=0\}/
                   \exp(H^0\otimes_\C\mathfrak n)],\\
 &[\{y\in V_\R\otimes_\R\mathfrak m\mid P_y k(y)=0,\ \nu(y)=0\}/
                   \exp(\ka\otimes_\R\mathfrak m)] .
 \end{aligned}
\]
The second equation also gives the real analytic equation in a unitary slice up to an invertible transverse equation and invertible analytic changes of target. On ordinary points the local unitary quotient is
\[
 \{y\mid k(y)=0,\ \nu(y)=0\}/K_0 .
\]
The moment equation admits equivariant real analytic coordinates in which it is exactly the quadratic moment equation of the linear action on~$V$. This further coordinate change need not be holomorphic.

When~$f^m=\id$, all the data in~\eqref{3-eq:charts} can be obtained by restriction from the pulled-back solution on the product cover to the deck-invariant subspaces. Integrated forms upstairs restrict to~$m$ times the downstairs forms.
\end{prop}

We first calculate the linearized ranges. Section~\ref{3-sec:graph} completes the proof by factoring the complex curvature through its harmonic part and using this factorization to solve the transverse real equations.

The mixed complex is elliptic. Its symbol at a real covector $\alpha+\lambda\,\dd t$ with $\alpha$ spatial and $\lambda\in\R$ is, up to a common imaginary factor, wedge by $\alpha^{0,1}+\lambda\,\dd t$. This is a nonzero exterior generator at every nonzero covector and contraction by a dual vector gives exactness. The internal~$K$ factor does not change exactness.

We use the orthogonal elliptic decomposition with Laplacian~$\Delta=DD^*+D^*D$, harmonic projection~$\mathsf H$ and inverse~$G$ on the orthogonal complement, extended by zero on harmonics. The identity~$1=\mathsf H+DD^*G+D^*DG$ holds in each degree. The inverse gains two derivatives and the projections preserve Sobolev orders~\cite[VI, (2.3)--(2.4)]{Dem}. The estimate on the complement follows from the elliptic estimate by compactness and absence of harmonic vectors there. Write~${E^{\rm ex}}_j=\operatorname{im}D_{j-1}$ and~${E^{\rm co}}_j=\operatorname{im}D_j^*$ for exact and coexact terms, with the indicated output order. In particular~$D_j$ is an isomorphism from~${E^{\rm co}}_j$ onto~${E^{\rm ex}}_{j+1}$ one order lower.

\begin{lem}\label{3-lem:positive}
In degree two~$*_{Q}$ interchanges the exact and coexact spaces and preserves the harmonic space. The map~$\pi_+\colon({E^{\rm ex}}_2)_{\R}\to ({E^{\rm ex}}_2\oplus{E^{\rm co}}_2)_+$ is an isomorphism of real spaces at each order. Both~${E^{\rm ex}}_2$ and~${E^{\rm co}}_2$ are isotropic.
\end{lem}
\begin{proof}
In the chosen metrics~$\mathsf Q(u,v)=\pair{u}{*_{Q}v}$ by~\eqref{3-eq:star}. Cyclicity and the differential rule give~$\mathsf Q(D_1 a,v)=\operatorname{Tr}_4(a D_2 v)$. The pairing between degrees one and three is nondegenerate already on fibres with values in densities, by exterior multiplication and trace. Thus the~$\mathsf Q$-annihilator of~${E^{\rm ex}}_2$ is~$\ker D_2$. Taking Hermitian complements gives~$*_{Q}{E^{\rm ex}}_2={E^{\rm co}}_2$. One can first use smooth sections and the elliptic decomposition, then complete. The orthogonal complement of their sum is invariant since~$*_{Q}$ is antiunitary. The inverse of projection on the stated real space is twice exact projection. Orthogonality gives both isotropy assertions.
\end{proof}

\paragraph{The real derivative.}
In~\eqref{3-eq:k} the derivative of~$\mathcal M$ at the base point is
\[
 d\mathcal M(v)=-D_0^*v-(D_0^*v)^\dagger .
\]
By equivariance at a zero this vanishes on~$D_0\xi$ for~$\xi$ skew-Hermitian. Thus~$D_0^*D_0$ preserves skew-Hermitian sections and commutes with adjunction by complex linearity. Its kernel~$H^0$ is the complexification of~$\ka$ since its skew-Hermitian part is precisely the infinitesimal unitary stabilizer. The stabilizer is compact, being a closed subgroup of a fibre unitary group by parallel transport for~$A$.

Take the unitary slice~$\operatorname{skew}D_0^*v=0$, with~$\operatorname{skew}a=(a-a^\dagger)/2$. Its elements have a unique decomposition
\[
 v=y+z+D_0 h,\qquad y\in V,\quad z\in{E^{\rm co}}_1,\quad
 h=h^\dagger\perp H^0 .
\]
Indeed the exact parameter can be chosen perpendicular to~$H^0$, and the slice then kills its skew part. On this slice the linearized real map is
\begin{equation}\label{3-eq:linear}
 (y,z,h)\longmapsto
 \bigl(\pi_+D_1 z,\,2iD_0^*D_0h\bigr).
\end{equation}
Lemma~\ref{3-lem:positive} identifies the first range with the complement of~$H^2_+$ in the positive space. The second is exactly the complement of~$\ka$ in the skew-Hermitian sections. This proves~\eqref{3-eq:hodge}.

\paragraph{Slices and regularity.}
In local frames multiplication is bounded at order $s-1>5/2$ and at higher orders~\cite[Thm.~7.16]{BH}. In exponential coordinates the gauge action, curvature and moment map are real analytic. The complex action and curvature are holomorphic. In displacement coordinates pullback is
\[
 v\cdot g=g^{-1}vg+g^{-1}D_0g,\qquad
 F(v\cdot g)=g^{-1}F(v)g,\qquad F(v)=Dv+v^2 .
\]
For the complex group use the slice $\ker D_0^*$ and parameters perpendicular to $H^0$. For the unitary group use $\ker(\operatorname{skew}D_0^*)$ and skew parameters perpendicular to $\ka$. The derivative of $(v,\xi)\mapsto v\cdot\exp\xi$ at zero is $v+D_0\xi$. To invert it at $u$, solve $D_0^*D_0\xi=D_0^*u$ on the complement in the complex case, replacing the right side by $\operatorname{skew}D_0^*u$ in the unitary case. Then $v=u-D_0\xi$. These bounded inverses give analytic action coordinates by the Banach inverse function theorem~\cite[p.~1081]{Whit}.

The stabilizer preserves the unitary slice. Its infinitesimal complexification preserves the complex slice since all the complex harmonic and orthogonal splittings are~$K_0$-invariant. Near the identity, factor a gauge as a stabilizer gauge followed by an exponential on its complement, using the inverse function theorem on multiplication. Uniqueness of the action coordinates leaves just the stabilizer between slice points. These factorizations apply through any nilpotent order at the identity. A marked gauge is an exponential by the terminating logarithm.

For the ordinary unitary quotient, any sequence of gauges relating configurations converging to the base solution has a subsequence converging in order $s+1$ to a stabilizer element by Lemma~\ref{lem:compact}. Hence all such gauges are close to $K_0$ after shrinking the slice. This gives the same uniqueness for the full local quotient.

The linear equation together with gauge fixing is elliptic. In fact for the real problem its two zero-form outputs combine into~$D_0^*$ up to fixed factors. At a nonzero real covector the image of the degree-one symbol into degree two is isotropic for the pointwise pairing by exterior multiplication by the same covector twice. Projection to the positive part is injective there. Exactness of the symbol complex and the adjoint equation give injectivity of the combined symbol, and the real ranks agree. For complex integrability with gauge fixing the same proof gives an injective symbol without the projection. The nonlinear terms in the slice equations have order zero. Solutions gain one derivative repeatedly by elliptic estimates, also coefficientwise for nilpotent variations. Gauges relating smooth representatives are smooth by the connection equation in the unitary case and the combined Dolbeault and transport equations for a complex change of frame in the complex case. Their joint principal symbol is that of~$D_0$, hence injective.

\subsection{The two obstruction maps and the residual moment}\label{3-sec:graph}\label{3-sec:curv}

The Bianchi identity factors the full curvature through its harmonic part. We then solve the transverse real equations over the whole harmonic space, so the remaining moment is the restriction of the original Hamiltonian to a graph defined even away from the zeros.

\begin{prop}\label{3-prop:factor}
For~$y\in V$ near zero there is a unique small displacement~$a(y)=y+n(y)$, $n(y)\in{E^{\rm co}}_1$, such that the exact projection of~$F(a)=Da+a^2$ vanishes. Put~$k(y)=\mathsf H F(a(y))$. Then
\begin{equation}\label{3-eq:factor}
 F(a(y))=L_y k(y),\qquad L_0=\text{inclusion of }H^2,\qquad
 \mathsf Q(k(y),k(y))=0 ,
\end{equation}
for a holomorphic family~$L_y\colon H^2\to\mathcal A^2$ at order~$s-1$. The map~$k$ has order at least two and gives the complex presentation of Proposition~\ref{3-thm:finite}.
\end{prop}
\begin{proof}
On the complex slice the exact equation has derivative~$D_1$ in~$n$, an isomorphism onto~${E^{\rm ex}}_2$ one order lower. The holomorphic implicit function theorem gives~$n(0)=dn_0=0$. All constructions are equivariant by uniqueness. The Bianchi identity~$DF=Fa-aF$ and the decomposition in Section~\ref{3-sec:hodge} give
\[
 F=k+D^*G(Fa-aF).
\]
Indeed $DD^*GF=0$ by the exact equation, while $D^*DGF=D^*GDF$. For $a=a(y)$ and $u\in\mathcal A^2$ of order $s-1$ define
\[
 B_a u=D^*G(ua-au),\qquad
 L_y=(1-B_a)^{-1}|_{H^2}.
\]
The estimate $\norm{B_a u}_{s-1}\le C\norm a_s\norm u_{s-1}$ follows from multiplication and the two derivatives gained by $G$. Thus the inverse exists by a convergent Neumann series for small $a$. This also gives a factorization over nilpotent rings. Isotropy of $F$ follows from Section~\ref{3-sec:projection}, since every complex displacement comes from real fields via~\eqref{3-eq:variables}. The coexact term $F-k$ is isotropic by Lemma~\ref{3-lem:positive} and pairs trivially with $k$ because $*_{Q}$ preserves the harmonic space. Hence $\mathsf Q(k,k)=0$.

The complex slice and uniqueness of the graph leave exactly the marked stabilizer action on the zeros of~$k$, since holomorphic equivariance for the compact group differentiates to its infinitesimal complexification. The slice solutions and all corresponding marked changes of frame are smooth by Section~\ref{3-sec:hodge}. Proposition~\ref{3-thm:dg} gives the asserted groupoid of triples.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{3-thm:finite}]
Only the nonlinear real assertions and naturality remain. Write~$\mathsf H_+$ for projection onto~$H^2_+$ in the positive target and~$\pi_{\ka}$ for orthogonal projection of skew sections onto~$\ka$. Put~$Q_+=1-\mathsf H_+$. Parameterize the full affine domain near zero by
\[
 v(y,z,\xi)=(a(y)+z)\cdot\exp\xi,\qquad
 z\in{E^{\rm co}}_1,\qquad \xi\in(H^0)^\perp
\]
where~$\xi$ is complex, of order~$s+1$. The dot has the affine meaning of Section~\ref{3-sec:hodge}. The derivative at zero is~$y+z+D_0\xi$, hence invertible. Form the transverse map
\begin{equation}\label{3-eq:trans}
 R(y,z,\xi)=\bigl(\operatorname{skew}D_0^*v,\,
        (1-\pi_{\ka})\mu(v),\, Q_+\pi_+ F(v)\bigr).
\end{equation}
Here $\mu(v)$ is the moment at the displaced field. The first two targets are skew sections perpendicular to $\ka$ of order $s-1$. Write $\xi_s=(\xi-\xi^\dagger)/2$ and $\xi_h=(\xi+\xi^\dagger)/2$. The derivative in~$(z,\xi)$ is
\[
 \bigl(D_0^*D_0\xi_s,\ 2iD_0^*D_0\xi_h,\ \pi_+D_1 z\bigr).
\]
It is invertible by~\eqref{3-eq:linear}, and the derivative in~$y$ vanishes. Thus~$(y,R)$ are real analytic coordinates. Write~$z_y,\xi_y$ for the small solution at~$R=0$ and~$j(y)=v(y,z_y,\xi_y)$. This is a~$K_0$-equivariant graph tangent to~$V$.

\emph{The projected component.}
Work first at fixed~$y,\xi$, near zero. Write $\operatorname{Ad}_g u=gug^{-1}$ for conjugation. By the curvature transformation law,
\[
 F(v)=\operatorname{Ad}_{\exp(-\xi)}
 \bigl(L_y k(y)+ B_{y,z} z\bigr),\qquad
 B_{y,z}=\int_0^1 dF_{a(y)+t z}|_{{E^{\rm co}}_1}\,\dd t .
\]
This formula holds with the gauge fixed. Define
\[
 C_y=\pi_+\operatorname{Ad}_{\exp(-\xi_y)} L_y,\qquad
 N_y=\pi_+\operatorname{Ad}_{\exp(-\xi_y)} B_{y,z_y}.
\]
Here $C_y\colon H^2_\R\to(\mathcal A^2)_+$ and $N_y\colon({E^{\rm co}}_1)_\R\to(\mathcal A^2)_+$ use the stated Sobolev orders. In particular
\[
 Q_+N_y\colon({E^{\rm co}}_1)_\R\longrightarrow
                  ({E^{\rm ex}}_2\oplus{E^{\rm co}}_2)_+
\]
has a bounded inverse near zero by Lemma~\ref{3-lem:positive} and $N_0=\pi_+D_1|_{{E^{\rm co}}_1}$. On the graph the third transverse equation gives
\[
 z_y=-(Q_+N_y)^{-1}Q_+ C_y k(y).
\]
In particular no division by a component of~$k$ has occurred. The finite projection is exactly
\begin{equation}\label{3-eq:schur}
 P_y=\mathsf H_+\bigl(1-N_y(Q_+N_y)^{-1}Q_+\bigr)C_y ,
 \qquad \mathsf H_+\pi_+F(j(y))=P_y k(y).
\end{equation}
All operators depend real analytically on~$y$. Since~$C_0$ takes values in~$H^2_+$, we have~$P_0=\pi_+|_{H^2}$. Its kernel is the anti-fixed part. Surjectivity and strict negativity of the kernel persist by finite dimensionality. Its dimension is half the real dimension of~$H^2$, so it is maximal negative.

On the unitary slice the first component of~$R$ is zero. Use the last two components, denoted together by~$r'$, as the transverse variable. In these coordinates put $A(y,r')=(\mathsf H_+\pi_+F(v),\pi_{\ka}\mu(v))$. Then
\[
 A(y,r')=A(y,0)+\left(\int_0^1\partial_{r'}A(y,t r')\,\dd t\right)r'.
\]
A triangular, invertible target change subtracts the last term. These analytic identities, with the slice factorizations of Section~\ref{3-sec:hodge}, give the claimed equivalence of equations and the marked real assertion. Over ordinary points, isotropy in~\eqref{3-eq:factor} and negativity imply~$P_y k(y)=0$ exactly when~$k(y)=0$. This proves the ordinary quotient statement once the remaining component is identified.

\emph{The Hamiltonian component.}
Set
\[
 \nu(y)=\pi_{\ka}\mu(j(y)),\qquad \Omega_V=j^*\Omega .
\]
The two-form $\Omega_V$ is closed and real analytic. It is symplectic near zero because~$dj_0$ includes the complex subspace~$V$ with its Hermitian metric. Equivariance of~$j$ and the moment identity of Section~\ref{3-sec:projection} give
\[
 \dd\pair{\nu}{\xi}=\Omega_V(\rho(\xi)y,\cdot),\qquad \xi\in\ka.
\]
The restriction to the graph retains the coexact correction $z_y$ proportional to the holomorphic obstruction.

For completeness let~$\Omega_0=(\Omega_V)_0$ be extended constantly. The radial homotopy gives an invariant primitive for~$\Delta\Omega=\Omega_V-\Omega_0$,
\[
 \lambda_y(u)=\int_0^1 t\,(\Delta\Omega)_{t y}(y,u)\,\dd t .
\]
It vanishes to second order. Solve~$\iota_{X_t}(\Omega_0+t\Delta\Omega)=-\lambda$ for~$0\le t\le1$. On a sufficiently small ball these forms are nondegenerate uniformly. The local flow exists up to time one after shrinking since~$X_t=O(|y|^2)$. It is equivariant and real analytic in initial data by analytic dependence for ordinary differential equations, also seen by Picard iteration on a smaller complexified ball. Differentiating the pulled-back form shows it is constant in time. Thus the time-one map~$\varphi$ satisfies
\begin{equation}\label{3-eq:momentnormal}
 \pair{\nu(\varphi(y))}{\xi}
   =\tfrac12\Omega_0(\rho(\xi)y,y).
\end{equation}
Indeed $\rho(\xi)$ preserves $\Omega_0$ infinitesimally, so the derivative of the right side in $v$ is $\Omega_0(\rho(\xi)y,v)$. This is also the derivative of the left side by equivariance and $\varphi^*\Omega_V=\Omega_0$. The two functions vanish at zero. In these coordinates the projected equation is $P_{\varphi(y)}k(\varphi(y))=0$.

\emph{Cover compatibility.}
Pullback to the product cover identifies the complex downstairs with the fixed subcomplex for the genuine deck action, using the pulled-back metric and fields. The pointwise adjoints and the involution commute with pullback, and the integrated inner products scale by~$m$. The harmonic projection, Green operator and exact and coexact projections restrict by uniqueness. In degree zero the invariant skew kernel is the Lie algebra of the descended stabilizer. The graph equations~\eqref{3-eq:factor} and~\eqref{3-eq:trans} are equivariant upstairs. On invariant inputs their unique small solutions are invariant and restrict to the constructions downstairs. The same applies to the integrals and inverses in~\eqref{3-eq:schur} and to the radial homotopy. The moment as a skew section is unchanged under this identification, while its pairing with an invariant infinitesimal symmetry scales by~$m$. This completes the proof.
\end{proof}

\subsection{The extension criterion}\label{3-sec:test}

In~\eqref{3-eq:linear} each tangent class of the real problem has a unique harmonic representative $y$. It has zero linearized complex curvature. By Proposition~\ref{3-thm:dg}, variation at time zero and of the holonomy takes this same $y$ to the tangent class of the triple. This proves the tangent isomorphism in Theorem~\ref{3-thm:test}. The following splitting relates the nonlinear obstruction to the fixed groups $Z^j$ of Section~\ref{scope:transport}.

\begin{lem}\label{3-lem:fixed}
Use the unitary temporal frame of~\eqref{3-eq:polar} and the unit time generator $\tau=\sqrt2\,\dd t$. On the surface complex $A_S$ put $d=\bp_a+[\Phi,-]$, $\Delta_d=dd^*+d^*d$ and let $\mathsf H_S$ be orthogonal projection onto $\ker\Delta_d$. Identify $Z^j$ with the harmonic representatives of the invariant classes. Then
\[
 H^j=Z^j\oplus\tau Z^{j-1},\qquad Z^{-1}=0.
\]
This splitting is equivariant for~$K_0$. For $w\in Z^1$ near zero let $a_S(w)$ be the small solution of
\[
 a_S(w)-w\in\operatorname{im}d^*,\qquad
 F_S(w):=d a_S(w)+a_S(w)^2\perp\operatorname{im}d.
\]
Put $k_S(w)=\mathsf H_S F_S(w)$. For $u\in Z^0$ near zero the obstruction map of Proposition~\ref{3-prop:factor} has the form
\begin{equation}\label{3-eq:split}
 k(w+\tau u)=k_S(w)+\tau [u,w],\qquad
 w\in Z^1,\quad u\in Z^0,\quad k_S(w)\in Z^2.
\end{equation}
\end{lem}
\begin{proof}
On the surface complex put $\ad x(v)=[x,v]$ and $J=-i\ad x$. In temporal gauge the coefficients are constant and
\[
 D=d+\tau\wedge(\partial_t+J)/\sqrt2 .
\]
The boundary operator~$B_h=h^{-1} f^*(-) h$ is unitary, with endpoint condition~$v(L)=B_h v(0)$. The parallelism and commutation relations in Section~\ref{3-sec:metric} imply that the self-adjoint~$J$ commutes with~$d,d^*$ and~$B_h$. The latter commutes with~$d,d^*$ as well. Adjoint time differentiation is~$-\partial_t$ by the boundary condition. Expanding the mixed Laplacian, cross terms cancel by the exterior sign, leaving on either summand
\[
 \Delta_d+\tfrac12(-\partial_t^2+J^2).
\]
Consequently mixed harmonics are constant surface harmonics fixed by~$B_h$ and killed by~$J$. The action defining~$Z^j$ on surface harmonics is~$\exp(LJ) B_h$ by~\eqref{3-eq:polar} and Section~\ref{3-sec:trace}. This identification uses naturality of the surface model. Since the two commuting factors are positive and unitary respectively, the fixed subspace is exactly the simultaneous space just described. These operations commute with the stabilizer.

The implicit function argument of Proposition~\ref{3-prop:factor} on the compact surface gives existence and uniqueness of $a_S(w)$. Write $n_S(w)=a_S(w)-w$. The symbol is exterior multiplication by the nonzero $(0,1)$ part of a nonzero real covector, so the same elliptic estimates apply. By uniqueness $a_S(w)$ is fixed by $B_h$ and by the unitary automorphisms $\exp(itJ)$ for real $t$, hence killed by $J$. On constant invariant forms the mixed Laplacian equals the surface Laplacian on each summand. The Hodge formulas therefore identify the exact, harmonic and coexact projections with the corresponding surface projections. Now
\[
 F(a_S+\tau u)=d a_S+a_S^2+\tau [u,w+n_S(w)].
\]
Here~$d u=0$ and the commutator with~$u$ preserves surface Hodge summands. Indeed~$Z^0=\ka\otimes_\R\C$ and this follows by differentiating the unitary symmetries and extending linearly. Thus the temporal component has harmonic term~$[u,w]$ and coexact remainder. The mixed exact equation holds, so uniqueness identifies~$a_S+\tau u$ with~$a(w+\tau u)$. Taking the harmonic projection gives~\eqref{3-eq:split}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{3-thm:test}]
For $\xi\in\ka$ the splitting of Lemma~\ref{3-lem:fixed} gives
\[
 \rho(\xi)(w+\tau u)=[w,\xi]+\tau[u,\xi].
\]
Since $\ka\otimes_\R\C=Z^0$, the two components vanish identically precisely when the actions on $Z^1$ agree and $Z^0$ is commutative. Assume first that this condition holds. The Hamiltonian identity and the value at zero imply~$\nu=0$. The marked stabilizer actions on parameters in both presentations are trivial as well. By~\eqref{3-eq:split} the image of~$k$ lies in~$Z^2$, a complex isotropic subspace since its elements have no time factor. The restriction of~$P_0$ to~$(Z^2)_\R$ is injective by negativity of its kernel. Choose a real left inverse $B\colon H^2_+\to(Z^2)_\R$. Over a local Artin test with maximal ideal $\mathfrak m$ satisfying $\mathfrak m^N=0$, put $A_y=B P_y|_{(Z^2)_\R}-1$. For $y\in V_\R\otimes\mathfrak m$ we have
\[
 A_y^N=0,\qquad
 k(y)=\sum_{j=0}^{N-1}(-A_y)^j B P_y k(y).
\]
Thus the equations~$P_y k(y)=0$ and~$k(y)=0$ define the same functor in these coordinates. The identity in the common parameters gives the required natural isomorphism with the prescribed derivative. Condition~(1) implies~(2) by naturality under reduction.

Suppose the infinitesimal action is nontrivial. Choose~$\xi\in\ka$ acting nontrivially on~$V$. Write its distinct eigenvalues as $i\lambda_a$ for $1\le a\le d$ with $\lambda_a\in\R$. They are constant since $\xi$ is parallel. The orthogonal projectors $e_a$ onto $\ker(\xi-i\lambda_a)$ are polynomials in~$\xi$, commute with the fields and preserve the gluing. The decomposition into blocks~$e_a\mathcal A e_b$ is orthogonal and preserved by~$D,D^*$, hence also by harmonic projection. There is a nonzero~$y\in e_a V e_b$ for some~$a\ne b$ with~$\rho(\xi)y=i\lambda y$, where $\lambda=\lambda_b-\lambda_a\ne0$. Block multiplication gives~$y^2=0$. The displacement~$\epsilon y$ therefore solves complex curvature to every order. Its second-order real moment obstruction, independent of the second coefficient of any lift, pairs with~$\xi$ as
\[
 \tfrac12\Omega_0(\rho(\xi)y,y)=\lambda\norm y^2\ne0 .
\]
This follows from~\eqref{3-eq:momentnormal} since~$d\varphi_0=1$ and the moment has no linear term. The marked action does not change first order. This contradicts~(2) and proves the result.
\end{proof}

\begin{example}\label{3-ex:jump}
Take the surface and involution of Example~\ref{3-ex:root}, the trivial rank-two bundle with zero field and~$T=\operatorname{diag}(1,-1)$ in the constant frame. The flat unitary gluing realizes this triple. On the surface the first cohomology of the pair complex vanishes, since~$H^1(S,\OO_S)=H^0(S,K)=0$ by the cohomology of the projective line and the product formula~\cite[Tags 01XT, 0BEC]{Stacks}. Hence~$Z^1=0$. Downstairs~$Z^0$ is the diagonal algebra, so the test holds. On the double cover the return is the identity, and~$Z^0$ is the full matrix algebra. The test fails there, for instance in the time direction~$\tau e_{12}$ where $e_{ij}$ denotes the matrix with entry $1$ in position $(i,j)$ and zeros elsewhere. This direction is absent from the deck invariants, in agreement with Proposition~\ref{3-thm:finite}.
\end{example}

\begin{example}\label{3-ex:infinite}
Let~$C$ be an elliptic curve, $S=C\times C$ with a flat product polarization, and
\[
 f(a,b)=(a+p,-b)
\]
for a nontorsion point~$p\in C$. This holomorphic isometry has infinite order. On the trivial bundle of rank two take~$\Phi=0$ and~$T=\operatorname{diag}(1,\lambda)$ for~$\lambda\in\C^\times$ with~$\lambda\ne1$. These triples satisfy the metric condition by Proposition~\ref{3-thm:real}. Their algebra~$Z^0$ is always diagonal. Let $P$ be the spectral sheaf of this pair on $X$ as in Section~\ref{scope:transport}. Write~$\alpha,\beta$ for the translation-invariant holomorphic one-forms from the respective factors, each nonzero. Then
\[
 \Ext_X^1(P,P)=
 \operatorname{Mat}_2(\C)\otimes
 \operatorname{span}_{\C}\{\bar\alpha,\bar\beta,\alpha\wedge\beta\}.
\]
Indeed, the differential of the surface complex is just~$\bp$. In the flat frame the harmonic coefficients are constant since the Dolbeault Laplacian acts by a scalar multiple of the ordinary Laplacian. Pullback on the three forms has signs~$+,-,-$. The two off-diagonal matrix units acquire factors~$\lambda,\lambda^{-1}$ from conjugation by~$T^{-1}$. Thus for~$\lambda\ne-1$ only diagonal multiples of~$\bar\alpha$ remain in~$Z^1$ and the test holds. For~$\lambda=-1$ the class~$e_{12}\bar\beta$ survives and the two actions of~$e_{11}$ on it differ. In the flat unitary solution for this value of~$\lambda$ the same form represents the square-zero direction obstructed by the real moment equation. Indeed~$\xi=i e_{22}$ acts on this class~$y$ by~$[y,\xi]=iy$, so its moment obstruction pairs with~$\xi$ as~$\norm y^2$. The dimension of~$Z^1$ jumps from two to six. In this frame the two eigenvalues of~$T$ stay distinct throughout.
\end{example}

The two examples separate the roles of the endomorphisms and the extensions. The spectral calculation in the last example uses the action on differential forms as well as the matrix of transport. This dependence on the geometry of~$f$ is already visible in the second-order lifting problem.

\section{Spectral deformations on a product}\label{ch:9}
\label{scope:period}
Specialize to~$f=\id$, so~$M=M_{\id}=S\times(\R/L\Z)$. We allow the full unitary group in rank~$r\ge1$, with the trace and determinant unconstrained. At a solution the complex holonomy~$T$ is semisimple, that is, fibrewise diagonalizable over $\C$. Its eigenbundles $E_\lambda=\ker(T-\lambda\id)$ isolate the directions that contribute to the local equations. We will express the spectral obstruction using one potential and the stabilizer action, then calculate the correction to the real moment equation in these same coordinates.

\subsection{Holonomy and stability}\label{2-sec:cut}\label{2-sec:metric}

For a Hermitian bundle $E$ write $\uu(E)=\{\xi\in\End E:\xi^\dagger=-\xi\}$. By Lemma~\ref{lem:energy}, even on a closed oriented Riemannian four-manifold, a solution on the product is given by slice data $(a,B,h)$ satisfying
\begin{equation}\label{2-eq:stationary}
d_a^*B=0\,,\qquad F_a^+=Q(B)\,,\qquad h^*a=a\,,\qquad h^*B=B\,.
\end{equation}
Here $h:E\to E$ is the positive unitary holonomy on the time-zero bundle, with $h^*\nabla_a=h^{-1}\nabla_a h$ and~$h^*B=h^{-1}Bh$. Slice isomorphisms preserve the fields and intertwine the two holonomies.

Return to the projective surface~$S$. In this section $H$ denotes a polarization. Take $H$ ample with~$c_1(H)=[\omega]$, and put~$\vol=\omega^2/2$ and~$K=K_S$. For a triple of the unrestricted problem the two operators now satisfy
\begin{equation}\label{2-eq:triple}
\Phi\colon E\longrightarrow E\otimes K\,,\qquad
T\colon E\xrightarrow{\ \sim\ } E\,,\qquad
(T\otimes1)\Phi=\Phi T\,.
\end{equation}
Stability requires $\mu(A)<\mu(E)$ for each saturated $A\subset E$ such that
\[
 0<\operatorname{rk}A<r,\quad \Phi(A)\subset A\otimes K,\quad T(A)\subset A.
\]
The last inclusion implies equality since the characteristic polynomial of $T$ has constant coefficients and nonzero constant term, so $T^{-1}$ is a polynomial in $T$. A polystable triple is a direct sum of stable triples of equal slope. Write $\Lambda=\Lambda_\omega$. For a solution put $x=\Lambda B/2$ at time zero. Then
\begin{equation}\label{2-eq:dictionary}
\Phi=B^{2,0}/\sqrt2\,,\qquad B=x\omega+\sqrt2(\Phi-\Phi^\dagger)\,,\qquad T=h\exp(iLx)\,.
\end{equation}
\begin{cor}\label{2-thm:class}
For~$S,H,\omega,L,r$ as above, restriction to~$t=0$ with holomorphic structure~$\bp_a=\nabla_a^{0,1}$ and the assignments~\eqref{2-eq:dictionary} give a bijection
\begin{equation*}
\frac{\{\text{solutions of~\eqref{3-eq:hw} on~$M$}\}}{\text{unitary isomorphism}}
\ \longleftrightarrow\
\frac{\{\text{polystable triples~\eqref{2-eq:triple} of degree zero on~$S$}\}}{\text{algebraic isomorphism}}\,.
\end{equation*}
Every such~$T$ is semisimple. On its eigenbundle of eigenvalue~$\lambda$, the operators~$h$ and~$x$ act by~$\lambda/|\lambda|$ and~$-i\log|\lambda|/L$, respectively.
\end{cor}
\begin{proof}
A stable triple of degree zero has only scalar endomorphisms. Indeed, as for the stable pairs in the proof of Lemma~\ref{lem:metric}, a map between two stable triples of slope zero with kernel of intermediate rank would have image of positive degree. Its saturation is invariant under both arrows by clearing denominators. Stability or the determinant in full rank rules this out. A nonzero map is therefore injective, has full rank by stability of the target and has nowhere vanishing determinant by ampleness and degree zero. Subtracting an eigenvalue at one point proves the assertion for endomorphisms.

In particular~$T$ itself is scalar on a stable triple, so the pair is stable. Conversely a stable pair with scalar nonzero~$T$ is a stable triple. Thus polystability at degree zero means precisely that the pair is polystable and each multiplicity matrix is diagonalizable, by splitting the multiplicity spaces into eigenlines. These are the length-one return matrices of Proposition~\ref{3-thm:real}. Its bijection applies and the unitary and positive factors of~$T$ give
\begin{equation}\label{2-eq:polar}
h|_{E_\lambda}=\frac{\lambda}{|\lambda|}\id\,,\qquad
x|_{E_\lambda}=-\frac{i}{L}\log|\lambda|\,\id\,.
\end{equation}
\end{proof}

\paragraph{The metric and its linearization.}
We record two consequences for the local equations. First, write~$m(a,\Phi)=i\Lambda F_a+[\Phi,\Phi^\dagger]_K$ as in~\eqref{3-eq:k}. The stationary equations split even at the level of their real tangent kernels. Compare the integrated formula of Bleher~\cite[Def.~2.1, Lem.~2.2]{Ble}.

\begin{lem}\label{2-lem:split}
For unitary~$a$ and self-dual~$B$ on~$S$, the first two equations of~\eqref{2-eq:stationary} are equivalent to
\begin{equation}\label{2-eq:split}
F_a^{0,2}=0\,,\quad \bp_a\Phi=0\,,\quad m(a,\Phi)=0\,,\quad
d_ax=0\,,\quad [x,\Phi]=0\,,
\end{equation}
with~$x,\Phi$ as in~\eqref{2-eq:dictionary}. At a solution, the two systems also have the same kernel after real linearization.
\end{lem}
\begin{proof}
In the coframe of~\eqref{2-eq:cyclic} adapted to~$\omega_1=\omega$, put~$\theta=(\omega_2+i\omega_3)/2$ and~$\Phi=p\theta$. Then~$Q(B)^{0,2}=-i[x,\Phi^\dagger]/\sqrt2$ and~$\Lambda Q(B)=i[p,p^\dagger]$. Besides $m=0$ the equations are $C=D=0$ for the residual forms
\begin{equation*}
C=F_a^{0,2}+\tfrac{i}{\sqrt2}[x,\Phi^\dagger]\,,\qquad
D=\bp_a\Phi+\tfrac1{\sqrt2}\partial_a x\wedge\omega\,.
\end{equation*}
Indeed~$\sqrt2D$ is the~$(2,1)$ part of~$d_aB$, and the conjugate equations follow by skew-adjointness. Let $*$ be the complex-linear Hodge star and write $F_a^{0,2}=f_0\bar\theta$. For the Hermitian~$L^2$ product, Stokes' theorem applied to~$\tr((\bp_a\Phi)x)$ and~$*(\xi\wedge\omega)=i\xi$ on~$(0,1)$-forms give
\begin{align*}
\pair{\bp_a\Phi}{\partial_a x\wedge\omega}
&=-i\int_S\tr(\bp_a\Phi\wedge\bp_a x)
=-i\int_S\tr([F_a^{0,2},\Phi]x)\\
&=i\int_S\tr(f_0[x,p])\,\vol
=-\pair{F_a^{0,2}}{i[x,\Phi^\dagger]}\,.
\end{align*}
Thus the mixed terms cancel and
\begin{equation}\label{2-eq:squares}
\norm C^2+\norm D^2
=\norm{F_a^{0,2}}^2+\norm{\bp_a\Phi}^2
+\tfrac12\norm{[x,\Phi^\dagger]}^2+\tfrac12\norm{\partial_a x}^2\,,
\end{equation}
since wedging a one-form with~$\omega$ is isometric. Taking adjoints exchanges $\partial_a x$ with $-\bp_a x$ and $[x,\Phi^\dagger]$ with $[x,\Phi]$. This proves the assertion about ordinary zeros. To compare kernels, vary $(a,B)$ through a zero along any smooth path. For every term $\|u(t)\|^2$ in~\eqref{2-eq:squares}, the coefficient of $t^2$ is $\|\dot u(0)\|^2$. Thus $\dot C(0)=\dot D(0)=0$ is equivalent to vanishing of the four derivatives on the right. Both systems also impose $\dot m(0)=0$.
\end{proof}

Second, the adjoint of a holomorphic symmetry is again a symmetry in the solution metric.

Let~$\Psi=(\Psi_j)_{1\leq j\leq n}$ be holomorphic endomorphisms twisted by Hermitian holomorphic lines~$N_j$, so~$\Psi_j\colon E\to E\otimes N_j$. Let~$a$ be the Chern connection of a Hermitian metric on the holomorphic bundle~$E$. Write $\Omega^0(V)=\Gamma(S,V)$ for smooth sections. A subscript $N_j$ contracts the line factors. For instance, if $\Psi_j=p_j\theta_j$ and $\psi_j=q_j\theta_j$ in a unit frame of $N_j$, then $[\Psi_j^\dagger,\psi_j]_{N_j}=[p_j^\dagger,q_j]$. Use the following operator and its complex~$L^2$ adjoint.
\begin{align*}
R_\Psi\colon \Omega^0(\End E)&\longrightarrow
\Omega^{0,1}(\End E)\oplus\bigoplus_{j=1}^n\Omega^0(\End E\otimes N_j)\,,\\
R_\Psi u&=(\bp_a u,([\Psi_j,u])_j)\,,\\
R_\Psi^*(\alpha,(\psi_j)_j)&=\bp_a^*\alpha+\sum_{j=1}^n[\Psi_j^\dagger,\psi_j]_{N_j}\,.
\end{align*}
\begin{lem}\label{2-lem:metric}
Suppose~$m_\Psi=i\Lambda F_a+\sum_{j=1}^n[\Psi_j,\Psi_j^\dagger]_{N_j}=0$. Then~$R_\Psi^*R_\Psi$ preserves skew-Hermitian sections. Every~$u\in\ker R_\Psi$ is parallel, and~$u^\dagger\in\ker R_\Psi$.
\end{lem}
\begin{proof}
Write a unitary connection variation as~$\alpha-\alpha^\dagger$, with~$\alpha$ of type~$(0,1)$, and a field variation as~$(\psi_j)_j$. The K\"ahler identity~$[\Lambda,\partial_a]=i\bp_a^*$ on the Chern bundle~$\End E$ \cite[VII, Thm.~1.1, p.~329]{Dem} gives
\begin{equation}\label{2-eq:momentdiff}
\delta m_\Psi=-(w+w^\dagger)\,,\qquad w=R_\Psi^*(\alpha,(\psi_j)_j)\,.
\end{equation}
Indeed~$i\Lambda\partial_a\alpha=-\bp_a^*\alpha$ and the other curvature term is its adjoint. Differentiating each commutator gives the two remaining adjoint terms. For~$\xi^\dagger=-\xi$ the variation~$R_\Psi\xi$ is an infinitesimal unitary change of frame and preserves~$m_\Psi=0$. This proves the first assertion. By complex linearity, $R_\Psi^*R_\Psi$ commutes with adjunction. Its kernel equals~$\ker R_\Psi$ since~$\pair{R_\Psi^*R_\Psi u}{u}=\norm{R_\Psi u}^2$. Thus~$\bp_a u=\bp_a u^\dagger=0$, and the second equality also gives~$\partial_a u=0$.
\end{proof}

For comparison, in degree zero the twisted quiver theorem~\cite[(2.2), Def.~2.5, Rem.~2.6(iii), Thm.~3.1]{AG} gives polystability exactly when some Hermitian metric satisfies
\begin{equation}\label{2-eq:two}
i\Lambda F_a+[\Phi,\Phi^\dagger]_K+[T,T^\dagger]=0\,.
\end{equation}
Use one vertex of weight one, parameter zero and loops with twists~$K^{-1},\OO_S$ in the dual canonical and unit metrics. The degree normalization in~\cite[\S2.3]{AG} leaves the zero condition unchanged. The saturated invariant subsheaves are those of~\eqref{2-eq:triple} by coherent comparison~\cite[Prop.~10(a), \S12, Thms.~1--3, Prop.~18]{Serre}. The metric is unique up to triple automorphisms. Since~$T\in\ker R_{(\Phi,T)}$, Lemma~\ref{2-lem:metric} gives parallelism and normality, recovering~$m=0$ and the orthogonal splitting in~\eqref{2-eq:polar}.

\subsection{The spectral algebra}\label{2-sec:ext}

Let $\pi:Y=\operatorname{Tot}_S(K)\times\GG_m\to S$ be the projection. Write $t'$ for the multiplicative coordinate denoted by $z$ in Section~\ref{3-sec:loops}. Here $z$ is the tautological section of $\pi^*K$, so $z(p,\vartheta,t')=\vartheta\in K_p$. The spectral sheaf $\FF$ of~\eqref{2-eq:triple} corresponds to the module $\pi_*\FF=E$ over~$(\operatorname{Sym}K^{-1})[t',t'^{-1}]$ with actions
\[
 \zeta\cdot v=(1\otimes\zeta)\Phi(v),\quad
 (t')^a\cdot v=T^av\qquad(\zeta\in K^{-1},\ a\in\Z,\ v\in E)
\]
on local sections. This is the affine equivalence~\cite[Tag 01SB]{Stacks}. The image algebra in~$\End E$ is finite over the Noetherian base, so the support is finite over~$S$. Conversely every coherent sheaf whose support is finite over~$S$ and whose pushforward is a rank~$r$ bundle gives a triple before any stability test. We use~$\Ext_Y^j(\FF,\FF)=H^j(R\operatorname{Hom}_Y(\FF,\FF))$.

For a semisimple~$T$ write~$\Sigma\subset\C^\times$ for its set of eigenvalues. The characteristic polynomial has constant coefficients by compactness and connectedness. Its distinct roots give projectors
\begin{equation*}
P_\lambda=\prod_{\mu\in\Sigma\setminus\{\lambda\}}
\frac{T-\mu\id}{\lambda-\mu}\,,\qquad E_\lambda=P_\lambda E\,,\qquad
\Phi_\lambda=\Phi|_{E_\lambda}\,.
\end{equation*}
These are algebraic subbundles by idempotency. For each~$\lambda\in\Sigma$ define the two-term complex in degrees zero and one
\begin{equation*}
\mathcal C_\lambda=
\bigl[\End E_\lambda\xrightarrow{[\Phi_\lambda,\,\cdot\,]}
\End E_\lambda\otimes K\bigr]\,.
\end{equation*}
Write~$\HH^j$ for hypercohomology, i.e. degree~$j$ cohomology after derived global sections, and put~$V^j=\bigoplus_{\lambda\in\Sigma}\HH^j(S,\mathcal C_\lambda)$, with~$V^j=0$ for~$j<0$.

\begin{prop}\label{2-prop:ext}
For any triple~\eqref{2-eq:triple} with semisimple~$T$ and its spectral sheaf~$\FF$, there are complex-linear isomorphisms
\begin{equation}\label{2-eq:ext}
\Ext^j_Y(\FF,\FF)\simeq V^j\oplus V^{j-1}\,,\qquad j\geq0\,.
\end{equation}
In degree one the two summands record deformations of the pairs on the eigenbundles and variations of~$T$ within those bundles, respectively.
\end{prop}
\begin{proof}
The one-coordinate resolution for a Higgs pair appears in Tanaka--Thomas~\cite[Props.~2.2, 2.11, 2.14]{TT}. We use tautological coordinate minus field, and add the invertible coordinate. Write~$P=\pi^*E$, $P'=\pi^*(E\otimes K^{-1})$, and set
\begin{equation*}
U=z-\pi^*\Phi\colon P'\longrightarrow P\,,\qquad W=t'-\pi^*T
\end{equation*}
where~$W$ acts on either bundle. The commuting actions yield a resolution
\begin{equation}\label{2-eq:koszul}
0\longrightarrow P'\xrightarrow{(-W,U)^{\mathsf t}}P'\oplus P
\xrightarrow{(U,W)}P\longrightarrow\FF\longrightarrow0\,.
\end{equation}
Indeed, on an affine trivialization, multiplication by~$z-\Phi$ is injective by comparison of highest powers of~$z$. Division by this monic matrix polynomial identifies the cokernel with~$E[t',t'^{-1}]$, in local module notation. There~$W$ is injective by the highest Laurent power, and its cokernel is~$E$ by evaluation at~$T$, using its inverse for negative powers. If~$Uu+Wv=0$, reduction modulo~$U$ thus gives~$v=Uw$. Then~$u=-Ww$ by injectivity. This proves exactness.

Apply sheaf Hom into~$\FF$ and push to~$S$. The resolution is locally free, and the projection is affine. Thus hypercohomology on~$S$ computes global Ext, as one also sees using a finite affine cover with affine intersections and its inverse image~\cite[Tag 01XB]{Stacks}. Write $P^\bullet$ for the resolving complex in~\eqref{2-eq:koszul} in degrees $-2,-1,0$, $d_P$ for its differential and $D_E=\End E$. Order the exterior generators by $(z,t')$. In the following display we use the differential given by precomposition with the resolution differential. To identify this convention with the internal Hom convention $d_{\rm Hom}(u)=(-1)^{j+1}u\,d_P$ in degree $j$, multiply the degree-$j$ term by $(-1)^{j(j+1)/2}$. The resulting complex in the precomposition convention is
\begin{equation}\label{2-eq:complex}
D_E\xrightarrow{d_0}(D_E\otimes K)\oplus D_E\xrightarrow{d_1}D_E\otimes K\,,
\qquad
\begin{aligned}
d_0u&=([\Phi,u],[T,u])\,,\\
d_1(\psi,b)&=[\Phi,b]-[T,\psi]\,.
\end{aligned}
\end{equation}
On the block $\mathcal Hom(E_\lambda,E_\mu)$ for $\lambda,\mu\in\Sigma$ the action~$[T,\cdot]$ is multiplication by~$\delta=\mu-\lambda$. Let $d$ be the differential of~\eqref{2-eq:complex}. When $\delta\neq0$, set $\mathsf h(\psi,b)=b/\delta$ and $\mathsf h(c)=(-c/\delta,0)$ in degrees one and two, and set $\mathsf h=0$ in degree zero. Then $d\mathsf h+\mathsf h d=1$. When~$\delta=0$, the first copy of $\mathcal C_\lambda$ ends in the $\psi$ component and the second runs from $b$ to the last term. Its differential is $[\Phi_\lambda,-]$. Multiplying the last term by $-1$ identifies this second complex with $\mathcal C_\lambda[-1]$. This gives~\eqref{2-eq:ext}.

To identify the first variation, apply Serre's comparison on the projective base~$S$ term by term in~\eqref{2-eq:complex}, then use the finite filtration by complex degree. Resolve the resulting holomorphic bundles by their Dolbeault complexes~\cite[V, (11.7)]{Dem}. In Dolbeault degree~$q$ use the total differential~$\bp+(-1)^q d$, where~$\bp$ is the induced bundle operator. A degree-one cocycle~$(\alpha,\psi,b)$ consists of a~$(0,1)$-form in~$D_E$ and sections of~$D_E\otimes K$ and~$D_E$, respectively, satisfying
\begin{equation}\label{2-eq:cocycle}
\begin{aligned}
\bp\alpha&=0\,,& \bp\psi+[\alpha,\Phi]&=0\,,\\
\bp b+[\alpha,T]&=0\,,& [\Phi,b]+[\psi,T]&=0\,.
\end{aligned}
\end{equation}
A boundary has the form~$(\bp u,[\Phi,u],[T,u])$. These formulas describe the first variations of~$(\bp,\Phi,T)$ modulo infinitesimal changes of frame. More concretely, push a self-extension of~$\FF$ to~$S$ and split the resulting extension of bundles smoothly. In this splitting each of the three operators has two identical diagonal entries and one upper off-diagonal entry. Those entries are~$\alpha,\psi,b$. Integrability, holomorphicity and commutation give precisely~\eqref{2-eq:cocycle}. Changing the splitting adds a boundary. Conversely these triangular operators reconstruct the extension, since the diagonal automorphism is invertible. On the diagonal eigenblocks~$b$ is a holomorphic endomorphism commuting with~$\Phi_\lambda$. This identifies its class in~$V^0$.
\end{proof}

At a solution let~$V=V^1$, so~$V$ now denotes only the pair part of the deformation space. Fix the stationary data $(a_0,B_{\rm base},h)$ of this solution. Let $\bp_0=\bp_{a_0}$ and denote the corresponding fields of~\eqref{2-eq:dictionary} by $\Phi_0,T_0,x_0$. Equivalently, with~$\alpha$ an endomorphism-valued~$(0,1)$-form, $\psi$ a section of~$\End E\otimes K$ and~$\xi$ a section of~$\End E$, all smooth and block diagonal, we have
\begin{equation}\label{2-eq:defV}
 V=\frac{\{(\alpha,\psi)\mid\bp_0\alpha=0,\quad \bp_0\psi+[\alpha,\Phi_0]=0\}}
 {\{(\bp_0\xi,[\Phi_0,\xi])\}}\,.
\end{equation}
Hereafter represent~$V$ by pairs $w=(\alpha,\psi)$ orthogonal to this denominator in the Hermitian $L^2$ product. In the cut frame the unitary stabilizer is
\[
 K_0=\{k\in\Gamma(\mathrm U(E)):d_{a_0}k=0,\ [B_{\rm base},k]=0,\ kh=hk\}.
\]
Every $k\in K_0$ commutes with $T_0$ by~\eqref{2-eq:dictionary}. It acts on both components by pullback $w\mapsto k^{-1}wk$.

\begin{prop}\label{2-prop:dga}
For semisimple~$T$ choose a finite ordered affine cover of $S$. Write $\operatorname{Tot}\check C^\bullet$ for its total \v Cech complex, with the internal differential multiplied by $(-1)^q$ in \v Cech degree $q$. A differential graded algebra model for~$R\operatorname{Hom}_Y(\FF,\FF)$ is
\begin{equation}\label{2-eq:dga}
 \prod_{\lambda\in\Sigma}
 \operatorname{Tot}\check C^\bullet(S,\mathcal C_\lambda)
       \otimes_\C\Lambda^\bullet(\C e)\,,
 \qquad |e|=1\,,\quad de=0\,.
\end{equation}
The tensor factor applies to each block. Use the ordered cup product and the graded tensor sign. Thus $(a\otimes e^p)(b\otimes e^q)=(-1)^{p|b|}ab\otimes e^{p+q}$ for homogeneous cochains, with $e^2=0$. The product on $\mathcal C_\lambda$ is composition with exterior multiplication in $\Lambda^\bullet K$. At a solution~$V^1=V$ and
\begin{equation}\label{2-eq:obspace}
 \Ext^2_Y(\FF,\FF)\simeq V^\vee\oplus V
\end{equation}
equivariantly for the stabilizer.
\end{prop}
\begin{proof}
Put~$N=K\oplus\OO_S$. Then $P^{-j}=\pi^*(E\otimes\Lambda^j N^\vee)$ for $0\le j\le2$. In local frames~$e_1,e_2$ of the two lines with~$e_2=1$, write $z=z_1e_1$, $\Phi=\Phi_1 e_1$, $z_2=t'$ and $\Phi_2=T$. For $i=1,2$ let $\iota_i$ contract by $e_i$. Then $d_P=\sum_{i=1}^2(z_i-\Phi_i)\iota_i$. Give~$D_E\otimes\Lambda^\bullet N$ the differential~$d(a\eta)=\sum_{i=1}^2[\Phi_i,a]e_i\wedge\eta$. There is a morphism of differential graded algebras to~$\pi_*\mathcal{E}nd^\bullet(P^\bullet)$ given by
\begin{equation*}
 a\,e_{i_1}\wedge\cdots\wedge e_{i_j}\longmapsto
 (-1)^j\pi^*a\,\iota_{i_1}\cdots\iota_{i_j}\,.
\end{equation*}
Contractions anticommute, and the coordinate terms cancel in the graded commutator with the differential. These formulas are independent of the frames. Postcomposition with~$P^\bullet\to\FF$ gives an isomorphism of complexes to~$\pi_*\mathcal{H}om^\bullet(P^\bullet,\FF)$, since the evaluation in degree~$j$ is the usual duality times~$(-1)^{j(j+1)/2}$ with the internal Hom differential. Postcomposition itself is a quasi-isomorphism by local freeness, boundedness and affineness. Thus the algebra morphism is a quasi-isomorphism. The inclusion of the diagonal subalgebra is another one by the contraction after~\eqref{2-eq:complex}. Its second exterior generator is~$e$ in~\eqref{2-eq:dga}.

The ordered \v Cech product computes derived composition by Lemma~\ref{lem:cech-algebra}, applied to~$P^\bullet$ on~$Y$ with the inverse image cover. The projection is affine, so all these opens and their finite intersections are affine. The cup sign is~$(-1)^{ij}$ for internal degree~$i$ passing \v Cech degree~$j$.

In each~$\mathcal C_\lambda$, trace of the product in internal degree one pairs the two bundles perfectly into~$K$. The differential is compatible since a commutator has trace zero. After Dolbeault resolution, integration gives a perfect pairing in complementary total degrees summing to three. Indeed filter by internal degree. On the first page this is ordinary bundle Serre duality~\cite[VI, (7.3)]{Dem}. The differentials are adjoint up to sign by the product rule and Stokes' theorem, so the pairing stays perfect on cohomology and hence on the finite filtered spaces. This identifies~$V^2$ with~$V^\vee$ and gives~\eqref{2-eq:obspace} by~\eqref{2-eq:ext}. All pairings respect conjugation by the stabilizer.
\end{proof}

\subsection{Reduction to constant blocks}\label{2-sec:linear}\label{2-sec:nonlinear}

We use the real gauge complex in degrees~$0,1,2$ with all skew-Hermitian coefficients. Its first map differentiates pullback and its second differentiates~\eqref{eq:hw}. The invertible change of equation in Proposition~\ref{3-thm:real} identifies the cohomology with that in~\eqref{3-eq:hodge}, where~$H^0_{\HW}=\ka=\operatorname{Lie}K_0$. We will need precise representatives for the nonlinear reduction. Joyce, Tanaka and Upmeier~\cite[\S4.2.7, before (4.9)]{JTU} work up to order-zero terms for orientations. Those terms and the gluing matter here.

Fix the base solution in the cut frame with gluing~$h$ and $z_0=(a_0,B_{\rm base})$. On the slice let~$\mathcal U=\Omega^0(\uu(E))$ and~$\mathcal V=\Omega^1(\uu(E))\oplus\Omega^2_+(\uu(E))$. For~$z=(a,B)$ write~$d_z\xi=(d_a\xi,[B,\xi])$, $X(z)=(d_a^*B,2(F_a^+-Q(B)))$ and put~$d=d_{z_0}$, $J=dX_{z_0}$ at the base pair~$z_0$. Give~$\mathcal V$ weights~$1,1/2$ and the temporal connection variation~$c$ weight one. By Lemma~\ref{lem:energy}, $J^*=J$ and~$Jd=0$. With $P_h U=\{v\in C^\infty(\R,U):v(t+L)=h^*v(t)\}$ for $U=\mathcal U,\mathcal V$, the complex for spatial and temporal variations~$(v,c)$ is
\begin{equation}\label{2-eq:paths}
P_h\mathcal U\xrightarrow{G}P_h\mathcal V\oplus P_h\mathcal U
\xrightarrow{P}P_h\mathcal V\,,\qquad
G\xi=(d\xi,\dot\xi)\,,\quad P(v,c)=\dot v-dc-Jv\,.
\end{equation}
\begin{lem}\label{2-lem:time}
For the complex~\eqref{2-eq:paths}, put $U^h=\ker(h^*-\id|_U)$ on each invariant space~$U$. Put~$\mathcal N=(\ker J\cap\ker d^*)^h$. There are identifications by constant representatives
\begin{equation}\label{2-eq:time}
H^0_{\HW}=(\ker d)^h=\ka\,,\qquad
H^1_{\HW}\simeq\mathcal N\oplus\ka\,,\qquad
H^2_{\HW}\simeq\mathcal N\,.
\end{equation}
\end{lem}
\begin{proof}
The real symbol and norm identities in the proof of Lemma~\ref{lem:time} for~\eqref{eq:lin} apply to all skew coefficients. They use only~$J^*=J$, $Jd=0$, the unitary twist and the principal symbol, unchanged on adjoining scalar endomorphisms. In particular~$(P,G^*)$ is elliptic. Now~$G^*G$ is inverted only on~$(\ker G)^\perp$, using elliptic decomposition~\cite[VI, (2.3)--(2.4)]{Dem}. This puts each class in~$\ker G^*$ uniquely and keeps the full image of~$P$ since~$PG=0$. The symbol of~$P$ is surjective by the augmented symbol calculation, so~$PP^*$ is elliptic and~$\ker P^*$ represents the cokernel. The norm identities force~$\dot v=Jv=d^*v=\dot c=dc=0$ on the kernel in the slice and~$\dot v=Jv=d^*v=0$ on the cokernel. Conversely these conditions suffice. The constant temporal parameters now contribute~$(\ker d)^h=\ka$.
\end{proof}

Put~$\mathfrak g=\ka\otimes_\R\C$ and~$R=R_{(\Phi_0)}$ at the base Chern connection, so $R\xi=(\bp_0\xi,[\Phi_0,\xi])$. In the following slice calculations $s$ denotes a scalar variation and the equation map will be denoted by $F$. For a slice variation~$(\gamma,\beta)$ put~$w=(\gamma^{0,1},\beta^{2,0}/\sqrt2)$ and~$s=\Lambda\beta/2$. The squared norm is~$2\norm w^2+\norm s^2$ and~$d\xi$ has coordinates~$(R\xi,[x_0,\xi])$.

\begin{lem}\label{2-lem:slice}
There are isomorphisms of real and complex vector spaces, respectively,
\begin{equation}\label{2-eq:slice}
\mathcal N\simeq (V^1)_{\R}\oplus\ka\,,\qquad
\ka\otimes_{\R}\C\simeq V^0\,.
\end{equation}
The first map takes~$(w,s)$ to~$([w],s)$ and the second extends inclusion.
\end{lem}
\begin{proof}
The action on the surface spectral endomorphisms sends~$a$ to~$T_0^{-1}aT_0$. In the surface model of Proposition~\ref{3-prop:trace} it acts on the block from~$E_\lambda$ to~$E_\mu$ by~$\lambda/\mu$. Thus the fixed group $Z^j$ of Section~\ref{scope:transport} identifies with $V^j$ in every degree. In particular~$V^0=\mathfrak g$ by Lemma~\ref{3-lem:fixed} and~\eqref{3-eq:hodge}. On the blocks this identifies~$\ker R$ with~$\mathfrak g$ by Lemma~\ref{2-lem:metric} and~\eqref{2-eq:polar}.

Take an orthogonal representative~$w$ of a class in~$V^1$ and any~$s\in\ka$. Such representatives exist by elliptic splitting for~$R^*R$ on the blocks. By Lemma~\ref{2-lem:split}, $J(w,s)=0$ amounts to the first row of~\eqref{2-eq:cocycle} and
\begin{equation}\label{2-eq:linear-pair}
R^*w+(R^*w)^\dagger=0\,,\qquad Rs=[x_0,w]\,.
\end{equation}
These are the derivatives of~$m=0$ and~$R_{(\Phi)}x=0$ by~\eqref{2-eq:momentdiff}. Both hold since~$R^*w=0$, $Rs=0$ and~$x_0$ is scalar on each block. We also have~$d^*(w,s)=0$ since~$[x_0,s]=0$. The resulting constant variation is fixed by~$h$, giving an injection~$(V^1)_\R\oplus\ka\to\mathcal N$. It is onto by dimensions. Indeed Lemma~\ref{3-lem:fixed} identifies the mixed harmonic space of Section~\ref{3-sec:hodge} as $H^1=V^1\oplus\sqrt2\,\dd t\,V^0$, and~\eqref{3-eq:hodge} and~\eqref{2-eq:time} give~$\dim_\R\mathcal N+\dim_\R\ka=2\dim_\C V^1+2\dim_\R\ka$.
\end{proof}

\begin{cor}\label{2-thm:inf}
At every solution in Corollary~\ref{2-thm:class}, first variation of the slice holomorphic structure, $\Phi$ and~$T$ induces a real-linear isomorphism
\begin{equation}\label{2-eq:tangent}
H^1_{\HW}\ \xrightarrow{\ \sim\ }\ \Ext^1_Y(\FF,\FF)_{\R}\,.
\end{equation}
Moreover~$\ka\otimes_{\R}\C\simeq\Ext^0_Y(\FF,\FF)$ and
\begin{equation*}
H^2_{\HW}\oplus\ka\simeq\Ext^1_Y(\FF,\FF)_{\R}
\end{equation*}
as real vector spaces. The full real gauge complex and the underlying real complex of derived global endomorphisms are never quasi-isomorphic for~$r\geq1$.
\end{cor}
\begin{proof}
By Lemmas~\ref{2-lem:time} and~\ref{2-lem:slice}, a first-order class has a constant representative specified by~$[w]\in V^1$ and two elements~$s,c\in\ka$. To vary holonomy keep the gluing fixed. Differentiating the transport equation~$\dot g=-\epsilon c g$ with~$g(0)=\id$ gives~$\delta h=-Lhc$. Because~$s,c$ commute with~$x_0$ and~$h$, differentiation of~\eqref{2-eq:dictionary} gives
\begin{equation}\label{2-eq:derivative}
b=\delta T=LT(-c+i s)\,.
\end{equation}
Thus~$(\alpha,\psi,b)$ satisfies~\eqref{2-eq:cocycle}. A change of representative by~$G\xi$ induces the boundary defined by~$\xi(0)$, since transport around the circle transforms by conjugation at the initial point. The formula therefore computes the stated first variation for every class. As~$L>0$ and~$T$ is invertible on each block, \eqref{2-eq:derivative} identifies~$\ka\oplus\ka$ real-linearly with~$V^0$. Proposition~\ref{2-prop:ext} gives~\eqref{2-eq:tangent} and the degree-zero assertion. Formula~\eqref{2-eq:time} gives the assertion about~$H^2_{\HW}$.

The Dolbeault total degree four of~\eqref{2-eq:complex} consists of~$(0,2)$-forms with values in~$D_E\otimes K$. Integrating the trace of the corresponding~$(2,2)$-form annihilates all boundaries by Stokes' theorem and the trace of a commutator. The value on~$\id_E\vol$ is~$r\int_S\vol>0$. Hence~$\Ext^4_Y(\FF,\FF)\neq0$, whereas the gauge complex ends in degree two.
\end{proof}

\paragraph{The Coulomb slice.}
Use Sobolev orders~$k,k+1,k-1$ for fields, gauges and equations, with integer~$k\ge4$. On the slice at the fixed gluing the equation is
\begin{equation}\label{2-eq:slicefull}
 F(v,c)=\dot v-d_{z_0+v}c-X(z_0+v)=0\,,\qquad
 G^*(v,c)=d^*v-\dot c=0\,.
\end{equation}
For the domain and target of $F$ on the slice set
\[
 \mathcal X_{\rm sl}=\{(v,c)\in H^kP_h(\mathcal V\oplus\mathcal U):d^*v=\dot c\},
 \qquad \mathcal Y_{\rm sl}=H^{k-1}P_h\mathcal V .
\]
Here the Sobolev order counts both spatial and time derivatives. In this formula~$v$ denotes the entire spatial variation. The differential of~$F$ at zero is~$P$ from~\eqref{2-eq:paths}.

The gauge argument of Section~\ref{3-sec:hodge} applies to this slice as well. Indeed~$G^*G$ has an inverse gaining two derivatives on~$\ka^\perp$, so~$(\xi,y)\mapsto G\xi+y$ on this complement and~$\mathcal X_{\rm sl}$ is an isomorphism. The analytic inverse function theorem~\cite[p.~1081]{Whit} and Sobolev multiplication~\cite[Thm.~7.16]{BH} give slice coordinates. Near~$K_0$ every gauge factors into an element of~$K_0$ and an exponential on the complement. Lemma~\ref{lem:compact} rules out additional identifications after shrinking. For marked gauges the inverse Taylor series at the identity suffices. Compare~\cite[Thm.~16]{FM} for a connection and a section.

\begin{prop}\label{2-prop:block}
For $\lambda\in\Sigma$ let $e_\lambda$ be the orthogonal projector $P_\lambda$ computed at~$T_0$. On each path space let~$\Pi$ be the projection given by
\begin{equation*}
 \Pi y=\sum_{\lambda\in\Sigma} e_\lambda
 \left(\frac1L\int_0^L y(t)\,\dd t\right)e_\lambda\,.
\end{equation*}
The equation~\eqref{2-eq:slicefull} on~$\mathcal X_{\rm sl}$ is analytically equivalent, equivariantly for~$K_0$, to its restriction to~$\Pi\mathcal X_{\rm sl}$ with target~$\Pi\mathcal Y_{\rm sl}$, together with the identity equation on~$(1-\Pi)\mathcal Y_{\rm sl}$.
\end{prop}
\begin{proof}
The diagonal blocks are periodic because~$h$ is scalar on each by~\eqref{2-eq:polar}. The projection is bounded on the stated spaces. It intertwines~$G,P$ and their adjoints since~$e_\lambda$ is parallel and commutes with~$B_{\rm base}$, and time derivatives of the diagonal blocks have zero average. Also~$F(\Pi\mathcal X_{\rm sl})\subset\Pi\mathcal Y_{\rm sl}$.

The kernel on the slice and the orthogonal cokernel representatives in $\ker P^*$ lie in the image of~$\Pi$ by Lemmas~\ref{2-lem:time} and~\ref{2-lem:slice}. On~$(\ker P^*)^\perp$ the bounded right inverse~$P^*(PP^*)^{-1}$ has image in the slice since~$G^*P^*=0$. For $b\in(1-\Pi)\mathcal Y_{\rm sl}$ this gives the preimage $(1-\Pi)P^*(PP^*)^{-1}b$. It is unique since $\ker(P|_{\mathcal X_{\rm sl}})\subset\Pi\mathcal X_{\rm sl}$. Thus $P:(1-\Pi)\mathcal X_{\rm sl}\to(1-\Pi)\mathcal Y_{\rm sl}$ is invertible.

For~$y\in\mathcal X_{\rm sl}$ use the coordinates~$(p,r)=(\Pi y,(1-\Pi)F(y))$. The derivative is invertible, and the inverse~$y(p,r)$ satisfies~$y(p,0)=p$ by uniqueness. In these coordinates the equation is
\begin{equation*}
 \bigl(F(p)+A(p,r)r,r\bigr)=0\,,\qquad
 A(p,r)=\int_0^1\partial_2(\Pi F\circ y)(p,\tau r)\,\dd\tau\,.
\end{equation*}
The integral is analytic by local power series. A triangular change of target removes the term~$A(p,r)r$. All operations commute with the stabilizer. Finally the nonlinear terms in the slice equation have order zero. If a solution has order $H^j$, $j\ge k$, the Sobolev product estimate places these terms in $H^j$ and elliptic regularity for $(P,G^*)$ places the solution in $H^{j+1}$. This argument works coefficient by coefficient over any Artin coefficient ring under consideration.
\end{proof}

\paragraph{The exact spatial equations.}
In the remaining construction all sections are constant in time and block diagonal. In particular we restrict $\mathcal U$ to the skew-Hermitian sections on the blocks. Let~$w=(\alpha,\psi)$ be the displacement of the pair, so~$\bp_a=\bp_0+\alpha$ and~$\Phi=\Phi_0+\psi$. Write~$\mathcal W$ for this complex space of displacements, and~$\mathcal U_\C$ for complex endomorphism sections on the blocks. More explicitly, if $\mathcal A=\bigoplus_{\lambda\in\Sigma}\End E_\lambda$, then
\[
 \mathcal W=\Omega^{0,1}(\mathcal A)\oplus\Omega^0(\mathcal A\otimes K),
 \qquad \mathcal U_\C=\Omega^0(\mathcal A).
\]
Define
\begin{equation*}
 R_w\xi=(\bp_a\xi,[\Phi,\xi])\,,\qquad R=R_0\,,\qquad
 s=x-x_0\,,\qquad U=(c-i s)/\sqrt2\in\mathcal U_\C\,.
\end{equation*}
Here $U$ is the increment of the variable in~\eqref{3-eq:variables} from its value $-ix_0/\sqrt2$ in the base temporal frame. Thus $c=(U-U^\dagger)/\sqrt2$ and $s=i(U+U^\dagger)/\sqrt2$. We use uppercase~$U$ for a section and lowercase~$u$ for its finite-dimensional parameter. The scalar $x_0$ is central on each block. With metric weights $(2,1)$ on $(w,s)$ the slice condition for constant variations therefore reads
\[
 0=2\operatorname{Re}\pair{R^*w}{\xi}
 \quad(\xi\in\mathcal U),\qquad\text{equivalently}\quad R^*w=(R^*w)^\dagger .
\] For the moment map we now use $M$ with arguments, reserving the bare $M$ for the product manifold. Set
\begin{equation}\label{2-eq:potential}
 W(w)=\int_S\tr(\Phi\wedge F_a^{0,2})\,,\qquad
 dW_w(\delta w)=\pair{\delta w}{g(w)}\,,\qquad
 M(w,U)=m(a,\Phi)+[U,U^\dagger]\,.
\end{equation}
In particular the potential is the holomorphic polynomial
\[
 W(\alpha,\psi)=
 \int_S\tr\big((\Phi_0+\psi)\wedge(\bp_0\alpha+\alpha\wedge\alpha)\big),
\]
since the base connection is integrable. By~\eqref{eq:realsplit} and its derivation, $g$ is antiholomorphic with zero set~$F_a^{0,2}=\bp_a\Phi=0$, and~$dW_w(R_w U)=0$ by complex gauge invariance. This identity extends by density to~$U$ of order~$k$ since the differential is represented by an order~$k-1$ field.

\begin{lem}\label{2-lem:spatial}
After multiplication by fixed invertible real-linear factors, the equation on the constant blocks is
\begin{equation}\label{2-eq:spatial}
 \mathcal S(w,U)=\bigl(g(w)-R_wU,\ M(w,U)\bigr)=0\,,\qquad R^*w=(R^*w)^\dagger\,.
\end{equation}
In particular~$\norm{g(w)-R_wU}^2=\norm{g(w)}^2+\norm{R_wU}^2$ for ordinary fields.
\end{lem}
\begin{proof}
The weighted gradient is~$(-\sqrt2\,g-iR_w s,-i m)$ by~\eqref{eq:realsplit}, since~$R_w x_0=0$. The infinitesimal pullback by~$c$ gives~$(R_wc,[s,c])$. Using~$[U,U^\dagger]=i[s,c]$, the two outputs of~\eqref{2-eq:slicefull} are therefore~$\sqrt2(g-R_wU)$ and~$iM(w,U)$. The norm identity follows from the preceding orthogonality.
\end{proof}

One can separate the two terms in the first equation on ordinary points. In particular, there~$U$ is a holomorphic endomorphism commuting with~$\Phi$. Apply Lemma~\ref{2-lem:metric} to~$(\Phi,U)$ using~$M(w,U)=0$. It follows that~$U$ is parallel and normal. Thus~$[s,c]=0$ and the actual monodromy variable in Corollary~\ref{2-thm:class} is
\begin{equation}\label{2-eq:exp}
 T=T_0\exp(-\sqrt2 L U)\,.
\end{equation}
Here transport for the constant temporal coefficient is~$h\exp(-Lc)$. We will also use~\eqref{2-eq:exp} as a coordinate on holomorphic deformations, where it makes sense without normality.

\subsection{The potential on eigenbundles}\label{2-sec:complex}

We now reserve~$v$ for a vector of~$V$. For~$\ell\in V^\vee$ define~$\ell^\sharp$ by~$\ell(v)=\pair{v}{\ell^\sharp}$. Write~$\rho(u)v=[v,u]$ for the infinitesimal action, extended complex linearly to~$u\in\mathfrak g$. Let~$A'$ be a local Artin real algebra with residue~$\R$ and maximal ideal~$\mathfrak m$, and put $A'_\C=A'\otimes_\R\C$ with maximal ideal $\mathfrak n=\mathfrak m A'_\C$. Keep~$\mathcal D_{\HW}$ of Theorem~\ref{3-thm:test}. With $Y_{A'_\C}=Y\times\Spec A'_\C$, set
\[
 \mathcal D_Y(A')=
 \big\{(\FF',\iota):\FF'\in\operatorname{Coh}(Y_{A'_\C})
 \text{ flat over }A'_\C,\ 
 \iota:\FF'|_Y\xrightarrow{\sim}\FF\big\}/\!\simeq .
\]
Isomorphisms respect the marking $\iota$. We impose no stability test on nilpotent parameters. Evaluate real analytic germs on~$\mathfrak m$ by their finite Taylor series, using restriction of scalars for complex variables.

The next result compares the equations before taking the residual quotient. Let~$y=(v,u)$ range near zero in~$V\oplus\mathfrak g$. For a holomorphic germ $\varphi$ at $0\in V$ define the map $Z$ and the quadratic form $q$ on its target by
\begin{equation*}
 Z(y)=(d\varphi(v),-\rho(u)v)\in V^\vee\oplus V\,,\qquad
 q(\ell,b)=\operatorname{Re}\ell(b)\,.
\end{equation*}
A negative subspace means a real subspace on which~$q$ is negative definite. The real quadratic form has signature $(2\dim_\C V,2\dim_\C V)$, since
$4q(\ell,b)=\|\ell^\sharp+b\|^2-\|\ell^\sharp-b\|^2$.

\begin{prop}\label{2-thm:local}
For $f=\id$, let $\mathcal D_Y$ record marked flat deformations of the spectral sheaf $\FF$ on $Y$ up to isomorphism, and $\mathcal D_{\HW}$ marked unitary solution classes. At every base point of Corollary~\ref{2-thm:class}, there is a~$K_0$-invariant holomorphic germ~$\varphi$ vanishing to order at least three and a real analytic map~$\nu\colon (V\oplus\mathfrak g,0)\to(i\ka,0)$ vanishing to order at least two. There are real analytic families of real-linear maps
\begin{equation*}
 P_y\colon V^\vee\oplus V\to V\,,\qquad
 B_y\colon V^\vee\oplus V\to i\ka\,,\qquad
 P_0(\ell,b)=\ell^\sharp+b\,,\quad B_0=0\,,
\end{equation*}
with all data equivariant for~$K_0$. Each~$\ker P_y$ is maximal negative and~$q(Z(y))=0$. For $y\in(V\oplus\mathfrak g)_{\R}\otimes_\R\mathfrak m$ the following presentations are natural in~$A'$.
\begin{align}
 \mathcal D_Y(A')&=\{y\mid Z(y)=0\}/\exp(\mathfrak g_{\R}\otimes_\R\mathfrak m)\,,\label{2-eq:extfun}\\
 \mathcal D_{\HW}(A')&=\{y\mid P_y Z(y)=0,\quad \nu(y)+B_y Z(y)=0\}/\exp(\ka\otimes_\R\mathfrak m)\,.\label{2-eq:hwfun}
\end{align}
The two actions are given by
\[
 (v,u)\cdot\exp(\xi)=\big(\exp(\rho(\xi))v,\ \exp(-\xi)\,u\exp(\xi)\big)
\]
for $\xi$ in the indicated Lie algebra. The exponentials terminate by nilpotence. The target of~$Z$ is identified with~$\Ext^2_Y(\FF,\FF)$ in Proposition~\ref{2-prop:dga}. In both charts the tangent coordinates give the pair class~$v$ and the automorphism variation~$-\sqrt2 L T_0 u$ under~\eqref{2-eq:tangent}.

On ordinary points the gauge equations in~\eqref{2-eq:hwfun} cut out exactly~$Z=0$, $\nu=0$. Their quotient by~$K_0$ gives the germ of the solution space modulo unitary gauge in a Sobolev slice of integer order at least four. In the slice, the full equation is equivalent to the displayed finite equation plus an invertible linear equation, by analytic changes of variables and an invertible analytic family of linear changes in the target.
\end{prop}

We prove the spectral assertion here and the real assertion in Section~\ref{2-sec:project}. The essential point is to keep both corrections~$P_y,B_y$ when eliminating transverse variables, even though the ordinary zeros can be read off by positivity.

We construct a finite-dimensional critical chart using the same surface fields as in~\eqref{2-eq:spatial}. This choice allows a comparison of the two obstruction maps. For bundles on compact Calabi--Yau threefolds, Tu~\cite[\S2.3(2)]{Tu} obtains the differential of a potential by restricting holomorphic Chern--Simons. Toda~\cite[\S5.5, Cor.~5.7]{Toda} describes convergent quiver potentials for Gieseker-polystable sheaves on a smooth projective Calabi--Yau threefold. Here the pair sheaf has proper support in the noncompact threefold~$\operatorname{Tot}(K)$. One can extend it by zero to the projective bundle compactification. The support is closed there by properness, so the extension is coherent, and it is perfect by smoothness. The canonical volume form on the open threefold supplies a volume germ along its support, as in van Garderen~\cite[Thms.~C and~D]{vG}. A cyclic analytic model alone would leave open how to transport the metric and the extra endomorphism. For this reason we carry out the reduction on the surface.

\begin{lem}\label{2-lem:artin}
Over every~$A'$ as above, marked flat sheaf deformations are equivalent to marked bundle triples over~$S\times\operatorname{Spec} A'_\C$. In a smooth trivialization their equations on the base eigenbundles are
\begin{equation}\label{2-eq:holom}
 dW_w=0\,,\qquad R_wU=0\,,
\end{equation}
with~$T$ given by~\eqref{2-eq:exp}. Maps are block diagonal complex changes of frame reducing to the identity.
\end{lem}
\begin{proof}
Write~$B'=A'_\C$. Over an affine open~$\operatorname{Spec}D\subset S$ trivializing~$E$ and~$K$, the module of a deformation over the inverse image is~$B'$-flat by the affine criterion~\cite[Tag 01U4]{Stacks}. Modulo~$\mathfrak n$ its pushforward is~$D^r$. Lift a basis. The resulting map from~$(D\otimes_\C B')^r$ is surjective since its cokernel equals its product with the nilpotent ideal~$\mathfrak n$. By flatness the kernel reduces to zero and thus also vanishes. The commuting actions on this bundle recover the triple. Conversely, a bundle with these actions defines a flat sheaf by the same affine criterion and the module equivalence~\cite[Tag 01SB]{Stacks}. This works with morphisms and base change.

The passage between bundle triples and integrable smooth operators, including marked morphisms and coefficient base change, is the one in the proof of Proposition~\ref{3-thm:dg}. It uses finite successive Dolbeault lifts and coherent comparison on the projective base.

Finally~$\prod_{\lambda\in\Sigma}(T-\lambda)$ has entries in~$\mathfrak n$. Raising to any power~$N$ with~$\mathfrak n^N=0$ gives zero. The relatively prime polynomials~$(t'-\lambda)^N$ give canonical idempotents by the Chinese remainder identity. The resulting summands are preserved by the holomorphic structure and~$\Phi$, and may be identified smoothly with the base blocks by maps reducing to the identity. On each summand~$T_0^{-1}T$ differs from the identity by a nilpotent. Writing $B_\lambda=\lambda^{-1}T|_{E_\lambda}-\id$ on the lifted block gives the inverse to~\eqref{2-eq:exp},
\[
 U|_{E_\lambda}=-\frac{1}{\sqrt2 L}
 \sum_{j=1}^{N-1}\frac{(-1)^{j+1}}j B_\lambda^j,\qquad B_\lambda^N=0 .
\] Holomorphicity and commutation of~$T$ are now exactly~$R_wU=0$. The other two holomorphic equations are precisely the components of~$dW$ by~\eqref{2-eq:potential}. Every intertwiner respects the canonical summands and the logarithm.
\end{proof}

\paragraph{Splitting the Hessian.}
Use~$H^k$ for~$w,U$, $H^{k+1}$ for gauge parameters and~$H^{k-1}$ for equations as before. Denote Sobolev order by a subscript on a space. Let~$Dg_0$ be the real derivative of~$g$ at zero, an antilinear operator denoted by~$J_0$. Let~$\mathcal L=\operatorname{im}R$ and~$\mathcal H_0=\ker R^*$. Thus~$\mathcal W_j=\mathcal L_j\oplus(\mathcal H_0)_j$ at order~$j=k,k-1$, with~$\mathcal L_j=R((\mathcal U_\C)_{j+1})$, by the elliptic splitting for~$R^*R$. We use $L^2$ orthogonality and write $\operatorname{pr}_D$ for orthogonal projection onto a closed summand $D$. In particular $\mathfrak g^\perp$ denotes the complement of $\mathfrak g$ in $\mathcal U_\C$ at the indicated order. On these blocks~$\ker R=\mathfrak g$. Write~$\mathcal N_0=\mathcal H_0\ominus V$ using the representatives of~\eqref{2-eq:defV}.

\begin{lem}\label{2-lem:hess}
The map~$J_0$ annihilates~$\mathcal L$, takes values in~$\mathcal H_0$ and induces a bounded antilinear isomorphism~$(\mathcal N_0)_k\to(\mathcal N_0)_{k-1}$.
\end{lem}
\begin{proof}
Differentiate~$dW_w(R_w\xi)=0$ at the critical point. Symmetry of the Hessian gives the first two assertions. Its kernel on~$\mathcal H_0$ is~$V$ by the two linearized holomorphic equations in~\eqref{2-eq:defV}. In particular~$J_0$ takes values perpendicular to~$V$. On the real slice each pair variation is uniquely~$w_0+R\eta$ with~$w_0\in\mathcal H_0$ and~$\eta$ Hermitian perpendicular to~$\mathfrak g$, since~$R^*R$ commutes with adjunction. The derivative of~\eqref{2-eq:spatial} is
\begin{equation}\label{2-eq:diagonal}
 (w_0+R\eta,U)\longmapsto
 \bigl(J_0w_0-RU,-2R^*R\eta\bigr)\,.
\end{equation}
It has closed range and real cokernel dimension~$\dim_\R V+\dim_\R\ka$ by Proposition~\ref{2-prop:block} and Lemmas~\ref{2-lem:time} and~\ref{2-lem:slice}. The summands~$V$ and the Hermitian kernel~$i\ka$ already account for this codimension. Thus the range of~$J_0$ fills~$(\mathcal N_0)_{k-1}$, with bounded inverse there.
\end{proof}

\begin{prop}\label{2-prop:holchart}
There is a holomorphic~$K_0$-equivariant germ $b:(V,0)\to((\mathcal H_0)_k,0)$ of the form $b(v)=v+n(v)$ with~$n(v)\in(\mathcal N_0)_k$ of order at least two, such that~$\varphi=W\circ b$ gives~\eqref{2-eq:extfun}. In addition
\begin{equation}\label{2-eq:factor}
 g(b(v))=A_v(d\varphi(v))\,,\qquad
 R_{b(v)}u=db_v(\rho(u)v)\quad (u\in\mathfrak g)\,,
\end{equation}
where~$A_v\colon V^\vee\to\mathcal W_{k-1}$ is a real analytic family of antilinear maps with~$A_0\ell=\ell^\sharp$.
\end{prop}
\begin{proof}
Use the complex slice~$R^*w=0$. The action of~$\exp\xi$ on this slice for~$\xi\perp\mathfrak g$ gives local holomorphic coordinates, since the derivative is~$(\xi,w)\mapsto R\xi+w$. A marked gauge factors uniquely into a stabilizer factor and such an exponential by the inverse function theorem on multiplication. The stabilizer preserves the slice. Indeed~$K_0$ acts unitarily, and its infinitesimal complexification acts complex linearly on each invariant subspace. This suffices for the marked group~$\exp(\mathfrak g\otimes_\C\mathfrak n)$. Therefore only that group acts between marked representatives in the complex slice.

Let~$\pi_N$ be orthogonal projection to~$\mathcal N_0$. Solve~$\pi_N g(v+n)=0$ for~$n$ using Lemma~\ref{2-lem:hess}. The map being solved is antiholomorphic, so taking its target in the conjugate vector space gives a holomorphic implicit problem. Uniqueness and the Hessian kernel give equivariance and~$n(0)=dn_0=0$. Consequently $\varphi$ is invariant. Since $dW_0=0$, $db_0$ is inclusion and $V\subset\ker J_0$, the chain rule gives $d\varphi_0=0$ and $d^2\varphi_0=0$. Also $\varphi(0)=0$. Differentiating equivariance and using complex linearity gives the second identity of~\eqref{2-eq:factor}.

For the first identity, let $a\in V$. Since $dn_v(a)\in\mathcal N_0$ and $\pi_N g(b(v))=0$,
\[
 d\varphi_v(a)=\pair{a+dn_v(a)}{g(b(v))}
 =\pair{a}{g(b(v))}.
\]
Thus the $V$ component of $g(b(v))$ is $d\varphi(v)^\sharp$. The remaining part has the form~$R\xi$. For any~$\ell\in V^\vee$, let~$A_v\ell=\ell^\sharp+R\xi$, with~$\xi\perp\mathfrak g$ determined by
\begin{equation*}
 \operatorname{pr}_{\mathfrak g^\perp} R_{b(v)}^*(\ell^\sharp+R\xi)=0\,.
\end{equation*}
The operator on~$\xi$ at zero is~$R^*R$ between the complements of its kernel in orders~$k$ and~$k-2$. It stays invertible by a convergent Neumann series. Invariance of~$W$ gives~$R_{b(v)}^*g(b(v))=0$, so uniqueness proves the formula. In particular the residual critical equation is precisely~$d\varphi=0$.

For~$w$ in the complex slice decompose~$U=u+U_\perp$ according to~$\mathfrak g\oplus\mathfrak g^\perp$. The term~$R_wu=[w,u]$ belongs to~$\mathcal H_0$ by stabilizer invariance. Projecting~$R_w U=0$ to~$\mathcal L_{k-1}$ forces~$U_\perp=0$, since the projected operator on the complement in order~$k$ is an isomorphism at zero and hence nearby. At~$w=b(v)$ the remaining equation is~$\rho(u)v=0$ by~\eqref{2-eq:factor} and the projection of~$db_v$ to~$V$. All these arguments use inverses and analytic identities, hence apply to nilpotent coefficients. In particular passing between~$dW$ and~$g$ uses conjugation on the complex factor of the real base extension, which is invertible. The formal slice representatives are smooth coefficientwise. At each order the implicit solutions use inverses of~$R^*R$ and of~$J_0$ on~$\mathcal N_0$. The former preserves smoothness by ellipticity and the latter by~\eqref{2-eq:diagonal} and the regularity of~$G^*\oplus P$. This justifies the use of the same representatives in Lemma~\ref{2-lem:artin}. The resulting marked quotient is~\eqref{2-eq:extfun}.
\end{proof}

\subsection{The residual moment equation}\label{2-sec:project}

The complex critical chart lies in the linear slice for complex gauge. The Hermitian equation requires a further change of frame. One must transport the extra endomorphism by this same change of frame. Otherwise its infinitesimal action on a real analytic graph need not be the complex derivative in~\eqref{2-eq:factor}.

\paragraph{The graph for the moment equation.}
Let~$\pi_{\mathfrak g}$ be~$L^2$ projection to~$\mathfrak g$, so its restriction to Hermitian endomorphisms projects to~$i\ka$. For~$y=(v,u)$ and~$\chi\in\mathfrak g^\perp$ of order~$k+1$ put~$a_\chi=\exp\chi$. Apply this complex change of frame to the holomorphic coordinates, even away from a zero. Write
\begin{equation}\label{2-eq:transport}
 w'=b(v)\cdot a_\chi\,,\qquad U'=a_\chi^{-1}u a_\chi\,.
\end{equation}
For $w=(\alpha,\psi)$ and a complex change of frame $a$ we use the action
\[
 w\cdot a=\big(a^{-1}(\bp_0+\alpha)a-\bp_0,\ a^{-1}(\Phi_0+\psi)a-\Phi_0\big).
\] The connection for the moment calculation is the unitary connection with this new~$(0,1)$ part in the fixed metric.

\begin{lem}\label{2-lem:graph}
Put $\operatorname{skew}(d)=(d-d^\dagger)/2$. There is a unique small~$\chi=\chi(y)$ as above satisfying
\begin{equation}\label{2-eq:graph}
 \operatorname{skew}(R^*w')=0\,,\qquad (1-\pi_{\mathfrak g})M(w',U')=0\,.
\end{equation}
It is equivariant, real analytic and of order at least two. Set~$\nu(y)=\pi_{\mathfrak g} M(w',U')$. Its quadratic term $\nu_2(y)=\tfrac12 d^2\nu_0(y,y)$ satisfies, for every~$a\in\ka$,
\begin{equation}\label{2-eq:nuquad}
 \nu_2(0,u)=[u,u^\dagger]\,,\qquad
 \pair{-i\nu_2(v,0)}{a}=-\operatorname{Re}\pair{v}{i\rho(a)v}\,.
\end{equation}
\end{lem}
\begin{proof}
Write~$\chi=\xi+\eta$ for its skew-Hermitian and Hermitian parts. In the two equations the partial derivative at zero is
\begin{equation*}
 (\xi,\eta)\longmapsto(R^*R\xi,-2R^*R\eta)\,.
\end{equation*}
This follows from~\eqref{2-eq:momentdiff}, Lemma~\ref{2-lem:metric} and~$u=0$ at the origin. Both target components lie in~$\mathfrak g^\perp$ at order~$k-1$. The elliptic inverse of $R^*R$ on $\mathfrak g^\perp$ gains two derivatives and commutes with adjunction. In particular the inverse of the displayed derivative takes $(a,b)$ to $\big((R^*R)^{-1}a,-\tfrac12(R^*R)^{-1}b\big)$ on the skew and Hermitian complements. The partial derivative in~$y$ vanishes by~$R^*v=0$. The implicit function theorem and uniqueness give all assertions about~$\chi$.

Projection to~$i\ka$ kills the linear variation of~$m$, so quadratic corrections to the graph do not affect~$\nu_2$. The commutator of~$u$ and~$u^\dagger$ lies in~$i\ka$ by closure under adjunction and commutators. For the pair component write $m(w)=m(a_w,\Phi_0+\psi)$, where $a_w$ is the unitary connection with $\bp_{a_w}=\bp_0+\alpha$. The moment derivative in~\eqref{eq:realsplit} gives
\begin{equation*}
 \frac{\dd}{\dd t}\pair{-i m(tv)}a=-2\operatorname{Re}\pair{v}{i R_{tv}a}
 =-2t\operatorname{Re}\pair{v}{i\rho(a)v}\,.
\end{equation*}
Integration gives~\eqref{2-eq:nuquad}.
\end{proof}

\paragraph{Eliminating the transverse equations.}
We give the analytic change of equations explicitly. In this way the resulting identity can be evaluated on nonreduced bases as well as on ordinary points.
\begin{proof}[Proof of Proposition~\ref{2-thm:local}]
Set~$j(y)=(w',U')$ on the graph of Lemma~\ref{2-lem:graph}. The tangent map at the origin is the inclusion of~$V\oplus\mathfrak g$ as the kernel in~\eqref{2-eq:diagonal}. For a family of real-linear maps $C_y:V^\vee\oplus V\to\mathcal W_{k-1}$ the equation on the graph has the special form
\begin{equation}\label{2-eq:onGraph}
 \mathcal S(j(y))=\bigl(C_y Z(y),\nu(y)\bigr)\,,\qquad
 C_0(\ell,b_1)=\ell^\sharp+b_1\,.
\end{equation}
The last formula uses the inclusion of $V$ in $\mathcal W_{k-1}$. To check this, let~$D_\chi$ be the derivative of the pair action for a \emph{fixed} gauge~$a_\chi$. It conjugates both variation components. Complex invariance of~$W$ gives~$g(w')=(D_\chi^{-1})^*g(b(v))$. Equivariance gives~$R_{w'}U'=D_\chi R_{b(v)}u$. Thus by~\eqref{2-eq:factor} we can take
\begin{equation*}
 C_y(\ell,b_1)=(D_\chi^{-1})^*A_v\ell+D_\chi db_v(b_1)\,.
\end{equation*}
The adjoint is a pointwise bundle map and all terms vary real analytically. No derivative of~$\chi(y)$ enters this identity.

Denote the orthogonal projection to the finite target~$V\oplus i\ka$ by~$H_2$, and let~$Q_2=1-H_2$. Use~$E'$ for the orthogonal complement of~$V\oplus\mathfrak g$ in the domain of~\eqref{2-eq:spatial}. Then~$(y,z)\mapsto j(y)+z$, $z\in E'$, is an analytic coordinate system by its derivative at zero. By~\eqref{2-eq:diagonal} and Lemma~\ref{2-lem:hess},
\begin{equation*}
 Q_2\,d\mathcal S_0|_{E'}\colon E'\longrightarrow\operatorname{im}Q_2
\end{equation*}
is an isomorphism. Use~$r=Q_2\mathcal S(j(y)+z)$ as a new transverse coordinate. Write~$z(y)$ for the unique solution at~$r=0$. As in Proposition~\ref{2-prop:block}, the terms in the finite target depending on~$r$ beyond their value at zero can be subtracted by an invertible triangular target change. It remains to compute~$H_2\mathcal S(j(y)+z(y))$.

Define the bounded operator
\begin{equation*}
 L_y=\int_0^1 d\mathcal S_{j(y)+t z(y)}|_{E'}\,\dd t\,.
\end{equation*}
Then~$Q_2L_y$ is invertible near zero. The transverse equation reads~$Q_2 L_y z(y)=-Q_2\mathcal S(j(y))$. Substitution gives the exact finite map
\begin{equation}\label{2-eq:schur}
 H_2\mathcal S(j(y)+z(y))=
 \bigl(H_2-H_2 L_y(Q_2L_y)^{-1}Q_2\bigr)\mathcal S(j(y))\,.
\end{equation}
The operator in parentheses fixes the finite target and equals~$H_2$ at zero. Define the two components by
\[
 \begin{pmatrix}P_y(\ell,b_1)\\ B_y(\ell,b_1)\end{pmatrix}
 =\bigl(H_2-H_2L_y(Q_2L_y)^{-1}Q_2\bigr)
 \begin{pmatrix}C_y(\ell,b_1)\\0\end{pmatrix}.
\] Formula~\eqref{2-eq:onGraph} proves the asserted form of the equations and the values of~$P_0,B_0$. All choices are~$K_0$-equivariant by orthogonal splitting or uniqueness. The residual action in these coordinates is the ordinary linear action, since the graph is equivariant.

The kernel of~$P_0$ is~$\{(\ell,-\ell^\sharp)\}$. On it~$q=-\norm{\ell^\sharp}^2$. Surjectivity and negativity persist near zero by finite dimensionality. Holomorphicity and invariance of~$\varphi$ give~$d\varphi(v)(\rho(u)v)=0$ even for complex~$u$. Hence~$Z$ is isotropic. On ordinary points~$P_y Z=0$ forces~$Z=0$, and then the second equation is just~$\nu=0$. In fact~$z(y)=0$ there by~\eqref{2-eq:onGraph} and uniqueness of the transverse solution.

The analytic coordinate changes and invertible target operations, including those in Proposition~\ref{2-prop:block}, give the asserted reduction of the full slice. Taking Taylor series in the slice coordinates proves~\eqref{2-eq:hwfun} with the marked residual group. For ordinary points the slice uniqueness argument gives the quotient by~$K_0$. Proposition~\ref{2-prop:holchart} proves~\eqref{2-eq:extfun}. Finally~$dj_0$ is inclusion, $dz(0)=0$ by~\eqref{2-eq:diagonal}, and~$U=(c-i s)/\sqrt2$ at first order. Formula~\eqref{2-eq:derivative} is therefore the derivative of~\eqref{2-eq:exp} in the common coordinates. This proves tangent compatibility.
\end{proof}

For a simple triple, meaning one with only scalar endomorphisms, the action on~$V$ is trivial and~$u$ is scalar. Then~$Z=(d\varphi,0)$ in the two summands of~\eqref{2-eq:obspace}. Compare the map for stable one-dimensional sheaves in a fibre class on a projective Calabi--Yau threefold times an elliptic curve in Cao, Maulik and Toda~\cite[proof of Lem.~2.6]{CMT}. The splitting of the Atiyah class in Diaconescu, Sheshmani and Yau~\cite[Thm.~1.1]{DSY} assumes scheme-theoretic support on a fixed zero section. Here the support moves with the eigenvalues, and at a general polystable point the second component of~$Z$ can be nonzero.

The hyperbolic form used in this argument is the evaluation form on~$V^\vee\oplus V$. The proof needs neither a choice of orientation of a virtual cycle nor an identification of this form with a normalized global Serre pairing. In particular~\eqref{2-eq:schur} keeps the Hermitian component even when the complex obstruction space admits a decomposition into dual summands.

\section{Mixed obstructions and eigenvalue collisions}\label{ch:10}
\subsection{The extension criterion and a mixed obstruction}\label{2-sec:tests}

On a product, Theorem~\ref{3-thm:test} gives a criterion in terms of multiplicities and extensions between distinct stable summands. It detects a second-order obstruction to lifting on the gauge side. With two parameters an obstruction can also occur in the opposite direction.

\begin{cor}\label{2-thm:iff}
Under the hypotheses of Proposition~\ref{2-thm:local}, the following are equivalent.
\begin{enumerate}
\item The isomorphism~\eqref{2-eq:tangent} extends to a natural isomorphism~$\mathcal D_{\HW}\simeq\mathcal D_Y$.
\item Every tangent vector that lifts on the sheaf side to~$\R[t]/(t^3)$ also lifts on the gauge side under~\eqref{2-eq:tangent}.
\item The Lie algebra~$\ka$ is abelian and~$\rho(\mathfrak g)V=0$.
\end{enumerate}
In this case both functors are given by the equations~$d\varphi(v)=0$ with~$u$ free. The comparison concerns marked classes. It allows different stabilizer groups.
\end{cor}
\begin{proof}
Lemma~\ref{2-lem:artin} identifies the triple functor for~$f=\id$ with~$\mathcal D_Y$, and~\eqref{2-eq:derivative} gives exactly the holonomy variation in Theorem~\ref{3-thm:test}. The fixed surface groups are~$Z^0=V^0=\mathfrak g$ and~$Z^1=V$. Commutativity of~$Z^0$ is equivalent to abelianness of its compact real form~$\ka$, and the difference of the two actions on~$Z^1$ is the commutator~$\rho$, up to sign. This proves the three equivalences.

To identify the common equations, suppose~$\ka$ is abelian and acts trivially on~$V$. Then~$Z=(d\varphi,0)$ and the residual actions in both functors are trivial. The graph used to define~$\nu$ is equivariant, so the identity component of the stabilizer fixes each point of the graph. Thus for~$a\in\ka$ we have~$R_{w'}a=0$ and~$[U',a]=0$ at the graph point~$(w',U')$. The moment component paired with~$a$ vanishes there. Indeed the commutator term pairs to zero by cyclicity, and~$R_{tw'}a=0$ for all real~$t$ since the action is affine. The moment derivative along this line vanishes by~\eqref{eq:realsplit}, and the initial moment is zero. Hence~$\nu$ vanishes as a real analytic germ. The map~$\ell\mapsto P_y(\ell,0)$ is real-linearly invertible near zero. The gauge ideal is therefore generated by the real and imaginary parts of~$d\varphi$, even on nilpotent parameters. The common coordinates give the natural isomorphism with the prescribed tangent map.
\end{proof}

\begin{prop}\label{2-prop:arrows}
Write the polystable triple as
\[
 (E,\Phi,T)=\bigoplus_{i=1}^d (E_i,\Phi_i,T_i)\otimes\C^{m_i}
\]
with pairwise nonisomorphic stable summands $(E_i,\Phi_i,T_i)$ of degree zero and $m_i\ge1$. Denote their spectral sheaves by $\FF_i$. The tangent identification extends as in Corollary~\ref{2-thm:iff} if and only if
\begin{equation*}
 m_i=1\quad\text{for all }i,\qquad
 \Ext_Y^1(\FF_i,\FF_j)=0\quad\text{for every }i\ne j\,.
\end{equation*}
\end{prop}
\begin{proof}
By the stable-map argument in Corollary~\ref{2-thm:class}, $\mathfrak g\simeq\prod_i\mathfrak{gl}_{m_i}(\C)$. This is abelian precisely for multiplicities one.

In that case the infinitesimal stabilizer acts trivially on the second summand~$V^0=\mathfrak g$ of~\eqref{2-eq:ext} in degree one. For $(a_i)_{i=1}^d\in\mathfrak g\simeq\C^d$ the pullback action on each $\Ext^1_Y(\FF_i,\FF_j)$ is multiplication by $a_i-a_j$. This follows either by functoriality or from the block decomposition of~\eqref{2-eq:complex}. The action vanishes exactly when all cross terms vanish. The result now follows from Corollary~\ref{2-thm:iff}.
\end{proof}

\paragraph{A cancellation over two parameters.}
Choose two independent parameters whose squares coincide and whose product vanishes. The real equation can then cancel an obstruction that survives in the holomorphic bundle.

\begin{prop}\label{2-prop:fat}
Let~$S$ be the product of two copies of~$\C/(\Z+i\Z)$ with its unit flat product form. At the trivial rank-two solution with~$B=0$ and product connection, there exists a marked gauge deformation over~$\R[p,q]/(pq,p^2-q^2)$ whose class modulo $(p,q)^2$ has no lift over the same ring on the sheaf side under~\eqref{2-eq:tangent}. In particular no natural transformation~$\mathcal D_{\HW}\to\mathcal D_Y$ can induce~\eqref{2-eq:tangent}.
\end{prop}
\begin{proof}
The K\"ahler class is the sum of the two degree-one classes. Use the translation-invariant orthonormal coframe of~\eqref{2-eq:cyclic} with~$\omega_1=\omega$. Take
\begin{equation*}
 A'=\R[p,q]/(pq,p^2-q^2)\,,\qquad
 U_1=\begin{pmatrix}i&0\\0&-i\end{pmatrix}\,,\qquad
 U_2=\begin{pmatrix}0&1\\-1&0\end{pmatrix}\,.
\end{equation*}
The ideal~$\mathfrak m=(p,q)$ has cube zero. In degree two the two independent relations leave~$\mathfrak m^2=\R p^2\ne0$. The two matrices are skew-Hermitian and $[U_1,U_2]=2i\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)$. Use the constant data
\begin{equation}\label{2-eq:fat}
 A=\dd+p(U_1 e^1+U_2 e^3)+qU_1\,\dd t\,,\qquad B=qU_2\omega_2\,.
\end{equation}
All products of spatial and temporal coefficients, and of spatial coefficients with~$B$, vanish by~$pq=0$. Thus the first row of~\eqref{eq:hw} vanishes. The quadratic~$Q(B)$ is zero since there is just one self-dual component. The second equation holds since
\begin{equation*}
 \nabla_{A,t}B=q^2[U_1,U_2]\omega_2
 =2\bigl(p^2[U_1,U_2]e^{13}\bigr)^+=2F_a^+\,.
\end{equation*}
Consider its restriction modulo~$\mathfrak m^2$. Any sheaf lift of the corresponding first-order deformation would give a deformation of the pushforward bundle by Lemma~\ref{2-lem:artin}. In a smooth trivialization its first-order Dolbeault variation would be
\begin{equation*}
 p\alpha\,,\qquad
 \alpha=(U_1e^1+U_2e^3)^{0,1}\,.
\end{equation*}
A first-order change of frame removing an exact difference lifts by exponentiating the same matrix over~$A'_\C$. Hence the full operator would be~$\bp+p\alpha+p^2\gamma$ for a matrix-valued~$(0,1)$-form~$\gamma$. Integrability requires
\begin{equation*}
 \bp\gamma=-\alpha\wedge\alpha=-[U_1,U_2](e^{13})^{0,2}\,.
\end{equation*}
The right side is a nonzero constant form since~$(e^{13})^{0,2}=(e^1-i e^2)\wedge(e^3-i e^4)/4$. It has nonzero mean in a matrix entry, while every coefficient of~$\bp\gamma$ has zero mean by periodicity. This is impossible. Finally a natural transformation with the given tangent map must induce precisely this first-order class, since the two maps to the dual numbers
\[
 A'/\mathfrak m^2\longrightarrow\R[\epsilon]/(\epsilon^2),
 \qquad (p,q)\longmapsto(\epsilon,0)\quad\text{or}\quad(0,\epsilon)
\]
determine the $p$ and $q$ coefficients independently. Indeed the equations and the marked change of frame are linear on the square-zero ideal. Naturality for $A'\to A'/\mathfrak m^2$ would then give the impossible sheaf lift.
\end{proof}

\subsection{Eigenvalue collisions and the abelian cokernel}\label{2-sec:examples}

We apply Proposition~\ref{2-prop:arrows} first to a family with constant stabilizer. The remaining examples distinguish stability of the field, semisimplicity of the return and the extra real equation class.

\begin{example}\label{2-ex:jump}
Take~$S=\mathbb P^1\times\mathbb P^1$ with polarization $H=\OO(1,1)$. Let $D=\OO(1,-1)$ denote the first summand in this example. Use~$E=D\oplus D^{-1}$, $\Phi=0$ and~$T=\operatorname{diag}(\lambda,\mu)$ with nonzero entries. The line summands have degree zero and remain nonisomorphic even when~$\lambda=\mu$. For distinct eigenvalues both cross terms vanish by the contraction in Section~\ref{2-sec:ext}. At equality the term from~$D^{-1}$ to~$D$ becomes
\begin{equation*}
 H^1(S,\OO(2,-2))\oplus H^0(S,\OO(0,-4))\oplus H^0(S,\OO(2,-2))
 \simeq\C^3\,.
\end{equation*}
Here~$K=\OO(-2,-2)$ by the coordinate Jacobians. The first summand has dimension~$3\cdot1$ by the product formula and the other two vanish~\cite[Tags 0BEC, 01XT]{Stacks}. The reverse term has the same dimension by symmetry. Thus the extension property fails exactly along~$\lambda=\mu$, although the stabilizer remains a two-dimensional torus.
\end{example}

\begin{example}\label{2-ex:nil}
Assume~$K\simeq N^2$ for a line bundle~$N$ of positive degree. As in the square-root construction of Vafa and Witten~\cite[\S2.4, (2.69)--(2.73)]{VW}, take
\begin{equation*}
E=N\oplus N^{-1}\,,\qquad
\Phi=\begin{pmatrix}0&0\\1&0\end{pmatrix}\colon E\longrightarrow E\otimes K\,.
\end{equation*}
The lower entry is the identification~$N\simeq N^{-1}\otimes K$. Over the function field a nonzero nilpotent matrix of size two has only its kernel as an invariant line. Hence any invariant rank-one subsheaf projects trivially to~$N$, since its projection vanishes generically and~$N$ is torsion-free. For a saturated subsheaf the inclusion in~$N^{-1}$ must be equality, since the residual quotient would be torsion in a torsion-free quotient of~$E$. Thus the only slope to test is~$-\deg N<0=\mu(E)$. For every~$\lambda\in\C^\times$, taking~$T=\lambda\id$ gives a stable triple. The resulting solutions have~$B^{2,0}\neq0$ and are mutually inequivalent by their~$T$-eigenvalues. Semisimplicity in Corollary~\ref{2-thm:class} concerns~$T$ alone.
\end{example}

\begin{example}\label{2-ex:jordan}
Take~$E=\OO_S^2$, $\Phi=0$ and~$T=\id$. The triple splits into two degree-zero lines. Replacing~$T$ by~$\id+J$ with~$J_{12}=1$ and all other entries zero gives an invertible commuting operator but no solution, by Corollary~\ref{2-thm:class}. At the original triple~$b=J$ nevertheless defines a nonzero class in the second summand of~\eqref{2-eq:ext} for~$j=1$. It is represented by the deformation~$T=\id+\epsilon J$ over~$\C[\epsilon]/(\epsilon^2)$. For every~$s\in\C^\times$ the straight family~$\id+sJ$ fails polystability. The curved family~$\id+sJ+s^2\operatorname{diag}(0,1)$ has the same derivative at zero and two distinct nonzero eigenvalues for~$0<|s|<1$. Indeed for $0<|s|<1$ the matrix of eigenvectors satisfies
\[
 \begin{pmatrix}1&s\\0&1+s^2\end{pmatrix}
 \begin{pmatrix}1&1\\0&s\end{pmatrix}
 =
 \begin{pmatrix}1&1\\0&s\end{pmatrix}
 \begin{pmatrix}1&0\\0&1+s^2\end{pmatrix}.
\]
This gives a polystable splitting over $S$ for each such $s$. The eigenvector matrix ceases to be invertible at $s=0$. The first derivative alone cannot distinguish these families.
\end{example}

\begin{example}\label{2-ex:p2}
Let~$S=\mathbb P^2_\C$ with hyperplane polarization. Write $d$ for the exterior derivative on $S$ and $\dd_M$ for that on $M$. Take the trivial line on~$M$ with product connection~$A=\dd_M$ and~$B=0$, so~$\Phi=0$ and~$T=1$. The complex~$\mathcal C_1$ is~$[\OO_S\xrightarrow{0}\OO_S(-3)]$, since the coordinate changes on the three affine charts give~$K=\OO_S(-3)$ by their Jacobian determinants. The only nonzero cohomology groups of these two line bundles are~$H^0(\OO_S)=\C$ and~$H^2(\OO_S(-3))=\C$ \cite[Tag 01XT]{Stacks}. Formula~\eqref{2-eq:ext} gives
\begin{equation*}
\bigl(\dim_\C\Ext^j_Y(\FF,\FF)\bigr)_{j=0}^4=(1,1,0,1,1)\,.
\end{equation*}
Here~$\ka=i\R$, so Corollary~\ref{2-thm:inf} gives~$\dim_\R H^2_{\HW}=1$. Directly, the second linearized equation has output~$\dot\beta-2(d\gamma)^+$ for slice variations~$(\gamma,\beta)$. Its pairing with~$i\omega$ integrates to zero by periodicity and~$d^*\omega=0$. This class in the equation cokernel exists even though the abelian equations are linear.
\end{example}

The discrepancy in the last example concerns the unrestricted equations and the fourfold $Y$. A trace-free invariant pair with prescribed determinant has different endomorphism and equation spaces. In particular the comparison of Theorem~\ref{thm:form} does not use the full fourfold obstruction space. For the distinction between projected charts and derived cotangent data in fourfold theory see Oh and Thomas~\cite[Thm.~8.1 and following discussion]{OTii}.

\section{Localized degrees and virtual classes}\label{ch:11}

The two counts of Section~\ref{scope:lifts} use the same zero set with different orientations. We also consider a second selection that prescribes the return and allows stability to depend on the lift. To treat both, we first compute a real Fredholm degree from local critical charts. The main point in applying the calculation will be to identify the cokernel maps at \emph{every} nearby zero, including points where the nullity changes.

\subsection{Orientations and localized degree}\label{7-sec:degree}\label{scope:degree}

For this subsection and the next $F$ and $Z$ are local notation. Let $F\to B$ be a smooth real Hilbert bundle over a separable Hilbert manifold and $s$ a smooth section. Work near a compact zero set $K_s=s^{-1}(0)$. At a zero $b$ let $D_bs:T_bB\to F_b$ be the derivative in a local trivialization, independent of the trivialization at a zero. Assume that its image is closed and
\[
 \dim_\R\ker D_bs=\dim_\R(F_b/\operatorname{im}D_bs)<\infty .
\]
Let $Z$ be a projective complex scheme, possibly nonreduced, and fix a homeomorphism $\iota:|Z^{\an}|\to K_s$. For a closed point $z$ with maximal ideal $\mathfrak m_z$ put $T_zZ=(\mathfrak m_z/\mathfrak m_z^2)^\vee$. At $b=\iota(z)$ assume given real isomorphisms
\begin{equation}\label{7-eq:dual}
 (T_z Z)_\R \xrightarrow{\ \sim\ }\ker D_b s,\qquad
 \operatorname{coker}D_b s\xrightarrow{\ \sim\ }(T_z Z)_\R^* .
\end{equation}
Here subscript~$\R$ means restriction of scalars, and the last dual is real.

At each zero choose an integer $n\ge0$, a ball $U\subset\C^n$ about the origin with coordinates $w=(w_1,\ldots,w_n)$, a holomorphic $W:U\to\C$ and a real Hilbert space $V$. Require smooth local source coordinates centred at that zero and smooth invertible linear changes of bundle fibre in which the section is given near $(0,0)$ by
\begin{equation}\label{7-eq:model}
 U\times V\longrightarrow(\C^n)^\vee\times V,\qquad (w,v)\longmapsto (dW(w),v).
\end{equation}
Here $dW=\sum_{i=1}^n\partial_i W\,dw_i$ with $\partial_i=\partial/\partial w_i$. A chart centred at $(0,0)$ is \emph{minimal} if $d^2W(0)=0$. Require the chosen chart to be minimal, with an analytic identification
\[
 \theta:Z^{\an}\supset Z'\xrightarrow{\sim}
 \Crit(W)=\{\partial_1 W=\cdots=\partial_n W=0\}\subset U,
 \qquad \iota(z)=(\theta(z),0)\quad(z\in Z')
\]
in these coordinates, with $Z'$ open and the full indicated ideal on the right. For $w=\theta(z)$ write $H_w=d^2W(w):\C^n\to(\C^n)^\vee$. Require the two maps of~\eqref{7-eq:dual} in chart coordinates to be
\[
 \xi\longmapsto (d\theta_z\,\xi,0),\qquad
 [\lambda]\longmapsto
 \big(\xi\longmapsto\operatorname{Re}\lambda(d\theta_z\,\xi)\big).
\]
Here $d\theta_z(T_z Z)=\ker H_w$ and $\lambda\in(\C^n)^\vee$ represents a class modulo $\operatorname{im}H_w=(\ker H_w)^\perp$, where $\perp$ denotes the annihilator. The last equality follows from symmetry and dimension. We impose these identifications at \emph{all} zeros in the chart, even where $H_w$ has positive rank. We call these the critical chart hypotheses.

Orient the real determinant line
\[
 \det_\R\ker D_bs\otimes(\det_\R\operatorname{coker}D_bs)^\vee
\]
by the complex orientation of~$T_z Z$ and that of its \emph{complex} dual, using~$\lambda\mapsto\operatorname{Re}\lambda$ in~\eqref{7-eq:dual}. The local Euler class $e(s)\in H_0(K_s,\Z)$ records the oriented Fredholm degree near each connected component, as defined below. We write~$[z]$ for a point class in homology.

Use the normal cone and Behrend function of Section~\ref{scope:lifts} for an embedding $Z\hookrightarrow M$ in a smooth projective variety. Here we write $D$ for a cone component, $m_D$ for its generic length and $A_D$ for its reduced image.

Write $h^i$ for the $i$th cohomology sheaf. A perfect obstruction theory on $Z$ consists of a perfect complex $E^\bullet$ locally represented by vector bundles in degrees $-1,0$ and a map $\varphi:E^\bullet\to\mathbb L_Z$ with $h^0(\varphi)$ invertible and $h^{-1}(\varphi)$ surjective. A symmetry is an isomorphism
$\sigma:E^\bullet\to(E^\bullet)^\vee[1]$ with $\sigma^\vee[1]=\sigma$ under biduality. It forces virtual rank zero. Write $A_0(Z)_\mathbb Q$ for the Chow group of zero-cycles with rational coefficients. We use the virtual class $[Z]^{\rm vir}\in A_0(Z)_\mathbb Q$ of Behrend and Fantechi~\cite[\S5]{BF} only through its image in ordinary homology.

\begin{prop}\label{7-thm:index}
Under the critical chart hypotheses the stated orientation is continuous along the zeros. For one point~$z_K$ in each connected component~$K$ of~$Z$, writing $\chi(K,\nu_Z)=\chi(K,\nu_Z|_K)$,
\begin{equation}\label{7-eq:degree}
 \iota_*^{-1}e(s)=\sum_K\chi(K,\nu_Z)[z_K]\quad\text{in }H_0(Z^{\rm an},\Z).
\end{equation}
If~$Z$ carries a symmetric perfect obstruction theory, this equals the homology class of its virtual zero-cycle with rational coefficients.
\end{prop}

We prove the comparison principle by realizing a transverse test of the characteristic cycle as a perturbation of the original section. Only the values in pointwise cokernels must agree when passing between charts. There is no assumption that these cokernels form a bundle.

\paragraph{The Fredholm degree.}
We recall the construction for clarity about signs and compactness. Compare the localized Euler class in Brussee~\cite[Prop.~14]{Bru} and the stabilization in Cieliebak, Mundet i Riera and Salamon~\cite[Thms.~7.4--7.5, Def.~7.6]{CMS}. Restrict to disjoint neighborhoods of the finitely many connected components. Each component is path connected by triangulability of complex projective schemes on underlying spaces. It suffices to define an integer near one of them.

Choose finitely many smooth local sections with cutoffs, spanning the cokernel at each zero by compactness and openness of surjectivity. For the chosen sections $b_1,\ldots,b_l$ put $A_b a=\sum_{j=1}^l a_j b_j(b)$ for $a\in\R^l$. Thus $(D_bs,-A_b):T_b B\oplus\R^l\to F_b$ is onto at each zero. Near the compact set with~$a=0$ the space
\[
 N=\{(b,a):s(b)-A_b a=0\}
\]
is a smooth real manifold of dimension~$l$. Orient $\rho_N:N\to\R^l$, $(b,a)\mapsto a$, by the exact sequence with $[A_b]a=A_ba\bmod \operatorname{im}D_bs$
\[
 0\to\ker D_bs\to T_{(b,0)}N\to\R^l
 \xrightarrow{[A_b]}\operatorname{coker}D_bs\to0.
\]
Our determinant convention eliminates any isomorphism block using the same ordered bases related by that isomorphism. In particular for a finite square map the relative orientation is the given source and target orientation. Equivalently split off the invertible directions first and apply the ordinary finite-dimensional degree convention to the remaining equations. For a general stabilization in~\eqref{7-eq:model} eliminate~$v$ and orient the kernel of the surjection~$(d^2 W,-A_{\rm fin})$ by its ordered source and complex target, where $A_{\rm fin}:\R^l\to(\C^n)^\vee$ is the first component of $A_b$ in these coordinates. This is continuous. The rank and nullity of the Hessian are even as real dimensions, so cancellation and the minus sign give the same convention as the exact sequence. On the zero set these local conventions agree, since an invertible complex block has positive real determinant. Indeed at another zero of~\eqref{7-eq:model} the Hessian has kernel~$K'$ and induces a complex isomorphism of a complement with the annihilator of~$K'$. Cancelling it and the identity in~$v$ yields precisely~\eqref{7-eq:dual} with the stated orientations. This proves continuity of the determinant orientation, including across jumps in nullity. The orientation of the stabilization along the compact zeros extends to a neighborhood by local triviality and shrinking.

For a component $K$ of $Z$ take a relatively compact open $O_K\subset N$ with $\overline O_K\cap \rho_N^{-1}(0)=O_K\cap\rho_N^{-1}(0)=\iota(K)\times\{0\}$. Its coefficient in $e(s)$ is the ordinary degree
\[
 \deg(\rho_N,O_K,0)
 =\sum_{u\in O_K\cap\rho_N^{-1}(a)}\operatorname{sgn}\det_\R(d\rho_N)_u
\]
at any sufficiently small regular value $a$. Adding a second list of sections does not change it. The new parameter is a submersion on the enlarged manifold near the old zeros by surjectivity for the old list. Its zero fibre is the old manifold. The identity block on the parameter cancels in the oriented degree, as can also be seen by taking a regular value of the form~$(a,0)$ for the two parameters. Exchanging the lists permutes the domain and target parameters together. A common enlargement gives independence. The construction is local on the zero set.

We will use small perturbations~$s-tb'$ for a fixed smooth section~$b'$ and real~$t>0$. Their localized degrees are computed with the continued orientation. More precisely, near the compact zeros the same stabilized equation with~$t$ added is a finite-dimensional manifold submersive over~$t$. A vector field lifting~$\partial_t$ trivializes it near any relatively compact neighborhood of the original zeros after shrinking the time interval. The projection to $a$ stays nonzero on the transported boundary for small $t$, so its degree is constant. All zeros considered here stay in such neighborhoods. One can first cover the compact set by finitely many smaller coordinate neighborhoods with closures in the chart domains. Solve the invertible equation in each chart by the implicit function theorem, uniformly on closed smaller finite-dimensional balls. Any sequence of zeros as~$t\to0$ then has a subsequence approaching an original zero. This applies also to a compact interval of interpolating perturbations and to small stabilization parameters. Thus excision computes the degree by a sum of local degrees when the limiting zeros are confined to finitely many points. These arguments use no properness at infinity of the section.

\paragraph{The test cycle.}
Keep the chosen embedding $Z\subset M$ and write $d=\dim_\C M$. Use holomorphic cotangent bundles. For a reduced irreducible $A\subset M$ write $A_{\rm sm}$ for its smooth locus. Define the conormal variety and test cycle by
\begin{equation}\label{7-eq:cycle}
 \Lambda_A=\overline{\{(a,\lambda)\in T^*M:a\in A_{\rm sm},\
             \lambda|_{T_aA}=0\}},\qquad
 \Lambda=\sum_D m_D [\Lambda_{A_D}].
\end{equation}
Write $|\Lambda|=\bigcup_D\Lambda_{A_D}$ for the support. Equal components in the sum carry the sum of their multiplicities. The intersection number of~$\Lambda$ with the zero section over each connected component~$K$ is~$\chi(K,\nu_Z)$. This is Behrend's conormal formula~\cite[Prop.~1.12, Prop.~4.6, Cor.~4.7]{Beh} applied to the signed cycle~$\sum_D(-1)^{\dim A_D}m_D[A_D]$. The sign appears twice and cancels. To see the topological intersection convention, over the Nash modification of~$A$ take the annihilator of the tautological tangent plane. Its total space maps properly and with degree one to~$\Lambda_A$. Intersecting with the zero section gives the top Chern class of the dual tautological plane by the Thom class of the quotient. This is exactly the calculation of~\cite[Prop.~4.6]{Beh} and identifies the ordinary oriented intersection number. For a symmetric perfect obstruction theory the virtual degree assertion follows from~\cite[Prop.~4.16, Thm.~4.18]{Beh} separately on open and closed components.

We give details on the use of analytic charts with this algebraic cycle. They are needed even for a zero set consisting of one nonreduced point.

\begin{lem}\label{7-lem:criticalcone}
In a minimal chart~\eqref{7-eq:model} centred at~$z$, the embedding of~$Z$ extends locally to a holomorphic embedding~$j:U\hookrightarrow M$. For $t\in\C^\times$ consider the graphs of~$t^{-1}dW$ in~$T^*U$. Their specialization as $t\to0$, with complex cycle multiplicities, is the normal cone~$C_{\operatorname{Crit}(W)/U}$ embedded by~$dW$. The inverse image of this cycle under the surjection $j^*:T^*M|_U\to T^*U$, viewed in $T^*M$ over $j(U)$, equals $\Lambda$ locally near $z$.
\end{lem}

\begin{proof}
Lift local coordinates of~$M$ from the critical space to~$U$. The differential of the lift is injective at the centre because there the Zariski tangent space is all of~$T_0U$. Shrink and straighten the embedding. In product coordinates~$M=U\times\C^{d-n}$ the extra normal variables add a free factor to the normal cone by the associated graded algebra. They also add all their covector directions to each conormal. The algebraic normal cone analytifies to the analytic one since analytification is flat and commutes with quotients and powers of the ideal. Multiplicities are preserved, as one can compute them on the dense smooth parts of the reduced components by the generic ranks of successive nilpotent quotients. For a local branch the same ranks result by restriction. Thus it remains to identify the cycle in~$T^*U$.

Write a covector as $\sum_{i=1}^n\lambda_i\,dw_i$ and put $J=(\partial_1 W,\ldots,\partial_n W)$. The deformation is the closure of the graphs with parameter~$t\ne0$. Its algebra before passing to analytic germs in the new coordinates is the extended Rees algebra
\[
 \mathcal A=\OO_U[t,J/t]\subset\OO_U[t,t^{-1}],\qquad
 \mathcal A/t\mathcal A\simeq\bigoplus_{a\ge0}J^a/J^{a+1}.
\]
Indeed, the substitution $\lambda_i\mapsto\partial_i W/t$ on $\OO_U[t,\lambda_1,\ldots,\lambda_n]$ has image $\mathcal A$, and its kernel consists of the relations on the graphs for $t\ne0$. In the quotient by $t$, the coefficient of $t^{-a}$ is defined modulo $J^{a+1}$. Flatness carries the presentation to analytic germs in the fibre and parameter variables. The localized polynomial ring over the analytic base germ and the corresponding convergent local ring have the same completion, faithfully flat over both. Thus injectivity of multiplication by~$t$ and the special fibre calculation persist. Equivalently this is the analytic deformation to the normal cone for a section, as in Siebert~\cite[\S3.1, Props.~3.4--3.5]{Sie}. The total space is reduced, pure of dimension~$n+1$, and~$t$ is a non-zero-divisor. Every special component has dimension~$n$.

For the conormal assertion we include the argument for holomorphic~$W$. On the normalization of the total space, at a general point of a divisor over a special component take local coordinates~$(s,u_1,\ldots,u_n)$ with $t=s^e$, where $e\ge1$ is the order of vanishing along the divisor, absorbing a unit by a local root. This is possible by regularity in codimension one. The map from this divisor to the reduced component is generically of full rank by finiteness and characteristic zero. The cotangent symplectic form pulls back to zero on the~$u$-directions for~$s\ne0$, since each graph is closed as a one-form. Hence it vanishes there at~$s=0$ as well. Thus each reduced component is Lagrangian. It is conic, so contraction with the fibre Euler vector shows that the tautological one-form vanishes on its smooth locus. At points projecting submersively to the smooth part of the image this says exactly that the covector annihilates the image tangent. Conicity gives closed image locally by taking the zero covector, and the dimension just computed gives the full conormal closure on each branch. This proves~\eqref{7-eq:cycle} with the multiplicities of the special fibre. Compare the algebraic argument of~\cite[Thm.~4.9, Cor.~4.15]{Beh}.
\end{proof}

\subsection{Perturbing with a cotangent section}\label{7-sec:cone}

\begin{lem}\label{7-lem:cut}
One can choose a smooth section~$\eta$ of the holomorphic cotangent bundle of~$M$ whose graph meets~$\Lambda$ at finitely many transverse points in the smooth parts of the reduced components, away from their intersections. The points can also be taken over the locus where the special fibre of Lemma~\ref{7-lem:criticalcone} is Cohen--Macaulay of generic multiplicity along a single smooth reduced branch, in any of a fixed finite collection of charts covering~$Z$. At a crossing in such a chart the section $(j^*\eta)_w=\eta_{j(w)}\circ dj_w$ has the same transverse sign against the reduced cone in~$T^*U$ as~$\eta$ has upstairs.
\end{lem}
\begin{proof}
Use finitely many smooth sections spanning every fibre on the compact ambient manifold. Evaluation in the coefficients is submersive. Transversality for almost all coefficients follows by Sard's theorem on the inverse image of each smooth stratum. The singular loci, pairwise intersections and any prescribed locally analytic subsets of complex dimension less than~$d$ in the cone are avoided by dimension. Countably many smooth pieces suffice. For each special fibre exclude embedded components and the failure of local freeness of the successive nilpotent quotients on its smooth reduction, pulling these exceptional subsets back by~$j^*$. Off them the generic lengths are constant and the filtration by locally free modules on a smooth branch implies the Cohen--Macaulay property by the depth lemma. These properties are intrinsic to the cone scheme, unchanged on adding free factors. Transverse intersections are finite since the graph is compact and the full support closed. In the product coordinates of Lemma~\ref{7-lem:criticalcone} the extra base coordinates must be zero and the extra covector coordinates are unrestricted. Eliminating these directions contributes the sign of a complex identity. This proves the sign assertion.
\end{proof}

\begin{lem}\label{7-lem:localnumber}
At one such crossing, let~$\gamma=j^*\eta$. In a sufficiently small ball about its base point the degree of~$dW-t\gamma$ for small positive~$t$ is the transverse sign times the multiplicity of the cone component.
\end{lem}
\begin{proof}
The degree is the intersection of the graph of~$t^{-1}dW$ with that of~$\gamma$ in complex cotangent coordinates. In the order (graph of $t^{-1}dW$, graph of $\gamma$), subtracting the first graph gives the difference $\gamma-t^{-1}dW$. Multiplication by $-t$ preserves the real orientation in complex dimension $n$. Straighten the smooth reduced special branch at the crossing to~$\{b=0\}$ in holomorphic coordinates~$(a,b)\in\C^n\times\C^n$ centred there. The testing graph is~$a=g(b)$ by real transversality. Its orientation relative to the complex~$b$-orientation is the stated sign. Deform it to~$a=0$ by multiplying~$g$ by a number in~$[0,1]$. All limiting intersections stay at the centre, so intersection degree in a small box is constant throughout for small positive~$t$. This follows by taking a convergent subsequence on the boundary and using the closed family of Lemma~\ref{7-lem:criticalcone}. Shrinking the ball in the base makes this the entire local intersection, by continuity of the testing section.

For clarity, the holomorphic slice~$a=0$ counts the full multiplicity. Projection of the family to~$(a,t)$ is a finite map of germs by analytic finiteness~\cite[Thms.~2.7.1--2.7.2]{Gui}, since the fibre over zero is isolated. The total space is Cohen--Macaulay there since~$t$ is regular and its quotient is Cohen--Macaulay. Hence the finite module over the smooth base is free. The parameters $(a_1,\ldots,a_n,t)$ form a regular sequence on the module by the Cohen--Macaulay property. Their Koszul resolution over the base therefore gives vanishing first Tor against the residue field. Lifting a basis modulo the maximal ideal gives a surjection whose kernel is zero by Nakayama's lemma. The rank equals the special multiplicity by restriction to~$t=0$ and the filtration in Lemma~\ref{7-lem:cut}. Taking a small regular value of~$a$ on a nearby fibre therefore counts that many points, all with complex positive sign. This proves the assertion, including for nonreduced special fibres.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{7-thm:index}]
Fix the finite charts and~$\eta$ above. In each chart lift the section~$(j^*\eta,0)$ back to~$F$ by the inverse target isomorphism. Combine these lifts by a smooth real partition of unity near the compact zeros, obtaining a section~$b'$. At every zero all the lifts give the same class in the cokernel. It is the restriction of~$\operatorname{Re}\eta$ to the Zariski tangent, by~\eqref{7-eq:dual}. Neither the lifts nor the embeddings of the surrounding manifolds have to agree off the zero space.

Here is the localization argument. Suppose~$s=t b'$ has solutions tending to~$\iota(z)$ as~$t\downarrow0$. Use a minimal chart centred at~$z$, even if this is a new chart. The transverse coordinate~$v$ tends to zero. Since the Hessian at the centre vanishes, the first component of the transformed perturbation at the centre is exactly~$j^*\eta(z)$, recovered from its real part on the full tangent. Writing $(b'_1,b'_2)$ for the transformed perturbation gives $t^{-1}dW(w)=b'_1(w,v)\to j^*\eta(z)$. Lemma~\ref{7-lem:criticalcone} implies~$\eta(z)\in|\Lambda|$. The argument also works for a convergent sequence of interpolation parameters between two perturbations having the same specified cokernel values along the zeros.

Thus the degree localizes to the finitely many crossings. Around each one interpolate to the pure lift from a chosen chart in the finite cover. On a small boundary surrounding the crossing there are no zeros for small~$t$, by the same limiting argument and the compactness observation of Section~\ref{7-sec:degree}. The pure lift gives exactly the map~$(dW-tj^*\eta,v)$. Its degree uses the complex orientations in the first factor, since the determinant convention agrees with them at every zero of the unperturbed chart. Lemma~\ref{7-lem:localnumber} computes this contribution. The sum is the intersection of~$\Lambda$ with the graph of~$\eta$, equal to the zero-section intersection by the homotopy of compact graphs~$u\eta$, $0\le u\le1$. Section~\ref{7-sec:degree} now gives~\eqref{7-eq:degree}.
\end{proof}

\subsection{Normalized return and the spectral scheme}\label{scope:normalized}\label{4-sec:spectral}

Return to the geometric data of Theorem~\ref{thm:main}. In both applications $f$ has finite order $m$, $G=\langle f\rangle$ and $\delta^{(m)}=1$. The remaining assumptions differ. In this subsection impose $h^{(m)}=1$ on the transport $h=T$ in~\eqref{eq:triple}. Extend the notation of Section~\ref{scope:lifts} by $h^{(0)}=\id_E$. The return condition makes $f^j\mapsto h^{(j)}$ a $G$-linearization, and every such linearization is recovered from $h$. We require stability of the triple, testing only $G$-equivariant $\Phi$-invariant subsheaves. The underlying pair may fail to be stable. For the quotient $q:S\to S/G$ assume an ample line $H$ on $S/G$ satisfies $c_1(q^*H)=a[\omega]$ for some $a>0$. Fix the Hilbert polynomial of $E$ for this pullback.

Put $\mathcal S=[S/G]$ and $\mathcal V=[\operatorname{Tot}(K_S)/G]$. Sheaves on these stacks are equivariant sheaves upstairs. In local coordinates $z_1,z_2$ on $S$ write a point of $K_S$ as $w\,dz_1\wedge dz_2$. The differential of this tautological two-form gives the invariant volume form $dw\wedge dz_1\wedge dz_2$ on $\mathcal V$. We construct the coarse scheme of stable spectral sheaves finite over $\mathcal S$ with bundle pushforward, determinant isomorphic to the linearized $D$, and trace-free fibre action. Here we first impose stability for the reduced Hilbert polynomial. We will select the slope-stable locus below.

Use the regular generating bundle~$\Xi=\OO_S\otimes_\C\C[G]$ on~$\mathcal S$. Its restriction to every stabilizer contains all irreducible representations, as required in~\cite[Prop.~2.9]{JK}. For a bounded complex $C$ with finite-dimensional cohomology put $\chi(C)=\sum_{i\in\Z}(-1)^i\dim_\C H^i(C)$. The modified Hilbert polynomial of an equivariant sheaf $A$ is
\[
 P_A(n)=\chi\big((R\Gamma(S,A\otimes q^*H^n)\otimes\C[G]^\vee)^G\big)
 =\chi(S,A\otimes q^*H^n).
\]
Indeed taking invariants is exact by averaging, and evaluation at the identity gives the last formula. For $A$ of positive rank set $p_A=P_A/\operatorname{lc}(P_A)$, with $\operatorname{lc}$ the leading coefficient. Stability requires $p_A(n)<p_E(n)$ for $n\gg0$ for every nonzero proper equivariant $\Phi$-invariant subsheaf $A\subset E$. Equivariant slope stability implies this condition. In smaller rank the linear coefficient after cancellation of the leading term compares slopes by Riemann--Roch. Saturation cannot decrease degree and preserves invariance under both operators by clearing local denominators. In full rank a proper subsheaf has nonzero torsion quotient and hence smaller polynomial.

The algebra $\operatorname{Sym} K_S^{-1}$ acts by $e\otimes v\mapsto(\id_E\otimes v)\Phi(e)$ on $E\otimes K_S^{-1}$. This gives the spectral sheaf and is reversible by affine pushforward. It works in families since the monic characteristic polynomial annihilates the action and gives a finite support bound. The lift condition is exactly equivariance of this module. On the compactification by lines in~$\OO\oplus K_S$ with infinity divisor~$H_\infty$, extend the sheaf by zero. Apply the resolution~\eqref{3-eq:resolution}. Its differential is natural under the lifted action, and monic division works over any base, so this gives the resolution for equivariant families. In particular the sheaf is pure, since a subsheaf would push forward to a subsheaf of a bundle. Conversely a proper support avoiding infinity is finite over the base surface by affineness and properness. The compactification polarization can be taken to pull back to a positive multiple of~$H_\infty$ plus a sufficiently large pullback of~$q^*H$ in additive notation. Indeed a divisible power descends under the finite quotient, by tensoring translates with their permutation action, and ampleness follows from relative ampleness. Its infinity factor is canonically trivial on the support. Pulling back the regular generating bundle as well replaces $n$ in the polynomial above by a common positive integral multiple. The stability tests therefore agree, as in~\cite[Prop.~2.20, Rem.~2.21]{JK}.

Let $\mathcal M$ be the open of the coarse stable sheaf moduli space parametrizing sheaves avoiding infinity with bundle pushforward. With $\operatorname{Pic}(\mathcal S)$ the Picard scheme of the proper quotient stack~\cite[Cor.~2.3.7(i)]{Bro}, consider
\[
 \begin{aligned}
 B_{\rm par}&=\operatorname{Pic}(\mathcal S)\times H^0(S,K_S)^G,\\
 \rho_{\rm par}:\mathcal M&\longrightarrow B_{\rm par},
       \qquad [E,\Phi]\longmapsto([\det E],\tr\Phi).
 \end{aligned}
\]
Take the scheme fibre $\mathcal M_0=\rho_{\rm par}^{-1}(([D],0))$. Avoidance is open by properness. Bundle pushforward is open by flatness, local freeness on fibres and properness of~$S$. In particular $\mathcal M_0$ is quasi-projective. By Nironi~\cite[Thm.~6.21]{Nir} the stable stack is a~$\GG_m$-gerbe there before specifying a determinant isomorphism. In particular it has local families in the \'etale topology. To specify an isomorphism to~$D$, the ratio line is trivial locally for the faithfully flat topology by the Picard fibre condition. Trivialize its restriction at any fixed choice of a point of~$S$ locally on the base. Normalize local equivariant trivializations to this value. They agree on overlaps because all invertible functions on the product with~$S$ come from the base by~$H^0(S,\OO_S)=\C$. The scalar action on determinants is the~$r$th power, so with the isomorphism chosen the residual band is~$\mu_r$. For the normalized problem let $Z$ denote any projective open and closed union in $\mathcal M_0$ consisting of equivariantly slope-stable triples. We do not assume properness of the full scheme.

\paragraph{The symmetric obstruction theory.}
We use the relative obstruction theory of Jiang and Kundu~\cite[\S3.2, Prop.~A.6]{JK} on the stable bundle locus. Its construction follows the surface argument of Tanaka and Thomas~\cite[Prop.~5.34]{TT}. We explain the restriction and shift. Write $\mathcal F$ for a universal spectral sheaf locally on the base, and~$\pi$ for projection from the product of~$\mathcal V$ with this base to the base. Use $\perp$ here for the projection that removes the two scalar terms $\OO_S$ and $K_S$ in the surface resolution, by $u\mapsto u-r^{-1}(\tr u)\id_E$ on each endomorphism factor. The relative deformation complex before the tangent shift is
\[
 \mathcal R=\big(R\pi_*R\mathcal Hom(\mathcal F,\mathcal F)\big)^\perp .
\]
By the resolution $\mathcal R$ is the $G$-invariant derived pushforward along the surface of
\begin{equation}\label{4-eq:paircomplex}
 \End_0 E\xrightarrow{[\Phi,-]}\End_0 E\otimes K_S
 \quad\text{in degrees }0,1 .
\end{equation}
Indeed the differential on the two scalar summands is zero, and the trace splits by division by~$r$. Base line twists cancel in the endomorphisms. Equivariant simplicity kills degree zero. Serre duality with the trace pairing exchanges degrees~$i$ and~$3-i$, also on invariants, so degree three vanishes. Thus $\mathcal R^\vee\simeq\mathcal R[3]$ and $\mathcal R$ has amplitude $[1,2]$. With $\mathbb L_{\mathcal M/B_{\rm par}}$ the relative cotangent complex for $\rho_{\rm par}$, the projected relative Atiyah class of Proposition~A.6 gives, after forgetting the fibre-scaling character, the symmetric obstruction theory
\[
 \mathcal R[2]\longrightarrow\mathbb L_{\mathcal M/B_{\rm par}},
 \qquad
 (\mathcal R[2])^\vee\simeq\mathcal R[1].
\]
Its fibre cohomology in degrees~$-1$ and~$0$ consists of the first and second cohomology of the pair complex, respectively. The dual on the right is the virtual tangent complex.

Passage to the fixed fibre gives an absolute theory there. To see the local product structure, take an equivariant line $M$ near the identity of $\operatorname{Pic}(\mathcal S)$ and $\tau\in H^0(S,K_S)^G$. The transformation
\[
 (E,\Phi)\longmapsto
 (E\otimes M,(\Phi+r^{-1}\id_E\otimes\tau)\otimes\id_M)
\]
takes the fibre over $([D],0)$ to that over $([D\otimes M^r],\tau)$. It has inverse given by $(M^{-1},-\tau)$. This trivializes the family \'etale locally near $([D],0)$. Indeed the identity component of the equivariant Picard group is smooth in characteristic zero and multiplication by~$r$ has invertible differential. These operations preserve the bundle locus and stability. Thus the fibre square is Tor-independent and the relative cotangent complex restricts to the fibre cotangent complex. For the inclusion $i:\mathcal M_0\hookrightarrow\mathcal M$ with derived pullback $Li^*$ this gives $Li^*\mathbb L_{\mathcal M/B_{\rm par}}\simeq\mathbb L_{\mathcal M_0}$. The cone of the obstruction morphism stays in degrees $\le-2$ under $Li^*$, which also preserves the symmetry by perfectness. Restrict this theory to~$Z$ and write $[Z]^{\rm vir}_{\rm sp}$ for its virtual class. We use its ordinary virtual zero-cycle on this projective union, with no localization by Higgs scaling.

\subsection{All lifts and the oriented pair space}\label{7-sec:spectral}

We now use the hypotheses and notation of Section~\ref{scope:lifts}. In particular $F$ is again the scheme equalizer in the coarse pair scheme $X$, and $Z$ now parametrizes lifts without a return constraint. Stability is imposed on the pair. No polarization on $S/G$ is required.

\begin{lem}\label{7-lem:lifts}
For the stable pair stack $\cX\to X$ of Section~\ref{scope:lifts}, let $F=X^f$ and let $Z$ be the \'etale sheafification of the presheaf of isomorphism classes of lifts~\eqref{7-eq:lift} over $F$. The forgetful map $p:Z\to F$, $(E,\Phi,\alpha,h)\mapsto [E,\Phi,\alpha]$, is a $\mu_r$-torsor. Its source is projective. The stack of lifted pairs is a $\mu_r$-gerbe over $Z$. On $Z$ the iterated return is $h^{(m)}=\zeta\id_E$ for a locally constant $\zeta:Z\to\mu_r$.
\end{lem}
\begin{proof}
On an \'etale chart of $F$ choose an object of $\cX$. Its pullback by $f$ with determinant identified using $\delta$ is an object over the same map to $X$, scheme-theoretically. The isomorphisms to this object form a $\mu_r$-torsor by the gerbe assumption. Changing the original object transports $h$ by conjugation with the change of object, using its pullback on the target. Explicitly a change $u:E\to E'$ sends $h$ to $(f^*u)h u^{-1}$. Multiplying $u$ by a scalar from $\mu_r$ leaves this formula unchanged. Thus the torsors descend to a finite \'etale scheme over $F$, projective by finiteness. This construction also identifies the remaining automorphisms, giving the claimed gerbe. The iterate preserves the determinant and is an automorphism of the pair. Hence it is scalar even on nonreduced tests. For $\xi\in\mu_r$, changing $h$ to $\xi h$ changes $\zeta$ to $\xi^m\zeta$. These are $r$ different lifts over a geometric point, with $\gcd(m,r)$ lifts per value that occurs.
\end{proof}

\paragraph{Marked deformations.}
For either choice of $Z$, the preceding gerbe descriptions give \'etale local families. At a complex point $z$ with chosen representative $\tau_z$, let $\operatorname{Def}_{\tau_z}(R)$ be the set of isomorphism classes of deformations over a local Artin $\C$-algebra $R$ with residue $\C$, marked by an identification with $\tau_z$ on the closed fibre. Then
\[
 \operatorname{Def}_{\tau_z}(R)\simeq
 \operatorname{Hom}_{\mathrm{loc},\C}(\widehat{\OO}_{Z,z},R).
\]
Indeed the atlas lifting argument of Lemma~\ref{lem:completion} applies. The isomorphism torsors are trivial over such tests and all scalar automorphisms of the closed fibre lift~\cite[Tags 02HM, 04FD]{Stacks}. This applies also to the pair stack over $X$ before lifting.

Return to the all-lifts problem. For $x=[E,\Phi,\alpha]\in X$ let $\mathcal C_{E,\Phi}$ be the complex~\eqref{4-eq:paircomplex} on $S$. With $\mathbb H^i(S,-)=H^i(R\Gamma(S,-))$ denoting hypercohomology, before taking invariants one has
\begin{equation}\label{7-eq:paircomplex}
 T_x X=\mathbb H^1(S,\mathcal C_{E,\Phi}) .
\end{equation}
Indeed in local frames the transition variations form a trace-free one-cocycle and the trace-free field variations differ by its commutator with $\Phi$. Changes of frames give precisely the total coboundaries. This identification respects transport. For $x\in F$ and $z\in p^{-1}(x)$,
\[
 T_zZ\xrightarrow[\sim]{dp_z} T_xF
   =\ker(df_x-1:T_xX\to T_xX)=(T_xX)^G,
\]
by \'etaleness and the equalizer property on dual numbers. Here $f$ on $X$ denotes the action by pullback. Simplicity follows from the stable pair argument in the proof of Lemma~\ref{lem:metric}.

\paragraph{The orientation on pairs.}
Apply Proposition~\ref{prop:cot} to bundles with the \emph{trivial group} in the construction of the bundle stack. This gives the derived Artin stack $\BBu$ of Section~\ref{scope:lifts}. For the projection $q:S\times U\to U$ over a test $U$,~\eqref{eq:dual} now reads
\[
 \mathbb T_{\BBu}|_E=(Rq_*\End_0 E)[1],\qquad
 \mathbb L_{\BBu}[-1]|_E=Rq_*(\End_0 E\otimes K_S).
\]
These complexes are perfect and commute with base change. Thus the ordinary objects of $\YYu$ are the pairs. The original cyclic group $G$ still acts by pullback. Naturality of trace and integration identifies its action with the cotangent lift, preserving the canonical shifted symplectic form. For $\pi:\YYu\to\BBu$ the orientation on the reduced truncation and its fibre at $x$ are, with $A^i=H^i(S,\End_0 E)$ and exponent $-1$ denoting the dual,
\begin{equation}\label{7-eq:orientation}
 \mathcal L=\pi^*\det\mathbb L_{\BBu},\qquad
 \mathcal L_x=\bigotimes_{i=0}^2(\det A^i)^{(-1)^i}.
\end{equation}
The square identification comes from the cotangent triangle with relative term $\pi^*\mathbb T_{\BBu}[1]$ and the canonical comparison with the critical line~\cite[Thm.~4.9, (4.13)]{Kin}. The formula for the fibre follows by the dual and shift in $\mathbb L_{\BBu}$. These determinant operations are natural for the action.

\paragraph{Descent of the orientation.}
We recall the precise consequences used from critical-locus theory. The truncation acquires a $d$-critical structure with canonical line identified on the reduction with the determinant of the derived cotangent~\cite[Thm.~3.18, (3.25)--(3.28)]{BBJ}. For a local embedding with ideal $J$ in a smooth ambient scheme $U$ write $V(J)$ for the closed subscheme it defines. The structure is represented by a class
\[
 [W]\in\ker\big(\OO_U/J^2\xrightarrow{d}\Omega_U^1/J\Omega_U^1\big),
 \qquad W|_{V(J)_{\rm red}}=0 .
\]
A critical chart realizes the ideal itself as $J=(\partial_1W,\dots,\partial_{\dim U}W)$ in local smooth coordinates. The canonical line there identifies with $K_U^{\otimes 2}$ on the reduction of the critical space~\cite[Thm.~2.28]{Joy}. These structures respect symplectic isomorphisms by the uniqueness of the truncation and naturality of the determinant comparison.

Restrict to $\cX$. A scheme chart $T\to X$ \'etale with a chosen object maps \'etale to $\cX$, since the band is finite \'etale. On $T\times_X T$ the two critical structures agree after the surjective \'etale base change given by the isomorphism torsor $T\times_{\cX}T$. They therefore agree already on the overlap by the sheaf description~\cite[Prop.~2.54, Thm.~2.56]{Joy}. The same descent gives the canonical line. For $\mathcal L$ scalar inertia acts trivially by conjugation on endomorphisms, so isomorphisms of objects identify the line independently of the choice of arrow. The square isomorphism descends as well. We use $\mathcal L$ also for this line on $X_{\rm red}$. Pullback gives a genuine $G$-action on the oriented critical structure downstairs. An iterate acting by a central automorphism on a chosen lift has no effect on the line.

The oriented critical scheme thus has the perverse sheaf $\PP$ with the chart convention of Section~\ref{scope:lifts}, by~\cite[Thm.~6.9]{BBDJS}. The isomorphisms under pullback compose and on critical charts act by the usual vanishing-cycle map times the map on the orientation torsors~\cite[Prop.~4.5]{BBJ}. In particular the stated action on $\PP$ is defined without a global universal bundle. The construction uses the unlifted pair space $X$. We do not assume an identification of its vanishing cycles restricted to $F$ with those of a different critical structure on $F$.

\subsection{Critical charts for the two counting problems}\label{7-sec:germs}

In each problem let $Z$ denote its projective scheme. Use the effective gauge quotient of Section~\ref{scope:lifts} and select the smooth irreducible solutions whose triples under Theorem~\ref{thm:main} belong to $Z$. Write $Z_{\HW}$ for their image, allowing every orbit with such a representative. In either case we use the full section~\eqref{eq:hw} near $Z_{\HW}$. Whenever the kernel is identified with the tangent to $Z$, orient the real determinant by that tangent and the complex dual via~\eqref{4-eq:pair}, as in Section~\ref{scope:degree}.

\begin{prop}\label{prop:twodegrees}
Let $Z$ be the coarse scheme of the selected triples and $Z_{\HW}$ their solution classes in the effective gauge quotient. In both cases below, cutting and taking holonomy induce a homeomorphism $Z_{\HW}\simeq |Z^{\an}|$. The selected zeros form an isolated compact subset of the full irreducible zero set. The critical chart hypotheses of Section~\ref{scope:degree} hold with cokernel pairing~\eqref{4-eq:pair}.
\begin{enumerate}
\item\label{4-thm:hw} \emph{Prescribed return.}
Under the hypotheses of Section~\ref{scope:normalized}, with $Z\subset\mathcal M_0$ and $h^{(m)}=\id_E$, the tangent map is variation of the triple. Under the homeomorphism, with $\operatorname{cl}$ denoting the homology class of a zero-cycle,
\begin{equation}\label{4-eq:virtual}
 e(s;Z_{\HW})=\operatorname{cl}([Z]^{\rm vir}_{\rm sp})
 \quad\text{in } H_0(Z^{\rm an},\mathbb Q).
\end{equation}
This equality holds componentwise, including on singular and nonreduced components.
\item\label{7-thm:hw} \emph{All lifts.}
Under the hypotheses of Section~\ref{scope:lifts}, with $p:Z\to X^f$ the cover of all lifts, the tangent map is variation of the pair via $T_zZ\simeq T_{p(z)}F$. The local degree on each connected component $K$ is $\chi(K,\nu_Z)$.
\end{enumerate}
\end{prop}
\begin{proof}
In both cases the geometric points of $Z$ correspond to the selected solutions by Theorem~\ref{thm:main}. Indeed normalized equivariant stability is precisely stability of~\eqref{eq:triple} with $T=h$ and $h^{(m)}=1$. Stability of a pair before choosing a lift implies stability of every lifted triple. In the normalized case an isomorphism may be corrected to preserve a chosen determinant identification by taking a scalar root. In both cases the resulting isomorphism between metric representatives is unitary by Lemma~\ref{lem:metric}. Passing to the effective quotient removes the central automorphisms.

\paragraph{Which germ occurs.}
The stable analytic triple stack in Theorem~\ref{thm:main} has on every \'etale chart an automorphism $h^{(m)}$. It intertwines the pair and the gluing and has determinant one by the condition on $\delta$. By Proposition~\ref{prop:functor} it is a locally constant scalar in $\mu_r$, including over nonreduced parameters. Thus imposing $h^{(m)}=1$ keeps the whole germ at a normalized lift. This also follows by simplicity over the residue field and induction on Artin quotients, since the infinitesimal determinant-preserving centralizer is zero. The normalized condition is exactly descent to the finite group, so on this germ the spectral description in Section~\ref{4-sec:spectral} gives the same objects and arrows. The selected union is open there. In the other problem the condition on the underlying pair is open by assumption, and Lemma~\ref{7-lem:lifts} describes the whole space of lifts.

Thus the marked deformations of Section~\ref{7-sec:spectral} exhaust the deformations of the triple. To make the analytic identification explicit, take the holomorphic map from an \'etale local family to the finite critical space of Lemma~\ref{lem:charts} by the construction of Lemma~\ref{lem:families}. In the normalized case one can use the equivariant family itself, and in the other case use a family on the cover of lifts. The marked Artin test calculation of Lemma~\ref{lem:completion} applies by the preceding paragraph, giving an isomorphism on completions. Minimal embeddings and Krull intersection as in that lemma identify the analytic germs, including their ideals. At every nearby point the derivative on Zariski tangents is the variation of the pair modulo complex gauge. This follows by applying the same slice projection over the dual numbers. A change in the identifying frame adds an infinitesimal gauge and the centre acts trivially.

\paragraph{The real quotient.}
For the all-lifts calculation fix the central return $\zeta$ of the reference solution. Choose a scalar $a_*$ with $a_*^m=\zeta^{-1}$. Replacing $(h,\delta)$ by $(a_*h,a_*^r\delta)$ is an identification with normalized transport, meaning that both iterates are the identity. This applies on the entire open and closed part of $Z$ with this return, including all Artin deformations, by Lemma~\ref{7-lem:lifts}. On the field side tensor by the flat unitary line from the time circle with gluing $a_*$. This identifies the full sections, including the off-shell variables, with changed determinant connection. Gauge and variation bundles, pairings and symbols on endomorphisms are unchanged. Undo the tensor operation after the local computation. In particular this choice neither identifies different lifts nor introduces further weights.

In either case use the product cover of length $mL$ with its finite deck symmetry. The projection $\Pi$ of Section~\ref{sec:time} is time averaging on this cover. Lemma~\ref{lem:time} gives analytic slices for gauges near the identity. Lemma~\ref{lem:compact} excludes further identifications near the reference solution modulo the centre and separates distinct orbits. The free quotient thus has smooth slice transitions and the targets form a Hilbert bundle. In a slice about a smooth solution the gauge-fixed nonlinear remainder has order zero, so elliptic estimates give smoothness of all nearby solutions by iteration.

\paragraph{The maps along the zero set.}
The section reduction of Lemmas~\ref{lem:time}, \ref{lem:constant} and~\ref{lem:charts} gives the required local section $(dW,\id)$. We check the map on arbitrary outputs throughout this chart. In the time reduction~\eqref{eq:analytic}, the derivative of the invariant row in a complementary direction is zero at every invariant input, by commutation with $\Pi$. Thus the triangular subtraction in the proof of Lemma~\ref{lem:charts} leaves the projection $\Pi Y=(mL)^{-1}\int_0^{mL}Y(t)\,\dd t$ as surviving output at each zero, in the cut frame on the cover.

Use $Y_1$ for the pair part of $Y$ as in Section~\ref{scope:lifts}. Recall from Lemma~\ref{lem:constant} that $y=(y_0+w)\cdot g$, $L_y=(R_y^*R_y)^{-1}R_y^*$ and $H_y=1-R_yL_y$. At any nearby zero $q'=c-ix=0$ and $M(y)=0$, with $x$ here the scalar field. For a tangent kernel element the variation~$\delta y$ equals~$g^{-1}ug$ plus an infinitesimal complex gauge, with~$u=\delta w$. By the linearized moment equation~$R_y^*\delta y$ is skew, hence~$L_y\delta y$ is skew. Thus~$H_y\delta y$ is the unitary horizontal representative. It has no~$x$ or~$c$ variation. It also satisfies the full horizontal condition at this solution. The real part of the first component in~\eqref{eq:target} evaluated on~$u$ is therefore the real pairing with this representative divided by~$\sqrt2$ for the pair metric. Explicitly, set $v=H_y\delta y$. The projection $H_y$ is orthogonal and kills the infinitesimal gauge term. The spatial metric on pairs has weight two, so
\[
 \frac1{\sqrt2}\operatorname{Re}\pair{g^{-1}ug}{H_y\Pi Y_1}
  =\frac1{\sqrt2}\operatorname{Re}\pair{v}{\Pi Y_1}
  =\frac1{2\sqrt2\,L}\int_0^L
       \pair{Y(t)}{v}_{\rm spatial}\,\dd t .
\]
In the last equality the $m$ periods contribute equally since $v$ is invariant and the gluing is unitary. This recovers~\eqref{4-eq:pair}. Changing the representative of the output by an infinitesimal section value does not change the result by~\eqref{eq:lin} at this zero.

It remains to check the last finite-dimensional elimination in Lemma~\ref{lem:charts}.
In this calculation $p$ is the covector map of~\eqref{eq:restricted}. Use $C_k=V\oplus N$ with $V=\ker p'(0)$ and $N=N_k$ as in Lemma~\ref{lem:charts}. At $w=a+b(a,0)$ write $H=p'(w)$ and let $H_{IJ}$ map vectors in $J$ to represented covectors on $I$ for $I,J\in\{V,N\}$. For a represented covector $\ell$ with restrictions $\ell_V,\ell_N$ the remaining row is
\[
 \ell_V-H_{VN}H_{NN}^{-1}\ell_N .
\]
This is restriction along~$u\mapsto u-H_{NN}^{-1}H_{NV}u$, since the Hessian is symmetric. Explicitly evaluate the bilinear form on~$H_{NN}^{-1}\ell_N$ and~$H_{NN}^{-1}H_{NV}u$ in the two orders. This uses only the represented covectors. The map of vectors is precisely the derivative of the graph. Restricting further to~$\ker d^2W(a)$ proves the assertion even at jumps of rank.

Together these computations give~\eqref{7-eq:dual} in all nearby critical charts. They also recover the normalization found on horizontal representatives in Section~\ref{sec:coords}.

The real moment correction in Lemma~\ref{lem:constant} depends analytically on the parameters. Hence the point bijection and its inverse are continuous in the local presentations just constructed. The selected set is open in the irreducible zeros by the germ description, and closed by projectivity and separation of the quotient. Taking the union of its chart neighborhoods isolates it. Proposition~\ref{7-thm:index} now gives the componentwise degrees in both settings. In the normalized case the symmetric theory of Section~\ref{4-sec:spectral} gives~\eqref{4-eq:virtual}.
\end{proof}

\subsection{The relative sign and finite descent}\label{7-sec:sign}

We use the symbol orientation and row conventions of Section~\ref{scope:lifts} for both selections. In the normalized case, write $H^j(S,\End_0 E)^G$ for the lift-invariant cohomology of trace-free endomorphisms.

\begin{prop}\label{4-thm:sign}
In the normalized setting of Proposition~\ref{prop:twodegrees}(\ref{4-thm:hw}) the symbol orientation is well defined. On each component its coefficient equals the complex-covector coefficient multiplied by
\begin{equation}\label{4-eq:parity}
 (-1)^{\chi_G(E)},\qquad
 \chi_G(E)=\sum_{j=0}^2(-1)^j\dim_\C H^j(S,\End_0 E)^G.
\end{equation}
On the normalized locus both orientations are preserved by the group~$\Gamma=\{\zeta\in\C^\times:\zeta^m=\zeta^r=1\}$ acting by~$h\mapsto\zeta h$. On any~$\Gamma$-invariant selected union the equality~\eqref{4-eq:virtual} descends with finite quotient weights. For the orbit map $\rho:|Z^{\an}|\to |Z^{\an}|/\Gamma$, apply $|\Gamma|^{-1}\rho_*$ on both sides. The resulting coefficient on an orbit of components is the contribution of one representative divided by its component stabilizer order.
\end{prop}

\begin{proof}[Proof of Proposition~\ref{4-thm:sign} and the orientation comparison in Theorem~\ref{7-thm:sign}]
We first compare the orientations at a single lift in either selection. The exponent is the alternating sum of the dimensions of the invariant endomorphism cohomology. It is $\chi_G(E)$ of~\eqref{4-eq:parity} on the normalized scheme and $\chi_f(x)$ of~\eqref{7-eq:parity} on the cover over $F$.

At the reference pair $y_0$ use $w=(\alpha',\psi)$ for its variation, $x_{\rm sc}=\Lambda_\omega B/2$ for the scalar field and $c=A_t$ for the time coefficient. With $(b,c')=(\dot x_{\rm sc},\dot c)$ put $u=(c'-ib)/\sqrt2$. At a stationary solution with $x_{\rm sc}=c=0$ the infinitesimal spatial action on the pair is~$R=R_{y_0}$. In this calculation write $T=(d g)_{y_0}$ for the real derivative of $y\mapsto g_y$. For clarity in this proof the gauge adjoint row applied to~$(w,b,c')$ is
\[
 2\operatorname{skew}R^*w-\partial_t c'.
\]
The scalar linearization is~$\partial_t b-i(R^*w+(R^*w)^\dagger)$. Hence the augmented operator is
\begin{equation}\label{7-eq:operator_sign}
 P_{\rm aug}=\partial_t/\sqrt2+
 \begin{pmatrix} T&-R\\ -R^*&0\end{pmatrix}
 \quad\text{on }(w,u).
\end{equation}
The change of rows is invertible over $\R$. The determinant identification with the quotient uses the isomorphism on the gauge summand~$\mathcal D^*\mathcal D$, and identifies kernels by the horizontal inclusion and cokernels by inserting zero in the gauge row. This fixes the sign convention intrinsically on kernel and cokernel.

Replace~$\Phi$ by~$\ell\Phi$ in the spatial matrix for~$0\le\ell\le1$, keeping the connection fixed. Denote the resulting blocks by~$T_\ell,R_\ell$ and the matrix by~$H_\ell$. This is a path of operators. The intermediate fields need not solve the equations. The operator~$T_\ell$ is the real Hessian of~$\operatorname{Re}W_S$ in the real part of the pair metric, hence self-adjoint and complex antilinear. At~$\ell=0$ it exchanges the two pair types, by the formula for~$dW_S$, while~$R_{\ell=0}$ has only the first type. Thus~$\partial_t/\sqrt2+H_0$ is~$I$-linear. The principal symbol is the same throughout and for all backgrounds, since all changes of field coefficients have order zero. This proves that projection onto the~$I$-linear part preserves the symbol. The path just given computes the orientation transport of Section~\ref{scope:lifts} because its initial operator and the projected operator are joined by an~$I$-linear path with the same symbol. The triangle of paths is contractible within this affine elliptic family. All identifications are invariant under unitary gauge.

Every~$H_\ell$ is real self-adjoint for the direct sum metric in~\eqref{7-eq:operator_sign}, commutes with the gluing and is constant in time. For a smooth section $v=(w,u)$ integration in time gives
\[
 \norm{(\pm\partial_t/\sqrt2+H_\ell)v}_{L^2}^2
  =\tfrac12\norm{\partial_tv}_{L^2}^2+\norm{H_\ell v}_{L^2}^2.
\]
The cross term is a boundary difference of $\pm\operatorname{Re}\pair{v}{H_\ell v}/\sqrt2$, which vanishes by unitary gluing. The complement of the mean is therefore invertible throughout, by ellipticity and vanishing of both kernels there. It contributes no sign.

On the invariant mean use the complex structure~$J'=(i,i,-i)$ on the three source components and~$-J'$ on the target. The spatial matrix is complex linear for this choice for every~$\ell$. At~$\ell=1$ its complex orientation is the complex-covector orientation. In fact its kernel has~$u=0$, $R^*w=0$, $Tw=0$ by simplicity and~\eqref{eq:lin}. The cokernel is represented by the same spatial pair vectors. The first space has its ordinary complex structure from the holomorphic slice. The second has the opposite structure, which makes~$Y\mapsto\pair{-}{Y}$ complex linear into the complex dual. The positive real factors in~\eqref{4-eq:pair} do not change orientation.

At~$\ell=0$ write $A_1$ for the invariant $\alpha'$ space and $A_2$ for the invariant $(\psi,u)$ space, with order $k$ in the source and $k-1$ in the target. The matrix is off diagonal. The source structure~$I$ differs from~$J'$ by conjugation on~$A_2$, and the target structure~$I$ differs from~$-J'$ by conjugation on~$A_1$. Thus the orientation ratio is~$(-1)$ to the sum of complex kernel and cokernel dimensions of the block~$A_2\to A_1$. Up to fixed signs this block is
\[
 (\psi,u)\longmapsto \bp_a^*(\psi^\dagger)-\bp_a u ,
\]
where in this formula the subscript on~$\bp$ denotes the fixed slice connection. Indeed varying~$\Phi$ in~$\int_S\tr(\Phi\wedge F_a^{0,2})$ and testing on~$\alpha'$ pairs~$\psi$ with~$\bp_a\alpha'$ by exterior product. Identifying this functional by the Hermitian product sends the top holomorphic form to its adjoint~$(0,2)$-form. Since the connection is integrable, the two output summands are orthogonal. By Hodge decomposition and equivariance, with $h_j=\dim_\C H^j(S,\End_0 E)^G$ and $D_{12}:A_2\to A_1$ denoting this block,
\[
 \dim_\C\ker D_{12}=h_0+h_2,\qquad
 \dim_\C\operatorname{coker} D_{12}=h_1 .
\]
The two changes of orientation contribute $(-1)^{h_0+h_2+h_1}=(-1)^{h_0-h_1+h_2}$. Thus the relative sign is $(-1)^{\chi_f(x)}$ or $(-1)^{\chi_G(E)}$, respectively for all lifts or normalized lifts. In particular the parity is locally constant since both determinant orientations are continuous.

Finally, in the normalized case, for $\zeta\in\Gamma$ tensor by the flat unitary line glued by~$\zeta$ in the time direction, with its prescribed trivial~$r$th power. This operation induces the stated action on the gauge spaces and on the triples. All operators on endomorphisms, the metric, the pairing and the gauge-fixed symbol are unchanged under the identification. On spectral sheaves this is tensoring the linearization by the corresponding character. The map between zero spaces intertwines the actions. Both classes are preserved. A component with stabilizer of size~$b$ has~$|\Gamma|/b$ translates. The finite quotient rule follows by summation, with no freeness assumption.
\end{proof}

\begin{proof}[Degree assertions of Theorem~\ref{7-thm:sign}]
On $Z$ these signs are pulled back from $F$ since transport on endomorphisms is unchanged by scalar multiples. Local constancy descends through the surjective \'etale map. The Behrend function of $Z$ is the pullback of $\nu_F$ by \'etale invariance~\cite[Prop.~1.5]{Beh}. Thus Proposition~\ref{prop:twodegrees}(\ref{7-thm:hw}) and integration along a degree $r$ covering give
\[
 \deg e(s;Z_{\HW})=r\chi(F,\nu_F),\qquad
 \deg e_I(s;Z_{\HW})=r\chi\big(F,(-1)^{\chi_f}\nu_F\big).
\]
This proves~\eqref{7-eq:cov} and the first equality of~\eqref{7-eq:trace}. No choice of a global lift on $F$ is involved.
\end{proof}

\section{The Lefschetz formula and two rotations}\label{ch:12}

\subsection{The trace on vanishing cycles}\label{7-sec:trace}

Resume the hypotheses of Section~\ref{scope:lifts}. There are two signs in the stalk calculation. The first is the parity of the moving coordinates of a minimal chart. The second comes from comparing two square roots. We compute the second sign even when the bundle has nonscalar endomorphisms.

\begin{lem}\label{7-lem:milnor}
At $x\in F$ put $V=T_x X$, $V^G=\ker(df_x-1)$, $n=\dim_\C V$ and $d=\dim_\C V^G$. Use the forward action on $V$ and the contragredient action on its dual. Let $\epsilon_x$ be the scalar by which the generator acts on
$\mathcal L_x\otimes\det V$, where $\mathcal L$ is the orientation line on $X_{\rm red}$. Then $\epsilon_x=\pm1$ and
\[
 \Str(f^*\mid\PP_x)=\epsilon_x(-1)^{n-d}\nu_F(x).
\]
\end{lem}
\begin{proof}
Take an invariant affine neighborhood of $x$ in $X$, by intersecting finitely many translates and using separatedness. Embed it in a representation using the translates of affine generators, translating $x$ to zero. In its ideal choose a $G$-subspace lifting the space of linear terms isomorphically, by averaging a splitting. Its equations cut out a smooth invariant ambient space $U$ near $x$ of dimension $n$ by the Jacobian criterion. Shrink invariantly at each step. Let $\mathfrak m_x$ now denote the maximal ideal in $\OO_{U,x}$. The ideal $J$ of $X$ in $U$ satisfies $J\subset\mathfrak m_x^2$ at $x$. The critical structure gives an invariant class modulo $J^2$ with a regular representative whose critical ideal is $J$~\cite[Prop.~2.7]{Joy}. For such a representative $W_0$ put
\[
 W=m^{-1}\sum_{g\in G}g^*W_0,\qquad
 W-W_0\in J^2,\qquad d(W-W_0)\in J\,dJ\subset\mathfrak m_x J\,\Omega_U^1 .
\]
Here $J\,dJ$ denotes the submodule generated by $a\,db$ for $a,b\in J$. The inclusion follows from minimality, and $W(x)=0$. Its partial derivatives still generate $J$ by Nakayama's lemma. For the fibre calculation use equivariant holomorphic coordinates on $U$ about $x$, obtained by averaging a map to $V$ with identity derivative. In the splitting $V=V^G\oplus V_{\rm mov}$, with $V_{\rm mov}=\operatorname{im}(df_x-1)$, the fixed ideal of the ambient linear action is generated by the coordinates on $V_{\rm mov}$. On $V^G$ the differential $dW$ kills this summand by invariance. Restricting the gradient ideal gives
\[
 (F,x)=\big(\Crit(W|_{V^G}),0\big)
\]
as analytic germs, with their ideals. The square identification for the critical chart identifies $\mathcal L_x^{\otimes 2}$ equivariantly with $(\det V^\vee)^{\otimes 2}$. The two square-compatible identifications are elements of the line $\operatorname{Hom}(\mathcal L_x,\det V^\vee)=(\mathcal L_x\otimes\det V)^\vee$. Its character squares to one, hence equals its inverse. The action on their sign line is precisely $\epsilon_x$~\cite[Prop.~4.5]{BBJ}.

For the untwisted calculation choose an invariant Hermitian norm, a sufficiently small closed ball and then a sufficiently small nonzero value for both Milnor fibres simultaneously. With radius $\rho$ and nearby value $t$, the two fibres are
\[
 B_W=\{v\in V:\|v\|\le\rho,\ W(v)=t\},
 \qquad B_{W|_{V^G}}=B_W\cap V^G=B_W^f .
\]
The fibre of a constant germ is empty. Choose $t$ to be a regular value with transverse boundary for each nonconstant germ. A smooth inward vector field averaged over $G$ pushes the boundary into the interior, so open and closed Milnor fibres have equivariantly isomorphic cohomology. The nearby-cycle stalk is the cohomology of this fibre, compatibly with the action. Indeed in the description on the universal cover of the punctured disc, restriction to a chosen lift of the value commutes with the action, which is trivial on the disc. Use the specialization triangle~\cite[Cor.~4.13, (14), Ex.~4.18]{Max}. For a compact Milnor fibre $B$ set $\chi(B)=\chi_c(B)$. The untwisted supertrace is
\[
 (-1)^n\big(1-\Str(f^*\mid H^\bullet(B_W,\C))\big)
 =(-1)^n\big(1-\chi(B_W^f)\big).
\]
For the second equality apply the local trace formula of Ike, Matsui and Takeuchi~\cite[Thms.~2.3, 2.14]{IMT} to the constant sheaf of the compact subanalytic fibre extended by zero in $V$. The fixed subspace is smooth and all normal eigenvalues are roots of unity different from one, outside $[1,\infty)$. The trace function on the fixed subspace is the indicator of $B_W^f$. Finally the analytic critical-locus formula~\cite[Thm.~4.7]{JS} gives $\nu_F(x)=(-1)^d(1-\chi(B_W^f))$. Multiplying by the twist proves the lemma.
\end{proof}

\begin{lem}\label{7-lem:character}
In the preceding notation,
$\epsilon_x(-1)^{n-d}=(-1)^{\chi_0-\chi_f(x)}$.
\end{lem}
\begin{proof}
Keep the forward action convention. Inverting all characters gives the same signs. Use~\eqref{7-eq:paircomplex} for the tangent of the pair scheme. The two trace-free terms of~\eqref{4-eq:paircomplex} come respectively from the fixed determinant and the trace-free field. For $A^j=H^j(S,\End_0E)$ let $B_\Phi:A^1\to(A^1)^\vee$ be the map induced by $[\Phi,-]$ followed by Serre duality. The hypercohomology sequence of $G$-modules begins
\[
 0\longrightarrow A^0\longrightarrow (A^2)^\vee
 \longrightarrow V\longrightarrow A^1
 \xrightarrow{\ B_\Phi\ }(A^1)^\vee .
\]
The first arrow is injective by simplicity of the pair. The map $B_\Phi$ is symmetric since on Dolbeault representatives $u,v$ of classes in $A^1$ its pairing is, up to the common Serre sign,
\[
 (u,v)\longmapsto \int_S\tr\big(\Phi\wedge(u\wedge v+v\wedge u)\big),
\]
by cyclicity with exterior signs. It is $G$-invariant. Write $Q_\Phi=A^1/\ker B_\Phi$ for the quotient with its induced nondegenerate symmetric form.

By~\eqref{7-eq:orientation} and the exact sequence,
\[
 \mathcal L_x=\frac{\det A^0\det A^2}{\det A^1},\qquad
 \det V=\frac{\det A^1}{\det A^0\det A^2\det Q_\Phi},
 \qquad \mathcal L_x\otimes\det V=(\det Q_\Phi)^\vee
\]
as representation lines, with division denoting tensoring by the dual. For any finite-dimensional $G$-module $U$ write $b(U)=\dim_\C U-\dim_\C U^G$. Reciprocal eigenvalues on $Q_\Phi$ have equal multiplicity since the form is invariant. Only the $-1$-eigenspace affects its determinant, so $\epsilon_x=(-1)^{b(Q_\Phi)}$. Exactness of taking invariants now gives
\[
 n-d+b(Q_\Phi)=b(A^2)-b(A^0)+b(A^1)
 \equiv\chi_0-\chi_f(x)\pmod 2 .
\]
This proves the claim. In particular discarding the orientation torsor in a minimal chart would omit the determinant of the nondegenerate quotient.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{7-thm:sign}]
The lemmas prove~\eqref{7-eq:stalk}. For clarity we spell out why integration of this identity gives the compactly supported trace even for a nonproper $X$. Pass to the reduced spaces for topological sheaves. The finite quotient $q:X_{\rm red}\to X_{\rm red}/G$ exists by quasi-projectivity. Proper base change identifies the stalk of $Rq_*\PP$ with the direct sum of the stalks on the orbit. The generator acts over the identity of the quotient, permuting the summands. Thus for any $x\in X$,
\[
 \Str\big(f^*\mid(Rq_*\PP)_{q(x)}\big)=
 \begin{cases}
 \Str(f^*\mid\PP_x),& f(x)=x,\\
 0,& f(x)\ne x .
 \end{cases}
\]
The supertrace of an endomorphism of a bounded constructible complex over the identity is the Euler integral of its stalk supertraces. Indeed stratify for the cohomology sheaves and subdivide into finitely many locally closed contractible cells. On a cell the cohomology sheaves are constant and compactly supported cohomology contributes its Euler sign. Additivity follows by the long exact sequences for the filtration and the cohomology-sheaf spectral sequence. Equivalently use a triangulation of a compactification compatible with the boundary and the strata. The singleton orbits form the image of $F_{\rm red}$, homeomorphic to it since the quotient is finite. With $\int_F a\,d\chi_c=\sum_{c\in a(F)}c\,\chi_c(a^{-1}(c))$ for a constructible function $a:F\to\C$ of finite image, we obtain
\[
 L(f,\PP)=\int_F\Str(f^*\mid\PP_x)\,d\chi_c(x).
\]
Substitute~\eqref{7-eq:stalk} and the weighted degrees from Section~\ref{7-sec:sign}. This proves~\eqref{7-eq:trace}.
\end{proof}

\begin{prop}\label{7-prop:iterates}
Suppose the coarse pair scheme $X$ of Theorem~\ref{7-thm:sign} is projective. For positive integers $a$ let $N_a=N_I(f^a;X)$ using the determinant lift $\delta^{(a)}$. Write $\mu$ for the M\"obius function defined by $\sum_{a\mid k}\mu(a)=\mathbf 1_{\{k=1\}}$, with all divisors positive. For every integer $k\ge1$,
\[
 \sum_{a\mid k}\mu(k/a)N_a\ \in\ k\Z .
\]
The sum vanishes if $k$ does not divide $m$.
\end{prop}
\begin{proof}
For $a\ge1$ the order of $f^a$ is $m/\gcd(m,a)$. The lift $\delta^{(a)}$ has identity return after this many steps since $m\mid am/\gcd(m,a)$, and $X^{f^a}$ is projective as a closed subscheme of $X$. Thus~\eqref{7-eq:trace} applies to every power. The cohomology action for a power is the corresponding power of one operator by functoriality of the orientation. The virtual character, including the fixed sign, is integer-valued on all powers by~\eqref{7-eq:trace} and~\eqref{7-eq:cov} with the component signs. In Fourier inversion on the cyclic group the signed multiplicities of primitive $e$th roots are therefore equal for each $e\mid m$, by cyclotomic Galois symmetry. The sum of the $a$th powers of all primitive $e$th roots is $\sum_{j\mid e,\ j\mid a}j\mu(e/j)$ by inversion from all $e$th roots. Writing $u_e$ for this common signed multiplicity, put $c_j=\sum_{j\mid e\mid m}u_e\,\mu(e/j)$ for $j\mid m$ and $c_j=0$ otherwise. We obtain
\[
 N_a=\sum_{j\mid a}j c_j,\qquad
 \sum_{a\mid k}\mu(k/a)N_a
 =\sum_{j\mid k}j c_j\sum_{j\mid a\mid k}\mu(k/a)=k c_k .
\]
This proves both assertions.
\end{proof}

\begin{example}\label{7-ex:cusp}
Let $Y$ be the derived zero locus of $x^2+y^3$ on $\C^2$ and consider $T^*[-1]Y$ with involution induced by $(x,y)\mapsto(-x,y)$. This tests the local argument independently of surface realizability. The involution fixes the multiplier $p$ dual to the equation. The critical presentation is
\[
 W=p(x^2+y^3),\qquad (x,y,p)\in\C^3 ,
\]
with the ambient orientation by~\cite[Lems.~2.7, 2.19]{Kin}. The base equation has trivial character and both the canonical root and $dx\wedge dy\wedge dp$ have character $-1$ at the fixed points, so there is no additional character in this three-dimensional chart.

The critical ideal is $(x^2+y^3,2px,3py^2)$. On the fixed plane the potential is $py^3$. At $(0,0,1)$ the restricted Milnor fibre has Euler characteristic three, by absorbing a local cube root of $p$ into $y$. The fixed Behrend value is $-2$, whereas the ambient stalk supertrace is $+2$. The minimal chart has coordinates $y,p$, both fixed, since the quadratic $x$ direction can be eliminated. Its orientation torsor has character $-1$ and supplies the necessary correction.

At the origin the three-dimensional chart is minimal. The restricted fibre $py^3=t$ in a ball of radius $\rho$ is an annulus for small nonzero $t$, since $|y|^2+|t|^2|y|^{-6}\le\rho^2$ cuts out a closed interval of positive radii. The fixed Behrend value is now $1$ and the stalk trace is $-1$. Along the same fixed line the two signs in Lemma~\ref{7-lem:milnor} both change, with constant product.
\end{example}

\subsection{All lifts for two rotations}\label{7-sec:examples}

We apply the extension calculation of Section~\ref{sec:ex} with \emph{all} extension classes. Here the determinant lift comes from the ordinary coordinate frames and both rotations have finite order. We first show that the extensions exhaust the prescribed numerical data.

\begin{prop}\label{7-thm:example}
On $S=\mathbb P^1\times\mathbb P^1$ with product polarization $\OO(5,3)$ write $\chi(E)=\chi(S,E)$ and take $\operatorname{rk}E=2$, $\det E\simeq\OO(5,-3)$ and $\chi(E)=-5$. In homogeneous coordinates $([X_1:Y_1],[Z_1:W_1])$ put $u=X_1/Y_1$, $v=Z_1/W_1$. Use the determinant lift on $\OO(1,-1)\otimes\OO(4,-2)$ from the two tensor lifts fixing $Y_1 W_1^{-1}$ and $Y_1^4 W_1^{-2}$ over $Y_1W_1\ne0$. The coarse space of all stable pairs is $\mathbb P^3$. For $f(u,v)=(-u,v)$, $(N_I,N_{\ct})=(4,-4)$. For $f(u,v)=(qu,qv)$ with $q$ a primitive fifth root of unity, $(N_I,N_{\ct})=(4,0)$. These counts exhaust the irreducible solutions with these data. The two central returns $+1$ and $-1$ each contribute $2$ to $N_I$ in both cases.
\end{prop}

\begin{proof}
Use the product form $\omega=5\omega_1+3\omega_2$ with unit-area Fubini--Study forms on the factors and the bundles $A=\OO(1,-1)$, $C=\OO(4,-2)$ and $D=A\otimes C$ of Proposition~\ref{prop:pencilcalc}. For $f(u,v)=(qu,sv)$ with $q,s$ roots of unity and $m=\operatorname{ord}(f)$ use the tensor lifts $h_A^0,h_C^0$ fixing the frames over $Y_1W_1\ne0$, and $\delta=h_A^0\otimes h_C^0$. They are unitary for the product metrics and have trivial return. The determinant curvature is primitive, and $A,C,K_S$ have degrees $-2,2,-16$.

\paragraph{Exhaustion.}
In fact consider a torsion-free $E$ of rank two with these determinant and Euler data and a pair semistable for slope, even if tested only against subsheaves invariant under both $\Phi$ and a specified lift. A saturated rank-one subsheaf $L\subset E$ of positive degree would be unique. Two generically distinct ones give a determinant of positive degree mapping into $D$, and two with identical generic fibre coincide by saturation. Thus it is preserved by transport when present. The composite $L\to E\otimes K_S\to(E/L)\otimes K_S$ vanishes since $\deg((E/L)\otimes K_S)=-\deg L-16<\deg L$. Thus $L$ would violate the assumed semistability. Hence $E$ is semistable and $\Phi=0$ by semistability and the negative canonical degree. The same conclusion holds for a stationary metric solution by the quiver theorem used in the proof of Lemma~\ref{lem:metric}.

Put $E'=E^{\vee\vee}$ and $\ell=\operatorname{length}(E'/E)$. The double dual is a bundle on the smooth surface, semistable by intersection with $E$. For integers $a,b$ put $E'(a,b)=E'\otimes\OO(a,b)$. We have $\chi(E')=-5+\ell$ and
\[
 \chi(E'(a,b))=\chi(E')-a+7b+2ab .
\]
Indeed increasing $a$ by one adds the Euler characteristic on the corresponding vertical fibre, $2-3+2b$, and increasing $b$ adds $2+5+2a$ on the horizontal fibre. Thus $\chi(E'\otimes A^{-1})=1+\ell$ and its second cohomology vanishes by Serre duality and slopes since $\operatorname{Hom}(E',A\otimes K_S)=0$. There is a nonzero map $A\to E'$. Its saturation is a line bundle by reflexivity. A nonzero divisorial gain has degree at least three, contradicting semistability. Hence this is the saturated subline. The quotient has the form $C\otimes I_B$ with $I_B$ the ideal of a zero-dimensional subscheme $B\subset S$, and
\[
 \operatorname{length} B=\chi(A)+\chi(C)-\chi(E')=-\ell .
\]
Both lengths vanish. We obtain a nonsplit extension
$0\to A\to E\to C\to0$, since splitting would destabilize. Conversely every such extension is stable by Proposition~\ref{prop:pencilcalc}.

\paragraph{The moduli scheme.}
In families the field vanishes as well. The perfect pushforward of $\End_0 E\otimes K_S$ has vanishing zeroth cohomology on every geometric fibre by slope. Locally it can therefore be represented in strictly positive degrees by splitting off isomorphism blocks in a bounded finite free complex. By the ordinary version of Proposition~\ref{prop:pencilcalc}, the coarse scheme is $X=\mathbb P(V)$ for $V=\Ext^1(C,A)$ and the determinant gerbe parametrizes square roots of its tautological line. In particular the gerbe has no global object, since this line has odd degree on a projective line.

For the sign we also need the endomorphism cohomology. All extensions from $C$ to $A$ outside degree one vanish and $A^\vee\otimes C$ is acyclic, as in Proposition~\ref{prop:pencilcalc}. Thus
$R\operatorname{Hom}(A,E)=\C$ and
$R\operatorname{Hom}(C,E)$ has just $V/\C e$ in degree one for extension class $e$, since the boundary sends $1$ to $e$. The restriction of $\id_E$ generates $\operatorname{Hom}(A,E)$, so applying $R\operatorname{Hom}(-,E)$ gives
\[
 H^0(S,\End_0 E)=H^2(S,\End_0 E)=0,\qquad
 H^1(S,\End_0 E)=V/\C e
\]
as vector spaces. In particular $\chi_0=-3$.

\paragraph{Weights and counts.}
Use the basis $u^{-j}Y_1^{-3}Z_1,u^{-j}Y_1^{-3}W_1$ for $j=1,2$ from the extension calculation. Transport on $V$ in the original end frames sends $u^{-j}$ times $Z_1,W_1$ to the same elements multiplied by $s q^{-j},q^{-j}$ respectively. For this transport $T_V$ let $V_\lambda=\ker(T_V-\lambda\id_V)$ and $d_\lambda=\dim_\C V_\lambda$, with $\lambda$ ranging over distinct eigenvalues. In an affine chart whose nonzero denominator has weight $\lambda$, the coordinate $z_\mu$ coming from a vector of weight $\mu$ satisfies $(\mu/\lambda-1)z_\mu=0$ on the fixed scheme. Hence $F=\coprod_\lambda\mathbb P(V_\lambda)$ scheme-theoretically. Over an eigenline the end lifts must have the form
\[
 (a h_A^0,a^{-1}h_C^0),\qquad a^2=\lambda,
\]
since the subline is canonical and the extension class must be unchanged by the corrected transport $a^{-2}\lambda$. Conversely the invariant Laurent cocycles glue the lifts. They are unique for prescribed ends since $\operatorname{Hom}(C,A)=0$. The coefficient $a$ on the evaluation line is intrinsic and varies algebraically, so both choices give separate sheets over each projective space. Their iterates are $a^m\id_E$ since $a^{2m}=1$.

At $[e]\in\mathbb P(V_\lambda)$ the pair tangent is $A^1$ by~\eqref{7-eq:paircomplex}, since $\Phi=0$ and $H^0(S,\End_0 E\otimes K_S)=(A^2)^\vee=0$. Its invariant space is $\operatorname{Hom}(\C e,V_\lambda/\C e)$, of dimension $d_\lambda-1$. Thus $\chi_f=1-d_\lambda$. Smoothness gives $\nu_F=(-1)^{d_\lambda-1}$ there~\cite[Prop.~1.5]{Beh}. Since the topological Euler characteristic is $\chi_c(\mathbb P(V_\lambda))=d_\lambda$, the two lifts and the scalar weight $1/2$ give block contribution
\[
 (N_I,N_{\ct})_\lambda=
 \tfrac{2}{2}\,d_\lambda\big(1,(-1)^{d_\lambda-1}\big).
\]
In the second row below $q$ is primitive of order five.
\[
\begin{array}{c|c|c|r|r}
 (q,s)& \text{eigenvalues}& \text{dimensions}& N_I&N_{\ct}\\ \hline
 (-1,1)&1,-1&2,2&4&-4\\
 (q,q)&q^{-2},q^{-1},1&1,2,1&4&0
\end{array}
\]
For the involution both lifts over an eigenline return its eigenvalue, so the two sectors each contribute $2$ to $N_I$. For the odd order each block has one lift of each return, again giving $2$ per sector.

There is a separate check on the trace. The pair space is smooth and the orientation line identifies with its canonical bundle equivariantly since $A^0=A^2=0$ and the tangent is $A^1$. The square identification differs from the one on the zero chart by at most a constant unit on projective space, removable by a constant square root. Thus $\PP=\C_X[3]$ with the ordinary action. The hyperplane class generates cohomology, so $L(f,\PP)=-4$ in both cases, as required by~\eqref{7-eq:trace}.
\end{proof}

\paragraph{Normalized contributions for the involution.}
Apply Section~\ref{scope:normalized} to count only lifts with return $+1$ for the involution. The quotient map squares the first coordinate and fixes the second, so $\OO(5,6)$ on the quotient pulls back to $\OO(10,6)$. In the first row of the table only $\lambda=1$ gives this return. The choices $a=1,-1$ give two disjoint copies of $\mathbb P^1$, exchanged by the nontrivial character. They are open and closed in the normalized scheme, since they are open there by pair stability and the calculation of the fixed scheme, and closed by projectivity and separation. Each has complex-covector degree $-2$ by smoothness and symbol degree $2$ by $\chi_G(E)=-1$. In the order of the table (symbol, complex covector), the total is $(4,-4)$ before division and $(2,-2)$ after division by the character group of Proposition~\ref{4-thm:sign}. In Theorem~\ref{7-thm:sign} the division by $r$ instead restores automorphism weights for \emph{all} lifts.

\begin{example}\label{4-ex:fixed}
On the same surface use the factor swap $f(p,q)=(q,p)$ and the product form $\omega=\omega_1+\omega_2$. Let
\[
 E=\OO(1,-1)\oplus\OO(-1,1),\qquad \Phi=0
\]
and let~$h$ exchange the summands into~$f^*E$. Prescribe its induced determinant lift. The return is one and the direct sum metric solves the moment equation. The two degree-zero lines have no cross maps. An equivariant endomorphism must therefore be diagonal with equal entries, so the solution is irreducible and Lemma~\ref{lem:metric} applies. Yet~$\operatorname{diag}(i,-i)$ is a determinant-one intertwiner from~$h$ to~$-h$. Thus the character action has a stabilizer even on the simple locus. This example makes no compactness claim.
\end{example}

\paragraph{Scope of the counts.}
The degrees use compact selected loci of bundles. The homology comparison in~\eqref{4-eq:virtual} uses a symmetric obstruction theory on the normalized quotient, whereas~\eqref{7-eq:trace} uses the vanishing cycles of the unlifted pairs. Neither formula requires a compactification by torsion-free sheaves. They give no count on such a boundary or on a general noncompact family with infinite-order return.

\clearpage
\phantomsection
\hypertarget{stack-guide}{}
\section*{Notation and conventions}
\addcontentsline{toc}{section}{Notation and conventions}
The last column links to a definition or a formula. Parentheses indicate equation numbers. For a derived stack $W$, write $t_0W$ for its classical truncation and $T^*[n]W$ for its $n$-shifted cotangent stack when $\mathbb L_W$ is perfect.

\begingroup
\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.4}
\newcommand{\nhead}[1]{\par\medskip\phantomsection\addcontentsline{toc}{subsection}{#1}\noindent{\normalsize\bfseries #1}\par\smallskip}
\newcommand{\nrow}[3]{\raggedright $#1$ & \raggedright #2 & #3\\[4pt]}
\newcommand{\nsec}[1]{\S\ref{#1}}
\newcommand{\nthm}[1]{\hyperref[#1]{Thm.~\ref*{#1}}}
\newcommand{\nbar}[1]{\multicolumn{3}{@{}l}{\itshape #1}\\[1pt]}
\newenvironment{nlist}{\par\noindent\begin{tabular}{@{}p{.213\linewidth}p{.628\linewidth}r@{}}\toprule
\textbf{Symbol}&\textbf{Convention}&\textbf{Location}\\\midrule}{\bottomrule\end{tabular}\par}

\nhead{Moduli stacks}
\begin{nlist}
\nbar{Fixed determinant, ordinary families}
\nrow{\Real}{Irreducible Haydys--Witten solutions on $M_f$ with unitary gauge arrows, on real analytic tests.}{\nthm{thm:main}}
\nrow{\Mix}{Integrable pairs with compatible time connection, up to complex gauge, on the same real tests. The transported triples are stable.}{\eqref{eq:mixed}}
\nrow{\Alg,\ \Alg^{\an,s}}{Algebraic triples $(E,\Phi,T)$ with determinant identification, and the stable open in the analytification of the Deligne--Mumford locus.}{\eqref{eq:triple}}
\nbar{Fixed determinant, derived families}
\nrow{\BB}{Derived algebraic stack of rank $r$ bundles on $S$ with $H$-linearization and equivariant determinant $D$.}{\nthm{thm:cover}}
\nrow{\YY=T^*[-1]\BB}{Equivariant bundles with a derived trace-free $K_S$-valued field. Evaluation at $b$ gives the lift $T$.}{\eqref{eq:classcover}}
\nrow{\Sol}{Real analytic stack of fields with a null homotopy of the equation and irreducible reduction, up to unitary gauge.}{\nthm{thm:global}}
\nrow{\Hol,\ \Hol_\R}{Invariant spatial fields with stable reduction and complex frame changes on complex analytic tests, and their realification.}{\nthm{thm:hol}}
\nrow{\mathcal Y^s,\ \mathcal Y_\R^s}{Complex and real analytic realizations of $\YY$ with stability tested on triples at $b$. The comparisons are $\Hol\simeq\mathcal Y^s$ and $\Sol\simeq\mathcal Y_\R^s$.}{\eqref{eq:enh}}
\nbar{Unrestricted determinant and complex transport}
\nrow{\mathcal B}{Derived stack of rank $r$ bundles on $S$ without a lift or a determinant constraint.}{\nsec{3-sec:loops}}
\nrow{\mathcal P_{\rm c}(W)}{Perfect complexes on $W$ with relatively proper support.}{\nsec{3-sec:loops}}
\nrow{\mathfrak P,\ \mathfrak S}{Objects of $\mathcal P_{\rm c}(X)$ and $\mathcal P_{\rm c}(Y)$ whose derived pushforwards to $S$ lie in $\mathcal B$, for $X=\operatorname{Tot}_S K_S$ and $Y=X\times\GG_m$.}{\nsec{3-sec:loops}}
\nrow{\mathfrak H_f=\mathcal L_f\mathfrak P}{Twisted loops in $\mathfrak P$. A point carries a path from the spectral object to its pullback by $f$.}{\eqref{3-eq:loop}}
\nbar{Fixed determinant, before choosing a lift}
\nrow{\BBu,\ \YYu}{Bundles with determinant identified with $D$, and their shifted cotangent stack $T^*[-1]\BBu$ of pairs $(E,\Phi)$ with trace-free field.}{\nsec{scope:lifts}}
\nrow{\cX}{Chosen open of $t_0\YYu$ with stability imposed on the pair itself. Its coarse scheme is denoted by $X$ in the counting problem.}{\nsec{scope:lifts}}
\end{nlist}
\clearpage
\nhead{Fields, triples and group actions}
\begin{nlist}
\nbar{Surface and mapping torus}
\nrow{S,\ \omega,\ K_S}{Polarized smooth projective surface, its K\"ahler form and its canonical line $\bigwedge^2\Omega_S^1$.}{\nsec{scope:stable}}
\nrow{f,\ L,\ M_f}{Holomorphic isometry, period and mapping torus obtained by identifying $(p,L)$ with $(f(p),0)$.}{\nsec{scope:stable}}
\nrow{D,\ \delta,\ D_f}{Determinant line on $S$, its unitary holomorphic lift $D\to f^*D$ and the glued line on $M_f$.}{\nsec{scope:stable}}
\nrow{\mathcal E,\ A,\ B}{Hermitian bundle on $M_f$, unitary connection and horizontal self-dual two-form with skew-Hermitian coefficients.}{\eqref{eq:hw}}
\nrow{a,\ c,\ \bp_a}{Spatial connection, time coefficient $\nabla_{A,t}-\partial_t$ and spatial Dolbeault operator $\nabla_a^{0,1}$.}{\nsec{scope:stable}}
\nrow{\mathcal C_k,\ \mathcal F_{k-1}}{Sobolev configuration and output spaces of the Haydys--Witten section $s$, of orders $k$ and $k-1$.}{\eqref{eq:hw}}
\nrow{\mathcal G_{k+1},\ \mu_r}{Determinant-one unitary gauges of order $k+1$ and the scalar stabilizer at an irreducible solution.}{\nsec{scope:stable}}
\nrow{\mathcal H,\ W_S}{Real functional on spatial fields and holomorphic functional $\int_S\tr(\Phi\wedge F_a^{0,2})$ on pairs.}{\eqref{eq:realsplit}}
\nrow{x,\ \Phi,\ y}{The fields $\Lambda_\omega B/2$ and $B^{2,0}/\sqrt2$, and the spatial pair $y=(\bp_a,\Phi)$. The coefficient $x$ of $\omega$ is also denoted by $x_{\rm sc}$.}{\nsec{sec:metric}}
\nrow{\kappa(y),\ M(y)}{Integrability pair $(F_a^{0,2},\bp_a\Phi)$ and moment map $i\Lambda_\omega F_a+[p,p^\dagger]$ for $\Phi=p\theta$ in a unit frame $\theta$.}{\nsec{sec:metric}}
\nrow{R_y,\ u}{Infinitesimal complex gauge action $\xi\mapsto(\bp_a\xi,[\Phi,\xi])$ and time coefficient $u=c-ix$.}{\nsec{sec:time}}
\nbar{Triples and linearizations}
\nrow{E,\ \Phi,\ T,\ \alpha}{Bundle on $S$, trace-free $K_S$-valued endomorphism, intertwiner $E\to f^*E$ and identification $\det E\simeq D$.}{\eqref{eq:triple}}
\nrow{\mu(A),\ s}{Slope $\deg A/\operatorname{rk}A$ of a subsheaf. The superscript $s$ tests slope stability on saturated subsheaves of smaller positive rank preserved by $\Phi$ and $T$.}{\nsec{scope:stable}}
\nrow{C_{\Phi,T},\ \mathrm{simp}}{Endomorphisms intertwining $\Phi$ and $T$. Simplicity means $C_{\Phi,T}=\C\,\id_E$ on complex fibres.}{\nsec{scope:stable}}
\nrow{G,\ G_c,\ a}{Diagonalizable group, maximal compact subgroup and a dense generator of $G_c$ inducing $(f,\delta)$.}{\nsec{scope:stable}}
\nrow{H,\ \pi,\ b}{In Theorem~\ref{thm:cover}, the cover $G^0\times\Z/(rd)$, map $\pi:H\to G$ and chosen lift of $a$, with $d=|\pi_0G|$.}{\eqref{eq:cover}}
\nrow{T_g,\ T_b}{Transport $E\to g^*E$ of an $H$-linearization and its value $T$ at $b$.}{\nsec{sec:cover}}
\nrow{\mathcal R_U,\ \mathcal R}{Gerbe of square roots of $\OO_{\mathbb P(U)}(-1)$ in the extension example and its specialization to a pencil.}{\nsec{sec:ex}}
\end{nlist}
\clearpage
\nhead{Derived tests and differential forms}
\begin{nlist}
\nbar{Test algebras and simplicial fields}
\nrow{(Z,A)}{An analytic test with space $Z$ and sheaf $A$ of nonpositively graded commutative dg algebras.}{\nsec{scope:analytic}}
\nrow{A_{\langle n\rangle},\ I}{The truncation $\tau_{\ge -n}A$ and the ideal $\ker(A\to H^0A)$, respectively.}{\nsec{scope:analytic}}
\nrow{A_\C,\ W_\R}{For a real test, $A_\C=A\otimes_\R\C$. The realification of a complex stack $W$ has $W_\R(Z,A)=W(Z,A_\C)$.}{\nsec{scope:hol}}
\nrow{(-)^\#,\ \RG(Z,-)}{Hypersheafification on opens of $Z$ and derived global sections. Thus $\Sol(Z,A)=\RG(Z,\Sol(A))$.}{\nsec{scope:analytic}}
\nrow{R_j,\ \partial}{The simplex algebra $\OOm(\Delta^j)\otimes A$ and its total differential, with simplex forms first.}{\nsec{scope:analytic}}
\nrow{v,\ \eta,\ \mathcal Q_j}{The gauge groupoid in simplex degree $j$ has objects $(v,\eta)$ of degrees $0,-1$ with $\partial v=0$ and $\partial\eta=-s(v)$.}{\eqref{eq:zero}}
\nrow{\sigma_h,\ D',\ \Psi}{Transport $\sigma_h(u)=h^{-1}(f^*u)h$ fixes the spatial data $D'=\partial+\bp_0+\beta$ and $\Psi$ of degrees $1$ and $0$.}{\eqref{eq:hol}}
\nbar{Marked lifts and their local models}
\nrow{\widehat{\Hol}_y(B)}{Marked lifts of $y$ to $B$. A marking identifies the reduction with $y$ and is part of the data.}{\nsec{scope:hol}}
\nrow{\widehat{\Sol}^{\,\C}_x(B)}{Marked solutions of the complex Taylor extension at $x$, with holomorphic and conjugate factors.}{\eqref{eq:double}}
\nrow{\Lie_{\HW},\ \Lie_{\rm stat}}{The graded equation with gauge variable on the mapping torus and its stationary restriction.}{\eqref{eq:zig}}
\nrow{\mathfrak c,\ \fix_\R}{The constrained stationary model and the invariant pair Lie algebra viewed over $\R$.}{\eqref{eq:zig}}
\nrow{\mathcal L_J,\ L_J}{Marked equivariant pair lifts on the affine intersection $U_J$ and their two-row linear complex.}{\nsec{sec:aff}}
\nrow{\mathcal Q_J,\ \mathcal P_{\rm inv}}{Marked invariant lifts on spatial germs along $F_J$ and on all of $S$, respectively. Here $J$ indexes an intersection.}{\eqref{eq:spacecompare}}
\nbar{Variations and one-forms}
\nrow{A\ltimes N,\ \LA_A}{The split square-zero extension by $N$ used for variations and the analytic cotangent complex of $A$.}{\nsec{sec:forms}}
\nrow{E(p),\ C(p)}{The shifted forms $\Omega^p[p]$ on a free resolution and the completed complex of closed forms of weight $p$.}{\nsec{scope:hol}}
\nrow{\dtest,\ \dR}{Analytic exterior differentiation before and after shifting by weight. The latter has degree $-1$.}{\nsec{scope:hol}}
\nrow{\lambda_{\YY},\ \lambda_{\YY}^{\an}}{The tautological one-form on $\YY=T^*[-1]\BB$ and its analytic realization on $\mathcal Y^s$.}{\nthm{thm:form}}
\nrow{\lambda_{\rm cut}}{The degree $-1$ one-form on $\Hol$ pairing the field $\Psi$ with the variation $\dot\beta$ by the integrated trace.}{\eqref{eq:primitive}}
\nrow{\lambda_{\HW}}{The one-form on $\Sol$ obtained by descent of the time average of the real part of $\lambda_{\rm cut}$.}{\eqref{eq:timeform}}
\end{nlist}
\clearpage
\nhead{Free transport and spectral deformations}
\begin{nlist}
\nbar{Fixed determinant and the twisted path algebra}
\nrow{\mathfrak g_{\rm sl}}{Real $L_\infty$ model of the fixed-determinant equation on a gauge slice at an irreducible solution.}{\nsec{sec:formal}}
\nrow{\dol,\ \fix=\dol^\sigma}{Trace-free Dolbeault Lie algebra of the pair and its fixed subalgebra for $\sigma=h^{-1}f^*(-)h$.}{\eqref{eq:pair}}
\nrow{\mix}{Polynomial $\dol$-valued forms $a(t)+\dd t\,b(t)$ subject to the endpoint condition $a(1)=\sigma a(0)$.}{\nsec{sec:formal}}
\nbar{Unrestricted unitary fields and complex transport}
\nrow{U,\ D_t}{Complex time coefficient $(c-ix)/\sqrt2$ and transport operator $\partial_t+\sqrt2 U$ with traces allowed.}{\eqref{3-eq:variables}}
\nrow{X,\ P=\mathcal F_X}{Threefold $\operatorname{Tot}_S K_S$ and spectral sheaf of $(E,\Phi)$ on it.}{\nsec{3-sec:trace}}
\nrow{Z^j}{Subspace of $\Ext_X^j(P,P)$ fixed by $T^{-1}f^*(-)T$. In particular $Z^0$ is the endomorphism algebra of the triple.}{\nsec{scope:transport}}
\nrow{\mathcal D_{\HW}(R)}{Marked solution classes over a local Artin real algebra $R$ with residue $\R$, modulo gauges reducing to the identity.}{\nsec{scope:transport}}
\nrow{\mathcal D_f(R)}{Marked isomorphism classes of triples over $R_\C=R\otimes_\R\C$ with unrestricted determinant.}{\nsec{scope:transport}}
\nrow{*_{Q},\ \pi_+,\ \mathsf Q}{Real involution on curvature data, projection to its fixed space and symmetric complex bilinear pairing.}{\eqref{3-eq:star}}
\nrow{A_S,\ \mathcal A}{Spatial pair algebra and mixed algebra with time forms. The tangent complex of $\mathfrak H_f$ at the triple is $\mathcal A[1]$.}{\nsec{3-sec:trace}}
\nrow{H^j,\ H^2_+}{Harmonic representatives for $\mathcal A$ and the real subspace of $H^2$ fixed by $*_{Q}$.}{\nsec{3-sec:hodge}}
\nrow{K_0,\ \ka}{Unitary stabilizer of the solution and its Lie algebra.}{\nsec{3-sec:hodge}}
\nrow{H^1_{\HW},\ H^2_{\HW}}{Real infinitesimal deformations modulo gauge and the real cokernel, identified with $H^1_\R$ and $H^2_+\oplus\ka$.}{\eqref{3-eq:hodge}}
\nrow{k,\ P_y,\ \nu}{Holomorphic obstruction map, real surjection onto $H^2_+$ and residual moment map in the chart on $H^1$.}{\eqref{3-eq:charts}}
\nbar{Product geometry}
\nrow{Y,\ \FF}{For $f=\id$, the fourfold $X\times\GG_m$ and the spectral sheaf of $(E,\Phi,T)$. The coordinate $t'$ acts by $T$.}{\nsec{2-sec:ext}}
\nrow{E_\lambda,\ \mathcal C_\lambda}{Eigenbundle of semisimple $T$ and its pair complex with differential $[\Phi_\lambda,-]$.}{\nsec{2-sec:ext}}
\nrow{V^j}{Sum of $\HH^j(S,\mathcal C_\lambda)$ over the eigenvalues. Then $\Ext_Y^j(\FF,\FF)\simeq V^j\oplus V^{j-1}$.}{\eqref{2-eq:ext}}
\nrow{\mathcal D_Y(A')}{Marked isomorphism classes of flat deformations of $\FF$ over $A'_\C$ for a local Artin real algebra $A'$ with residue $\R$.}{\nsec{2-sec:complex}}
\nrow{Z(y),\ y=(v,u)}{Product obstruction map $(d\varphi(v),-\rho(u)v)$ for the pair potential $\varphi$ and infinitesimal stabilizer action $\rho$.}{\nsec{2-sec:complex}}
\end{nlist}
\clearpage
\nhead{Finite return and virtual degrees}
\begin{nlist}
\nbar{Pairs and their lifts}
\nrow{G=\langle f\rangle,\ m}{Cyclic group generated by $f$ and its order.}{\nsec{scope:lifts}}
\nrow{\cX\to X}{The chosen stack of pairs $(E,\Phi,\alpha)$ stable before lifting is a $\mu_r$-gerbe over its coarse scheme $X$.}{\nsec{scope:lifts}}
\nrow{F=X^f}{Projective fixed scheme of $f$ on the coarse pair scheme.}{\nsec{scope:lifts}}
\nrow{h,\ h^{(m)}}{Lift $E\to f^*E$ compatible with $\Phi$ and the determinant, and its return after $m$ steps.}{\eqref{7-eq:lift}}
\nrow{p:Z\to F}{The scheme $Z$ of all lifts is a $\mu_r$-torsor over $F$. The stack of lifted pairs is a $\mu_r$-gerbe over $Z$.}{\nsec{7-sec:spectral}}
\nbar{Prescribed return}
\nrow{\mathcal S,\ \mathcal V}{Quotient stacks $[S/G]$ and $[\operatorname{Tot}(K_S)/G]$ for the problem with $h^{(m)}=1$.}{\nsec{scope:normalized}}
\nrow{Z\subset\mathcal M_0}{For $h^{(m)}=1$, a projective open and closed union of equivariantly slope-stable triples in the coarse spectral scheme with fixed determinant and zero trace.}{\nsec{scope:normalized}}
\nrow{\chi_G(E)}{Invariant Euler characteristic for prescribed return.}{\eqref{4-eq:parity}}
\nrow{[Z]^{\rm vir}_{\rm sp}}{Virtual zero-cycle from the spectral obstruction theory for prescribed return.}{\eqref{4-eq:virtual}}
\nbar{Gauge classes, orientations and degrees}
\nrow{Z_{\HW}}{Solution classes corresponding to the selected $Z$ in the effective gauge quotient.}{\nsec{7-sec:germs}}
\nrow{e,\ e_I}{Local Fredholm degrees with the complex-covector and symbol orientations, respectively.}{\nsec{scope:lifts}}
\nrow{N_{\ct},\ N_I}{Counts over all lifts, given by $\deg e/r$ and $\deg e_I/r$.}{\nsec{scope:lifts}}
\nrow{\chi_f(x),\ \chi_0}{Euler characteristics of $H^\bullet(S,\End_0E)^G$ and $H^\bullet(S,\End_0E)$ at a fixed pair $x$.}{\eqref{7-eq:parity}}
\nrow{\nu_F,\ \chi(F,\nu_F)}{Behrend function of $F$ and its weighted Euler characteristic.}{\nsec{scope:lifts}}
\nbar{Vanishing cycles on the coarse pair scheme}
\nrow{\pi:\YYu\to\BBu}{Projection forgetting $\Phi$ and retaining the bundle with its determinant identification.}{\nsec{scope:lifts}}
\nrow{\mathcal L,\ \PP}{Orientation line $\pi^*\det\mathbb L_{\BBu}$ and the resulting perverse sheaf of vanishing cycles on $X$.}{\eqref{7-eq:orientation}}
\nrow{L(f,\PP)}{Supertrace of geometric pullback on the compactly supported hypercohomology of $\PP$ on $X^{\an}$.}{\nsec{scope:lifts}}
\end{nlist}
\endgroup
\clearpage

\section*{Acknowledgements}
\addcontentsline{toc}{section}{Acknowledgements}
\noindent\textbf{Statement on the use of AI.}
The author used OpenAI Codex (GPT-6) to review the literature, develop and check proofs, verify calculations, and draft and revise the manuscript. The author takes full responsibility for the content of this paper.

\begingroup\normalsize\raggedright

\endgroup

\bigskip
\noindent\begin{minipage}{\linewidth}
\small\raggedright
\textbf{Yexu Xing}\\[3pt]
Fudan University, Shanghai, China\\
Shanghai Institute for Mathematics and Interdisciplinary Sciences (SIMIS), Shanghai, China\\[2pt]
\href{mailto:25114020022@m.fudan.edu.cn}{\nolinkurl{25114020022@m.fudan.edu.cn}}
\end{minipage}\par
\end{document}